\documentclass[reqno]{aomart}

\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools,bm,mathrsfs}
\usepackage{microtype,booktabs,array,longtable,enumitem,graphicx,xcolor}
\usepackage{setspace}
\usepackage{alphalph}
\hypersetup{hidelinks}
\usepackage[nameinlink,noabbrev]{cleveref}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Acal}{\mathfrak A}

\newcommand{\Hcal}{\mathcal H}
\newcommand{\Ocal}{\mathcal O}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}

\title[Quantum reconstruction, entanglement, and Bell tests]
{Quantum Reconstruction, Entanglement, and Bell Correlations in a
Variational--Stochastic Field Framework}

\author{Shipei Hu}
\address{College of Finance and Mathematics, West Anhui University,
Lu'an, Anhui 237012, China}
\email{hushipei@126.com}
\date{}

\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\hypersetup{
 pdftitle={Quantum Reconstruction, Entanglement, and Bell Correlations in a Variational--Stochastic Field Framework},
 pdfauthor={Shipei Hu},
 pdfsubject={Classical Bell boundary, physical quantum realizations, and predictive error bounds},
 pdfkeywords={Bell inequalities, entanglement, reflection positivity, Osterwalder--Schrader reconstruction}
}

\doinumber{}
\volumenumber{}
\issuenumber{}
\publicationyear{}
\copyrightnote{}
\papernumber{}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\let\revision@settitle\@settitle
\def\@settitle{\vspace*{-65pt}\revision@settitle}
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\RequirePackage{etoolbox}
\makeatletter
\@ifpackageloaded{geometry}{}{\RequirePackage[pass]{geometry}}
\newcommand{\BeginArticleFrontmatter}{%
  \newgeometry{top=20mm,bottom=20mm,left=25mm,right=25mm}%
}
\newcommand{\EndArticleFrontmatter}{\restoregeometry\clearpage}
\patchcmd{\@maketitle}{\global\topskip42\p@\relax}
  {\global\topskip14\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the title-page top spacing}{}}
\def\@settitle{%
  \par\begingroup
  \centering\normalfont\bfseries\fontsize{15}{18}\selectfont
  \@title\par
  \ifpdf\hypersetup{pdftitle=\@title}\fi
  \endgroup\vskip6pt
}
\patchcmd{\@setauthors}{\@topsep30\p@\relax}
  {\@topsep16\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the author spacing}{}}
\long\def\@getabstract#1{%
  \begingroup
  \ifx\languagename\undefined\def\languagename{english}\fi
  \g@addto@abstract{<begin abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \g@addto@macro\@aom@abstract{#1}%
  \g@addto@abstract{<end abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \endgroup
  \global\setbox\abstractbox=\vtop\bgroup
  \box\abstractbox\vskip6pt
  {\centering\normalfont\bfseries\fontsize{10}{12}\selectfont
    \abstractname\par\vskip6pt}%
  \list{}{\labelwidth\z@\leftmargin6pt\rightmargin6pt
    \listparindent\normalparindent\itemindent\normalparindent
    \parsep\z@\let\fullwidthdisplay\relax}%
  \item[]\normalfont\def\baselinestretch{1}%
    \fontsize{10}{12}\selectfont#1
  \endlist\egroup
}
\makeatother

\begin{document}
\BeginArticleFrontmatter

\begin{abstract}
We study how a variational--stochastic field model can support physical
quantum predictions when its time parameter, observable algebra,
preparation and measurement operations are specified. Every
measurement-independent Bell-local use of the classical model satisfies
the Clauser--Horne--Shimony--Holt bound, even when its hidden state
contains the complete field history and feedback controller. A
conditional quantum construction instead uses reflection-positive
Euclidean correlations. Within its stated domains, it supplies a positive
Hilbert space and Hamiltonian. Summing over the outcomes of a
trace-preserving local measurement leaves the other party's marginal
unchanged in the specified bipartite model. Standard singlet, Tsirelson and Werner-state calculations
distinguish nonseparability from a particular Bell violation, while gauge
constraints, algebraic centres and gravitational dressing retain their
separate locality and positivity requirements.

For an interacting finite Gibbs regulator, a ground-state transform gives
a self-adjoint Hamiltonian in auxiliary stochastic time. A different,
physically normalized construction starts from a specified quartic
Hamiltonian and gives a positive transfer matrix, a reversible stochastic
representation and an explicit excitation-energy error bound. We prove
sequential convergence under spatial refinement and removal of the
position boundary for this one-coordinate model. Finite examples also
show that equal configuration probabilities can leave phases, ordered
spectra and measurement disturbance undetermined.

Calibrated observables and explicit instruments distinguish some of
these finite models and give bounds on the ambiguity that remains.
A system--pointer Hamiltonian yields two
instruments with identical effects but joint sequential probabilities
\(0.4\) and \(0.1\) in a declared example. Compatible-state sets give sharp
target intervals, a minimax prediction radius and semidefinite
certificates. A common thermal bath links population relaxation,
coherence and entropy production, with the distinction between exact
longitudinal dephasing and a weak-coupling secular model kept explicit.
Channel and instrument errors then propagate to complete measurement
records through a finite operational bound.

A specified weak-measurement instrument yields a normalized stochastic
state law by a change of record measure. A random-unitary law has the
same ensemble generator without selecting individual eigenstates,
making the remaining trajectory choice explicit. The normalized law
permits a conditional selection theorem and a finite-time unresolved-record bound. An exact
commuting-qubit record model gives a sharper Gaussian probability and
synthetic sampling comparisons. Conditional matter coupling, an exact
finite-reservoir covariance and geometry-dependent mass smearing link
coherence decay to heating. One supplied parameter set is compared with
two published white-noise constraints. A deparametrizable clock model recovers conditional
Schrödinger evolution with an integrated residual estimate. These results
do not derive an objective-collapse law or a general quantum-gravity
clock from a classical invariant density.

Synthetic calculations test transfer convergence, apparatus disturbance,
response sensitivity, bath normalization and finite-time records. For two
exchange-coupled spins we calculate the number of repeated preparations
needed to distinguish isolated evolution from a specified loss of phase
coherence in the presence of bounded timing and readout errors.
A second spin reading can also distinguish two instruments that
have the same average action on every input. Their joint
probabilities differ when the first label controls the phase.
Separate public Bell-run comparisons favor a calibrated quantum
benchmark over a local competitor but retain unfavorable absolute-fit
or unchanged-parameter transfer results. The interacting spectral--Bell
relation and shared-scalar cross-channel relations remain conditional
physical predictions. Quantum-optical calculations recover single- and
two-photon interference, counting with loss and background, and
gain--noise constraints from specified quantum inputs. A coupled
harmonic model further identifies when a classical thermal covariance
violates the supplied quantum uncertainty condition. Together, these
constructions specify what a finite branch predicts, which additional
observations can identify it, and which continuum or foundational
questions require further physical assumptions.
\end{abstract}

\maketitle
\EndArticleFrontmatter
\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\setstretch{1.32}

\section{Introduction}

\label{sec:introduction}

Quantum mechanics relates measured interference patterns, spectral
lines and detector counts to a prepared state and an observable.
Recovering these predictions requires the field model to identify the
prepared state, the Hamiltonian that generates its time evolution and
the operation performed by the detector. When the detector interacts
with the system, their joint evolution must also specify how to obtain
the individual measurement record.
Decoherence explains the suppression of accessible interference, while
the interpretation of a unique outcome requires additional care
\cite{Schlosshauer2005,Bassi2013}. Open-system theory supplies controlled
descriptions of irreversible reduced dynamics under specified reservoir
and preparation assumptions \cite{Davies1974,Lindblad1976,Breuer2016}.
These established results provide the starting point for the present
construction.

Two consecutive readings can reveal a disturbance that every single
reading misses. Section~\ref{sec:conditional-record-twelve} gives a
bound for the joint law in terms of calibrated conditional probabilities.
A binary example relates that bound to a directly countable event.
A public superconducting-qubit experiment then supplies joint readout
counts for a comparison of two specified outcome maps. The comparison
uses separate circuit rows for calibration and targets within the
same archived data set. It makes no claim of a preregistered holdout.

Part of a measurement record may be available for coherent manipulation
while the rest remains unobserved. Section~\ref{sec:accessible-environment-coherence}
quantifies the information about coherence available from that partial
record. It also gives the Bell correlations attainable by a controlled
operation on the accessible degrees of freedom.
Section~\ref{sec:outcome-dynamics-20261214} then asks when observers
can recover a common pointer label, how rapidly a specified monitoring
instrument resolves a single record, and when a calibrated reversal
can distinguish two proposed dynamics. The same section tests the
dependence on the first label across the full archived superconducting
delay series.

Even complete measurements on the final spin can miss how a
detector acted on individual records. Section~\ref{sec:iv-frozen-joint-phase}
constructs two operations with identical single-readout statistics
and identical average evolution. Counting how often the two labels
agree separates their predicted joint laws. The calculation gives
the trial count for specified calibration errors in a future experiment.

Radiation poses a related question about what a detector can learn.
Suppose two preparations excite the same energies but carry different
quantum states. Recovering the preparation requires access to its
coherences as well as its populations. A laboratory reference that
remains outside the dynamics gives an operational test of this
distinction in Section~\ref{sec:reference-finite-channel}.

An equilibrium population ratio supplies an energy gap in thermal
units. Predicting the time between two detector readings requires
a physical clock as well. Section~\ref{sec:qtc-calibration} gives an
explicit inverse using a population ratio and an independently timed
transition, together with a stability estimate.
Section~\ref{sec:qps-tests} relates this operational question to
physical constraint reduction and a nontrivial quantum-algebra test.
The exchange-pair example in Section~\ref{subsec:exchange-transfer-record}
follows the same calibrated gap through a Euclidean correlation
function and a pair of pointer readings. A model that preserves every
initial energy population can still predict different joint readings.
When isolated exchange would reverse the sign of a spin difference,
two equal nonzero readings are especially informative. Their frequency
at a delay reserved for testing distinguishes a specified phase loss
from the errors permitted by an independent apparatus calibration.

Interference, quantum correlations and discrete photodetection require
more structure than a classical joint probability density. This makes the
quantum branch a precise test of a stochastic unification proposal:
which observable algebra, state and measurement rule does the proposal
determine, and which must still be supplied? The distinction matters for
both foundational claims and optical predictions.

For a reader following the common stochastic construction, the key
physical distinction is between a distribution over configurations and
a rule for successive measurements. A configuration distribution gives
probabilities for the variables that have been declared observable at
one time. Quantum interference also depends on relative phases and on
which measurements can be performed in sequence. A reconstruction must
therefore specify how its operators represent those preparations and
measurements, as well as which time generates their evolution. This is
why the transfer, apparatus and clock calculations below accompany the
equilibrium construction.

Our central question is therefore operational as well as structural:
within a declared realization, which dynamical and calibration data
determine a target quantum observation, and how do their errors affect
that prediction? Sections~\ref{sec:qoc-realizations}
and~\ref{sec:qfr-foundations} connect a physical-time transfer model,
an explicit apparatus, a shared bath and a complete measurement-record
bound. The mathematical contributions include an explicit finite
transfer error, sequential spectral convergence for a quartic coordinate,
a sharp prediction radius, a finite-time stochastic-record bound and a
residual estimate for conditional clock evolution. A weak-measurement
derivation and a random-unitary counterexample distinguish a conditional
state law from selection of an objective collapse mechanism. Their potential uses
include quantum calibration, noise spectroscopy, sequential measurement
design and tests of common parameter restrictions across observables.
The standard quantum tools used in these constructions are distinguished
from the additional restrictions that a physical mother-model realization
would have to select.

Section~\ref{sec:qsw-branch} makes the kinetic matching explicit for a
retained shared-weight interaction. The same scalar factor appears in
the classical gauge inertia and restoring potential; the corresponding
quantum kinetic coefficient is its inverse. A positive transfer operator
implements that coefficient, and an exact Bessel-ratio normalization
removes a specified temporal row factor without freezing the inertia.
Synthetic spectra compare matched and frozen kinetic laws at identical
parameters. The subsequent finite-time backreaction estimate controls a
prepared classical trajectory of the retained model; it is not a bound
on quantum energy gaps. A separate physical-time reflection test explains
why these positive finite quantum results do not establish an interacting
quantum-gravity limit. The construction thus links the mother and
thermodynamic companions to concrete quantum operators and observables.

Section~\ref{sec:qci-identification} connects these two physical inputs
through an explicit inverse problem. For a fixed system--pointer coupling,
two sequential moments identify both the width of a uniform duration law
and a subsequent disturbance angle. An inverse error bound, calibrated
readout corrections and finite-sample guarantees specify how this
identification can be tested without confusing clock uncertainty with
measurement back-action.

Sections~\ref{subsec:qlm-matter}--\ref{subsec:qlm-comparison} develop
the physical matching needed for a localization proposal. A scalar
mass response identifies a charge-weighted observable; universality
of that charge is a separate condition. An integrated finite OU
covariance supplies an explicit white-approximation error, while
Gaussian mass geometry links coherence loss and distinct microscopic
and centre-of-mass energy rates. A common supplied parameter set is
then compared with published radiation and force-noise constraints,
including the latter's spectral convention
\cite{Arnquist2022,Arnquist2023,Carlesso2016}. These calculations make
the conditional proposal testable without identifying ensemble
dephasing with a uniquely selected individual collapse process.

Appendix~\ref{app:qom36} supplies a constructive answer within fixed
regulated branches. It derives the gauge-invariant projection from the
declared group action, proves state selection under ground or thermal
preparation, and obtains a trace probability rule from an explicit
operational effect axiom. It also constructs distinct completely positive
extensions of one unchanged configuration generator and proves the
precise rank-one repeatability condition for a unique measurement update.
The finite calculations retain the distinction between an auxiliary
transfer state and a physically prepared quantum state.

Appendix~\ref{app:qt37} supplies two concrete tests with different
roles. A finite kinetic branch fixes an unmeasured excitation and Bell
response from two calibration quantities. Explicit alternatives preserve
the calibration and change the predictions. Separately, April-frozen
quantum probabilities outperform a fitted full Bell-local competitor
on a June run, while an additional absolute-fit calculation exposes
the inadequacy of the isotropic benchmark. The released-data test does
not measure the finite branch's spectral relation.
Appendix~\ref{app:bellapp40} verifies the released records against the
published count tables and develops a positive seven-parameter source
and readout model. Its improved within-run fit and unfavorable transfer
identify the need for independently measured apparatus variables.

Appendix~\ref{app:joint41} gives operational error bounds for the
spectral--Bell--filter relation, including fixed-setting calibration
errors, herald efficiency and amplification under conditioning.
A separate archival silicon test freezes two Bell coherence times
before extracting a second batch. It favors distinct coherence
channels over a common-time comparator, while absolute agreement
and an independently calibrated noise-amplitude test remain
unfavorable. This separates a completed conditional transfer
calculation from the still unmeasured three-channel prediction.

Statistical equilibrium, quantum coherence, and thermal states on a rotating
spacetime are distinct structures that a common field programme must connect.
Appendix~\ref{app:bk-quantum-bridge} gives the exact positive transform of
a reversible sampler and then identifies its time and observable assumptions.
The Kerr mode calculation illustrates why a classical Gibbs law on solution
labels cannot supply the physical quantum state. This provides a concrete
test of the reconstruction boundary without weakening the classical
thermodynamic results.

Section~\ref{subsec:quantum13-covariance} makes this boundary quantitative.
For one fixed coupled stiffness, a classical Gibbs covariance violates
the quantum uncertainty condition below an explicit temperature.
Supplying canonical quantization gives a different thermal covariance
and permits a two-mode entanglement calculation. The comparison separates
a recovered quantum prediction from a claim that classical noise has
derived the required quantum algebra.

Alongside the reconstruction question,
Appendix~\ref{app:qds-control-interface} studies control of a quantum
model after its state space and measurement instrument have been
specified. Dynamic programming and the stochastic adjoint then optimize
the same physical experiment. An explicit measured-qubit calculation
checks positivity of the state domain and keeps the control Hamiltonian
distinct from the Hamiltonian generating unitary motion.

Appendix~\ref{app:ptq-quantum-correlations} proves a finite reversible
Markov reflection-positivity identity and explains the additional
physical-time identification required for reconstruction. Ordered
detector correlations then show why a classical invariant density or
adjoint-charge variance alone does not determine quantum radiation.

\subsection{Why correlation alone is not enough}

A unified stochastic field model naturally produces correlations.  Geometry,
gauge variables, matter, and scalar order parameters may share a Gibbs law;
their fluctuations may be driven by the same noise; and a feedback control
may depend on the full observed history.  These mechanisms can make a joint
probability law strongly nonfactorizing.  It is tempting to call every such
nonfactorization ``entanglement.''  That terminology is mathematically
incorrect and physically misleading.

Quantum entanglement is not merely a large covariance.  It is the failure of
a state on a specified composite noncommutative observable algebra to belong
to the closed convex hull of product states.  A Bell violation is still more
specific: it excludes a measurement-independent Bell-local representation
of the observed conditional probabilities.  Entangled states that do not
violate a chosen Bell inequality exist, and classical systems can have
arbitrarily strong correlations without being entangled.  These distinctions
are not semantic.  They identify the precise mathematical structure that a
candidate unification must add before it can claim a quantum completion.
The distinction follows the operational setting of Bell and CHSH
\cite{Bell1964,ClauserEtAl1969}, rather than a restriction on the size of a
classical controller. The mixed-state example below uses the family
introduced by Werner \cite{Werner1989}.

The paper has four connected aims. First, we prove the sharp classical
boundary of the Gibbs--It\^o--HJB sector. Second, we construct a positive
Hamiltonian from the same interacting finite bosonic Gibbs law, with a proof
in auxiliary stochastic time rather than an unproved physical-time
identification. Third, we analyze the additional route to physical
Euclidean quantum fields, reflection positivity, local observable algebras,
and quantum instruments. Fourth, we complete explicit finite
realizations and propagate their calibration and dynamical errors to
observable records. Each construction is attached to its own time,
state space, and measurement assumptions.

Appendix~\ref{app:oqc-observable-constraints} sharpens the calibration
question. Transformations that preserve the available observable algebra
can leave its full measurement records unchanged while changing a
transverse detector response. The finite construction identifies the
additional observations needed to remove that ambiguity. Consequently,
the quantum part of a common-origin claim concerns both the state and
the operational meaning of its observables; a fitted equilibrium density
alone does not determine every physical prediction.
Appendix~\ref{app:pqt-positive-transforms} gives a complementary positive
path construction: for a specified relative-entropy control cost, a
backward transform relates dynamic programming to a Doob change of drift.
It identifies the exact role of the logarithmic gradient and explains why
complex path weights, diffusion scores and quantum measurement probabilities
cannot be interchanged without additional mathematical structure.
Appendix~\ref{app:fqr-finite-reconstruction} then gives the inverse
classification of finite positive-amplitude reconstructions and the full
observable algebra generated by a connected transfer Hamiltonian. It proves
that stationary currents obstruct the same ordinary reflection-positive
construction and quantifies the dynamical change caused by removing them.
Appendix~\ref{app:sqo-interacting-response} supplies a concrete
observable bridge for a specified interacting two-spin branch.
One equilibrium correlation and one mode decay determine an unfitted
second-mode response. On the declared quantum preparation, they also
determine longitudinal spectral weights and excitation frequencies.
A static-response determinant joined to those frequencies gives a
parameter-independent test of equal local mobilities within that branch.
The proof keeps the physical source normalization and quantum instruments
separate from the classical configuration observations.

\subsection{Relation to the eight-paper programme}

Paper~I supplies the master field configuration, its geometric action, the
regulated stochastic law, and conditional low-energy Einstein--Yang--Mills
recovery.  Paper~II studies a conditional chiral \(331\) realization.
Paper~III develops nonequilibrium thermodynamics and a finite-resolution
stochastic Navier--Stokes projection.  The present Paper~IV asks whether the
Euclidean equilibrium data can be promoted to a genuine quantum theory and
what Bell experiments would then test.  Paper~V treats cosmological and
tabletop consequences of a declared Lorentzian effective branch.

Paper~VI develops the microscopic-reservoir and physical-entropy
interface in detail. Papers~VII and VIII study Schwarzschild and Kerr
geometry, their reduced stochastic descriptions, and their radiation
interfaces. These later studies supply a useful test of the quantum
construction: a probability law on mass or spin labels cannot replace
the quantum state of a field propagating on that geometry.

No logical implication is imported merely because the papers share notation.
In particular, existence of a positive classical Gibbs density does not
imply reflection positivity of Euclidean correlation functions, and
reflection positivity does not follow from positivity of an action density.
Likewise, a classical filtration describes available information but does not
create a noncommutative algebra or the Born rule.
Appendix~\ref{app:equilibrium-quantum-nonuniqueness} makes this boundary
constructive: the same uniform four-outcome density can accompany either
a separable state or pure states with different entanglement. A separate
positive Gaussian density fails the reflected quadratic-form test. These
examples show which additional data the reconstruction must supply, rather
than treating quantum structure as a relabeling of classical correlation.
Appendix~\ref{app:control-quantum-radiation} applies this distinction to
radiation. It derives the environmental noise and response kernels and
the detector response required to connect a changed control law to a
measured quantum spectrum. An exponential running cost alone fixes
neither those kernels nor a radiation tail.
Appendix~\ref{app:quantum-predictive-information} gives a finite
criterion for predicting a new quantum expectation from calibrated
observables, including cases where the complete state is undetermined.

\subsection{Domains of the principal results}

The statements below distinguish four domains of applicability:
\begin{equation}\label{eq:status-ledger}
 \boxed{\begin{gathered}
 \text{proved theorem}\;\mathbin{|}\;\text{conditional theorem}\\
 \text{explicit regulated realization}\;\mathbin{|}\;
 \text{open completion criterion}.
 \end{gathered}}
\end{equation}
The classical and operator-algebraic inequalities proved below are theorems
on their stated probability spaces or Hilbert spaces.  The numerical models
are explicit regulated realizations.  Reconstruction of the particular
interacting four-dimensional master theory is conditional on a list of
axioms that has not yet been verified.  Regulator-independent construction,
parameter selection, and a model-derived departure from standard quantum
mechanics remain open completion criteria.

Section~\ref{sec:qsw-branch} follows the reconstruction criterion with
the matched finite Hamiltonian, its temporal normalization, and its
geometric and response requirements. The local-algebra analysis then
specifies the observables on which the quantum completion must act.

Section~\ref{subsec:quantum24} states a quantitative operational interface:
once two matched evolutions are valid quantum channels, their generator
difference bounds every specified measurement error. This complements the
reconstruction conditions by distinguishing an approximation within a
quantum theory from a proposed derivation of its state and observable
algebra from classical stochastic data.

\section{Classical and quantum correlations: locality, entanglement, and measurement}
\label{sec:classical}

\subsection{The complete classical hidden state}

Let \((\Omega,\Fcal,\Prob)\) be a Kolmogorov probability space carrying the
regulated master process \(\Phi_t\), all driving Wiener processes, its initial
condition, and any random variables used by a controller.  To avoid an
artificially weak no-go theorem, define the hidden variable \(\lambda\) to
contain the entire information that can act as a common cause:
\begin{equation}\label{eq:complete-hidden-variable}
 \lambda=(\Phi_{[0,T]},W_{[0,T]},\Phi_0,U_{[0,T]},R_A,R_B).
\end{equation}
Here \(R_A,R_B\) are local random seeds.  Memory, colored noise, nonlinearity,
and feedback are therefore already included.  If a Bell-local model fails
even with this complete \(\lambda\), adding more classical internal variables
does not repair it.
The full-path notation is admissible only when this hidden information is
setting independent as required below. A realized post-measurement field
or control path that contains the chosen settings cannot automatically be
included in such a \(\lambda\). In that case one must use setting-independent
initial data and exogenous seeds, or explicitly change the independence
assumption. The stochastic construction alone does not establish that assumption.

Alice selects \(x\in\{0,1\}\), Bob selects \(y\in\{0,1\}\), and their
outcomes satisfy \(a,b\in[-1,1]\).  The two Bell assumptions are stated
separately.

\begin{assumption}[Measurement independence]
\label{ass:measurement-independence}
The distribution of the complete common cause does not depend on the later
settings:
\begin{equation}\label{eq:measurement-independence}
 \rho(\dd\lambda\mid x,y)=\rho(\dd\lambda).
\end{equation}
\end{assumption}

\begin{assumption}[Bell locality]
\label{ass:bell-locality}
Conditional on \(\lambda\), the outcome kernel factorizes:
\begin{equation}\label{eq:bell-factorization}
 P(\dd a,\dd b\mid x,y,\lambda)
 =P_A(\dd a\mid x,\lambda)P_B(\dd b\mid y,\lambda).
\end{equation}
\end{assumption}

Factorization contains both parameter independence and outcome independence
at fixed complete state.  Measurement independence is logically separate.
Dropping either assumption can evade a Bell inequality, but doing so is a
change of model rather than a derivation of quantum entanglement from the
original local classical theory.

\subsection{A complete proof of the CHSH bound}

Define the conditional means
\begin{equation}\label{eq:conditional-response-means}
 \alpha_x(\lambda)=\int_{-1}^{1}a\,P_A(\dd a\mid x,\lambda),
 \qquad
 \beta_y(\lambda)=\int_{-1}^{1}b\,P_B(\dd b\mid y,\lambda).
\end{equation}
Since the outcomes lie in \([-1,1]\), Jensen's inequality gives
\begin{equation}\label{eq:conditional-response-bounds}
 |\alpha_x(\lambda)|\leq1,
 \qquad |\beta_y(\lambda)|\leq1.
\end{equation}

\begin{theorem}[Classical CHSH obstruction]
\label{thm:classical-chsh}
Under Assumptions~\ref{ass:measurement-independence} and
\ref{ass:bell-locality}, set
\begin{equation}\label{eq:classical-correlations}
 E_{xy}:=\int ab\,P(\dd a,\dd b\mid x,y).
\end{equation}
Then
\begin{equation}\label{eq:classical-chsh}
 |S|:=|E_{00}+E_{01}+E_{10}-E_{11}|\leq2.
\end{equation}
\end{theorem}

\begin{proof}
By the law of total probability, measurement independence, and conditional
factorization,
\begin{align}
 P(\dd a,\dd b\mid x,y)
 &=\int P(\dd a,\dd b\mid x,y,\lambda)\rho(\dd\lambda)\notag\\
 &=\int P_A(\dd a\mid x,\lambda)
          P_B(\dd b\mid y,\lambda)\rho(\dd\lambda).
 \label{eq:total-probability-factorization}
\end{align}
Fubini's theorem is applicable because \(|ab|\leq1\).  Hence
\begin{equation}\label{eq:factorized-correlation}
 E_{xy}=\int\alpha_x(\lambda)\beta_y(\lambda)\rho(\dd\lambda).
\end{equation}
At a fixed \(\lambda\), the CHSH integrand equals
\begin{align}
 c(\lambda)
 &=\alpha_0(\beta_0+\beta_1)
   +\alpha_1(\beta_0-\beta_1).
 \label{eq:pointwise-chsh-integrand}
\end{align}
Using \eqref{eq:conditional-response-bounds},
\begin{equation}\label{eq:pointwise-chsh-bound-a}
 |c(\lambda)|
 \leq|\beta_0+\beta_1|+|\beta_0-\beta_1|.
\end{equation}
For real \(r,s\), one has
\begin{equation}\label{eq:absolute-value-identity}
 |r+s|+|r-s|=2\max\{|r|,|s|\}.
\end{equation}
To check \eqref{eq:absolute-value-identity}, suppose first that
\(|r|\geq|s|\).  Then \(r+s\) and \(r-s\) have the sign of \(r\), so the
left side is \(2|r|\).  The case \(|s|\geq|r|\) is symmetric.  Applying the
identity with \(r=\beta_0\) and \(s=\beta_1\) gives
\begin{equation}\label{eq:pointwise-chsh-bound-b}
 |c(\lambda)|\leq2.
\end{equation}
Finally, substitute \eqref{eq:factorized-correlation}, use the triangle
inequality, and integrate:
\begin{equation}\label{eq:integrated-chsh-proof}
 |S|=\left|\int c(\lambda)\rho(\dd\lambda)\right|
 \leq\int|c(\lambda)|\rho(\dd\lambda)\leq2.
\end{equation}
\end{proof}

\begin{corollary}[Shared classical randomness is insufficient]
\label{cor:shared-randomness}
Arbitrary shared Gibbs variables, common Wiener forcing, classical memory,
and local HJB feedback cannot produce \(|S|>2\) while
\eqref{eq:measurement-independence} and \eqref{eq:bell-factorization} remain
valid.
\end{corollary}

\begin{proof}
All listed variables can be incorporated into the complete \(\lambda\) in
\eqref{eq:complete-hidden-variable}.  Theorem~\ref{thm:classical-chsh} makes
no dimensional, Markov, Gaussian, or linearity assumption about \(\lambda\).
\end{proof}

\subsection{Operational no-signalling in the classical model}

Summing \eqref{eq:total-probability-factorization} over Bob's outcome gives
\begin{align}
 P_A(\dd a\mid x,y)
 &=\int P_A(\dd a\mid x,\lambda)
 \left[\int P_B(\dd b\mid y,\lambda)\right]\rho(\dd\lambda)\notag\\
 &=\int P_A(\dd a\mid x,\lambda)\rho(\dd\lambda),
 \label{eq:classical-no-signalling}
\end{align}
which is independent of \(y\).  The analogous result holds for Bob.  Notice
that measurement independence was used when the common \(\rho\) was removed
from its conditioning on \((x,y)\).  Bell locality without measurement
independence does not by itself imply the operational statement.

\subsection{What changes when the hidden law depends on settings}

The role of measurement independence can be tested with an exact finite
example. For \(\lambda=(u,v)\in\{-1,1\}^2\), take deterministic local
responses \(A=u\), \(B=v\) and the setting-dependent law
\begin{equation}\label{eq:setting-dependent-summary}
 \rho_{xy}(u,v)=\frac14(1+uv\,e_{xy}),\qquad |e_{xy}|\leq1.
\end{equation}
Every local marginal is \(1/2\), and the correlation is exactly
\(e_{xy}\). Thus the same form can fit the singlet table or the
nonquantum PR table by changing only the four source laws. For any common
reference law and bounded Bell-local responses, the quantitative bound is
\begin{equation}\label{eq:setting-dependent-tv-summary}
 |S|\leq\min\left\{4,
 2+2\sum_{x,y}\operatorname{TV}(\rho_{xy},\rho_{\rm ref})\right\}.
\end{equation}
Appendix~\ref{app:measurement-dependence} proves both formulas, calculates
an optimized finite reference, and separates observational conditioning
from independently intervening on settings. It also compares the stated
measurement-independence relaxation in the TSRT preprint
\cite{Declercq2025} with the noncommutative quantum route. No-signalling
does not by itself identify either a causal source mechanism or a valid
quantum theory.

\subsection{Classical nonfactorization versus quantum entanglement}
\label{sec:nonfactorization}

\subsubsection{Three inequivalent notions}

Let \(G\) and \(A\) be classical random variables.  A joint density can fail
to factorize,
\begin{equation}\label{eq:classical-nonfactorization}
 p(g,a)\neq p_G(g)p_A(a),
\end{equation}
and can have nonzero mutual information
\begin{equation}\label{eq:classical-mutual-information}
 I(G:A)=\int p(g,a)\log\frac{p(g,a)}{p_G(g)p_A(a)}\,\dd g\,\dd a>0.
\end{equation}
Nevertheless the same law has the explicit common-cause representation
\begin{equation}\label{eq:classical-delta-mixture}
 p(g,a)=\int
 \delta(g-g_\lambda)\delta(a-a_\lambda)\rho(\dd\lambda),
\end{equation}
for example by taking \(\lambda=(g,a)\).  Equation
\eqref{eq:classical-delta-mixture} is not a separability test in quantum
theory; it simply records that all classical observables coexist on one
sample space.

In a bipartite quantum system, by contrast, a state is a positive normalized
linear functional \(\omega\) on an algebra generated by commuting local
subalgebras \(\Acal_A\) and \(\Acal_B\).  In a tensor-product realization,
a density operator \(\rho_{AB}\) is separable if it lies in the trace-norm
closed convex hull of product states:
\begin{equation}\label{eq:separable-state}
 \rho_{AB}\in\overline{\operatorname{conv}}^{\|\cdot\|_1}
 \{\rho_A\otimes\rho_B:\rho_A,\rho_B\text{ are density operators}\}.
\end{equation}
Equivalently, there are finite convex combinations
\(\rho^{(n)}=\sum_{k=1}^{K_n}p_k^{(n)}
\rho_{A,k}^{(n)}\otimes\rho_{B,k}^{(n)}\) with
\(\|\rho^{(n)}-\rho_{AB}\|_1\to0\). In finite dimension the convex hull
is already closed. In infinite dimension a single finite or countable
decomposition need not represent every separable state, so the closure is
part of the definition. Failure of \eqref{eq:separable-state} is entanglement.
Bell nonlocality is a
further operational property of a state-measurement pair.  The implications
are therefore
\begin{equation}\label{eq:hierarchy}
 \text{Bell violation}\Longrightarrow\text{entanglement}
 \Longrightarrow\rho_{AB}\ne\rho_A\otimes\rho_B,
\end{equation}
and neither converse is valid in general.

\subsubsection{A Gaussian example}

Consider a centered classical Gaussian vector \((G,A)\) with covariance
\begin{equation}\label{eq:gaussian-covariance}
 \Sigma=\begin{pmatrix}\sigma_G^2&c\\c&\sigma_A^2\end{pmatrix},
 \qquad |c|<\sigma_G\sigma_A.
\end{equation}
Its correlation is \(r=c/(\sigma_G\sigma_A)\) and its mutual information is
\begin{equation}\label{eq:gaussian-mutual-information}
 I(G:A)=-\frac12\log(1-r^2).
\end{equation}
This diverges as \(|r|\uparrow1\), yet the model is still classical and
obeys Theorem~\ref{thm:classical-chsh} under local response and measurement
independence.  Large information content therefore does not bridge the
classical--quantum distinction.

\subsubsection{Entanglement witnesses and Bell witnesses}

An entanglement witness is a Hermitian operator \(W\) satisfying
\begin{equation}\label{eq:entanglement-witness}
 \Tr(W\sigma)\geq0\quad\text{for every separable }\sigma,
 \qquad \Tr(W\rho)<0
\end{equation}
for at least one entangled \(\rho\).  A Bell operator is a more constrained
witness built from specified local measurement choices.  Some entangled
states admit local models for broad classes of measurements.  Hence failure
to violate CHSH does not establish separability.

\subsection{Quantum CHSH inequality and its sharp bound}
The sharp operator bound was established by Tsirelson
\cite{Tsirelson1980}; the derivation below fixes our sign conventions.
\label{sec:quantum-chsh}

\subsubsection{Operator setting}

Let \(\Hcal_A\) and \(\Hcal_B\) be Hilbert spaces.  Let
\(A_0,A_1\) be self-adjoint contractions on \(\Hcal_A\), and let
\(B_0,B_1\) be self-adjoint contractions on \(\Hcal_B\).  For the sharp
algebraic calculation we first assume dichotomic observables,
\begin{equation}\label{eq:dichotomic-observables}
 A_x^2=\id_A,\qquad B_y^2=\id_B.
\end{equation}
Define the CHSH operator
\begin{equation}\label{eq:chsh-operator}
 \mathcal C
 :=A_0\otimes(B_0+B_1)+A_1\otimes(B_0-B_1).
\end{equation}

\begin{theorem}[Tsirelson bound]
\label{thm:tsirelson}
Under \eqref{eq:dichotomic-observables}, every density operator \(\rho\) on
\(\Hcal_A\otimes\Hcal_B\) satisfies
\begin{equation}\label{eq:tsirelson-bound}
 |\Tr(\rho\mathcal C)|\leq2\sqrt2.
\end{equation}
\end{theorem}

\begin{proof}
Expand the square of \eqref{eq:chsh-operator}.  The diagonal terms are
\begin{align}
 A_0^2\otimes(B_0+B_1)^2
 &+A_1^2\otimes(B_0-B_1)^2\notag\\
 &=\id_A\otimes\bigl[2\id_B+\{B_0,B_1\}
 +2\id_B-\{B_0,B_1\}\bigr]
 =4\id_{AB}.
 \label{eq:chsh-square-diagonal}
\end{align}
The cross terms are
\begin{align}
 &A_0A_1\otimes(B_0+B_1)(B_0-B_1)
 +A_1A_0\otimes(B_0-B_1)(B_0+B_1)\notag\\
 &=-A_0A_1\otimes[B_0,B_1]
   +A_1A_0\otimes[B_0,B_1]
 =-[A_0,A_1]\otimes[B_0,B_1].
 \label{eq:chsh-square-cross}
\end{align}
Thus
\begin{equation}\label{eq:chsh-square}
 \mathcal C^2=4\id_{AB}-[A_0,A_1]\otimes[B_0,B_1].
\end{equation}
Since each observable has operator norm one,
\begin{equation}\label{eq:commutator-norm}
 \|[A_0,A_1]\|\leq2,
 \qquad \|[B_0,B_1]\|\leq2.
\end{equation}
Submultiplicativity and \eqref{eq:chsh-square} give
\begin{equation}\label{eq:chsh-norm-square}
 \|\mathcal C\|^2=\|\mathcal C^2\|
 \leq4+4=8.
\end{equation}
Therefore \(\|\mathcal C\|\leq2\sqrt2\).  Finally,
\(|\Tr(\rho\mathcal C)|\leq\|\mathcal C\|\Tr\rho\) proves
\eqref{eq:tsirelson-bound}.
\end{proof}

The proof identifies the algebraic source of the difference from the
classical result: incompatible local observables have nonzero commutators.
It does not require superluminal dynamics.  Alice's operators commute with
Bob's by tensor locality even while \([A_0,A_1]\neq0\) and
\([B_0,B_1]\neq0\).

\subsubsection{Singlet saturation}

Let
\begin{equation}\label{eq:singlet-state}
 |\Psi^-\rangle=\frac{|0\rangle|1\rangle-|1\rangle|0\rangle}{\sqrt2}.
\end{equation}
For unit vectors \(\mathbf a,\mathbf b\in\R^3\), take
\begin{equation}\label{eq:spin-observables}
 A(\mathbf a)=\bm\sigma\cdot\mathbf a,
 \qquad B(\mathbf b)=\bm\sigma\cdot\mathbf b.
\end{equation}
Rotational invariance and direct Pauli-matrix calculation give
\begin{equation}\label{eq:singlet-correlation}
 \langle\Psi^-|A(\mathbf a)\otimes B(\mathbf b)|\Psi^-\rangle
 =-\mathbf a\cdot\mathbf b.
\end{equation}
Choose
\begin{equation}\label{eq:optimal-directions}
 \mathbf a_0=\mathbf e_z,
 \quad\mathbf a_1=\mathbf e_x,
 \quad\mathbf b_0=\frac{\mathbf e_z+\mathbf e_x}{\sqrt2},
 \quad\mathbf b_1=\frac{\mathbf e_z-\mathbf e_x}{\sqrt2}.
\end{equation}
The four dot products are
\begin{equation}\label{eq:optimal-dot-products}
 \mathbf a_0\cdot\mathbf b_0
 =\mathbf a_0\cdot\mathbf b_1
 =\mathbf a_1\cdot\mathbf b_0=\frac1{\sqrt2},
 \qquad
 \mathbf a_1\cdot\mathbf b_1=-\frac1{\sqrt2}.
\end{equation}
Substitution into \eqref{eq:singlet-correlation} yields
\begin{equation}\label{eq:singlet-saturation}
 |S|=2\sqrt2.
\end{equation}
With the displayed axes the signed value is \(-2\sqrt2\). To use
the convention with positive saturation, reverse both of Bob's output
labels. The four local operators are then
\[
 A_0=Z,\quad A_1=X,\qquad
 B'_0=-(Z+X)/\sqrt2,\quad B'_1=-(Z-X)/\sqrt2 ,
\]
where \(X,Z\) are Pauli matrices acting on the corresponding spin.
The correlations in the order \(00,01,10,11\) are
\((1,1,1,-1)/\sqrt2\), giving
\(S=E_{00}+E_{01}+E_{10}-E_{11}=2\sqrt2\).
The singlet has local density matrix \(\id_2/2\) on each wing.
Summing the joint Born probabilities over the complete measurement
on the other spin therefore leaves each local probability equal to
\(1/2\) at all four settings. The general proof for arbitrary local
states and instruments is in Section~\ref{sec:no-signalling}.
Here the tensor-product spin algebra, the prepared state and the
detector operators are inputs. An implication from the mother
dynamics requires a physical algebra, state and instruments meeting
Assumption~\ref{ass:completion-package}, as well as independent
material parameters for any claimed departure from the spin result.

\subsection{Werner states: entanglement is not Bell violation}
\label{sec:werner}

\subsubsection{Definition and partial transpose}

For \(0\leq v\leq1\), define the two-qubit Werner mixture
\begin{equation}\label{eq:werner-state}
 \rho_v=v|\Psi^-\rangle\langle\Psi^-|+(1-v)\frac{\id_4}{4}.
\end{equation}
The parameter \(v\) is the visibility.  The maximally mixed component has
zero Pauli correlation, so
\begin{equation}\label{eq:werner-correlation}
 E_v(\mathbf a,\mathbf b)=-v\,\mathbf a\cdot\mathbf b.
\end{equation}

\begin{proposition}[PPT and CHSH thresholds]
\label{prop:werner-thresholds}
The state \(\rho_v\) is entangled exactly when \(v>1/3\).  Its maximal CHSH
value over nondegenerate traceless qubit spin observables is
\begin{equation}\label{eq:werner-max-chsh}
 S_{\max}(v)=2\sqrt2\,v,
\end{equation}
so it violates CHSH exactly when \(v>1/\sqrt2\). If deterministic observables
\(\pm\id\) are also allowed, the maximum over all dichotomic qubit
observables is \(\max\{2,2\sqrt2v\}\); the violation threshold is unchanged.
\end{proposition}

\begin{proof}
In the computational basis, the singlet projector is
\begin{equation}\label{eq:singlet-matrix}
 |\Psi^-\rangle\langle\Psi^-|
 =\frac12\begin{pmatrix}
 0&0&0&0\\
 0&1&-1&0\\
 0&-1&1&0\\
 0&0&0&0
 \end{pmatrix}.
\end{equation}
Partial transposition on Bob moves the two off-diagonal entries into the
corners.  The resulting eigenvalues of \(\rho_v^{T_B}\) are
\begin{equation}\label{eq:werner-ppt-eigenvalues}
 \frac{1+v}{4},\quad\frac{1+v}{4},\quad\frac{1+v}{4},
 \quad\frac{1-3v}{4}.
\end{equation}
For two qubits, the Peres--Horodecki criterion is necessary and sufficient
for separability \cite{Peres1996,HorodeckiSeparability1996}. Therefore
\(\rho_v\) is entangled if and only if the last
eigenvalue is negative, namely \(v>1/3\).

The correlation tensor of \(\rho_v\) is \(T=-vI_3\).  The two largest
eigenvalues of \(T^{\mathsf T}T=v^2I_3\) sum to \(2v^2\).  The Horodecki
criterion for spin measurements \cite{Horodecki1995} therefore gives
\(S_{\max}=2\sqrt{2v^2}=2\sqrt2v\). Equivalently,
the directions in \eqref{eq:optimal-directions} already attain this value by
\eqref{eq:werner-correlation}.  Comparing with the classical bound gives the
threshold \(v>1/\sqrt2\).

If one setting is deterministic, that party's two observables commute.
In each joint eigenspace their outcomes are signs \(a_0,a_1\).
The CHSH operator on the other wing is then
\((a_0+a_1)B_0+(a_0-a_1)B_1\), of norm at most two. Constant outcomes
attain two, giving the other branch of the maximum in the proposition.
\end{proof}

The interval
\begin{equation}\label{eq:entangled-local-interval}
 \frac13<v\leq\frac1{\sqrt2}
\end{equation}
contains entangled Werner states that do not violate CHSH.  It supplies a
concrete counterexample to the identification of entanglement with a single
Bell inequality.

For example, at \(v=1/2\) the smallest partial-transpose eigenvalue
is \(-1/8\), whereas the optimal spin CHSH value is \(\sqrt{2}\).
The local density matrix on each wing is \(\id_2/2\) for every \(v\).
The joint records carry the visibility information. The next section
shows why a local setting cannot transmit it to the other observer.

\subsection{No-signalling and local quantum instruments}
\label{sec:no-signalling}

\subsubsection{POVM proof}

Let \(\{M_a^x\}_a\) and \(\{N_b^y\}_b\) be positive operator-valued
measures satisfying
\begin{equation}\label{eq:povm-completeness}
 \sum_aM_a^x=\id_A,
 \qquad\sum_bN_b^y=\id_B.
\end{equation}
The Born probability is
\begin{equation}\label{eq:born-joint-probability}
 P(a,b\mid x,y)=\Tr\!\left[\rho_{AB}(M_a^x\otimes N_b^y)\right].
\end{equation}

\begin{theorem}[Quantum no-signalling]
\label{thm:no-signalling}
For every density operator and every pair of complete local POVMs,
\begin{equation}\label{eq:no-signalling-relations}
 P(a\mid x,y)=P(a\mid x),
 \qquad P(b\mid x,y)=P(b\mid y).
\end{equation}
\end{theorem}

\begin{proof}
Sum \eqref{eq:born-joint-probability} over \(b\) and use linearity of the
trace and \eqref{eq:povm-completeness}:
\begin{align}
 P(a\mid x,y)
 &=\sum_b\Tr[\rho_{AB}(M_a^x\otimes N_b^y)]\notag\\
 &=\Tr\!\left[\rho_{AB}
  \left(M_a^x\otimes\sum_bN_b^y\right)\right]\notag\\
 &=\Tr[\rho_{AB}(M_a^x\otimes\id_B)].
 \label{eq:no-signalling-proof}
\end{align}
The final expression has no \(y\)-dependence.  The proof for Bob is
identical.
\end{proof}

Bell violation and no-signalling are therefore compatible. A Bell-violating
joint state is nonseparable, whereas the no-signalling identity holds for
both separable and entangled states: the reduced statistics at one wing do
not depend on the remote setting. State-update language must not be confused
with a controllable dynamical signal.

\subsubsection{Completely positive instruments}

A measurement instrument is a family of completely positive trace-
nonincreasing maps \(\{\mathcal I_a^x\}\) whose sum is trace preserving.
For a bipartite state, Alice's unconditioned operation is
\begin{equation}\label{eq:local-instrument}
 \rho'_{AB}=\sum_a(\mathcal I_a^x\otimes\operatorname{Id})(\rho_{AB}).
\end{equation}
Trace preservation implies that Bob's reduced state is unchanged:
\begin{equation}\label{eq:instrument-no-signalling}
 \Tr_A\rho'_{AB}=\Tr_A\rho_{AB}.
\end{equation}
Equation \eqref{eq:instrument-no-signalling} is the dynamical version of
Theorem~\ref{thm:no-signalling}.  A proposed quantum completion must specify
such instruments or an equivalent operational measurement model; a state
alone does not assign laboratory outcome channels.

\section{Euclidean data and conditional quantum reconstruction}
\label{sec:os}

\subsection{Why a Gibbs density is not enough}

Suppose a regulated Euclidean theory has a normalized measure
\begin{equation}\label{eq:regulated-euclidean-measure}
 \mu_{a,N}(\dd\Phi)=Z_{a,N}^{-1}
 \exp[-S_{a,N}(\Phi)]\,D_{a,N}\Phi.
\end{equation}
Positivity of \(\mu_{a,N}\) makes it a classical probability measure.  It
does not automatically imply positivity of the Lorentzian Hilbert-space
inner product.  The missing condition is reflection positivity for the
Euclidean correlation functions, together with compatible limits and the
remaining Osterwalder--Schrader axioms
\cite{OsterwalderSchrader1973,OsterwalderSchrader1975}.

Let \(\vartheta(\tau,\mathbf x)=(-\tau,\mathbf x)\) be time reflection and
let \(\Theta\) combine pullback by \(\vartheta\) with complex conjugation
and the appropriate tensor or spin action.  Let \(\mathcal E_+\) be the
algebra of cylinder functionals supported at positive Euclidean times.

\begin{definition}[Reflection positivity]
\label{def:reflection-positivity}
A Euclidean expectation \(\langle\cdot\rangle_E\) is reflection positive if
for every finite family \(F_1,\ldots,F_m\in\mathcal E_+\) and every
\(c_1,\ldots,c_m\in\CC\),
\begin{equation}\label{eq:reflection-positivity}
 \sum_{i,j=1}^m\overline{c_i}c_j
 \left\langle(\Theta F_i)F_j\right\rangle_E\geq0.
\end{equation}
\end{definition}

This is a matrix-positivity condition for all positive-time observables.  A
pointwise positive Boltzmann weight does not imply it.  Higher-derivative
terms, gauge fixing, nonlocal kernels, or an incorrect continuation can
violate \eqref{eq:reflection-positivity} even when
\eqref{eq:regulated-euclidean-measure} is normalizable.

\subsection{Reconstruction data}

For scalar notation, let \(S_n(x_1,\ldots,x_n)\) denote the limiting
Schwinger distributions.  A usable reconstruction requires at least:
\begin{enumerate}[label=(OS\arabic*)]
\item the distributional regularity and growth bounds required by the
chosen Osterwalder--Schrader reconstruction theorem, not merely
normalizability of each regulated measure;
\item Euclidean covariance;
\item permutation symmetry, with graded modifications for fermions;
\item reflection positivity;
\item clustering for the selected vacuum sector;
\item a compatible short-distance and regulator-removal limit.
\end{enumerate}
Gauge fields require gauge-invariant observables or a separately controlled
indefinite-metric construction followed by a physical quotient.  A gauge-
fixed two-point function need not itself define a positive state on the
physical algebra.

\begin{theorem}[Conditional reconstruction statement]
\label{thm:conditional-os}
Assume that a regulator sequence of gauge-invariant master observables has
Schwinger functions converging in the required distribution topology and
that the limiting family satisfies the stated Osterwalder--Schrader axioms,
including reflection positivity and clustering.  Then the standard
reconstruction procedure yields a Hilbert space \(\Hcal\), a cyclic vacuum
\(\Omega\), a nonnegative self-adjoint Hamiltonian \(H\), a strongly
continuous unitary representation of time translations after analytic
continuation, and operator-valued distributions whose vacuum correlators
continue the Schwinger functions.
\end{theorem}

\begin{proof}
Define a sesquilinear form on \(\mathcal E_+\) by
\begin{equation}\label{eq:os-pre-inner-product}
 (F,G)_{\rm OS}:=\langle(\Theta F)G\rangle_E.
\end{equation}
Reflection positivity gives \((F,F)_{\rm OS}\geq0\).  The Cauchy--Schwarz
inequality for positive semidefinite forms shows that the null space
\begin{equation}\label{eq:os-null-space}
 \mathcal N:=\{F\in\mathcal E_+:(F,F)_{\rm OS}=0\}
\end{equation}
is orthogonal to all of \(\mathcal E_+\).  Therefore
\eqref{eq:os-pre-inner-product} descends to a positive definite inner product
on \(\mathcal E_+/\mathcal N\).  Completing that quotient gives
\begin{equation}\label{eq:os-hilbert-space}
 \Hcal=\overline{\mathcal E_+/\mathcal N}^{\|\cdot\|_{\rm OS}}.
\end{equation}

Write \(\tau_tF\) for the shift of the support of \(F\) forward by
Euclidean time \(t\ge0\). Reflection reverses translations and the
expectation is translation invariant. Thus
\((\tau_t F,G)_{\rm OS}=(F,\tau_t G)_{\rm OS}\). In particular,
\(\|\tau_tF\|_{\rm OS}^2=(F,\tau_{2t}F)_{\rm OS}\). If \(F\) is a
null vector, Cauchy--Schwarz makes the right side zero. The shifts
therefore act on equivalence classes.

For completeness, on the dense algebra of finite smeared field
polynomials put \(b_F(t)=\|\tau_tF\|_{\rm OS}\). Cauchy--Schwarz
gives \(b_F(t)^2\le b_F(0)b_F(2t)\). For \(b_F(0)>0\), iteration
through \(n\) successive doublings gives
\[
 b_F(t)\le b_F(0)^{1-2^{-n}}b_F(2^nt)^{2^{-n}} .
\]
The regularity bound used here is polynomial growth of the reflected
correlator for each fixed smeared polynomial under this translation.
In the tempered-distribution formulation it follows by translating the
test functions in their Schwartz seminorms. Thus
\(b_F(s)\le C_F(1+s)^{m_F}\) for some finite \(C_F,m_F\), and
the upper bound tends to at most \(b_F(0)\). Each shift extends to a
contraction \(T(t)\) on the completion. Continuity of the translated
smeared correlators at \(t=0\) gives
\(\|\tau_t F-F\|_{\rm OS}\to0\) there. Density and the contraction
bound give strong continuity on all of \(\Hcal\).
Symmetry now extends from the dense quotient to the bounded operator
on the full Hilbert space, so each \(T(t)\) is self-adjoint.
Moreover, \((v,T(t)v)=\|T(t/2)v\|^2\). The spectral theorem for strongly
continuous symmetric contraction semigroups then gives
\begin{equation}\label{eq:os-hamiltonian}
 T(t)=\e^{-tH},\qquad H=H^*,\qquad H\geq0.
\end{equation}
Normalize the Euclidean expectation by \(\langle 1\rangle_E=1\).
The class of the constant functional then defines a unit vector \(\Omega\). Euclidean
translation invariance gives \(T(t)\Omega=\Omega\), hence \(H\Omega=0\).
Clustering selects a pure vacuum sector under the usual hypotheses.

Spatial Euclidean motions act unitarily on the quotient.  Analytic
continuation of the Euclidean correlation functions, using the OS
regularity and covariance axioms, produces Wightman distributions with the
spectrum condition.  Locality follows from Euclidean permutation symmetry
and the continuation domains.  The resulting fields acting on \(\Omega\)
reproduce the continued Schwinger functions.  Each conclusion uses one of
the assumptions; none follows solely from normalizability of
\eqref{eq:regulated-euclidean-measure}.
\end{proof}

Theorem~\ref{thm:conditional-os} is conditional in the present programme:
the full interacting four-dimensional master Schwinger family has not yet
been constructed with regulator-uniform bounds and reflection positivity.
The theorem identifies what must be proved rather than replacing those
proofs.

Table~\ref{tab:quantum-time-record-data} identifies the time variable
and the positivity test used on each side of this construction.
The distinction matters even for two spins, where every operator is
a finite matrix and the readout can be calculated exactly.
\begin{table}[tb]
\centering\small
\caption{Data needed to pass from correlations to a detector record.}
\label{tab:quantum-time-record-data}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.19\linewidth}
>{\raggedright\arraybackslash}p{.38\linewidth}
>{\raggedright\arraybackslash}p{.35\linewidth}@{}}
\toprule
Object & Time and physical input & Positivity and output\\
\midrule
Schwinger functions & Reflected Euclidean coordinate, positive-time
gauge-invariant test algebra and continuum hypotheses &
Reflection form gives a quotient norm and a reconstructed state space.\\
Finite transfer operator & Euclidean step and spectrum on the
specified spin algebra & Strictly positive spectrum defines a
self-adjoint logarithm.\\
Prepared pair & Bath temperature, spin Hamiltonian, equilibration and
isolation before measurement &
Positive trace-one Gibbs matrix gives the initial ensemble.\\
Pointer record & Physical delay, unitary evolution or a declared noise
channel, fresh pointer and Born rule &
Completely positive instrument gives joint frequencies and conditional
states.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{From an exchange gap to two pointer readings}
\label{subsec:exchange-transfer-record}
Consider the exchange-coupled pair of
Section~\ref{app:quantum-thermal-equilibrium}. Work in units
\(k_B=\hbar=1\), use the two-spin algebra on
\(\mathbb C^2\otimes\mathbb C^2\), and shift the energy origin to the
singlet. Then \(H=J P_t\) for \(J>0\), with singlet projector \(P_s\)
and triplet projector \(P_t\). A thermal bath prepares the Gibbs law
at inverse temperature \(\beta\); assume isolation for the subsequent
unitary and pointer operations. For a Euclidean step \(h=\beta/N\),
\(N\ge2\), the transfer matrix \(K=P_s+qP_t\) has \(q=e^{-hJ}\).
Its eigenvalues \(1,q,q,q\) reproduce the gap
\(-\log(q)/h=J\). Thus \(K^N/\Tr K^N=(P_s+bP_t)/(1+3b)\)
with \(b=e^{-\beta J}\). The Euclidean step \(h\) enters the
preparation and the thermal trace; the real time between interrogations
will be denoted by \(t\).

Let \(Z\) be the Pauli operator with \(Z|0\rangle=|0\rangle\) and
define the normalized spin difference
\[
 D=(Z\otimes\id-\id\otimes Z)/2.
\]
A pair with spins pointing in the same direction gives zero. In the
opposite-spin subspace \(D\) interchanges the singlet and the
zero-magnetization triplet. Inserting either matrix in that two-state
subspace gives the Euclidean trace for \(0\le n\le N\),
\begin{equation}\label{eq:exchange-euclidean-lag}
 C_E(nh)=\frac{\Tr(K^{N-n}D K^n D)}{\Tr K^N}
        =\frac{q^n+q^{N-n}}{1+3q^N}.
\end{equation}
The first term in the numerator propagates the triplet for \(n\)
steps and the second for \(N-n\) steps. Independently, in the energy
basis \(D(t)=e^{\mathrm iHt}D e^{-\mathrm iHt}\) has one matrix element
with phase \(e^{\mathrm iJt}\) and its conjugate with phase
\(e^{-\mathrm iJt}\). Its symmetrized thermal correlator is
\begin{equation}\label{eq:exchange-symmetrized-lag}
 \tfrac12\Tr\bigl[\rho_\beta(D(t)D+DD(t))\bigr]
     =w\cos(Jt),\qquad w=\frac{1+b}{1+3b}.
\end{equation}
We now specify an instrument for which this last quantity is
measurable as the mean product of two recorded outcomes.

Let \(\Pi_d\) denote the spectral projectors of \(D\) for
\(d=-1,0,1\). Couple a fresh three-position pointer in state
\(|0\rangle\) by \(U=\sum_d\Pi_d\otimes S^{f(d)}\), where \(S\)
shifts the three pointer states cyclically and \(f\) maps the three
outcomes bijectively to their positions. Orthogonality and
completeness of the \(\Pi_d\) give \(U^*U=UU^*=\id\).
Position readout with the Born rule induces
\(\mathcal I_d(\rho)=\Pi_d\rho\Pi_d\); each operation is completely
positive and their sum preserves the trace. A reading \(d\) has
probability \(\Tr\mathcal I_d(\rho)\); division by this probability
gives the conditional state when the reading occurs.

Prepare the pair anew on each trial, measure once, evolve for the
registered delay \(t\), and measure again with a fresh pointer.
A first reading zero selects the two equal-spin states, both of
which remain in the same eigenspace. A reading \(a=\pm1\) selects
one of the product states \(|01\rangle,|10\rangle\). These are
equal-amplitude superpositions of the singlet and the middle triplet.
The probability of repeating its sign is therefore
\(|1+e^{-\mathrm iJt}|^2/4=(1+\cos Jt)/2\).
In particular the full record law is
\begin{align}
 \Pr(0,0)&=1-w,&
 \Pr(0,\pm1)&=\Pr(\pm1,0)=0,\notag\\
 \Pr(a,c)&=\frac{w}{4}[1+ac\cos(Jt)]\quad(a,c=\pm1).
 \label{eq:exchange-pointer-law}
\end{align}
The four signed entries and the zero pair sum to one; their mean
product gives \eqref{eq:exchange-symmetrized-lag}. This equality
uses the stated instrument and the invariant equal-spin subspace.
Other measurements of the same initial state can have different
disturbance and two-time statistics.

For a worked example choose \(b=1/5,\ N=4\) and \(t=\pi/(3J)\).
The thermal visibility is \(v=(1-b)/(1+3b)=1/2\).
Equation~\eqref{eq:exchange-euclidean-lag} gives
\(C_E(2h)=\sqrt5/4\). The probabilities of two matching nonzero
signs, opposite signs, and two zeros are \(9/16,3/16,1/4\),
respectively, and the expected product is \(3/8\).
The earlier optimal spin-CHSH result gives \(\sqrt2\) and the
smallest partial-transpose eigenvalue is \(-1/8\) at the same
preparation. These are exact model values.

The unused delay can distinguish two dynamical descriptions.
Keep the same preparation, and allow a separately calibrated phase
noise between the interrogations with generator
\(\mathcal L\rho=-\mathrm i[H,\rho]
+(\gamma/2)(A\rho A-\rho)\), where \(A=P_s-P_t\) and \(\gamma\ge0\).
The term has Lindblad operator \(\sqrt{\gamma/2}\,A\). It preserves
the thermal populations while each singlet--triplet coherence
acquires a factor \(e^{-\gamma t}\). The signed joint probabilities
in~\eqref{eq:exchange-pointer-law} therefore replace \(\cos(Jt)\)
by \(e^{-\gamma t}\cos(Jt)\). With \(t_*=\pi/J\) and
\(\gamma t_*=\log 2\), the two models predict
\(\mathbb E[ac]=-3/4\) and \(-3/8\), respectively, at \(b=1/5\).
Both assign the same probability to every one-time spin reading in
the initial ensemble.

For a comparison with data, determine \(w\) from an independent
preparation calibration, \(J\) from spectroscopy, and any proposed
\(\gamma\) from separate coherence records. Fix the trial count,
delay, readout rule and detector error model before inspecting the
joint counts. For independent preparations these counts have the
multinomial likelihood with cell probabilities
\eqref{eq:exchange-pointer-law}, composed with the calibrated readout
channel when appropriate. Extra occupied cells that have ideal
probability zero can reveal leakage or readout error. If
\(|w-\widehat w|\le\delta_w\), \(|J-\widehat J|\le\delta_J\) and
\(|t-\widehat t|\le\delta_t\) hold simultaneously, the unitary
prediction and its plug-in value differ by at most
\[
 \delta_w+|\widehat t|\delta_J+|\widehat J|\delta_t
             +\delta_J\delta_t .
\]
Indeed \(0\le w,\widehat w\le1\), \(|\cos x-\cos y|\le |x-y|\),
and expansion of \(Jt-\widehat J\widehat t\) yields the last three
terms. Clock, preparation and counting errors thus enter at identifiable
places. Attributing the damping rate to the mother dynamics would
also require its derivation or independent calibration in that branch.
This example uses an assigned spin Hilbert space, exchange Hamiltonian
and Born instrument; the continuum hypotheses of
Theorem~\ref{thm:conditional-os} remain independent requirements.

\subsection{A count at a delay reserved for testing}
\label{sec:exchange-count-design}

If the pair is isolated, the delay \(Jt=\pi\) reverses every nonzero
spin difference. A loss of coherence allows the same sign to recur.
Readout errors can cause apparent recurrences even in an isolated
pair. To separate these effects, let \(r\) denote the fraction of
singlet--triplet coherence retained during the delay. Thus \(r=1\)
for isolated exchange and \(r=e^{-\gamma t}\) for the phase noise
specified above. Write \(\phi=Jt\) in units \(\hbar=1\). With units
restored, \(\phi=Jt/\hbar\) when \(J\) is an energy.

Consider an apparatus in which a recorded nonzero sign is reversed
with probability \(f\) and a zero is recorded correctly. The two
readout errors are independent conditional on the true signs. They
act on the stored labels after the respective pointer operations. A
readout error in this model leaves the conditional evolution given
the true first outcome unchanged. With \(A,C\) the observed outcomes,
\begin{equation}
 \label{eq:exchange-observed-cell}
 p(w,f,\phi,r)=\Pr(A=C\ne0)
       =\frac{w}{2}\{1+(1-2f)^2r\cos\phi\}.
\end{equation}
Indeed the probability of a nonzero pair is \(w\). Conditional on a
nonzero pair, the latent product has mean \(r\cos\phi\). Independent
readout flips multiply that mean by \((1-2f)^2\). For a sign-valued
product \(X\), \(\Pr(X=1)=(1+\mathbb E X)/2\), which gives
\eqref{eq:exchange-observed-cell}. Retaining zero pairs in the total
trial count accounts for the preparation efficiency \(w\).

To specify the accuracy required of the calibrations, consider the
following illustrative simultaneous bounds,
\begin{equation}
 \label{eq:exchange-design-box}
 .74\le w\le .76,\qquad .018\le f\le .022,\qquad
 |\phi-\pi|\le .05 .
\end{equation}
The phase-loss alternative has \(.48\le r\le .52\). These are design
inputs for a single delay. An experimental use would determine the
population from independent preparations, the gap and physical clock
from spectroscopy and timing, the flip rate from known pointer
readings, and the alternative coherence range from a separate
measurement. Let \(p_0^+\) be the largest admissible same-sign
probability under isolation and \(p_1^-\) the smallest under the
phase-loss alternative. On the phase interval in
\eqref{eq:exchange-design-box}, \(-1\le\cos\phi\le-\cos(.05)\).
The bracket in \eqref{eq:exchange-observed-cell} is nonnegative.
It increases with \(f\) and decreases with \(r\) on the stated
intervals. Hence
\begin{align}
 p_0^+ &= \tfrac{.76}{2}\{1-(1-2\cdot .022)^2\cos(.05)\}
              = .0331383491\ldots,\notag\\
 p_1^- &= \tfrac{.74}{2}\{1-(1-2\cdot .018)^2\cdot .52\}
              = .1912034496 .
 \label{eq:exchange-design-extrema}
\end{align}

For \(n\) independent preparations with the same fixed parameters,
write \(K\) for the number of equal nonzero recorded pairs. Define
\[
 B_{n,k}(p)=\Pr(K\ge k)=
       \sum_{j=k}^{n}\binom{n}{j}p^j(1-p)^{n-j}.
\]
Using one uniform random variable per trial to couple the Bernoulli
indicators at different probabilities shows that \(B_{n,k}\) is
nondecreasing in \(p\). For \(n=47\), fix the rejection rule \(K\ge6\).
Its false-positive probability throughout the isolation range is
bounded above by \(B_{47,6}(p_0^+)=.00443205\ldots\), and its power
throughout the specified alternative is bounded below by
\(B_{47,6}(p_1^-)=.90788237\ldots\). Among deterministic upper-tail
rules for \(K\), this is the smallest \(n\) that reaches size
\(.01\) and power \(.90\) for these bounds. To check the finite
search, for each \(n=1,\ldots,46\) choose the smallest
\(k\in\{1,\ldots,n+1\}\) with \(B_{n,k}(p_0^+)\le.01\), taking
\(B_{n,n+1}=0\). The largest resulting \(B_{n,k}(p_1^-)\) over
this range is \(.89673058\ldots\), attained at \(n=46,\ k=6\).

Table~\ref{tab:exchange-count-design} gives a synthetic check using
the full nine possible outcome cells. In each simulated experiment
the latent joint probabilities from \eqref{eq:exchange-pointer-law}
with coherence factor \(r\) pass through the independent sign-readout
channels. Exchanging the two signs leaves the two equal-sign cells
equiprobable. Adding their counts gives \(K\); the mixed zero/sign
cells have probability zero in this apparatus. Figure~\ref{fig:exchange-count-power}
shows how discrimination falls as more coherence survives.
\begin{table}[htbp]
\centering
\caption{Probability of rejecting isolation in 47 trials. The synthetic
column gives the number of rejections in 100\,000 independent
simulated experiments per row. Nominal calibration uses
\(w=.75,\ f=.02,\ \phi=\pi\). The last two rows attain
the extrema in \eqref{eq:exchange-design-extrema}.}
\label{tab:exchange-count-design}
\small
\begin{tabular}{lrrr}
\hline
Parameters & \(\Pr(A=C\ne0)\) & Exact rejection & Synthetic count\\
\hline
Nominal, \(r=1\)   & .029400 & .002465 & 251\\
Nominal, \(r=.50\) & .202200 & .934204 & 93\,416\\
Largest null rate  & .033138 & .004432 & 473\\
Smallest alternative rate & .191203 & .907882 & 90\,904\\
\hline
\end{tabular}
\end{table}
\begin{figure}[htbp]
\centering
\includegraphics[width=.77\linewidth]{exchange_pointer_power_20261125.pdf}
\caption{Exact rejection probability for \(K\ge6\) among 47
independent preparations as a function of retained coherence. The solid
line uses nominal calibration. The shaded region varies \(w,f,\phi\)
over~\eqref{eq:exchange-design-box}. The points mark isolated evolution
and half-retained coherence at nominal calibration.}
\label{fig:exchange-count-power}
\end{figure}

The error rates above hold when the bounds and detector model apply.
If separate calibration procedures give their joint ranges with
coverage at least \(1-\delta\), and the trial run is independent
of calibration, then counting calibration failure as a failed
guarantee adds at most \(\delta\) to either conditional error bound.
This statement requires a procedure for which the displayed design
bounds are valid on the calibration success event. Failure of the
calibration requirements leaves the proposed test without these
guarantees. Timing drift shared across runs, correlations between
successive readouts, or confusion between zero and a sign require
an independently calibrated observation law and new operating
characteristics. The complete nine-cell counts can expose some such
failures. Under the stated simultaneous calibration, the test
discriminates phase loss of the specified size from isolation.
Different physical mechanisms that produce the same \(r\) at the chosen
delay remain observationally equivalent for this test.

\section{Shared temporal weights and a positive interacting quantum branch}
\label{sec:qsw-branch}

The reconstruction criterion of Section~\ref{sec:os} leaves a concrete
matching question: which quantum kinetic operator represents a
field-dependent weight already present in a classical action? This
question can be answered for a retained compact gauge mode interacting
with a scalar. The example uses the common-weight structure of the
mother programme \cite{HuUnified2026}, with explicitly declared temporal
inertias, canonical volume, and operator ordering. These data define a
finite quantum realization; their unique selection from the complete
mother theory is not assumed.

\subsection{Matching the action, inertia, and Hamiltonian}
\label{subsec:qsw-temporal-matching}

Freeze the coframe coordinates at their reference values. Let $q\in S^1$
denote a retained $U(1)$ holonomy angle and shift the scalar reference to
$\sigma_\star=0$, absorbing the constant weight into both $\beta$ and
the temporal gauge inertia $I$. In fixed
dimensionless reference units, with $\hbar=1$, define
\begin{equation}
 w(\sigma)=e^{-\alpha\sigma},\qquad
 V(q,\sigma)=\beta w(\sigma)(1-\cos q)+\tfrac12 K_\sigma\sigma^2,
 \quad \beta,K_\sigma>0.
 \label{eq:qsw-retained-potential}
\end{equation}
Here $K_\sigma$ is the scalar onsite coefficient $m_\sigma^2 f^2$ in
the fixed normalization. Temporal coefficients require their own regulator
scaling: write $I=\lim_{a\downarrow0}a\beta_t(a)>0$ for the gauge
coefficient and $J>0$ for the analogously normalized scalar inertia.
These limits are matching conditions on temporal edge coefficients.
The unscaled four-dimensional plaquette coefficient alone does not determine
them without the spatial cell volume and field normalization.

The local Lorentzian mechanical action associated with these temporal
coefficients is
\begin{equation}
 L_L=\tfrac12 Iw(\sigma)\dot q^2
       +\tfrac12 J\dot\sigma^2-V(q,\sigma),\qquad
 H_L=\frac{p_q^2}{2Iw(\sigma)}+\frac{p_\sigma^2}{2J}+V.
 \label{eq:qsw-legendre}
\end{equation}
Both inertias are positive. The momenta are $p_q=Iw\dot q$ and
$p_\sigma=J\dot\sigma$, so the Legendre map is invertible at every
finite scalar value. Its Euler--Lagrange equations read
\begin{equation}
 Iw\ddot q+Iw'\dot\sigma\dot q+V_q=0,\qquad
 J\ddot\sigma-\tfrac12 Iw'\dot q^2+V_\sigma=0.
 \label{eq:qsw-euler}
\end{equation}
The two terms containing $w'$ exchange energy between the retained gauge
and scalar modes. Direct differentiation of $H_L$ along the canonical
equations gives $\dot H_L=0$. The Wick substitution $t=-i\tau$ gives
the positive kinetic Euclidean action
$S_E=\int[ Iw(q')^2/2+J(\sigma')^2/2+V]d\tau$.
This is an explicit finite-mode continuation; it is not an analytic
continuation theorem for the full fluctuating-coframe measure.

\paragraph{The kinetic mismatch and its correction.}
Choose flat canonical volume $dq\,d\sigma$ and the symmetric divergence
ordering. The corresponding differential expression is
\begin{equation}
 \mathsf H=-\frac{1}{2Iw(\sigma)}\partial_q^2
            -\frac{1}{2J}\partial_\sigma^2+V.
 \label{eq:qsw-matched-hamiltonian}
\end{equation}
Since $w$ is independent of $q$, the gauge kinetic term is exactly
$-\partial_q[(2Iw)^{-1}\partial_q]$. There is no missing scalar drift
in this chosen flat-volume ordering. A constant gauge coefficient
$\nu=(2Iw(0))^{-1}$ instead changes the kinetic energy of a Fourier
mode $e^{inq}$ at a fixed scalar value by
\begin{equation}
 \delta E_n(\sigma)=\frac{n^2}{2I}
                 \bigl(w(\sigma)^{-1}-w(0)^{-1}\bigr).
 \label{eq:qsw-constant-kinetic-defect}
\end{equation}
Thus agreement at the reference vacuum does not imply agreement on the
interacting branch. On $|\sigma|\le S$, $|n|\le N$, the exact operator
norm of this kinetic difference is
\begin{equation}
 \|\delta\mathsf H_q\|=\frac{N^2}{2I}(e^{\alpha S}-1)
 \quad (\alpha\ge0).
 \label{eq:qsw-defect-band-bound}
\end{equation}
This is a kinetic norm bound on a declared finite Fourier band, not a
bound for full gravitational field evolution.

\paragraph{A positive transfer operator with the corrected coefficient.}
First restrict the scalar to $(-S,S)$ with Dirichlet boundary conditions,
keeping the angle periodic. This additional field-amplitude regulator
makes the coefficient smooth and uniformly elliptic. Let
$\mathsf K_q=-(2Iw)^{-1}\partial_q^2$ and
$\mathsf K_\sigma=-(2J)^{-1}\partial_\sigma^2$. Define
\begin{equation}
 \mathsf T_a=e^{-aV/2}e^{-a\mathsf K_\sigma/2}
       e^{-a\mathsf K_q}e^{-a\mathsf K_\sigma/2}e^{-aV/2}.
 \label{eq:qsw-matched-transfer}
\end{equation}
The gauge heat operator acts independently at each scalar value and has
the explicit fiber kernel
\begin{equation}
 p_a(q'-q;\sigma)=\frac{1}{2\pi}\sum_{n\in\mathbb Z}
       e^{-a n^2/(2Iw(\sigma))}e^{in(q'-q)}.
 \label{eq:qsw-fiber-kernel}
\end{equation}
Its Gaussian image representation has variance $a/(Iw)$ and includes the
normalizing factor $(Iw/(2\pi a))^{1/2}$. Both the exponent and this
field-dependent factor matter in comparison with a configuration integral.

\begin{proposition}[Matched positive evolution on the retained branch]
\label{prop:qsw-matched-transfer}
For fixed $S<\infty$, the operator \eqref{eq:qsw-matched-transfer} is
an injective positive self-adjoint trace-class contraction. Its even
periodic-time cylinder measure is reflection positive for the declared
real nonnegative coordinate kernel and reflection of the retained time slices. For every $t>0$,
$\mathsf T_{t/n}^{\,n}\to e^{-t\mathsf H_S}$ strongly, where
$\mathsf H_S$ is the Dirichlet realization of
\eqref{eq:qsw-matched-hamiltonian}. After restoring $\hbar$ in the kinetic
terms, its leading semiclassical symbol is the Hamiltonian in
\eqref{eq:qsw-legendre}.
\end{proposition}
\begin{proof}
Put $B=e^{-a\mathsf K_q/2}e^{-a\mathsf K_\sigma/2}e^{-aV/2}$.
Every factor is an injective contraction, and $\mathsf T_a=B^*B$.
For the trace, expand in angle Fourier modes and let $s_{a/2}$ be the
Dirichlet scalar heat kernel. Since $V\ge0$,
\begin{equation}
 \|B\|_{\rm HS}^2\le
 \int_{-S}^S\!\int_{-S}^S
 |s_{a/2}(\sigma',\sigma)|^2
 \sum_{n\in\mathbb Z}e^{-a n^2/(2Iw(\sigma'))}
 d\sigma\,d\sigma'<\infty.
 \label{eq:qsw-transfer-trace}
\end{equation}
Boundedness above and below of $w$ on this interval controls the Gaussian
sum, and the scalar heat operator is Hilbert--Schmidt. For a finite periodic chain with an even number of time steps,
reflect through two opposite time slices. At fixed configurations on
these slices, integrate the positive-time half of the kernel product
and an observable $F$ to obtain an amplitude $A_F$. Symmetry identifies
the reflected half with its complex conjugate. The unnormalized
reflection form is consequently the integral of $|A_F|^2$ over the two
slice configurations, and is nonnegative. Dividing by the finite positive
partition function preserves this sign. Positivity of $\mathsf T_a$ also
gives the positive Gram form for a reflection through links.
The uniformly elliptic Dirichlet operator on the compact cylinder is
self-adjoint, with the smooth Dirichlet functions as a core. The symmetric
contraction product formula gives the stated time limit. Taking the
principal symbol, or performing the Legendre calculation in
\eqref{eq:qsw-legendre}, identifies the kinetic coefficient $Iw$.
\end{proof}

The amplitude restriction can also be removed for this two-coordinate
Hamiltonian. On $S^1\times\mathbb R$, close the nonnegative form
\begin{equation}
 \mathfrak q[\psi]=\int\left[
 \frac{|\partial_q\psi|^2}{2Iw}
 +\frac{|\partial_\sigma\psi|^2}{2J}+V|\psi|^2\right]dq\,d\sigma
 \label{eq:qsw-full-form}
\end{equation}
initially on smooth functions with compact scalar support. Such a closure
exists by local ellipticity and positivity. The increasing union of the
finite-interval Dirichlet form domains is dense in this closed form by its
definition. Monotone convergence of closed forms therefore gives strong
resolvent, and then strong positive-time semigroup, convergence as
$S\to\infty$, with the natural zero extensions. This constructs a
positive Hamiltonian after removing an amplitude cutoff at fixed spatial
and modal content. It does not remove a spatial field regulator or prove
the remaining relativistic reconstruction requirements.

\paragraph{What normalization of a Wilson temporal link changes.}
The same matching can be checked against the actual compact-link
interaction rather than only a quadratic approximation. At fixed $\sigma$
the temporal Wilson factor and its row integral are
\begin{equation}
 r_a(\delta;\sigma)=e^{-z(1-\cos\delta)},\qquad
 z=\frac{Iw(\sigma)}{a},\qquad
 c_a(\sigma)=2\pi e^{-z}I_0(z).
 \label{eq:qsw-wilson-row}
\end{equation}
Here $I_n(z)=(2\pi)^{-1}\int_{-\pi}^{\pi}
e^{z\cos\delta}e^{-in\delta}d\delta$ is the modified Bessel coefficient.
The normalized convolution $r_a/c_a$ has positive Fourier multipliers
$I_n(z)/I_0(z)\le1$. For fixed Fourier band and a compact scalar interval,
their energy satisfies, uniformly as $a\downarrow0$,
\begin{equation}
 -a^{-1}\log\frac{I_n(z)}{I_0(z)}
 =\frac{n^2}{2Iw}+\frac{a n^2}{4I^2w^2}+O(a^2).
 \label{eq:qsw-bessel-energy}
\end{equation}
The fixed-order Bessel expansion is given in \cite{OlverEtAl2010},
formula 10.40.1 of its online companion. For completeness, the first two
logarithmic terms follow by expanding
$I_n(z)=e^z(2\pi z)^{-1/2}
[1-(4n^2-1)/(8z)+(4n^2-1)(4n^2-9)/(128z^2)+O(z^{-3})]$.
Subtracting the logarithmic series for $n=0$ gives
$\log(I_n/I_0)=-n^2/(2z)-n^2/(4z^2)+O(z^{-3})$.

The unnormalized factor is not equivalent to the normalized one when
$\sigma$ fluctuates. Relative to the reference row integral, the additional
multiplication factor can be written $e^{-aU_a(\sigma)}$, with
\begin{align}
 U_a(\sigma)&=-a^{-1}\log\frac{c_a(\sigma)}{c_a(0)},\notag\\
 &=\frac{1}{2a}\log\frac{w(\sigma)}{w(0)}
   -\frac{1}{8I}\left(\frac1{w(\sigma)}-\frac1{w(0)}\right)+O(a).
 \label{eq:qsw-normalization-potential}
\end{align}
For the exponential weight the leading term is $-\alpha\sigma/(2a)$.
This term is field dependent and generally divergent at fixed nonzero
$\sigma$ as $a\downarrow0$. It cannot be discarded as a constant
partition normalization. One must specify the temporal measure or a
compensating local factor. The compact-interval asymptotic statement does
not assert a limiting vacuum for the unnormalized full field model.
Section~\ref{subsec:qbr-normalization} specifies a symmetric endpoint
arrangement and calculates its exact compensating factor, including the
finite term left by leading-power normalization alone.

\paragraph{Quantum ordering is a separate declared choice.}
The metric kinetic interpretation uses
$ds_Q^2=Iw(\sigma)dq^2+Jd\sigma^2$. Its natural volume is proportional
to $\sqrt w\,dq\,d\sigma$. Quantization by $-\Delta_Q/2+V$, followed
by the unitary map $\psi\mapsto w^{1/4}\psi$ to flat volume, gives
\begin{equation}
 U(-\tfrac12\Delta_Q+V)U^{-1}=\mathsf H+V_{\rm ord},\qquad
 V_{\rm ord}=\frac{(\log w)''}{8J}
                      +\frac{[(\log w)']^2}{32J}.
 \label{eq:qsw-ordering-potential}
\end{equation}
To check the formula, the scalar part of $\Delta_Q$ is
$J^{-1}[\partial_\sigma^2+\tfrac12(\log w)'\partial_\sigma]$;
conjugation removes the first derivative and gives the displayed potential.
For $w=e^{-\alpha\sigma}$, $V_{\rm ord}=\alpha^2/(32J)$ is constant,
so the two choices have identical energy gaps in this reduced example.
For more general retained weights this need not be a constant. The
classical action alone therefore does not settle the quantum ordering.

\paragraph{The nonabelian lattice extension and its exact Gauss constraints.}
The kinetic correction extends to the full compact link group at a fixed
spatial graph. First take retained coframe coordinates $e$ and scalars $\sigma$ as
singlets under this internal link-group action, and choose positive temporal weights $w_\ell(e,\sigma)$ from
the same retained weight. For source and target vertices $s(\ell),t(\ell)$,
introduce a temporal gauge multiplier $A_{0,v}$ and the covariant velocity
\begin{equation}
 D_tU_\ell=\dot U_\ell+A_{0,s(\ell)}U_\ell
                 -U_\ell A_{0,t(\ell)},\qquad
 L_g=\sum_\ell\frac{I_\ell w_\ell}{2}
           \|U_\ell^{-1}D_tU_\ell\|^2-V_h.
 \label{eq:qsw-nonabelian-velocity}
\end{equation}
Add the declared positive kinetic terms for the singlet variables.
The group norm is bi-invariant. Under a time-dependent site transformation,
$U_\ell\mapsto g_sU_\ell g_t^{-1}$ and
$A_{0,v}\mapsto g_vA_{0,v}g_v^{-1}-\dot g_vg_v^{-1}$,
the covariant velocity transforms as $D_tU_\ell\mapsto g_s(D_tU_\ell)g_t^{-1}$.
Thus the spatial Wilson potential and the full kinetic expression are
gauge invariant even when the weights fluctuate.

Let $\mathcal G=K^{\mathcal V_h^{\rm sp}}$ act by this link transformation.
On the cotangent phase space, choose the equivariant moment-map convention
$\{G[\xi],G[\zeta]\}=G[[\xi,\zeta]]$.
The components of $G$ are the sums of outgoing left and incoming minus
right link momenta, with this fixed momentum convention.
Variation of $A_0$ imposes $G_v^a=0$.
\begin{proposition}[Finite lattice Gauss closure and positive quantization]
\label{prop:qsw-gauss-closure}
For the continuous-time lattice action \eqref{eq:qsw-nonabelian-velocity},
the Gauss constraints are first class and preserved by its Hamiltonian:
\begin{equation}
 \{G_v^a,G_u^b\}=\delta_{vu}f^{ab}{}_{c}G_v^c,
 \qquad \{G_v^a,H_h\}=0.
 \label{eq:qsw-gauss-algebra}
\end{equation}
At a fixed finite scalar/coframe amplitude box with Dirichlet boundary,
replace the constant link kinetic coefficient by
\begin{equation}
 \mathsf K_g=-\sum_\ell\frac{1}{2I_\ell w_\ell(e,\sigma)}
                 \Delta_{K,\ell}.
 \label{eq:qsw-group-kinetic}
\end{equation}
The symmetric transfer construction using $\mathsf K_g$, the singlet
kinetic operator, and $V_h$ is positive and preserves the gauge-invariant
Hilbert subspace. On smooth gauge vectors, the quantum Gauss generators
close without a central term.
\end{proposition}
\begin{proof}
The cotangent lift of a site action has the canonical moment map obtained
by pairing each link momentum with the corresponding infinitesimal link
variation. Left and right actions on the same link commute, actions on
different links commute, and the action at a vertex has Lie bracket
$[\xi_v,\zeta_v]$. The canonical moment-map brackets consequently give
the first equation in \eqref{eq:qsw-gauss-algebra}. Invariance of the
Hamiltonian gives the second. The covariant time action therefore preserves
Gauss constraints; it is not an unconstrained evolution with an added
numerical projection.

For quantization, let $\mathcal U(g)$ be the unitary pullback representation
on product Haar and singlet volume. Define
$\widehat G_v^a=i\,d\mathcal U(T_v^a)$, so that
$\mathcal U(e^{tT_v^a})=e^{-it\widehat G_v^a}$. Differentiating the
representation identity gives
$[\widehat G_v^a,\widehat G_u^b]
=i\delta_{vu}f^{ab}{}_{c}\widehat G_v^c$ on smooth vectors.
This calculation contains no central term. The bi-invariant link Laplacian,
the singlet weights, and $V_h$ commute with the site action. Each transfer
factor therefore commutes with the Haar projection
$\Pi_{\mathcal G}=\int_{\mathcal G}\mathcal U(g)dg$.
Its range is precisely the invariant subspace, equivalently the joint
kernel of the infinitesimal generators for the connected group used here.
Positivity follows from the same $B^*B$ factorization as
\eqref{eq:qsw-matched-transfer}. On the finite amplitude box the link
diffusion coefficients have a common positive lower bound; the compact-group
heat trace is uniformly finite. Together with the singlet Dirichlet heat
trace this gives the trace-class estimate as in
\eqref{eq:qsw-transfer-trace}.
\end{proof}

This proves the full finite-graph internal Gauss algebra for this selected
continuous-time action and its invariant quantum subspace. The lapse,
shift, and dynamical spacetime coframe have not been introduced in this
construction. Accordingly the hypersurface-deformation algebra of gravity,
spatial regulator removal, and their quantum realization remain additional
requirements.

\paragraph{Calculations with the same parameter registry.}
The following synthetic calculations fix
$I=J=\beta=K_\sigma=1$, $\alpha=0.3$ and $\sigma_\star=0$ before
any comparison. Fourier modes $-N,\ldots,N$ represent the angle;
centered scalar differences use Dirichlet data at $\sigma=\pm6$.
The matched kinetic operator and the reference-frozen constant coefficient
use identical potentials and identical numerical spaces. No parameter is
refitted between them. The scalar mean in the table is the quantum
ground-state expectation, not a classical thermal mean.
Table~\ref{tab:qsw-spectrum} gives the energy gaps on the common grid used for both kinetic laws.

\begin{table}[t]
\centering
\caption{Synthetic coupled spectrum on 200 scalar interior points and angle modes $-6,\ldots,6$. Parameters, potential, and discretization are identical in both rows. Grid and Fourier refinements are recorded separately.}
\label{tab:qsw-spectrum}
\begin{tabular}{lrrr}
\hline
Kinetic coefficient & Ground energy & First energy gap & $\langle\sigma\rangle_0$\\
\hline
Matched shared weight & 0.96746453 & 0.89250524 & 0.01522086\\
Frozen at reference & 0.96571572 & 0.86815162 & 0.07642631\\
\hline
\end{tabular}
\end{table}

The finite link energy and its normalization respond differently to step refinement, as Figure~\ref{fig:qsw-matching} shows for a fixed scalar field.

\begin{figure}[t]
 \centering
 \includegraphics[width=.95\linewidth]{quantum_shared_temporal_matching_20261105.pdf}
 \caption{Synthetic retained-mode matching. Left: normalized Wilson-link
 energy error relative to the matched heat energy, for $n=1$ and fixed
 scalar values. Right: the field-dependent normalization term at
 $\sigma=1$ compared with its calculated leading divergence. These are
 tests of a finite shared-weight branch, not gravitational observations.}
 \label{fig:qsw-matching}
\end{figure}

The spectra compare two kinetic laws at fixed supplied parameters.
The scalar boundary remains $[-6,6]$ in these numerical runs, so the
table alone does not quantify amplitude-boundary error. Ground energies,
energy gaps, and quantum expectation values are not classical oscillation
frequencies. In particular, the later classical response example uses
its own stated scalar stiffness and initial preparation.

The calculation resolves a specific part of the matching problem:
on this retained interacting branch the common temporal weight fixes the
classical inertia and the principal quantum kinetic coefficient, and a
positive transfer operator implements both. It also identifies the measure
normalization and ordering data still required. Gravitational coframe
variation, the full nonlinear constraint algebra, and a spatial quantum
continuum are not supplied by freezing those degrees of freedom.

\subsection{Exact temporal normalization and the retained inertia}
\label{subsec:qbr-normalization}

A second connection concerns the time coordinate. A field-dependent
normalization repeated at each time slice can change the limiting
Hamiltonian, even when it seems harmless in a single integral. The
retained $U(1)$ mode allows this effect to be computed without an expansion
of the full field theory. Put $w=e^{-\alpha\sigma}$, $w(0)=1$, and let
$\epsilon>0$ denote the temporal spacing. The Wilson row integral is
\begin{equation}
 c_\epsilon(\sigma)=\int_{-\pi}^{\pi}
 e^{-Iw(\sigma)(1-\cos q)/\epsilon}\,dq
 =2\pi e^{-z}I_0(z),\quad z=\frac{Iw(\sigma)}\epsilon,
 \quad R_\epsilon=\frac{c_\epsilon(\sigma)}{c_\epsilon(0)}.
 \label{eq:qbr-bessel-row}
\end{equation}
$I_0$ is the modified Bessel function. To specify how this row factor
enters a transfer operator, consider the symmetric arrangement
$T_{\rm raw}=R_\epsilon^{1/2}T_{\rm norm}R_\epsilon^{1/2}$,
where each $R_\epsilon$ acts by multiplication. This is a declared
kernel arrangement; an arbitrary mother kernel need not factor this way.

\begin{proposition}[Endpoint compensation for one compact mode]
\label{prop:qbr-endpoints}
In this arrangement the exact compensating kernel multiplier is
\begin{equation}
 N_\epsilon(\sigma,\sigma')
 =R_\epsilon(\sigma)^{-1/2}R_\epsilon(\sigma')^{-1/2}.
 \label{eq:qbr-exact-compensation}
\end{equation}
Uniformly on each fixed compact scalar interval,
\begin{equation}
 \log R_\epsilon=-\tfrac12\log w
 +\frac\epsilon{8I}(w^{-1}-1)+O(\epsilon^2).
 \label{eq:qbr-row-expansion}
\end{equation}
Thus its leading endpoint multiplier is
$w(\sigma)^{1/4}w(\sigma')^{1/4}$.
\end{proposition}
\begin{proof}
Multiplication by \eqref{eq:qbr-exact-compensation} cancels the two
endpoint factors algebraically. The large-$z$ formula
$I_0(z)=e^z(2\pi z)^{-1/2}(1+1/(8z)+O(z^{-2}))$
gives \eqref{eq:qbr-row-expansion}, since $w$ is bounded above and below
on the specified interval. Taking minus one half of this logarithm gives
the quarter power at each endpoint.
\end{proof}

For a constant scalar value, the uncompensated effective contribution
$U_\epsilon=-\epsilon^{-1}\log R_\epsilon$ is
\begin{equation}
 U_\epsilon=-\frac{\alpha\sigma}{2\epsilon}
            -\frac{e^{\alpha\sigma}-1}{8I}+O(\epsilon).
 \label{eq:qbr-row-potential}
\end{equation}
A half power of $w$ at each endpoint overcompensates and leaves the
opposite divergence $+\alpha\sigma/(2\epsilon)$. A quarter power at
each endpoint cancels the divergence but leaves the finite term
$-(e^{\alpha\sigma}-1)/(8I)$. Exact compensation cancels the entire
declared row factor. For $d$ independent Gaussian kinetic coordinates
with the same scalar weight, the leading endpoint exponent is $d/4$;
with a general kinetic matrix it is the corresponding determinant factor.
The exponent must therefore be computed for the retained variables.

For example, the synthetic values $I=1$, $\alpha=0.3$, $\sigma=1$ give
the following direct Bessel evaluations. The last column concerns only
the row contribution, not the complete Hamiltonian.
\begin{center}
\small
\begin{tabular}{rrrr}
\hline
$\epsilon$ & $\epsilon U_{\rm raw}$ & $\epsilon U_{1/2}$ & $U_{1/4}$\\
\hline
0.10000 & $-0.15501838$ & $0.14498162$ & $-0.05018378$\\
0.05000 & $-0.15232871$ & $0.14767129$ & $-0.04657415$\\
0.02500 & $-0.15112701$ & $0.14887299$ & $-0.04508030$\\
0.01250 & $-0.15055487$ & $0.14944513$ & $-0.04438996$\\
0.00625 & $-0.15027536$ & $0.14972464$ & $-0.04405726$\\
\hline
Limit & $-0.15$ & $0.15$ & $-0.04373235$\\
\hline
\end{tabular}
\end{center}
Figure~\ref{fig:qbr-normalization} shows how the compensating exponent controls the normalization potential at short times.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{quantum_temporal_endpoint_normalization.pdf}
\caption{Synthetic normalization calculation for one retained compact mode.
Left: the uncompensated and half-power choices have opposite divergent
potentials. Right: quarter-power compensation leaves a finite potential,
whereas the exact Bessel ratio removes the declared row factor.}
\label{fig:qbr-normalization}
\end{figure}

Normalization does not remove the matched inertia $Iw(\sigma)$ in
\eqref{eq:qsw-legendre}. Rescaling the angle by a scalar-dependent factor
would change its periodicity and introduce mixed derivatives when the
scalar moves. Nor does the factor $J(\Delta\sigma)^2/(2\epsilon)$ in a
short-time action imply a Hamiltonian inertia proportional to
$\epsilon^{-1}$: the factor $\epsilon^{-1}$ arises from integrating a
squared velocity over a time step. Temporal normalization, kinetic
matching, and spatial regulator removal are separate operations.

\subsection{Equilibrium preservation does not select a physical clock}
\label{subsec:qbr-clock}

The equilibrium reference constrains admissible dynamics, but a reference
density does not determine the rate of physical evolution. This is
particularly relevant when a thermodynamic model is matched to a
field-theoretic clock. Let $\pi\propto e^{-U/\theta}$, and write the
reversible diffusion generator in fixed Euclidean coordinates as
\begin{equation}
 Lf=\theta\pi^{-1}\nabla\!\cdot(\pi\Gamma\nabla f)
 =\theta\nabla\!\cdot(\Gamma\nabla f)-\Gamma\nabla U\cdot\nabla f.
 \label{eq:qbr-clock-generator}
\end{equation}
Here $\Gamma$ is symmetric positive definite. Under the time change
$dt=r(X_s)ds$, with smooth $0<c\le r\le C$, the new generator and
stationary law are
\begin{equation}
 L_r=r^{-1}L,\qquad d\pi_r=Z_r^{-1}r\,d\pi,
 \qquad Z_r=\int r\,d\pi.
 \label{eq:qbr-clock-change}
\end{equation}
To verify stationarity, integrate $L_rf$ against $\pi_r$ and cancel $r$.
More explicitly, choose $\Gamma_r=\Gamma/r$ and
$U_r=U-\theta\log r$. The derivative of $r^{-1}$ in the divergence
term cancels the derivative of $-\theta\log r$ in the drift, leaving
$L/r$. The Dirichlet form becomes $\mathcal E_r=\mathcal E/Z_r$.
Although $U_r$ represents the new occupation density, this algebra does
not show that a mechanical energy has changed solely because a clock
has been relabelled. Physical heat and work must use the calibrated
generator and the declared bath model.

For a concrete obstruction, take
$L_a=\theta\partial_y^2-2\theta a y\partial_y$ and
$r(y)=e^{-(a'-a)y^2}$ with $a,a'>0$. The stationary density after time
change is still Gaussian, proportional to $e^{-a'y^2}$, but its diffusion
coefficient is $\theta/r(y)$ and is nonconstant if $a'\ne a$.
Thus the Gaussian Gibbs family is preserved while the constant-diffusion
Ornstein--Uhlenbeck family is not. Although this $r$ need not be bounded,
its stationary mean is finite and positive; ergodicity of the original
process gives $\int_0^s r(X_u)du\to\infty$, so the time change remains
conservative. Even a constant $r$ leaves a global clock-scale freedom.
Selecting a physical time therefore requires a dynamical matching or a
clock observable beyond membership in a Gibbs family.

The same issue cannot be transferred to quantum amplitudes by simply
dividing a Hamiltonian by a position-dependent clock rate. Already for
finite Hermitian matrices $H$ and strictly positive $r$, the operator
$A=r^{-1}H$ need not be Hermitian in the original inner product. With
$H=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ and
$r=\operatorname{diag}(1,2)$, its off-diagonal entries are $1$ and $1/2$.
For $\psi=(1,i)^{\mathsf T}/\sqrt2$, the equation $i\dot\psi=A\psi$
has $\left.d\|\psi\|^2/dt\right|_{t=0}=1/2$, so it does not preserve
the original probability norm. It is symmetric in the $r$-weighted
inner product because $rA=H$, and
the corresponding operator in the original volume is
$r^{-1/2}Hr^{-1/2}$. This finite calculation changes the inner-product
identification as well as the generator. It is not a derivation of a
relational quantum clock. The independent constrained-clock construction
in Section~\ref{subsec:qfr-clock} retains its own physical assumptions.

\subsection{Backreaction from the same shared weight}
\label{subsec:qbr-backreaction}

The retained mechanical model now gives a quantitative test of how a
common weight affects an observable. A changing scalar changes both the
gauge kinetic energy and its restoring force. The leading frequency at
a fixed scalar value is consequently independent of that weight, while
energy exchanged with a moving scalar gives an amplitude-dependent
correction. This distinction determines which experiment the model
would require.

Write $K=K_\sigma>0$, $x=\sigma-\sigma_0$, and
$w_0=e^{-\alpha\sigma_0}$. The previous branch has $\sigma_0=0$;
a displaced reference requires an explicitly included preparation or
stabilizing potential $K(\sigma-\sigma_0)^2/2$. With
$\omega_0^2=\beta/I$ and $\Omega^2=K/J$, the exact equations are
\begin{align}
 \ddot q-\alpha\dot x\dot q+\omega_0^2\sin q&=0,\label{eq:qbr-exact-q}\\
 J\ddot x+Kx&=\alpha w_0e^{-\alpha x}
       [\beta(1-\cos q)-I\dot q^2/2].\label{eq:qbr-exact-x}
\end{align}
Their conserved energy is
\begin{equation}
 E=\tfrac12 Iw_0e^{-\alpha x}\dot q^2+\tfrac12 J\dot x^2
       +\beta w_0e^{-\alpha x}(1-\cos q)+\tfrac12 Kx^2.
 \label{eq:qbr-energy}
\end{equation}
The scalar source contains a potential contribution and a kinetic
contribution with opposite signs. Substitution of $q=A\cos\omega_0t$
gives $F\cos2\omega_0t$ to order $A^2$, where
\begin{equation}
 F=\tfrac12\alpha\beta w_0A^2,\qquad
 \Delta=K-4J\omega_0^2,\qquad B=F/\Delta.
 \label{eq:qbr-response-parameters}
\end{equation}
Its mean vanishes at this order. For $\Delta\ne0$, the periodic
particular solution is $B\cos2\omega_0t$, whereas zero scalar position
and velocity initially give
\begin{equation}
 x_a(t)=B(\cos2\omega_0t-\cos\Omega t).
 \label{eq:qbr-transient}
\end{equation}
At $\Omega=2\omega_0$, direct resonant forcing instead gives
\[
 x_a(t)=\frac{\alpha\beta w_0A^2}{8J\omega_0}\,t\sin2\omega_0t.
\]
The static denominator $K$ cannot replace $\Delta$ in an oscillatory
response, and proximity to resonance requires a different approximation.

For a smooth small-amplitude periodic branch admitting a regular expansion,
the order-$A^3$ equation for $q$ contains the fundamental forcing
$\omega_0^2A^3/8+\alpha B A\omega_0^2$.
The first term follows from $\cos^3 t=(3\cos t+\cos3t)/4$;
the second follows from
$2\sin2t\sin t=\cos t-\cos3t$ in $\alpha\dot x\dot q$.
Removing the secular fundamental term therefore gives the coefficient
\begin{equation}
 \frac{\omega-\omega_0}{\omega_0}
 =-\frac{A^2}{16}
  -\frac{\alpha^2\beta w_0 A^2}{4\Delta}+O(A^4).
 \label{eq:qbr-frequency}
\end{equation}
This coefficient calculation presumes such a regular branch and excludes
the displayed resonance. It does not establish its global existence or
a uniform remainder for arbitrary preparations. A finite-time estimate
for an explicitly prepared trajectory can, however, be proved directly.

\begin{proposition}[Finite-time response estimate]
\label{prop:qbr-finite-time}
Assume $I,J,\beta,K,w_0>0$, $\alpha\ge0$, $0<A<\pi$ and
$\Delta\ne0$. Let the exact solution start at
$(q,\dot q,x,\dot x)=(A,0,0,0)$, and set
$y_a=(A\cos\omega_0t,-A\omega_0\sin\omega_0t,x_a,\dot x_a)$.
Define $E_0=\beta w_0(1-\cos A)$ and
\begin{align}
 S_e&=\sqrt{2E_0/K},& w_-&=w_0e^{-\alpha S_e},&
 Q_e&=\arccos(1-E_0/(\beta w_-)),\nonumber\\
 V_e&=\sqrt{2E_0/(Iw_-)},&Z_e&=\sqrt{2E_0/J},&
 S_a&=2|B|,\quad Z_a=|B|(2\omega_0+\Omega).
 \label{eq:qbr-region-initial}
\end{align}
Require $E_0<2\beta w_-$ and put
\begin{align}
 Q&=\max(Q_e,A),\quad V=\max(V_e,A\omega_0),\quad S=\max(S_e,S_a),\nonumber\\
 Z&=\max(Z_e,Z_a),\qquad w_+=w_0e^{\alpha S}.
 \label{eq:qbr-region}
\end{align}
In the norm $\|y\|_E^2=\omega_0^2q^2+v^2+\Omega^2x^2+z^2$,
the exact error obeys, for every finite $t\ge0$,
\begin{equation}
 \|y(t)-y_a(t)\|_E\le\eta\frac{e^{L_Et}-1}{L_E},
 \label{eq:qbr-error-bound}
\end{equation}
with the continuous interpretation $\eta t$ if $L_E=0$, where
\begin{align}
 \eta_v&=\omega_0^2A^3/6+\alpha Z_aA\omega_0,\nonumber\\
 \eta_z&=\frac{\alpha\beta w_0}{J}
   \left[\frac{A^2}{2}(e^{\alpha S_a}-1)+e^{\alpha S_a}\frac{A^4}{24}\right],
 \qquad\eta=(\eta_v^2+\eta_z^2)^{1/2},\label{eq:qbr-residual}\\
 L_E^2&=\left(\frac{\omega_0Q^2}{2}\right)^2+(\alpha Z)^2+(\alpha V)^2
       +\left(\frac{\alpha\beta w_+Q}{J\omega_0}\right)^2\nonumber\\
 &\quad+\left(\frac{\alpha Iw_+V}{J}\right)^2
       +\left[\frac{\alpha^2w_+(\beta Q^2+IV^2)}{2J\Omega}\right]^2.
 \label{eq:qbr-Lipschitz}
\end{align}
\end{proposition}
\begin{proof}
Energy conservation gives $|x|\le S_e$, $|\dot x|\le Z_e$ and
$|\dot q|\le V_e$. A continuous trajectory from $A\in(0,\pi)$ cannot
reach either $q=\pi$ or $q=-\pi$, because its potential energy there is
at least $2\beta w_->E_0$. On this connected potential well it therefore
satisfies $|q|\le Q_e$. The approximate trajectory lies in the enlarged
box \eqref{eq:qbr-region}, so every line segment between the two
trajectories lies in that box. These bounds also prevent finite-time
escape of the exact solution.

Separate the first-order vector field as $\dot y=\mathsf Ay+N(y)$,
where $\mathsf A$ is the direct sum of the two harmonic oscillators and
\begin{equation}
 N(y)=\left(0,\alpha zv+\omega_0^2(q-\sin q),0,
 \frac{\alpha w_0e^{-\alpha x}}J[\beta(1-\cos q)-Iv^2/2]\right).
 \label{eq:qbr-nonlinearity}
\end{equation}
The linear group is an isometry in $\|\cdot\|_E$. The six possibly
nonzero entries of the weighted Jacobian of $N$ have the bounds whose
squares appear in \eqref{eq:qbr-Lipschitz}. Here one uses
$|\sin q|\le|q|$ and $1-\cos q\le q^2/2$. Their Frobenius norm
bounds the operator norm, giving a Lipschitz constant $L_E$ on the box.

Only the velocity equations have a residual at $y_a$.
The bound $|q-\sin q|\le|q|^3/6$ gives $\eta_v$.
For the scalar equation,
\begin{equation}
 \beta(1-\cos q_a)-Iv_a^2/2
 =\tfrac12\beta A^2\cos2\omega_0t+\rho(t),
 \qquad |\rho(t)|\le\beta A^4/24.
 \label{eq:qbr-source-remainder}
\end{equation}
Multiply by $e^{-\alpha x_a}$ and use
$|e^{-\alpha x_a}-1|\le e^{\alpha S_a}-1$ to obtain $\eta_z$.
Variation of constants then bounds the error by
$\int_0^t(L_E\|y(s)-y_a(s)\|_E+\eta)ds$.
Gronwall's inequality gives \eqref{eq:qbr-error-bound} because the
initial error is zero.
\end{proof}

The estimate controls a complete trajectory in fixed time units, not only
the scalar amplitude. It can be conservative over long observation windows
because it grows exponentially. A small frequency correction therefore
still needs a phase-error estimate, a sufficiently long calibrated
measurement, and detector noise below the signal. In particular,
\eqref{eq:qbr-error-bound} supplies no automatic experimental resolution.

\paragraph{Synthetic comparisons without changing the parameters.}
Fix $I=J=\beta=1$, $K=9$, $\alpha=0.3$, and $\sigma_0=0$.
For zero scalar initial data, integrate the complete equations
\eqref{eq:qbr-exact-q}--\eqref{eq:qbr-exact-x} for $T=2\pi$.
An eighth-order DOP853 calculation uses relative tolerance $2\cdot10^{-12}$,
absolute tolerance $2\cdot10^{-14}$, and maximum step $0.025$.
The table compares the largest error on 2001 equally spaced samples
with the analytic bound at $T$, which also bounds all earlier times.
\begin{center}
\small
\begin{tabular}{rrrr}
\hline
$A$ & $L_E$ & Sampled maximum error & Bound at $T$\\
\hline
0.05 & 0.03015577 & $5.26033\cdot10^{-5}$ & $1.83037\cdot10^{-4}$\\
0.10 & 0.06072202 & $4.20385\cdot10^{-4}$ & $1.61928\cdot10^{-3}$\\
0.20 & 0.12368627 & $3.34897\cdot10^{-3}$ & $1.60915\cdot10^{-2}$\\
\hline
\end{tabular}
\end{center}
The maximum sampled relative energy drift is below $7.5\cdot10^{-14}$.
This is a numerical conservation check; floating-point integration is not
an interval enclosure of the exact trajectory.

A separate long-time calculation uses the same coefficients and
$(q,\dot q,x,\dot x)=(A,0,B,0)$, which matches the periodic preparation
through order $A^2$. DOP853 tolerances are $2\cdot10^{-11}$ and
$2\cdot10^{-13}$, the maximum step is $0.15$, and the duration is
$240\pi$; frequency is measured from successive peaks after $40\pi$.
For $A=0.05,0.10,0.20$, respectively, the measured frequencies are
$0.999832510370$, $0.999330165599$, and $0.997322636213$.
Equation~\eqref{eq:qbr-frequency} gives $0.999832500000$,
$0.999330000000$, and $0.997320000000$. The coefficients approach
$(1-\omega)/A^2=0.067$, whereas the frozen-scalar pendulum has leading
coefficient $1/16=0.0625$. Its exact comparator is
$\pi/[2\mathsf K(\sin^2(A/2))]$, where
$\mathsf K(m)=\int_0^{\pi/2}(1-m\sin^2u)^{-1/2}du$.
No coefficient is fitted between these comparisons. The two initial
preparations must be distinguished: the finite-time theorem above
addresses the zero-scalar preparation, not the long-time peak estimator.
Figure~\ref{fig:qbr-response} separates the frequency comparison from the finite-time response to the specified initial state.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{quantum_shared_weight_response_certificate.pdf}
\caption{Synthetic shared-weight response. Left: frequencies from the
coupled equations, compared with the frozen-scalar pendulum and the
perturbative coefficient, using the same registered parameters. Right:
the zero-scalar preparation at $A=0.1$, compared with the analytic
finite-time error bound. These simulations are finite-model calculations,
not observations of a new interaction.}
\label{fig:qbr-response}
\end{figure}

\subsection{Geometric measures, internal symmetry, and physical positivity}
\label{subsec:qbr-geometry}

The retained quantum model freezes geometric variables. Allowing them
to fluctuate requires control of inverse coframes and their transformation
law before their appearance in observables can be justified. In fixed
dimensionless Euclidean coordinates write $e=R\exp S$, with
$R\in\mathrm{SO}(4)$ and $S=S^{\mathsf T}$. The point $S=0$ is regular:
$e=R$ and $\det e=1$. The inverse singularity lies in the tail
$\lambda_{\min}(S)\to-\infty$.

The change from matrix-entry volume to these coordinates is
\begin{equation}
 de=c_4e^{4\operatorname{tr}S}
 \prod_{i<j}\frac{\sinh(\lambda_i-\lambda_j)}{\lambda_i-\lambda_j}
 \,dS_F\,dR,
 \label{eq:qbr-polar-volume}
\end{equation}
where $\lambda_i$ are the eigenvalues of $S$ and repeated-eigenvalue
ratios have value one. The factors arise by composing the polar
Jacobian $\prod_{i<j}(e^{\lambda_i}+e^{\lambda_j})$ with the differential
of the matrix exponential. Thus rewriting a matrix-entry measure
retains this Jacobian and the original action. By contrast, a
logarithmic Gaussian law is an explicit alternative choice,
\begin{equation}
 d\nu_a=(a/\pi)^5e^{-a\operatorname{tr}S^2}\,dS_F\,dR,
 \qquad a>0,
 \label{eq:qbr-log-law}
\end{equation}
where the ten Frobenius coordinates are $S_{ii}$ and $\sqrt2S_{ij}$,
and Haar measure is normalized. This is a choice of measure, not the
matrix-entry mother law expressed in different coordinates. Since
$\operatorname{tr}S$ is Gaussian with variance $2/a$,
\begin{equation}
 \mathbb E_{\nu_a}(\det e)^{-r}=e^{r^2/a},\qquad
 \mathbb E_{\nu_a}\|e^{-1}\|_F^r
 \le 2^{r+5}e^{r^2/(2a)}\quad(r>0).
 \label{eq:qbr-log-moments}
\end{equation}
For the second inequality, use $\|e^{-1}\|_F\le2e^{\|S\|_F}$ and
$r\|S\|_F\le(a/2)\|S\|_F^2+r^2/(2a)$. The remaining ten-dimensional
Gaussian integral has ratio $2^5$.

These bounds can coexist with local rotation covariance on a finite
graph. Let $e_v=R_ve^{S_v}$, $U_{vw}\in\mathrm{SO}(4)$, and transform
$R_v\mapsto L_vR_v$, $U_{vw}\mapsto L_vU_{vw}L_w^{-1}$, with
$S_v,\sigma_v$ inert. The covariant difference transforms as
$e_v-U_{vw}e_w\mapsto L_v(e_v-U_{vw}e_w)$. A nonnegative invariant
interaction is therefore
\begin{equation}
 W_h=\frac\kappa2\sum_{(v,w)}\|e_v-U_{vw}e_w\|_F^2
 +\sum_p\omega_{v(p)}(4-\operatorname{tr}U_p)
 +\frac{f^2}{2}\sum_{(v,w)}(\sigma_v-\sigma_w)^2,
 \label{eq:qbr-covariant-W}
\end{equation}
where $\omega_v=e^{-\alpha\sigma_v}
[1+\eta\operatorname{tr}S_v^2/(1+\operatorname{tr}S_v^2)]>0$,
$\kappa,f^2,\eta\ge0$, and $v(p)$ is the declared plaquette base.
Use product logarithmic Gaussians, normalized Haar measures, and scalar
Gaussians as a probability reference $\nu_h$. Then
$d\mu_h=Z_h^{-1}e^{-W_h}d\nu_h$ is invariant, $0<Z_h\le1$, and
\eqref{eq:qbr-log-moments} holds with an additional factor $Z_h^{-1}$.
The factor follows directly from $e^{-W_h}\le1$ and cannot be omitted
when the graph is refined.

For this different local-rotation action the cotangent Gauss generator
includes the coframe momentum:
\begin{equation}
 G[\xi]=\sum_{(v,w)}p_{U_{vw}}(\xi_vU_{vw}-U_{vw}\xi_w)
             +\sum_vp_{R_v}(\xi_vR_v).
 \label{eq:qbr-coframe-charge}
\end{equation}
The internal moment-map algebra closes in the convention already stated
for the link model. This finite covariance statement supplies neither
spacetime diffeomorphism constraints nor a physical quantum inner product.
It also does not derive this logarithmic law from the original mother
measure.

At a declared observation scale, let $D_v=\det e_v$ and
$\bar D_j=\sum_vb_{jv}D_v$, with deterministic $b_{jv}\ge0$ and
$\sum_vb_{jv}=1$. Jensen's inequality gives
$\bar D_j^{-r}\le\sum_vb_{jv}D_v^{-r}$. A union bound and minimization
over $r>0$ then yield, for a finite list of $M$ observations and $0<\delta<1$,
\begin{equation}
 \Prob\{\min_j\bar D_j<\delta\}
 \le\min\{1,MZ_h^{-1}e^{-a\log^2(1/\delta)/4}\}.
 \label{eq:qbr-coarse-bound}
\end{equation}
Here determinants are relative to the fixed coordinate reference volume.
Uniform control of $Z_h^{-1}$ and spatial regularity are still needed
for a continuum infimum. Furthermore, $\operatorname{diag}(z,z^{-1},1,1)$
has determinant one and unbounded inverse norm as $z\to\infty$.
A determinant criterion cannot replace inverse-metric shape control.

\paragraph{A physical-time reflection test.}
Ordinary positivity of a geometric probability law does not imply the
reflection condition of Section~\ref{sec:os}. Consider a retained physical
tensor polarization whose quadratic covariance is
\begin{equation}
 C_\ell(p)=\frac{\hbar}{p^2(1+\ell^2p^2)}
          =\frac{\hbar}{p^2}-\frac{\hbar}{p^2+\ell^{-2}},\qquad\ell>0.
 \label{eq:qbr-negative-residue}
\end{equation}
At a nonzero spatial frequency $a=|k|$, put
$b=(a^2+\ell^{-2})^{1/2}>a$. Euclidean-time inversion gives
$C_\ell(t,k)=\hbar e^{-a|t|}/(2a)-\hbar e^{-b|t|}/(2b)$.
For $0<t_1<t_2$, choose $c_1=e^{-at_2}$ and $c_2=-e^{-at_1}$.
The positive massless contribution cancels, so
\begin{equation}
 \sum_{i,j=1}^2c_ic_jC_\ell(t_i+t_j,k)
 =-\frac{\hbar}{2b}
       (e^{-at_2-bt_1}-e^{-at_1-bt_2})^2<0.
 \label{eq:qbr-negative-reflection}
\end{equation}
Smooth time tests localized near the two strictly positive times retain
the negative sign by continuity. This is a direct obstruction for the
specified physical covariance, consistent with the negative-residue
problem of higher-derivative gravity \cite{Stelle1977}. It is not a
statement that every independent-connection or enlarged-field completion
has this covariance. Interpreting the kernel only as a low-energy
expansion also makes no claim about its high-frequency completion.

The positive transfer operator of the retained compact model does not
repair a negative reflection form in a different gravitational sector.
Any proposed extension must derive its actual physical covariance,
reduce first- and second-class constraints, and test massive modes as
well as massless ones. A null Hessian direction or a formal BRST charge
does not supply this reduction. The Hilbert-space construction for the
retained model, the coframe measure, and the physical gravitational constraint problem
therefore remain related but distinct parts of the quantum programme.

\section{Local algebras, gauge constraints, and entanglement}
Locality and state restriction are used in the algebraic sense of
\cite{Haag1996}. Bell correlations in quantum field theory are discussed in
\cite{SummersWerner1987}; their existence does not establish reconstruction
of the particular master measure considered here.
\label{sec:local-algebras}

\subsection{Algebraic definition}

Assign to each suitable spacetime region \(\Ocal\) a von Neumann algebra
\(\Acal(\Ocal)\subset\mathcal B(\Hcal)\).  Microcausality requires
\begin{equation}\label{eq:microcausality}
 [X,Y]=0
 \quad\text{if}\quad
 X\in\Acal(\Ocal_A),\quad Y\in\Acal(\Ocal_B),
\end{equation}
whenever the regions are spacelike separated.  A state \(\omega\) on
\(\Acal(\Ocal_A)\vee\Acal(\Ocal_B)\) is separable if it is a weak-* limit
of convex combinations of product states.  Otherwise it is entangled.

In continuum quantum field theory, local algebras are commonly type III and
do not generally admit a canonical factorization
\(\Hcal=\Hcal_A\otimes\Hcal_B\).  The algebraic definition remains valid;
the elementary density-matrix formula \eqref{eq:separable-state} should be
used only when a tensor factorization or split inclusion has been supplied.

\subsection{Gauss constraints and centres}

In gauge theory, the Gauss law
\begin{equation}\label{eq:gauss-law}
 (D_iE^i-\rho)\,|\text{phys}\rangle=0
\end{equation}
links flux through a region boundary to charge inside.  The gauge-invariant
operator algebra of a spatial region may have a centre generated by boundary
fluxes.  Different choices of electric centre, magnetic centre, or extended
Hilbert space lead to different bookkeeping of edge degrees of freedom.
Consequently, a claim about ``the entanglement between two gauge regions''
must specify:
\begin{enumerate}[label=(\roman*)]
\item the physical observable algebras;
\item the treatment of their centres and superselection sectors;
\item whether edge modes are included;
\item the state and the operational measurements.
\end{enumerate}
Failure to state these data makes an entanglement entropy ambiguous even
when the global gauge theory is well defined
\cite{CasiniHuertaRosabal2014,DonnellyFreidel2016}.

\subsection{BRST and positivity}
The BRST construction \cite{BecchiRouetStora1976} addresses gauge redundancy,
but its algebraic definition alone does not establish positivity of the
physical quotient.

A covariant gauge-fixed path integral often lives first in an indefinite
state space.  Let \(Q_{\rm BRST}\) be a nilpotent charge,
\begin{equation}\label{eq:brst-nilpotence}
 Q_{\rm BRST}^2=0.
\end{equation}
The physical state space is a cohomology,
\begin{equation}\label{eq:brst-cohomology}
 \Hcal_{\rm phys}=\ker Q_{\rm BRST}/\operatorname{im}Q_{\rm BRST}.
\end{equation}
A complete construction must prove that the induced inner product on
\eqref{eq:brst-cohomology} is positive, that the Hamiltonian descends to it,
and that anomalies do not spoil \eqref{eq:brst-nilpotence}.  Formal ghost
cancellation does not replace these statements.

For gravity, diffeomorphism-invariant observables may require relational or
asymptotically anchored dressing.  Such dressing is generally nonlocal.  The
meaning of spacelike separated subsystems and their commuting algebras must
therefore be re-established rather than borrowed unchanged from a fixed-
background tensor product.

\section{A conditional quantum-completion theorem for the framework}
\label{sec:completion}

\begin{assumption}[Reconstruction and physical-algebra package]
\label{ass:completion-package}
Assume the following data are constructed from one fixed microscopic master
model, without fitting the Bell outcomes under analysis:
\begin{enumerate}[label=(Q\arabic*)]
\item a regulator family and gauge-invariant Schwinger functions satisfying
the hypotheses of Theorem~\ref{thm:conditional-os};
\item a positive physical Hilbert space after all gauge constraints;
\item a net of physical local or relational observable algebras satisfying
the relevant locality property;
\item a selected normalized state \(\omega_*\);
\item completely positive local instruments and a Born probability rule;
\item independently fixed detector couplings and setting choices;
\item anomaly-free Ward identities and a controlled continuation to the
energies used by the experiment.
\end{enumerate}
\end{assumption}

\begin{theorem}[Conditional quantum Bell completion]
\label{thm:completion}
Under Assumption~\ref{ass:completion-package}, the framework defines a
quantum Bell model.  If \(\omega_*\) is separable across the two measurement
algebras, no CHSH violation is possible.  If specified local dichotomic
observables give \(|\omega_*(\mathcal C)|>2\), then \(\omega_*\) is
entangled and no measurement-independent Bell-local classical model can
reproduce the four observed correlators.  Complete local instruments still
obey no-signalling.
\end{theorem}

\begin{proof}
The reconstruction and physical quotient provide a positive state on the
observable algebra.  For a separable state, linearity reduces every CHSH
expectation to a convex combination of product-state expectations.  Each
product state admits the factorized response means used in
Theorem~\ref{thm:classical-chsh}, so \(|S|\leq2\).  Therefore a value above
two implies nonseparability.  The same value contradicts every classical
model satisfying the assumptions of Theorem~\ref{thm:classical-chsh}.
Finally, Theorem~\ref{thm:no-signalling} applies to the complete local POVMs
associated with the instruments.
\end{proof}

The theorem is deliberately modular.  It does not say that a classical
HJB equation creates entanglement.  It says that, once the noncommutative
reconstruction and measurement package is derived, the global equilibrium
state can be tested for entanglement by standard operator-algebraic criteria.

\section{Conditional predictions and numerical tests}
\label{sec:prediction}

\subsection{Response model}

Let a canonically normalized light scalar \(\phi\) couple weakly to
laboratory sectors through independently specified coefficients.  For two
clock ratios, a cavity ratio, and a fifth-force sensor, write the linear
responses
\begin{equation}\label{eq:metrology-responses}
 \begin{aligned}
 y_i(t)&:=\delta\ln\nu_i(t)=d_i\frac{\phi(t)}{M_*}+n_i(t),\\
 y_c(t)&:=\delta\ln\nu_c(t)=d_c\frac{\phi(t)}{M_*}+n_c(t),\\
 y_F(t)&:=\delta F(t)/F_0=d_F\frac{\phi(t)}{M_*}+n_F(t).
 \end{aligned}
\end{equation}
If a reconstructed entangled source has a visibility that depends smoothly
on the same scalar, then to first order
\begin{equation}\label{eq:visibility-response}
 \delta v(t)=d_v\frac{\phi(t)}{M_*}+n_v(t).
\end{equation}
The coefficient \(d_v\) must be calculated from the source, propagation,
and detector model.  It is not fixed by the classical master action alone.

Let \(S_{ij}(f)\) denote the cross-power spectral density. Assume that
these spectral densities exist, that every channel samples the same
coherent scalar amplitude, and that \(S_{\phi n_i}=0\) for every \(i\).
If also \(S_{n_i n_j}=0\) for distinct channels, then
\begin{equation}\label{eq:cross-spectrum-factorization}
 S_{ij}(f)=\frac{d_id_j}{M_*^2}S_\phi(f),\qquad i\ne j.
\end{equation}
The measured auto-spectrum retains its own noise:
\(S_{ii}=d_i^2S_\phi/M_*^2+S_{n_i n_i}\).
Thus for distinct \(i,j,r\) and \(d_jd_rS_\phi(f)\ne0\), the ratios satisfy
\begin{equation}\label{eq:cross-spectrum-ratios}
 \frac{S_{ir}(f)}{S_{jr}(f)}=\frac{d_i}{d_j}
\end{equation}
on the specified line or band. The same formula permits repeated
indices only for the signal matrix after subtraction of its noise
matrix. A zero response or zero common power makes the corresponding
ratio undefined. The sign is physical: opposite clock
sensitivities predict an anticorrelated line.  Equation
\eqref{eq:cross-spectrum-ratios} is stronger than a search for independent
excesses because it ties several instruments to one latent spectrum.

\subsection{Bell-channel response and safeguards}

For the Werner example with nondegenerate spin settings,
\begin{equation}\label{eq:scalar-modulated-chsh}
 S_{\max}(t)=2\sqrt2\,[v_0+d_v\phi(t)/M_*]+O(\phi^2).
\end{equation}
This modulation remains no-signalling because it changes a common source
parameter or local apparatus response, not the marginal dependence on the
remote setting.  A valid search must pre-register the following controls:
\begin{enumerate}[label=(\arabic*)]
\item the settings and event-selection rule;
\item the time-stamping and coincidence window;
\item no-click outcome treatment;
\item independent bounds on electromagnetic, thermal, seismic, and timing
cross-talk;
\item coupling coefficients fixed without using the candidate line;
\item a look-elsewhere correction for frequency scans;
\item direct verification of setting-conditioned marginals.
\end{enumerate}
Without these controls, a common instrumental disturbance can mimic
\eqref{eq:cross-spectrum-factorization}.

\begin{proposition}[Falsifiable common-line relation]
\label{prop:common-line}
Suppose \eqref{eq:metrology-responses}--\eqref{eq:visibility-response} hold
with stationary second moments, a common coherent scalar amplitude,
and the spectral and noise-orthogonality conditions just stated.
Let all response coefficients be fixed independently.
Then every nonzero cross-spectrum between distinct channels
has the same support as \(S_\phi\), its phase is zero or \(\pi\) for real
instantaneous coefficients, and all ratios obey
\eqref{eq:cross-spectrum-ratios} whenever its denominator is nonzero.
A population-level violation contradicts this instantaneous one-scalar
response model under its stated noise and coherence assumptions.
\end{proposition}

\begin{proof}
Fourier transformation of each channel gives
\(\widetilde y_i=d_i\widetilde\phi/M_*+\widetilde n_i\).  Multiplication by
the conjugate reference channel and ensemble averaging eliminates every
assumed cross-noise term, yielding \eqref{eq:cross-spectrum-factorization}.
Real coefficients contribute phases \(0\) or \(\pi\).  Cancellation of the
common factors gives \eqref{eq:cross-spectrum-ratios}.  Therefore failure of
the support, phase, or ratio condition contradicts at least one premise.
\end{proof}

This proposition is a conditional consistency relation of the declared
shared-scalar branch. Finite-sample discrepancies require a statistical
test incorporating noise-model and calibration uncertainty; an estimated
ratio need not equal its population value. The outer-product relation
itself is shared by other single-source linear models.
No amplitude is predicted until \(d_i\), \(M_*\), and
\(S_\phi\) are fixed.  High-curvature corrections or common covariance by
themselves are not unique signatures of this framework.

\subsection{Reproducible numerical examples}
\label{sec:numerics}

\subsubsection{Purpose and data status}

The calculations in this section verify formulas and finite-sample scaling.
They use synthetic random draws from declared distributions.  They are not
experimental observations, not evidence that the master theory is realized
in nature, and not used to fit any coupling in
Section~\ref{sec:prediction}. The random seed is \(20261007\).
The numerical methods are described in Appendix~\ref{app:code};
the implementation and generated data are supplied separately.

\subsubsection{Angular correlation example}

For comparison with the singlet law, take a two-dimensional Bell-local
hidden direction \(\lambda\) uniformly distributed on the circle and
responses
\begin{equation}\label{eq:sign-model}
 A(\mathbf a,\lambda)=\sgn(\mathbf a\cdot\lambda),
 \qquad
 B(\mathbf b,\lambda)=-\sgn(\mathbf b\cdot\lambda).
\end{equation}
If \(\vartheta\in[0,\pi]\) is the relative angle, the signs disagree on a
fraction \(\vartheta/\pi\) of the circle.  Hence
\begin{equation}\label{eq:classical-angular-law}
 E_{\rm cl}(\vartheta)=-1+\frac{2\vartheta}{\pi},
\end{equation}
whereas the singlet gives
\begin{equation}\label{eq:quantum-angular-law}
 E_{\rm qm}(\vartheta)=-\cos\vartheta.
\end{equation}
Both laws equal \(-1\) at \(0\), vanish at \(\pi/2\), and equal \(1\) at
\(\pi\), but they differ between those points.  Matching a few endpoints
therefore does not establish quantum equivalence.

\begin{figure}[t]
 \centering
 \includegraphics[width=\textwidth]{bell_and_werner_benchmarks.png}
 \caption{Synthetic formula examples.  Left: Bell-local sign correlation and
 singlet correlation as functions of relative angle.  Right: Werner-state
 negativity and maximal CHSH value.  The vertical lines mark \(v=1/3\) and
 \(v=1/\sqrt2\).  These are generated theoretical reference calculations, not measured
 data.}
 \label{fig:bell-werner}
\end{figure}

The right panel of Figure~\ref{fig:bell-werner} directly evaluates
Proposition~\ref{prop:werner-thresholds}.  It shows the nonempty interval in
which entanglement exists but CHSH is not violated.

\subsubsection{Finite-shot experiment}

For each of the four setting pairs in \eqref{eq:optimal-directions}, the
singlet joint distribution for outcomes \(a,b\in\{-1,1\}\) is
\begin{equation}\label{eq:singlet-joint-probability}
 P(a,b\mid x,y)=\frac14
 \left[1-ab\,\mathbf a_x\cdot\mathbf b_y\right].
\end{equation}
The dot product lies in \([-1,1]\), so every probability is nonnegative. The four probabilities sum to one, have uniform one-party marginals and give the correlation \eqref{eq:singlet-correlation}.  We draw an equal number \(n\) of
events per setting, compute the four sample correlations, and repeat the
complete experiment 400 times for each
\begin{equation}\label{eq:shot-grid}
 n\in\{100,300,1000,3000,10000,30000\}.
\end{equation}
The empirical no-signalling diagnostic is
\begin{equation}\label{eq:empirical-ns-residual}
 R_{\rm NS}:=\max_{x\in\{0,1\}}
 \left|\widehat{\E}[A\mid x,y=0]
       -\widehat{\E}[A\mid x,y=1]\right|.
\end{equation}
It is nonzero in finite samples even though the generating law is exactly
no-signalling.

\begin{figure}[t]
 \centering
 \includegraphics[width=\textwidth]{finite_shot_diagnostics.png}
\caption{Finite-shot synthetic example using 400 repeated experiments at
 each sample size. The points on the left show the absolute value of
 the mean signed CHSH estimate across replications. The chosen axes give
 \(S=-2\sqrt2\). The bars show one standard deviation of the individual
 signed estimates. The right panel gives the mean and 95th-percentile empirical no-signalling
 residual compared with \(n^{-1/2}\) scaling.}
 \label{fig:finite-shot}
\end{figure}

For Bernoulli-bounded observations, the standard error of each sample mean is
\(O(n^{-1/2})\).  A finite maximum of differences has the same rate, so the
trend in Figure~\ref{fig:finite-shot} is the expected sampling behavior.  An
observed nonzero residual must be compared with a pre-declared finite-sample
null distribution before it is interpreted as signalling.

\subsubsection{Uncertainty formula}

For one setting pair, let \(Z_i=A_iB_i\in\{-1,1\}\) with mean \(E_{xy}\).
Then
\begin{equation}\label{eq:correlation-variance}
 \operatorname{Var}(\widehat E_{xy})
 =\frac{1-E_{xy}^2}{n}.
\end{equation}
Independent samples across setting pairs give
\begin{equation}\label{eq:chsh-variance}
 \operatorname{Var}(\widehat S)
 =\frac1n\sum_{x,y}(1-E_{xy}^2).
\end{equation}
At the optimal singlet angles, every squared correlation is \(1/2\), so
\begin{equation}\label{eq:optimal-chsh-standard-error}
 \operatorname{sd}(\widehat S)=\sqrt{\frac2n}.
\end{equation}
This analytical value is compared with the standard deviation across
independent Monte Carlo replications in the accompanying numerical data.

\subsection{Further physical examples and conditional signatures}
\label{sec:further-examples}

\subsubsection{A classical field with arbitrarily strong correlations}

Let \(Z\) be a centered standard Gaussian random variable and define
\(G=Z\) and \(A=rZ+\sqrt{1-r^2}\,Z'\), where \(Z'\) is an independent
standard Gaussian and \(0<r<1\).  The covariance matrix is
\begin{equation}\label{eq:strong-classical-example}
 \Sigma_r=\begin{pmatrix}1&r\\r&1\end{pmatrix},
 \qquad
 I(G:A)=-\frac12\log(1-r^2).
\end{equation}
As \(r\) tends to one, the mutual information diverges.  Nevertheless every
bounded local response constructed from \(G,A\) remains within the local
polytope of Section~\ref{app:correlation-sets}.  This example separates a
measurable classical effect, such as a large cross-spectrum, from a Bell
witness.  A laboratory search that reports only large covariance has not
tested the quantum claim.

\subsubsection{An entangled state without a CHSH violation}

The Werner interval
\begin{equation}\label{eq:werner-entangled-local-example}
 \frac13<v\leq\frac1{\sqrt2}
\end{equation}
is not a mathematical curiosity.  Take \(v=0.5\).  The partial-transpose
eigenvalue in \eqref{eq:werner-ppt-eigenvalues} is \(-1/8\), so the state is
entangled, while
\begin{equation}\label{eq:werner-half-chsh}
 S_{\max}(0.5)=\sqrt2<2.
\end{equation}
No choice of projective qubit measurements violates CHSH for this state.
Consequently an experiment that observes \(\lvert S\rvert\leq2\) cannot
conclude that the source is separable.  A fidelity or partial-transpose
witness supplies a different question and must be analyzed with its own
detector assumptions.

\subsubsection{A contextuality example}

Bell nonlocality is not the only obstruction to a classical value assignment.
Consider a single qutrit with the Peres--Mermin square of commuting rows and
columns.  Each observable has eigenvalues \(\pm1\); products in every row
and the first two columns equal \(+1\), whereas the last column product equals
\(-1\).  A noncontextual assignment would multiply all six row and column
products and obtain \(+1\), while the operator identities give \(-1\).
The contradiction arises without spatial separation.  It illustrates why a
future master completion must specify whether its observable algebra is
contextual, noncontextual, or genuinely quantum; a Bell test alone does not
settle this broader issue.

\subsubsection{Finite detector efficiency}

Let a detector click with setting-dependent efficiencies
\(\eta_A(x,\lambda)\) and \(\eta_B(y,\lambda)\).  If no-click events are
discarded, the retained hidden-state law becomes
\begin{equation}\label{eq:postselected-hidden-law}
 \rho_{\rm ret}(\lambda\mid x,y)
 =\frac{\eta_A(x,\lambda)\eta_B(y,\lambda)\rho(\lambda)}
 {\int\eta_A(x,\lambda)\eta_B(y,\lambda)\rho(\dd\lambda)}.
\end{equation}
Even when the original \(\rho\) satisfies measurement independence, the
retained law in \eqref{eq:postselected-hidden-law} generally depends on
\((x,y)\).  This is the detection loophole in one line.  Assigning a fixed
outcome to every no-click restores a single trial space, at the cost of a
different experimental bound.  A prediction of the master framework must
state which convention is used before a Bell value is calculated.
\subsubsection{Colored common noise}

Suppose two classical channels satisfy
\begin{equation}\label{eq:colored-common-noise}
 \dd X_t=-\gamma X_t\dd t+\sqrt{2D}\,\dd W_t,\qquad
 Y_t=cX_t+\sqrt{2D_Y}\,\dd W'_t,
\end{equation}
with independent Wiener processes.  Their stationary cross-spectrum is
\begin{equation}\label{eq:colored-cross-spectrum}
 S_{XY}(f)=\frac{2cD}{\gamma^2+(2\pi f)^2}.
\end{equation}
The Lorentzian line can be narrow and statistically significant, but it is
still a classical common-cause spectrum.  The same calculation applies to a
shared scalar or a shared thermal reservoir.  A Bell violation requires a
measurement protocol that cannot be represented by this local process, not
merely a narrow common line.

\subsubsection{A conditional quantum-completion signature}

Assume a future reconstruction yields a two-qubit source whose visibility is
\begin{equation}\label{eq:visibility-distance-law}
 v(L)=v_0\exp[-L/L_\phi]
 \left[1+\epsilon_\phi\cos(m_\phi L+\delta_\phi)\right],
\end{equation}
where \(L_\phi,m_\phi,\epsilon_\phi,\delta_\phi\) are fixed by the master
state and propagation calculation.  At the optimal CHSH settings,
\begin{equation}\label{eq:distance-dependent-chsh}
 S_{\max}(L)=2\sqrt2\,v(L).
\end{equation}
The same scalar mass predicts a frequency
\(f_\phi=m_\phi c^2/(2\pi\hbar)\) in the clock and cavity channels of
Paper~V.  A nonzero \(\epsilon_\phi\) therefore produces two linked
signatures: a distance-dependent Bell visibility and a laboratory spectral
line.  This is falsifiable with separated sources and does not permit
superluminal signalling because the marginal probabilities remain those of
the local instruments.  Equation \eqref{eq:visibility-distance-law} is a
conditional model family; the classical stochastic sector does not fix its
coefficients.

\subsubsection{A finite-temperature entanglement witness}

For a two-qubit Heisenberg pair with
\begin{equation}\label{eq:heisenberg-hamiltonian}
 H_J=J\,\bm\sigma_A\cdot\bm\sigma_B,
\end{equation}
the Gibbs state is diagonal in singlet and triplet sectors:
\begin{equation}\label{eq:heisenberg-gibbs-state}
 \rho_\beta=\frac{\e^{3\beta J}|\Psi^-\rangle\langle\Psi^-|
 +\e^{-\beta J}\Pi_T}{\e^{3\beta J}+3\e^{-\beta J}},
\end{equation}
where \(\Pi_T\) is the triplet projector.  Its singlet fidelity is
\begin{equation}\label{eq:heisenberg-fidelity}
 F_-(\beta)=\frac{\e^{4\beta J}}{\e^{4\beta J}+3}.
\end{equation}
For antiferromagnetic \(J>0\), the fidelity witness in
\eqref{eq:singlet-witness} certifies entanglement exactly when
\(\e^{4\beta J}>3\), equivalently
\begin{equation}\label{eq:heisenberg-entanglement-temperature}
 k_BT<\frac{4J}{\log3}.
\end{equation}
This example links a Gibbs equilibrium to entanglement only because the
underlying state is a density operator on a noncommutative two-spin algebra.
A classical Gibbs density with the same energy spectrum would not inherit
the witness.

\subsubsection{Additional completion conditions}

The conditional signatures above require more than a fitted visibility.  The
source state, propagation map, local POVMs, and detector response must be
fixed independently.  The master calculation must preserve positivity of all
probabilities, Tsirelson's bound, no-signalling, and the complete uncertainty
budget.  Failure of any condition is evidence against that specific
completion, not against the classical CHSH obstruction.

\section{Quantum optics: coherence, counting, and physical noise}
\label{sec:optics12}

Quantum optics connects a state of radiation to measured interference and
counting statistics. It therefore supplies a concrete test of the distinction
between a classical path measure and a physical quantum state. In this
section the bosonic field algebra, Planck's constant, the prepared state,
and the photodetection instrument are specified quantum data. Their
derivation from the mother process is not assumed. The coherence and
counting formulas below are established quantum-optical results
\cite{Glauber1963,Kimble1977,Hong1987}; their role here is to specify which
quantities a common dynamical projection must preserve.

\subsection{Modes, states, and what a detector measures}
\label{subsec:optics12-detection}

Choose normalized, physical transverse wave-packet modes and write
\[
 [a_j,a_k^\dagger]=\delta_{jk},\qquad
 H_{\rm rad}=\sum_j\hbar\omega_j a_j^\dagger a_j,\qquad
 E^{(+)}(x)=\sum_j \mathcal E_j(x)a_j,\quad
 E^{(-)}=(E^{(+)})^\dagger .
\]
The zero-point constant is omitted from this finite-mode Hamiltonian.
A density operator is positive with unit trace. Whenever fourth moments
are used, their finiteness is an additional domain condition; bounded
matrix truncations alone cannot realize the exact canonical commutator.
For an ideal absorption detector in its regime of linear response, the
single-count intensity and two-count correlation are proportional to
\begin{align}
 G^{(1)}(x,y)&=\operatorname{Tr}
       \bigl(\rho E^{(-)}(x)E^{(+)}(y)\bigr),\\
 G^{(2)}(x,y)&=\operatorname{Tr}
       \bigl(\rho E^{(-)}(x)E^{(-)}(y)E^{(+)}(y)E^{(+)}(x)\bigr).
\end{align}
Finite bandwidth, time gates, and quantum efficiency enter by integrating
these functions against the detector response. These are normally ordered
correlations, not arbitrary classical covariances. The detector clock fixes
the meaning of the time arguments and of a rate measured in counts per second.

\subsection{A single photon can interfere}

Let $|1_A\rangle$ and $|1_B\rangle$ be orthogonal path states, and consider
\[
 |\psi\rangle=\frac{|1_A\rangle+e^{i\phi}|1_B\rangle}{\sqrt2}.
\]
A balanced recombiner measures in the basis
$|\pm\rangle=(|1_A\rangle\pm|1_B\rangle)/\sqrt2$. Direct projection gives
\[
 P_\pm=\frac{1\pm\cos\phi}{2}.
\]
There is one detection event per ideal trial, but repeated trials reveal
interference. For this state $\langle E^{(+)}\rangle=0$, since annihilation
changes photon number. The off-diagonal entries of $G^{(1)}$, rather than
a nonzero mean electric field, account for the fringe.

If the paths become correlated with normalized marker states,
\[
 |\Psi\rangle=\frac{|1_A\rangle|d_A\rangle
                    +e^{i\phi}|1_B\rangle|d_B\rangle}{\sqrt2},
 \qquad \mu_d=\langle d_A|d_B\rangle ,
\]
tracing out the marker multiplies the off-diagonal path coherence by
$\mu_d$ or its conjugate, according to the matrix-entry convention.
Consequently $P_+=(1+\operatorname{Re}(e^{i\phi}\mu_d))/2$ and the
visibility is $V=|\mu_d|$. For pure markers with equal prior probabilities,
the optimal path distinguishability is
$\mathcal D=\tfrac12\||d_A\rangle\langle d_A|
 -|d_B\rangle\langle d_B|\|_1=\sqrt{1-|\mu_d|^2}$.
The last equality follows by diagonalizing the difference on the
two-dimensional span of the markers. Thus $V^2+\mathcal D^2=1$ in this
specified case; the more general inequality requires the appropriate
definitions of preparation and measurement \cite{Englert1996}.
Neither formula identifies a classical hidden path or proves that a photon
changes its ontology when the apparatus is changed.

\subsection{Factorial moments distinguish photon statistics}

For one detected mode let $N=a^\dagger a$ and suppose
$0<\bar n=\langle N\rangle<\infty$. Since
$a^\dagger a^\dagger aa=N(N-1)$,
\begin{equation}\label{eq:optics12-g2}
 g^{(2)}(0)=\frac{\langle N(N-1)\rangle}{\bar n^2}.
\end{equation}
A number state $|n\rangle$, $n\geq1$, has $g^{(2)}=1-1/n$.
A coherent state has Poisson statistics and $g^{(2)}=1$.
A single-mode thermal state has geometric statistics,
$\langle N(N-1)\rangle=2\bar n^2$, and $g^{(2)}=2$.
The normalized quantity is undefined in the exact vacuum.

For a positive probabilistic mixture of coherent states let
$I=|\alpha|^2$. Normal ordering gives
$g^{(2)}=\mathbb E I^2/(\mathbb E I)^2\geq1$ by nonnegative variance.
Thus $g^{(2)}(0)<1$ excludes that classical optical representation for the
specified mode and ideal measurement. It is not, by itself, a Bell test.
In particular, sub-Poissonian counting and spacelike nonlocal correlations
test different statements about a physical state.

\subsection{Loss and background must be propagated through the instrument}

Let every incident photon be transmitted independently with probability
$\eta$, with no number-dependent response. Conditional on $N$, the signal
count $N_s$ is binomial, so
\[
 \mathbb E N_s=\eta\bar n,\qquad
 \mathbb E[N_s(N_s-1)]=\eta^2\mathbb E[N(N-1)].
\]
Independent linear loss therefore preserves $g^{(2)}$ when the detected
mean is nonzero. Let $N_b$ be an independent Poisson background of mean
$b$, and put $s=\eta\bar n$. Expanding the factorial moment of
$N_s+N_b$ gives
\begin{equation}\label{eq:optics12-background}
 g_{\rm det}^{(2)}
 =\frac{g_{\rm sig}^{(2)}s^2+2sb+b^2}{(s+b)^2}
 =1+(g_{\rm sig}^{(2)}-1)\left(\frac{s}{s+b}\right)^2 .
\end{equation}
Table~\ref{tab:optics12-counts} is calculated both from this formula and by
convolving the transmitted number distribution with the Poisson law.
It uses $\eta=0.35$ and $b=0.03$; all entries are synthetic. The
declared mixture has $(p_0,p_1,p_2)=(0.10,0.88,0.02)$.
Detector dead time, afterpulsing, saturation, or a correlated background
requires a different instrument model. A reduced value caused by such an
instrument must not be interpreted as intrinsic antibunching.
\begin{table}[tbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Declared photon states and independent counting models. The detector column uses efficiency $\eta=0.35$ and Poisson background mean $b=0.03$ per gate. These are calculated examples.}
\label{tab:optics12-counts}
\begin{tabular}{lrrr}
\toprule
State & $\langle n\rangle$ & $g^{(2)}$ & $g^{(2)}_{\rm det}$\\
\midrule
One photon & 1.00 & 0.000000 & 0.151662\\
Two photons & 2.00 & 0.500000 & 0.540251\\
Declared mixture & 0.92 & 0.047259 & 0.202738\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Two-photon interference and an independent matrix calculation}

For normalized packet functions $f,g$, send
$a^\dagger(f)b^\dagger(g)|0\rangle$ into a balanced beam splitter. Use
$a^\dagger(f)\mapsto[c^\dagger(f)+d^\dagger(f)]/\sqrt2$ and
$b^\dagger(g)\mapsto[c^\dagger(g)-d^\dagger(g)]/\sqrt2$.
The component with one quantum in each output is
\[
 \frac12\bigl[d^\dagger(f)c^\dagger(g)
                   -c^\dagger(f)d^\dagger(g)\bigr]|0\rangle .
\]
Its squared norm, using the packet commutators, is
\begin{equation}\label{eq:optics12-hom}
 P_{11}=\frac{1-|\langle f,g\rangle|^2}{2}.
\end{equation}
Orthogonal packets give $1/2$, while identical packets give zero.
This is Hong--Ou--Mandel interference \cite{Hong1987}.
For a dimensionless Gaussian delay convention
$\langle f,g_\tau\rangle=\exp(-\tau^2/2)$, the dip is
$(1-e^{-\tau^2})/2$.

An independent calculation writes
$g=\mu f+\sqrt{1-|\mu|^2}h$ with $h\perp f$, and exponentiates the
beam-splitter generator on the exact total-two-particle subspace of the
four modes $(a_f,a_h,b_f,b_h)$. This space has dimension
$\binom{5}{2}=10$ and is invariant under the number-preserving generator.
It is therefore an exact restriction for these initial states, not a
claim that a finite matrix obeys the full bosonic algebra.
Across the delay grid the maximum discrepancy from
\eqref{eq:optics12-hom} is $8.33\times10^{-17}$ and the matrix unitarity
residual is $7.55\times10^{-16}$.
The fringe and coincidence dip in Figure~\ref{fig:optics12-interference} correspond to different preparations of the optical modes.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.95\textwidth]{optics12_interference.pdf}
 \caption{Synthetic single-photon and two-photon interference. The path
 density matrix determines the single-photon fringe. An independent
 number-conserving matrix exponential reproduces the two-photon dip.
 These calculations check the stated quantum branch and do not constitute
 an experimental test of the mother model.}
 \label{fig:optics12-interference}
\end{figure}

\subsection{Thermal relaxation is distinct from unitary coherence}

For a supplied oscillator and a Markov thermal bath one may use
\[
 \frac{d\rho}{dt_{\rm lab}}=-\frac{i}{\hbar}[H_{\rm rad},\rho]
 +\gamma(n_T+1)\mathcal D[a]\rho
 +\gamma n_T\mathcal D[a^\dagger]\rho,\qquad
 \mathcal D[L]\rho=L\rho L^\dagger-\tfrac12\{L^\dagger L,\rho\}.
\]
Here $n_T=(e^{\beta\hbar\omega}-1)^{-1}$ and $\gamma$ is a rate per
laboratory second. Acting on $N$ with the adjoint generator yields
\[
 \frac{d\langle N\rangle}{dt_{\rm lab}}
       =-\gamma(\langle N\rangle-n_T),\qquad
 \langle N\rangle_t=n_T+(\langle N\rangle_0-n_T)e^{-\gamma t}.
\]
For the well-defined completely positive semigroup, its invariant thermal
state $\rho_T$ and finite quantum relative entropy, data processing gives
$D(\rho_t\|\rho_T)\leq D(\rho_0\|\rho_T)$.
An entropy derivative additionally requires differentiability and domain
control. At zero temperature the reference vacuum is not faithful, so
the same finite-relative-entropy statement cannot be used for arbitrary
initial states. Coherent Hamiltonian motion, thermal relaxation, and
measurement-induced state updates remain distinct operations
\cite{Lindblad1976,Davies1974}.

\subsection{A quantitative compatibility condition for response and noise}

Use dimensionless quadratures with $[q,p]=i$ and covariance
$V_{ij}=\langle\{\Delta R_i,\Delta R_j\}\rangle/2$; vacuum has $V=I/2$.
A one-mode Gaussian channel takes
\[
 V\longmapsto XVX^{\mathsf T}+Y,\qquad
 Y+\frac{i}{2}\bigl(\Omega-X\Omega X^{\mathsf T}\bigr)\succeq0,\qquad
 \Omega=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The matrix inequality is its complete-positivity condition. For an
isotropic channel $X=\sqrt{\mathcal G}\,I$, $Y=yI$, its two eigenvalues
are $y\pm(1-\mathcal G)/2$. Hence
\begin{equation}\label{eq:optics12-noise}
 y\geq\frac{|1-\mathcal G|}{2}.
\end{equation}
The lower bound is realized by mixing with a vacuum mode for attenuation,
or by a two-mode squeezing dilation for amplification. The latter requires
a creation operator and produces spontaneous output noise
\cite{Caves1982}. Arbitrarily choosing a gain and then sending the added
noise to zero would violate the supplied quantum algebra.

This is a useful cross-check on a common projection: the projected drift,
noise, state, and instrument must satisfy the same quantum channel
constraint. It does not fix a unique physical gain, derive $\hbar$, or
construct a relativistic quantum field from a classical density.
New predictions would be restrictions on these response and noise
coefficients inherited from the fixed mother parameters, evaluated with
the detector map and physical clock held fixed on independent data.

\section{Physical realizations and prediction from incomplete calibration}
\label{sec:qoc-realizations}

A stochastic representation becomes a physical quantum model only after
its clock, Hamiltonian, prepared state and measurement operations have
been identified. These choices play different roles. The Hamiltonian
specifies energy and evolution, the preparation selects an initial state,
and an instrument specifies both the probability of a record and its
disturbance. Equilibrium configuration probabilities alone generally
determine none of these choices uniquely. We now connect these ingredients
in finite models for which each dependence can be calculated explicitly.

There are two directions of construction. A specified physical Hamiltonian
can generate a positive transfer matrix and a stochastic representation.
Conversely, a classical stochastic model can generate an auxiliary
Hamiltonian whose physical interpretation still has to be established.
The distinction is essential when comparing excitation frequencies.
Throughout this section, a parameter is either supplied by a declared
model, fixed by independent calibration, or left free. A target used to
fit a free parameter is a reconstructed quantity, not an independent
prediction.

\subsection{A positive transfer operator with a physical clock}
\label{subsec:qoc-transfer}

Consider first a single coordinate with mass $m>0$ and potential
\begin{equation}\label{eq:qoc-quartic}
 V(q)=\frac{m\omega_0^2q^2}{2}+\lambda_4q^4,
 \qquad \omega_0>0,\quad\lambda_4>0.
\end{equation}
Here $\lambda_4$ has units of energy divided by length to the fourth
power. On $[-R,R]$, impose Dirichlet boundary conditions and use $N$
interior nodes with spacing $h=2R/(N+1)$. Let
\[
 T_h=-\frac{\hbar^2}{2m}\Delta_h,\qquad
 V_h=\operatorname{diag}(V(q_1),\ldots,V(q_N)),\qquad H_h=T_h+V_h.
\]
The scalar product is $h\sum_i\overline u_i v_i$; multiplication of every
vector by $\sqrt h$ identifies it with the ordinary Euclidean scalar
product used below. The matrix $T_h$ is positive definite, has
nonpositive off-diagonal entries and connects adjacent nodes.

For a duration $a>0$ in physical Euclidean time, define the symmetric
product
\begin{equation}\label{eq:qoc-transfer}
 \mathcal T_{a,h}
 =e^{-aV_h/(2\hbar)}e^{-aT_h/\hbar}e^{-aV_h/(2\hbar)}.
\end{equation}
Symmetric product splitting is an established approximation method
\cite{Strang1968}. Its role here is to preserve a positive transfer
structure while retaining a specified energy--time normalization.

\begin{proposition}[Positive transfer and reversible representation]
\label{prop:qoc-positive-transfer}
The matrix $\mathcal T_{a,h}$ is symmetric positive definite and
entrywise strictly positive. Let $\lambda_0$ be its largest eigenvalue,
and let $g$ be its positive eigenvector normalized by $\sum_i g_i^2=1$.
Then
\begin{equation}\label{eq:qoc-doob}
 P_{ij}=\frac{\mathcal T_{a,h}(i,j)g_j}{\lambda_0g_i},
 \qquad \pi_i=g_i^2
\end{equation}
defines a stochastic matrix reversible with respect to $\pi$. If the
remaining eigenvalues are ordered decreasingly, its effective excitation
energies are
\begin{equation}\label{eq:qoc-gaps}
 \Delta E_j(a,h)=-\frac{\hbar}{a}
                  \log\frac{\lambda_j}{\lambda_0}.
\end{equation}
\end{proposition}
\begin{proof}
The exponential of the symmetric matrix $-aT_h/\hbar$ is positive
definite. Congruence by the invertible positive diagonal matrix
$e^{-aV_h/(2\hbar)}$ preserves positive definiteness. To check entrywise
positivity, add a sufficiently large scalar multiple of the identity to
$-T_h$ to obtain a nonnegative matrix. The exponential series and the
connected nearest-neighbour graph show that every entry of its exponential
is positive. Removing the scalar shift preserves this property.
Perron--Frobenius theory therefore gives a simple largest eigenvalue and
a positive eigenvector. The eigenvector equation yields
\[
 \sum_jP_{ij}=\frac{(\mathcal T_{a,h}g)_i}{\lambda_0g_i}=1.
\]
Symmetry gives
\[
 \pi_iP_{ij}=\lambda_0^{-1}g_i\mathcal T_{a,h}(i,j)g_j
           =\pi_jP_{ji}.
\]
Finally, the principal self-adjoint matrix logarithm defines
$H^{\mathrm{eff}}_{a,h}=-(\hbar/a)\log(\mathcal T_{a,h}/\lambda_0)$.
Diagonalizing this matrix proves \eqref{eq:qoc-gaps}.
\end{proof}

The stochastic representation is discrete in time. A logarithm of a
stochastic matrix need not have nonnegative off-diagonal entries, so
$a^{-1}\log P$ is not automatically a continuous-time Markov generator.
The generator $(P-I)/a$ always defines a finite jump chain, but generally
has different finite-step excitation energies.

\begin{proposition}[An explicit fixed-grid energy bound]
\label{prop:qoc-transfer-error}
Put $M_h=(\|T_h\|+\|V_h\|)/\hbar$, using the operator norm. If
$E_j(h)$ are the eigenvalues of $H_h$ in increasing order, then
\begin{align}
 \|\mathcal T_{a,h}-e^{-aH_h/\hbar}\|
 &\le \frac{(aM_h)^3}{3}e^{aM_h},\label{eq:qoc-splitting-bound}\\
 |\Delta E_j(a,h)-E_j(h)+E_0(h)|
 &\le\frac{2\hbar a^2M_h^3}{3}e^{2aM_h}.
 \label{eq:qoc-gap-bound}
\end{align}
\end{proposition}
\begin{proof}
Write $A=T_h/\hbar$ and $B=V_h/\hbar$. Multiplication of the three
exponential series gives the coefficients $I$, $-(A+B)$ and
$(A+B)^2/2$ through degree two. At degree $n$, the sum of the norm
majorants of all product terms is at most
$(\|A\|+\|B\|)^n/n!$, by the multinomial identity. The same majorant
applies to $e^{-a(A+B)}$. Thus the difference of the two tails is at most
\[
 2\sum_{n\ge3}\frac{(aM_h)^n}{n!}
 \le \frac{(aM_h)^3}{3}e^{aM_h}.
\]
Since $A,B\ge0$, for every unit vector $v$,
\[
 v^*\mathcal T_{a,h}v
 \ge e^{-a\|A\|}\|e^{-aB/2}v\|^2
 \ge e^{-aM_h}.
\]
The same lower bound holds for $e^{-aH_h/\hbar}$. Weyl's eigenvalue
inequality bounds each ordered eigenvalue difference by
\eqref{eq:qoc-splitting-bound}. On $[e^{-aM_h},\infty)$, the derivative
of the logarithm is at most $e^{aM_h}$. Applying this estimate to the
$j$th eigenvalue and to the largest eigenvalue, then multiplying by
$\hbar/a$, proves \eqref{eq:qoc-gap-bound}.
\end{proof}

The bound is deliberately explicit and can be conservative. It is not
uniform in the grid spacing because $\|T_h\|$ grows as $h^{-2}$.
For a desired time-discretization error $\eta>0$, a sufficient choice is
\begin{equation}\label{eq:qoc-step-choice}
 a\le\min\left\{M_h^{-1},
 \left(\frac{3\eta}{2e^2\hbar M_h^3}\right)^{1/2}\right\}.
\end{equation}
This formula concerns analytic splitting error. Floating-point errors in
the exponentials and eigenvectors require separate enclosures if a
numerically certified energy interval is sought.

\subsection{Spatial refinement and removal of the position boundary}
\label{subsec:qoc-continuum}

The preceding finite construction has a controlled continuum counterpart
for the specified one-dimensional potential. This assertion concerns a
Schr\"odinger operator, not an interacting relativistic field theory.

\begin{theorem}[Sequential spectral convergence for the quartic branch]
\label{thm:qoc-quartic-limit}
Let $H_R$ be the Dirichlet realization of
$-(\hbar^2/2m)\partial_q^2+V$ on $[-R,R]$, with $V$ given by
\eqref{eq:qoc-quartic}. Let $H$ be its form realization on $L^2(\R)$.
For every fixed eigenvalue index $j$,
\[
 E_j(h,R)\longrightarrow E_j(R)\quad(h\downarrow0),\qquad
 E_j(R)\downarrow E_j\quad(R\uparrow\infty).
\]
The first limit uses the finite-difference matrices above. Combining
these limits with \eqref{eq:qoc-step-choice} gives a diagonal sequence
of positive transfer matrices whose first finitely many excitation
energies converge to those of $H$.
\end{theorem}
\begin{proof}
Set $c=\hbar^2/(2m)$. For grid values $u_0=u_{N+1}=0$, let $u_h$ be
their continuous piecewise-linear interpolant. Define
$m_h=h\sum_{i=1}^N|u_i|^2$. Direct integration on each grid interval gives
\begin{equation}\label{eq:qoc-lumped-mass}
 m_h-\|u_h\|_{L^2}^2
 =\frac{h}{6}\sum_{i=0}^{N}|u_{i+1}-u_i|^2
 =\frac{h^2}{6}\|u_h'\|_{L^2}^2.
\end{equation}
The kinetic numerator of the grid Rayleigh quotient equals
$c\|u_h'\|_{L^2}^2$ exactly. Let $\omega_V(h)$ denote the modulus of
continuity of $V$ on the fixed interval. On one cell, compare both the
integral and the endpoint quadrature with a constant value of $V$ in
that cell. Summing the resulting estimates gives
\begin{equation}\label{eq:qoc-potential-quadrature}
 \left|\int_{-R}^R V|u_h|^2\,dq
       -h\sum_{i=1}^NV(q_i)|u_i|^2\right|
 \le 2\omega_V(h)m_h
       +\frac{\|V\|_\infty h^2}{6}\|u_h'\|_{L^2}^2.
\end{equation}
Indeed the two changes of the potential contribute at most
$\omega_V(h)(\|u_h\|^2+m_h)\le2\omega_V(h)m_h$, while the constant
part contributes its modulus times \eqref{eq:qoc-lumped-mass}.

For the upper spectral bound, approximate a finite-dimensional span of
the first $j+1$ continuum eigenfunctions in the form norm by smooth
compactly supported functions and then interpolate their grid samples.
The mass and energy matrices converge by
\eqref{eq:qoc-lumped-mass}--\eqref{eq:qoc-potential-quadrature}.
The min--max principle gives
$\limsup_{h\downarrow0}E_j(h,R)\le E_j(R)$.

For the lower bound, take grid eigenvectors for indices $0,\ldots,j$,
orthonormal in the lumped scalar product. Their eigenvalues are bounded
by the upper-bound construction. Since $V\ge0$, their interpolants have
uniformly bounded $H_0^1$ norms. Compactness gives a subsequence converging
strongly in $L^2$ and weakly in $H_0^1$. Polarization of
\eqref{eq:qoc-lumped-mass} shows that the limits remain orthonormal.
The potential terms converge, and weak lower semicontinuity bounds the
kinetic terms. Applied to every linear combination in this
$(j+1)$-dimensional span, these statements and the min--max principle
give $E_j(R)\le\liminf E_j(h,R)$.

On the whole line, the quadratic form
\[
 \mathfrak h[u]=c\|u'\|_2^2+\int_\R V|u|^2\,dq,
 \quad
 \mathcal Q=\{u\in H^1(\R):\sqrt V u\in L^2(\R)\}
\]
is densely defined, closed and nonnegative. Its unit form ball has
uniformly small tails because
\begin{equation}\label{eq:qoc-quartic-tail}
 \int_{|q|>R}|u(q)|^2\,dq
 \le \frac{\mathfrak h[u]}{m\omega_0^2R^2/2+\lambda_4R^4}.
\end{equation}
Rellich compactness on each bounded interval, followed by this tail
bound, proves compactness of the form embedding. Hence $H$ has discrete
spectrum. Extending a Dirichlet function by zero embeds the finite-domain
form spaces into $\mathcal Q$ in increasing order, so $E_j(R)$ decreases
and stays above $E_j$. Smooth cutoff and mollification show that
$C_c^\infty(\R)$ is a form core: the weighted tail tends to zero and
the cutoff derivative terms vanish. Approximate the first $j+1$
whole-line eigenfunctions by this core and apply min--max again to obtain
$\limsup_{R\to\infty}E_j(R)\le E_j$.
Finally select $R$, then $h$, then $a$ for each required accuracy. The
finite bound \eqref{eq:qoc-gap-bound} makes the final selection explicit.
\end{proof}

The tail estimate bounds probability outside a chosen interval. It is
not by itself an eigenvalue-error formula, because a cutoff also changes
kinetic energy. The theorem establishes sequential convergence; the
numerical values below remain finite-grid comparisons until spatial,
boundary and roundoff errors are separately quantified.

\subsection{Synthetic transfer and response calculations}
\label{subsec:qoc-transfer-numerics}

Use $\hbar=m=\omega_0=1$, $\lambda_4=0.1$ and $R=5$. Direct
diagonalization of $H_h$ provides a finite-grid reference independent of
the transfer logarithm. Table~\ref{tab:qoc-transfer} compares three
spatial grids and three time steps. Halving the time step reduces the
largest error in the first three gaps by a factor between $3.8$ and
$4.2$ at each fixed grid, as expected for symmetric splitting.
\begin{table}[htbp]
\centering\small
\caption{Synthetic finite quartic model on $[-5,5]$. The error is the largest absolute error in the first three excitation gaps relative to the Hamiltonian on the same grid.}
\label{tab:qoc-transfer}
\begin{tabular}{rrrr}
\toprule
Interior nodes & Time step & Gap error & Row residual\\
\midrule
31 & 0.0500 & 1.0638e-03 & 4.44e-16\\
31 & 0.0250 & 2.6615e-04 & 4.44e-16\\
31 & 0.0125 & 6.6551e-05 & 5.55e-16\\
47 & 0.0500 & 1.2096e-03 & 1.11e-15\\
47 & 0.0250 & 3.0267e-04 & 8.88e-16\\
47 & 0.0125 & 7.5685e-05 & 6.66e-16\\
63 & 0.0500 & 1.2630e-03 & 6.66e-16\\
63 & 0.0250 & 3.1602e-04 & 7.77e-16\\
63 & 0.0125 & 7.9023e-05 & 8.88e-16\\
\bottomrule
\end{tabular}
\end{table}

For $N=63$ and $a=0.0125$, the direct first excitation gap is
$1.2049947030634556$ and the transfer value is
$1.204977546759359$. The largest error in the first three gaps is
$7.9023\times10^{-5}$. The maximum row-sum and detailed-balance
residuals are respectively $8.9\times10^{-16}$ and $5.3\times10^{-18}$.
Because \eqref{eq:qoc-doob} divides by $g_i$, norm accuracy of the
eigenvector is insufficient in a small-amplitude tail. Positive Perron
iteration was used to refine componentwise relative accuracy. This
preserves the transfer identity; independently normalizing each row
would generally change it.

The two-spin response relation in Appendix~\ref{app:sqo-interacting-response}
provides a complementary check on dynamical identification. In its
declared source units,
\begin{equation}\label{eq:qoc-response-diagnostic}
 \mathcal D=\frac{\hbar^2}{16}\det\chi_{ZZ}(0)
                     (\Omega_1+\Omega_2)^2
 =\frac{(\gamma_1+\gamma_2)^2}{4\gamma_1\gamma_2}.
\end{equation}
Reconstructing the four-state generator, transforming it to a symmetric
Hamiltonian and evaluating the response through excited-state matrix
elements reproduces this identity at six mobility ratios. For
$\gamma_1/\gamma_2=1+\epsilon$,
\[
 \mathcal D-1=\frac{\epsilon^2}{4(1+\epsilon)}.
\]
The sensitivity is quadratic. At ratio $1.1$, the excess is only
$0.0022727$; an absolute response error of $0.01$ would not resolve it.
These are synthetic consistency calculations, not measurements of a new
physical effect.

\subsection{One bath for population, coherence and heat}
\label{subsec:qoc-bath}

Population relaxation exchanges energy with the environment, whereas
dephasing suppresses coherence between energy levels. A common bath can
constrain both processes, provided its ordered correlation and coupling
are specified. Consider
\begin{equation}\label{eq:qoc-bath-coupling}
 H_S=\frac{\hbar\omega_0}{2}Z,\qquad
 H_{SB}=\lambda(a_xX+a_zZ)\otimes B.
\end{equation}
Here $X,Y,Z$ are Pauli matrices, $\lambda,a_x,a_z$ are dimensionless,
and $B$ has energy units. Assume zero bath mean, absorbing a nonzero
mean into $H_S$ when appropriate. With $\beta=(k_BT)^{-1}$, write
\[
 S_B(\omega)=\int_\R e^{i\omega t}\langle B(t)B(0)\rangle_\beta\,dt.
\]
The spectrum has units energy squared times time. For a harmonic thermal
bath, choose the following explicit positive-frequency density:
\begin{align}
 J_B(\omega)&=A_B\frac{\omega\tau_B}{1+(\omega\tau_B)^2}
                       e^{-(\omega/\Lambda)^2},\quad\omega>0,
 \label{eq:qoc-bath-density}\\
 S_B(\omega)&=\frac{2\pi J_B(\omega)}{1-e^{-\beta\hbar\omega}},
 \qquad S_B(-\omega)=e^{-\beta\hbar\omega}S_B(\omega).
 \label{eq:qoc-kms-spectrum}
\end{align}
The constants $A_B,\tau_B,\Lambda$ have units energy squared times
time, time and inverse time, respectively. In particular,
$S_B(0)=2\pi A_B\tau_B/(\beta\hbar)$ is finite.

An operator realization can be specified before taking a reduced limit.
On bosonic Fock space let $H_B=\mathrm d\Gamma(\hbar\omega)$ and
$B=a(g)+a^\dagger(g)$, with $|g(\omega)|^2=J_B(\omega)$ in the
chosen spectral measure. Both
$\int_0^\infty J_B(\omega)\,d\omega$ and
$\int_0^\infty J_B(\omega)/(\hbar\omega)\,d\omega$ are finite.
The annihilation estimate
\[
 \|a(g)\psi\|\le
 \|g/\sqrt{\hbar\omega}\|\,\|H_B^{1/2}\psi\|
\]
and commutation of system and bath operators imply, with
$S=a_xX+a_zZ$, that the interaction form satisfies
\[
 |\langle\psi,\lambda S\otimes B\,\psi\rangle|
 \le \varepsilon\langle\psi,I\otimes H_B\,\psi\rangle
 +\frac{\lambda^2\|S\|^2\|g/\sqrt{\hbar\omega}\|^2}{\varepsilon}
   \|\psi\|^2
\]
for every $\varepsilon>0$. Thus the interaction is infinitesimally form
bounded, and the closed-form construction gives a self-adjoint total
Hamiltonian bounded below. This statement is about the specified
spin--boson realization. An infinite thermal bath is described by its
quasifree equilibrium state, not by assuming a trace-class Gibbs density
on the infinite-volume Fock representation.

For a factorized thermal preparation and the stationary weak-coupling
secular limit \cite{Davies1974}, the rates are
\begin{align}
 \Gamma_\downarrow&=\lambda^2a_x^2S_B(\omega_0)/\hbar^2,&
 \Gamma_\uparrow&=\lambda^2a_x^2S_B(-\omega_0)/\hbar^2,\label{eq:qoc-rates}\\
 \Gamma_1&=\Gamma_\uparrow+\Gamma_\downarrow,&
 \Gamma_\varphi&=2\lambda^2a_z^2S_B(0)/\hbar^2,\qquad
 \Gamma_2=\Gamma_1/2+\Gamma_\varphi.\notag
\end{align}
The factor two in $\Gamma_\varphi$ follows directly from the action of
$c(Z\rho Z-\rho)$ on an off-diagonal matrix entry. The smooth ultraviolet
cutoff and the regular zero-frequency extension in
\eqref{eq:qoc-kms-spectrum} give integrable bath correlations. The
weak-coupling limit still has its preparation and rescaled-time
hypotheses; these rate formulas alone do not provide a numerical
finite-coupling remainder.

Writing $\sigma_-=|1\rangle\langle0|$ for decay from the positive-energy
state, the reduced generator is
\begin{equation}\label{eq:qoc-gksl}
 \mathcal G(\rho)=-\frac{i}{\hbar}[H_S+H_{\rm LS},\rho]
 +\Gamma_\downarrow\mathcal D[\sigma_-]\rho
 +\Gamma_\uparrow\mathcal D[\sigma_+]\rho
 +\frac{\Gamma_\varphi}{2}\mathcal D[Z]\rho,
\end{equation}
where $\mathcal D[L]\rho=L\rho L^\dagger-\{L^\dagger L,\rho\}/2$.
All coefficients are nonnegative, so this is a completely positive,
trace-preserving semigroup generator \cite{Lindblad1976}. The Lamb-shift
Hamiltonian $H_{\rm LS}$ follows from the dispersive part of the same
correlation. In the secular qubit model it commutes with $H_S$. It leaves
the equilibrium population calculation unchanged but contributes to
spectroscopic frequencies; a frequency prediction must include it or
use an independently calibrated renormalized Hamiltonian consistently.

The bath spectrum gives the detailed-balance identity
$\Gamma_\uparrow=e^{-\beta\hbar\omega_0}\Gamma_\downarrow$ even when
the transverse coupling vanishes. Write $p_e$ for the excited-state
population. The rate equation is
$\dot p_e=\Gamma_\uparrow(1-p_e)-\Gamma_\downarrow p_e$.
At thermal occupation, $p_e/(1-p_e)=e^{-\beta\hbar\omega_0}$, so
the net population flux vanishes. The diagonal Gibbs state
$\rho_\beta=e^{-\beta H_S}/\Tr(e^{-\beta H_S})$ is therefore stationary.
For $\Gamma_\downarrow>0$ the population relaxes to that value at rate
$\Gamma_\uparrow+\Gamma_\downarrow$. When both rates vanish, every
energy-diagonal preparation remains stationary, even if phase noise
damps the coherence of a superposition.
For strictly positive $\rho$, relative-entropy contraction gives
\begin{equation}\label{eq:qoc-entropy}
 \sigma(\rho)=-\Tr\{\mathcal G(\rho)(\log\rho-\log\rho_\beta)\}\ge0.
\end{equation}
At a rank-deficient state the integrated contraction remains meaningful;
the derivative requires a justified limit rather than substitution into
$\log\rho$ at zero eigenvalues. With
$S_{\rm vN}=-k_B\Tr(\rho\log\rho)$ and heat entering the system defined
by $\dot Q=\Tr(H_S\mathcal G(\rho))$, differentiation gives
\[
 \dot S_{\rm vN}-\dot Q/T=k_B\sigma(\rho)\ge0.
\]
This is the entropy-production relation for the specified equilibrium
generator \cite{Spohn1978}; strong coupling and several reservoirs need
their own energy and reservoir decompositions.

For the longitudinal Gaussian branch alone, ideal control switching
$y(s)\in\{-1,1\}$ gives the coherence magnitude
\begin{align}
 |W_y(t)|&=e^{-\chi_y(t)},\label{eq:qoc-filter}\\
 \chi_y(t)&=\frac{2\lambda^2a_z^2}{\hbar^2}
 \int_\R\frac{d\omega}{2\pi}S_B^{\rm sym}(\omega)|Y_t(\omega)|^2,
 \quad Y_t(\omega)=\int_0^ty(s)e^{i\omega s}\,ds.\notag
\end{align}
This formula uses a Gaussian stationary bath and a factorized initial
preparation. The symmetric spectrum is
$S_B^{\rm sym}=(S_B(\omega)+S_B(-\omega))/2$. Ramsey and ideal
single-echo sequences yield, respectively,
\[
 |Y_R|^2=\frac{4\sin^2(\omega t/2)}{\omega^2},\qquad
 |Y_E|^2=\frac{16\sin^4(\omega t/4)}{\omega^2}.
\]
A real scalar classical noise can reproduce a symmetric spectrum, but
does not by itself determine the ordered asymmetry
\eqref{eq:qoc-kms-spectrum}. Simultaneous transverse and longitudinal
coupling is noncommutative: an exact pure-dephasing envelope cannot
simply be multiplied by a relaxation factor without an approximation
argument. Memory and weak-coupling descriptions must be distinguished
\cite{Breuer2016}.

For the synthetic inputs
\[
 \hbar=1,\quad \omega_0=1.2,\quad k_BT=0.8,\quad
 (A_B,\tau_B,\Lambda)=(0.03,0.7,8),\quad
 (\lambda,a_x,a_z)=(0.2,0.9,0.3),
\]
the rates are
\[
 \Gamma_\downarrow=0.0037855444,\quad
 \Gamma_\uparrow=0.0008446691,\quad
 \Gamma_\varphi=0.0007600141,\quad \Gamma_2=0.0030751209.
\]
Their ratio is $e^{-1.5}=0.2231301601$. Direct application of the
finite generator to $\rho_\beta$ has residual below $1.6\times10^{-19}$.
Finite-time Choi matrices at times $1$, $10$ and $100$ are positive in
the numerical calculation, consistently with the analytic generator
form. Figure~\ref{fig:qoc-transfer-bath} uses the same declared spectrum
for the longitudinal filter curves. The inputs are supplied model
parameters, not independently measured mother-theory constants.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\textwidth]{qoc_transfer_bath.pdf}
 \caption{Synthetic finite calculations. Left: convergence of transfer
 excitation gaps at fixed spatial grid. Middle: the response diagnostic
 is quadratic near equal mobilities. Right: Ramsey and echo coherence
 from one specified longitudinal Gaussian bath. The last panel describes
 the pure-dephasing branch, not an exact factorization of simultaneous
 transverse and longitudinal dynamics.}
 \label{fig:qoc-transfer-bath}
\end{figure}

\subsection{A measurement Hamiltonian and a sequential discriminator}
\label{subsec:qoc-apparatus}

A measurement effect specifies an outcome probability, while an
instrument also specifies the conditional disturbance. This distinction
can be seen without an infinite apparatus. Prepare a pointer qubit in
$|0\rangle_A$, let $P_j=|j\rangle\langle j|$ on the system, and apply
the interaction for a duration $T_A>0$:
\begin{align}
 H_{SA}&=\frac{\hbar}{T_A}(\theta_0P_0+\theta_1P_1)\otimes Y_A,
 \label{eq:qoc-apparatus-hamiltonian}\\
 \cos\theta_0&=\sqrt{(1+\eta)/2},\qquad
 \cos\theta_1=\sqrt{(1-\eta)/2},\qquad0<\eta<1,\notag
\end{align}
with both angles in $(0,\pi/2)$. Since
$e^{-i\theta Y}|0\rangle=\cos\theta|0\rangle+\sin\theta|1\rangle$,
reading the pointer in its displayed basis gives
\begin{equation}\label{eq:qoc-kraus}
 K_+=\sqrt{(I+\eta Z)/2},\qquad
 K_-=\sqrt{(I-\eta Z)/2},\qquad
 K_+^\dagger K_++K_-^\dagger K_-=I.
\end{equation}
The state update is $\mathcal I_\pm(\rho)=K_\pm\rho K_\pm^\dagger$.
The interaction duration, ready state and pointer basis are physical
inputs; the quantum probability rule remains an operational premise.

\begin{proposition}[Equal effects with distinguishable disturbance]
\label{prop:qoc-sequential}
Replacing both $K_\pm$ by $XK_\pm$ leaves every single-outcome
probability unchanged. For input $|+x\rangle$, the probability of first
obtaining $+$ and then measuring $Z=+1$ is $(1+\eta)/4$ for the original
instrument and $(1-\eta)/4$ for the modified instrument.
\end{proposition}
\begin{proof}
Because $X^\dagger X=I$, both instruments have the same effects
$E_\pm=(I\pm\eta Z)/2$. For the input $(I+X)/2$, the unnormalized
state after the first $+$ result is
\[
 K_+\frac{I+X}{2}K_+
 =\frac14\begin{pmatrix}1+\eta&\sqrt{1-\eta^2}\\
                  \sqrt{1-\eta^2}&1-\eta\end{pmatrix}.
\]
Its trace is $1/2$. The subsequent $Z=+1$ event selects its upper-left
entry. Conjugation by $X$ exchanges the diagonal entries, proving the
claim.
\end{proof}

At $\eta=0.6$ the two joint probabilities are $0.4$ and $0.1$.
An independent exponential of the four-dimensional joint Hamiltonian
reproduces the Kraus operators and these probabilities. The example
identifies an experimentally meaningful calibration requirement; standard
quantum mechanics describes both instruments. Selecting the one realized
by a device requires its coupling and readout information.

\subsection{Sharp prediction intervals and the next calibration}
\label{subsec:qoc-prediction}

Let $E_j$ be fixed calibrated Hermitian operators, $y_j$ their reported
means and $\epsilon_j$ deterministic error bounds. The compatible states
form the compact convex set
\begin{equation}\label{eq:qoc-feasible}
 \mathcal K=\{\rho\succeq0:\Tr\rho=1,
       \ |\Tr(\rho E_j)-y_j|\le\epsilon_j\text{ for all }j\}.
\end{equation}
An empty set means that these data intervals and the model are
incompatible. Suppose henceforth that $\mathcal K\ne\varnothing$.

\begin{proposition}[Minimax prediction and dual bounds]
\label{prop:qoc-minimax}
For a Hermitian target $O$, put
$q_- =\min_{\mathcal K}\Tr(\rho O)$ and
$q_+ =\max_{\mathcal K}\Tr(\rho O)$. The smallest possible worst-case
absolute error of a scalar prediction based only on this information is
$(q_+-q_-)/2$, attained by $(q_-+q_+)/2$. Every real family $b_0,b_j$
such that $b_0I+\sum_jb_jE_j\succeq O$ gives the upper certificate
\begin{equation}\label{eq:qoc-dual}
 q_+\le b_0+\sum_jb_jy_j+\sum_j|b_j|\epsilon_j.
\end{equation}
\end{proposition}
\begin{proof}
The extrema exist by compactness. For every proposed value $v$,
\[
 \max\{|v-q_-|,|v-q_+|\}\ge(q_+-q_-)/2.
\]
Every feasible target lies between the extrema, so the midpoint attains
the bound. To prove \eqref{eq:qoc-dual}, take the trace of the positive
operator inequality against $\rho\succeq0$, use $\Tr\rho=1$, and
maximize each signed mean error over its stated interval.
\end{proof}

The upper problem is a semidefinite dual. Its weak bound is valid
without a strict-feasibility assumption; equality with the primal optimum
requires an appropriate constraint qualification or another proof.
If an approximate slack matrix is enclosed below by $-\delta I$, adding
$\delta$ to the upper certificate restores validity. Unknown detector
operators or Hamiltonian parameters can create bilinear constraints.
A convex relaxation then gives an outer interval and is not automatically
the exact image of the original mother-model parameter set.

For a qubit with $\langle X\rangle=x=0.3$ and
$\langle Z\rangle=z=0.4$, positivity gives
\[
 -r\le\langle Y\rangle\le r,\qquad
 r=\sqrt{1-x^2-z^2}=\sqrt{0.75}.
\]
Both endpoints correspond to pure states. An exact upper dual witness is
$Q=(I-xX-zZ)/r$: the scalar part of $Q-Y$ equals the Euclidean norm
of its Pauli coefficients, so $Q-Y\succeq0$. Its objective is $r$.
The interval is therefore sharp, not an optimizer's approximate guess.

For a fixed additional observable $F$ with error $\epsilon_F$, its
worst remaining target diameter is the semidefinite optimum
\begin{equation}\label{eq:qoc-measurement-design}
 \begin{aligned}
 \max_{\rho_+,\rho_-,z_F}\quad&\Tr[O(\rho_+-\rho_-)]\\
 \text{subject to}\quad&\rho_\pm\in\mathcal K,\\
 &|\Tr(F\rho_\pm)-z_F|\le\epsilon_F.
 \end{aligned}
\end{equation}
Both candidate states must be compatible with the same future reported
value. This explains why the optimization measures residual ambiguity.
A finite catalogue of fixed observables can be compared by solving this
problem for each member. Adaptive or continuously variable apparatus
designs need additional optimization.

For $F=(Y+Z)/\sqrt2$ and $\epsilon_F=0.1$, the known $z$ restricts
$Y$ to an interval of width at most $2\sqrt2\epsilon_F$.
At reported value $z/\sqrt2$, both endpoints are feasible, so the worst
diameter is exactly $0.2828427$, down from $1.7320508$. This is an
information calculation, not a new physical effect. To turn it into a
future prediction, fix $H_S=\hbar\omega Z/2$ independently and predict
\[
 \langle X(t)\rangle=x\cos(\omega t)-\langle Y\rangle\sin(\omega t).
\]
The residual interval width is multiplied by $|\sin(\omega t)|$.
Testing that later value then checks the independently fixed evolution
and apparatus together.

\subsection{An error bound for complete measurement records}
\label{subsec:qoc-record-errors}

An instrument can be represented as a trace-preserving channel whose
output contains the remaining system and a classical record. This
representation keeps selective and nonselective operations distinct and
allows their errors to be propagated through an experiment.

\begin{theorem}[Error in a finite measurement protocol]
\label{thm:qoc-record-error}
On a fixed finite-dimensional Hilbert space, suppose the exact and
approximate generators define completely positive trace-preserving
semigroups and satisfy
$\|\mathcal G_k-\widehat{\mathcal G}_k\|_\diamond\le\delta_k$.
Suppose the complete instrument channels satisfy
$\|\mathcal M_k-\widehat{\mathcal M}_k\|_\diamond\le\eta_k$.
For any final record event $A$ after intervals $t_k\ge0$,
\begin{equation}\label{eq:qoc-end-to-end}
 |p(A)-\widehat p(A)|\le
 \min\left\{1,\frac12\|\rho_0-\widehat\rho_0\|_1
       +\frac12\sum_kt_k\delta_k+\frac12\sum_k\eta_k\right\}.
\end{equation}
\end{theorem}
\begin{proof}
Duhamel's formula reads
\[
 e^{t\mathcal G}-e^{t\widehat{\mathcal G}}
 =\int_0^t e^{(t-s)\mathcal G}
      (\mathcal G-\widehat{\mathcal G})e^{s\widehat{\mathcal G}}\,ds.
\]
Quantum channels have diamond norm one, giving the bound $t\delta$;
their difference is also bounded by two. Expand the difference between
the two entire protocol compositions as a telescoping sum, changing one
channel at a time. The other factors are channels, so each contribution
is bounded by its own diamond error. The initial-state contribution is
its trace distance. Finally a classical event probability differs by at
most half the trace norm between the normalized output states.
\end{proof}

For Hamiltonian errors alone,
$\|[-i(H-\widehat H)/\hbar,\,\cdot\,]\|_\diamond
\le2\|H-\widehat H\|/\hbar$. A separately calibrated final effect
adds at most $\|E-\widehat E\|$ to the probability error. It should
not also be counted as the same instrument-channel error. Conditional
probabilities require a lower bound on the conditioning probability;
otherwise a rare event can amplify a small unconditional error.

For $m$ Pauli means from $n$ independent repetitions per setting,
Hoeffding's inequality and a union bound give
\[
 \Prob\!\left(\max_j|\widehat\mu_j-\mu_j|>\epsilon\right)
 \le2m e^{-n\epsilon^2/2}.
\]
Temporal drift or dependent records require an appropriate dependence
model instead. A discriminating test must separate the allowed target
intervals of competing models after adding theory, calibration and
sampling uncertainty. Agreement with one fitted centre is not enough
when those intervals overlap.

\section{Measurement records, macroscopic coherence and relational time}
\label{sec:qfr-foundations}

The preceding construction fixes finite predictions once their physical
inputs are supplied. It does not determine what constitutes a unique
individual outcome. That question concerns the interpretation or further
dynamics of the complete system, apparatus and environment. We first
separate it from ordinary decoherence, then study a specified stochastic
extension and a tractable relational-clock model. Neither extension is
assumed to follow solely from a classical invariant density.

\subsection{What decoherence establishes}
\label{subsec:qfr-decoherence}

For an idealized premeasurement, unitary evolution gives
\[
 \left(\sum_i c_i|s_i\rangle\right)|A_0\rangle|E_0\rangle
 \longmapsto\sum_i c_i|s_i\rangle|A_i\rangle|E_i\rangle.
\]
After tracing out the environment,
\begin{equation}\label{eq:qfr-reduced}
 \rho_{SA}=\sum_{i,j}c_ic_j^*\langle E_j|E_i\rangle
          |s_iA_i\rangle\langle s_jA_j|.
\end{equation}
Small environmental overlaps suppress interference in accessible
system--apparatus observations. The reduced state is an improper mixture
arising from entanglement, not by itself a proof that one global branch
has already been selected. The operational theory of instruments is
mathematically consistent; its existence does not settle all questions
about individual outcomes. Conversely, disagreement between
interpretations is not a proof of inconsistency of every interpretation
\cite{Schlosshauer2005}.

Three requirements should therefore be separated: universal unitary
evolution, completeness of the wave function as an individual-system
description, and a unique outcome in that description. Interpretations
and modified dynamics address their tension in different ways. A model
that claims a new resolution must say which description it adopts and
how an actual record is represented. A conditional state need not be
pure when readout is inefficient, outcomes are degenerate, or apparatus
degrees of freedom are unobserved.

\subsection{A declared stochastic state law}
\label{subsec:qfr-state-law}

Let $H$ and $A$ be Hermitian matrices on a finite-dimensional Hilbert
space. Consider the normalized It\^o equation
\begin{equation}\label{eq:qfr-sse}
 d\psi=\left[-\frac{i}{\hbar}H
       -\frac\kappa2(A-\langle A\rangle_\psi)^2\right]\psi\,dt
       +\sqrt\kappa(A-\langle A\rangle_\psi)\psi\,dW_t,
 \qquad\kappa>0.
\end{equation}
The dimension of $\kappa$ is $[A]^{-2}\,\mathrm{time}^{-1}$. Equations
of this type occur in continuous measurement and objective-collapse
models \cite{WisemanMilburn2009,Bassi2013}. Here the operator, coefficient
and noise law are additional specified data. Their derivation from the
mother process is a separate physical matching problem.

\begin{proposition}[Norm, ensemble and asymptotic selection]
\label{prop:qfr-selection}
For normalized initial data, \eqref{eq:qfr-sse} has a global normalized
solution. Its ensemble state obeys
\begin{equation}\label{eq:qfr-ensemble}
 \frac{d\overline\rho}{dt}
 =-\frac{i}{\hbar}[H,\overline\rho]
  -\frac\kappa2[A,[A,\overline\rho]].
\end{equation}
If $[H,A]=0$ and $A$ has a finite nondegenerate spectrum $\{a_i\}$,
then the weights $p_i(t)=|\langle a_i|\psi(t)\rangle|^2$ converge
almost surely to a single vertex, with
\[
 \Prob(p_i(\infty)=1)=p_i(0).
\]
\end{proposition}
\begin{proof}
On the unit sphere the coefficients are smooth. Extend them smoothly
to a neighbourhood to obtain local existence and uniqueness. It\^o's
formula gives a drift norm contribution
$-\kappa\langle(A-\langle A\rangle)^2\rangle\,dt$ and an equal
quadratic-variation contribution of the opposite sign. The stochastic
norm term is zero because $A-\langle A\rangle$ has zero expectation.
The solution stays on the compact unit sphere and therefore cannot
explode. Applying the product rule to $\rho=|\psi\rangle\langle\psi|$
gives the deterministic term in \eqref{eq:qfr-ensemble}; the remaining
bounded stochastic integral has zero mean.

Under commutation, the diagonal weights satisfy
\begin{equation}\label{eq:qfr-weight-sde}
 dp_i=2\sqrt\kappa(a_i-\overline a_t)p_i\,dW_t,
 \qquad\overline a_t=\sum_ja_jp_j(t).
\end{equation}
They are bounded martingales and converge almost surely. It\^o's
formula for $p_i^2$ gives
\[
 \E\int_0^\infty4\kappa(a_i-\overline a_t)^2p_i(t)^2\,dt\le1.
\]
The nonnegative integral is finite almost surely. If two distinct
eigenvalues retained positive limiting weights, at least one of their
integrands would tend to a positive constant, a contradiction. The
weights sum to one, so exactly one limiting weight is one. Bounded
convergence and the martingale property give its stated probability.
\end{proof}

The conclusion is conditional on the added state equation. It does not
derive the Hilbert space, the physical localization operator or the noise
coefficient from the original classical law. Degeneracy gives selection
of an eigenspace rather than of a unique vector. When $[H,A]\ne0$,
the weight martingales used in the proof need not exist.

\subsection{Deriving the conditional law from a specified weak measurement}
\label{subsec:qfr-conditional-derivation}

The nonlinear coefficients in \eqref{eq:qfr-sse} need not be guessed
once a particular measurement instrument has been supplied. This
conditional derivation also shows precisely which physical input remains.
For a short interval $\delta t$, let the readout increment be $y\in\R$
and define the Gaussian Kraus density
\begin{equation}\label{eq:qfr-gaussian-kraus}
 K_y=(2\pi\delta t)^{-1/4}
       \exp\!\left[-\frac{(y-2\sqrt\kappa A\delta t)^2}{4\delta t}\right].
\end{equation}
Here $y$ has units of square root of time. Spectral calculus for the
finite Hermitian matrix $A$ gives
$\int_\R K_y^\dagger K_y\,dy=I$: in an eigenvector of eigenvalue $a_i$
the integral is the normalization of a Gaussian with mean
$2\sqrt\kappa a_i\delta t$ and variance $\delta t$.
The outcome density and conditional update are
$\|K_y\psi\|^2$ and $K_y\psi/\|K_y\psi\|$. These are supplied quantum
instrument rules, not consequences of a classical invariant measure.

Removing the scalar reference Gaussian from \eqref{eq:qfr-gaussian-kraus}
leaves the unnormalized update
$\exp(\sqrt\kappa Ay-\kappa A^2\delta t)$. For $H=0$, a product of
these commuting updates is exactly
$\exp(\sqrt\kappa A\sum y-\kappa A^2\sum\delta t)$.
Under Gaussian reference increments it is therefore the restriction
to the partition times of the linear stochastic solution below.
The It\^o term $y^2$ changes the drift coefficient from $-\kappa A^2$
in the exponential to $-\kappa A^2/2$ in its stochastic equation.
A general noncommuting Hamiltonian can
be included directly in that continuous equation; the proposition
does not require an unproved finite-step operator identity.

\begin{proposition}[Normalization and change of record measure]
\label{prop:qfr-normalization}
Let $Y_t$ be Brownian under a reference probability $\mathbb Q$, and
let $\phi_0$ be normalized. For bounded Hermitian $H,A$, solve
\begin{equation}\label{eq:qfr-linear-state}
 d\phi=\left(-\frac{i}{\hbar}H-\frac\kappa2A^2\right)\phi\,dt
                         +\sqrt\kappa A\phi\,dY_t.
\end{equation}
On every finite horizon, $Z_t=\|\phi_t\|^2$ defines a probability
change $d\mathbb P|_{\mathcal F_t}=Z_t\,d\mathbb Q|_{\mathcal F_t}$.
With $\psi_t=\phi_t/\sqrt{Z_t}$ and
$\overline a_t=\langle\psi_t,A\psi_t\rangle$, the process
\[
 W_t=Y_t-2\sqrt\kappa\int_0^t\overline a_s\,ds
\]
is Brownian under $\mathbb P$, and $\psi_t$ satisfies
\eqref{eq:qfr-sse}.
\end{proposition}
\begin{proof}
The linear matrix equation has a global solution. Its fundamental
matrix is invertible on finite intervals, as follows by applying the
It\^o product rule to the solution and its inverse linear stochastic
equation. In particular, $Z_t>0$. The norm product rule gives
\[
 dZ_t=2\sqrt\kappa\,\overline a_tZ_t\,dY_t.
\]
Since $|\overline a_t|\le\|A\|$, the exponential martingale satisfies
Novikov's finite-horizon integrability condition; hence
$\mathbb E_{\mathbb Q}Z_t=1$. Girsanov's theorem
\cite{Girsanov1960} gives the stated Brownian innovation under
$\mathbb P$. Moreover,
\[
 d(Z^{-1/2})=-\sqrt\kappa\,\overline a\,Z^{-1/2}dY
                  +\frac{3\kappa}{2}\overline a^2Z^{-1/2}dt.
\]
The cross variation with $d\phi$ contributes
$-\kappa\overline a A\psi\,dt$. Therefore, before changing the
record differential, the normalized drift is
$[-iH/\hbar-\kappa A^2/2-\kappa\overline a A
 +3\kappa\overline a^2/2]\psi$ and the noise coefficient is
$\sqrt\kappa(A-\overline a)\psi$.
Substituting $dY=dW+2\sqrt\kappa\,\overline a\,dt$ reduces the drift to
$[-iH/\hbar-\kappa(A-\overline a)^2/2]\psi$, as required.
\end{proof}

The derivation fixes the nonlinear normalization terms from a specified
linear measurement law and its physical record probability. It does
not fix $A$, $\kappa$, the monitored observable or the decision to
interpret an unobserved universal process as a real collapse. In a
continuous-measurement interpretation, \eqref{eq:qfr-sse} is the state
conditioned on an actual record. An objective-collapse interpretation
adds a statement about physical individual realizations beyond that
operational use.

\begin{proposition}[The ensemble equation does not select collapse]
\label{prop:qfr-unravelling}
The norm-preserving random-unitary law
\begin{equation}\label{eq:qfr-random-unitary}
 d\psi=\left(-\frac{i}{\hbar}H-\frac\kappa2A^2\right)\psi\,dt
                                   -i\sqrt\kappa A\psi\,dB_t
\end{equation}
has the same ensemble equation \eqref{eq:qfr-ensemble}. If $[H,A]=0$,
the probabilities of the spectral subspaces of $A$ are constant on
each realization. For nondegenerate $A$, these are its eigenbasis
populations. In contrast, \eqref{eq:qfr-sse} has the selection property of
Proposition~\ref{prop:qfr-selection}.
\end{proposition}
\begin{proof}
The stochastic norm term in \eqref{eq:qfr-random-unitary} vanishes
because its coefficient is anti-Hermitian; the drift and quadratic
norm terms cancel. The density-matrix product rule gives
$-\kappa(A^2\rho+\rho A^2)/2+\kappa A\rho A$ in the drift, yielding
\eqref{eq:qfr-ensemble} after expectation. Under commutation the
solution is
$\psi_t=e^{-iHt/\hbar-i\sqrt\kappa A B_t}\psi_0$.
Each spectral projector $P_i$ of $A$ commutes with both unitary factors,
so $\|P_i\psi_t\|^2=\|P_i\psi_0\|^2$. For a nondegenerate eigenvalue,
this is the squared modulus of its eigencomponent. Within a degenerate
subspace, $H$ may still mix basis vectors.
\end{proof}

For $A=Z$, both ensembles have coherence
$\rho_{01}(t)=\rho_{01}(0)e^{-2\kappa t}$ when $H=0$.
The random-phase average uses
$\mathbb E e^{-2i\sqrt\kappa B_t}=e^{-2\kappa t}$, while the
conditional law uses the nontrivial weight evolution below. Thus even
an exactly identified dephasing generator cannot decide which
individual trajectory interpretation applies. A classical fluctuating
Hamiltonian naturally gives the random-unitary example. Promoting it
to objective localization requires additional physical structure,
not just a relabeling of the same covariance.

\subsection{How much coherence can an observer recover?}
\label{sec:accessible-environment-coherence}
A measuring apparatus can store a record in several degrees of freedom.
Some of them may be accessible to a controlled reversal. The others
remain unobserved. We ask how much an experiment can learn about the
coherence of a pair of branches when it can act on only the accessible
part of the record.

Let \(L\) have orthogonal labels \(\lvert0\rangle,\lvert1\rangle\).
Let \(O\) be the accessible part of the record and \(U\) the unobserved
part. Take normalized vectors \(E_0,E_1\) in \(O\otimes U\), possibly
entangled across this split, and take \(0\leq p\leq1\).
Write \(v_i=\lvert i\rangle E_i\) and \(c=\sqrt{p(1-p)}\).
Consider, for \(|\lambda|\leq1\),
\[
 \rho_\lambda=p\lvert v_0\rangle\langle v_0\rvert+
 (1-p)\lvert v_1\rangle\langle v_1\rvert+
 c\bigl(\lambda\lvert v_0\rangle\langle v_1\rvert+
 \bar\lambda\lvert v_1\rangle\langle v_0\rvert\bigr).
\]
In the ordered pair \(v_0,v_1\), this matrix has trace one and determinant
\(p(1-p)(1-|\lambda|^2)\geq0\). Both diagonal entries are nonnegative, so
it is a density matrix. The case \(\lambda=1\) is the coherent pure
state. The case \(\lambda=0\) is the corresponding mixture.

Set \(T=\operatorname{Tr}_{U}\lvert E_0\rangle\langle E_1\rvert\) and
\(\rho_i^U=\operatorname{Tr}_O\lvert E_i\rangle\langle E_i\rvert\).
Use \(D(\rho,\sigma)=\|\rho-\sigma\|_1/2\) for trace distance and
\(F_{\rm r}(\rho,\sigma)=\|\sqrt{\rho}\sqrt{\sigma}\|_1\) for root
fidelity. Then
\begin{equation}\label{eq:accessible-distance}
 D(\operatorname{Tr}_U\rho_1,\operatorname{Tr}_U\rho_\lambda)
 = c\,|1-\lambda|\,\|T\|_1
 = c\,|1-\lambda|\,F_{\rm r}(\rho_0^U,\rho_1^U).
\end{equation}
To prove the first equality, write the observed difference in label
blocks as \(\left(\begin{smallmatrix}0&Z\\ Z^\dagger&0\end{smallmatrix}\right)\)
with \(Z=c(1-\lambda)T\). The square has diagonal blocks \(ZZ^\dagger\)
and \(Z^\dagger Z\). The positive square root therefore has trace
\(2\|Z\|_1\), including any zero singular values.

To prove the second equality, expand \(E_i\) in product bases and let
\(A_i\) be the matrix of its coefficients with the row indexed by \(O\).
Then \(T=A_0A_1^\dagger\) and
\((\rho_i^U)^{\mathsf T}=A_i^\dagger A_i\). Write
\(A_i=V_i\sqrt{A_i^\dagger A_i}\) using the polar decomposition. The
partial isometry \(V_i\) preserves lengths on the support of the
positive factor. Applying \(V_0\) on the left and \(V_1^\dagger\)
on the right therefore preserves the nonzero singular values of the
product of the two factors. Transposition reverses the order of the
two positive factors. Trace norm is invariant under transpose and
under adjoint. These facts give the stated root fidelity.

Equation~\eqref{eq:accessible-distance} also quantifies binary
discrimination with equal priors. A two-outcome measurement is
specified by an effect \(0\leq M\leq I\). Choosing one hypothesis for
the outcome \(M\) gives success probability
\(1/2+\operatorname{Tr}[M(\operatorname{Tr}_U\rho_1-
\operatorname{Tr}_U\rho_\lambda)]/2\).
The maximum is attained by the projector onto the positive spectral
subspace of the trace-zero difference. Its trace against the difference
equals the trace distance. Thus the optimal success probability is
\((1+D)/2\) for unrestricted measurements on \(L\otimes O\).
This expression is an upper bound for an apparatus with a restricted
set of operations. In particular, orthogonal unobserved supports give
\(F_{\rm r}=0\). Every measurement on \(L\otimes O\) then has the same
law under the two hypotheses.

\subsubsection{Recovery of Bell correlations by controlled operation}
Use the two labels \(\lvert00\rangle,\lvert11\rangle\) of a pair of
qubits. Suppose a coherent controlled unitary can act on \(O\), with
one unitary \(W_i\) per label, before the two measurement settings are
chosen. The resulting off-diagonal matrix element of the two qubits,
after discarding \(O\), is \(c\lambda\operatorname{Tr}(W_1^\dagger W_0T)\).
If \(T=X\Sigma Y^\dagger\) is a singular-value decomposition, choose
\(W_1^\dagger W_0=YX^\dagger\), with arbitrary unitary extensions on
zero singular subspaces. The trace is then \(\operatorname{Tr}\Sigma\).
For any other unitary each diagonal entry in this trace has modulus at
most one, so the magnitude cannot exceed \(\|T\|_1\).

A local phase rotation makes this off-diagonal entry real and
nonnegative. Set \(v=2c|\lambda|F_{\rm r}(\rho_0^U,\rho_1^U)\).
The correlation matrix of the three Pauli operators is
\(\operatorname{diag}(v,-v,1)\). For example the \(X\otimes X\)
operator exchanges the two labels and evaluates to \(v\), while
\(Z\otimes Z\) is one on both labels. The two largest squared singular
values are \(1\) and \(v^2\). The optimal spin
Clauser--Horne--Shimony--Holt value is therefore \(2\sqrt{1+v^2}\).
The case \(p=1/2\), \(\lambda=1\) has \(v=F_{\rm r}\). One can use
a local control on the first qubit if it carries the branch label
and the accessible record is co-located. A unitary acting on the
record alone leaves the qubit marginal invariant.

The controlled readout tests coherence between branches. A retained,
perfectly distinguishable copy of the branch record in \(U\) makes
the unobserved supports orthogonal. The Bell readout and a permanent
copy of that record thus impose different experimental conditions.
The assumed control and measurement rules must come from a physical
apparatus before the result can test a dynamical model.

\subsubsection{Local records and no-signalling}
For setting \(x\), write local outcome effects \(E_{a|x}\geq0\) with
\(\sum_a E_{a|x}=I\). Use \(F_{b|y}\) for the other party's effects.
The joint probability is
\(\operatorname{Tr}[\rho(E_{a|x}\otimes F_{b|y})]\). Summing over
\(a\) gives \(\operatorname{Tr}[\rho(I\otimes F_{b|y})]\), which is
independent of \(x\). If a measurement keeps a distinct conditional
state per outcome, the same calculation uses the trace-preserving
sum of its outcome maps on the first party's side. This identity
depends on the full set of outcomes and applies even when the
normalized state conditioned on one outcome changes at the other
side. An event-ready protocol finishes heralding and controlled
preparation before the parties choose their test settings.

\subsubsection{Definite records and the accuracy of classical pointer readings}
\label{subsec:conditional-single-outcomes-classical}
Consider a measurement that preserves the two orthogonal system states
\(\lvert 0\rangle,\lvert 1\rangle\). The ready apparatus responds to
each eigenstate by recording its label. Linearity then sends a
superposition with coefficients \(\alpha,\beta\) to
\[
 \alpha\lvert 0\rangle\lvert P_0\rangle\lvert E_0\rangle+
 \beta \lvert 1\rangle\lvert P_1\rangle\lvert E_1\rangle .
\]
Here \(P_i\) and \(E_i\) denote the pointer and environment vector for
branch \(i\). When the environment vectors become orthogonal, the
reduced system--pointer state has only the two diagonal blocks.
The full state still has both amplitudes when \(\alpha\beta\ne0\).
The trace calculation determines the statistics of a pointer
measurement under the Born rule. Selecting an actual global outcome
requires a further physical account.

A declared stochastic instrument gives one account of the observed
record. For the two-level nondemolition measurement of \(Z\), let
\(\kappa>0\) be the monitoring strength in
Proposition~\ref{prop:qfr-selection}. In the interaction picture, the
conditional probability \(p_t\) of the positive eigenvalue satisfies
\(dp_t=4\sqrt{\kappa}\,p_t(1-p_t)\,dW_t\), where \(W_t\) is the
innovation obtained from the continuous record in
Section~\ref{subsec:qfr-finite-time}. The martingale converges to a
label of weight zero or one. Its mean remains \(p_0\), so the probability
of the limiting positive label is \(p_0\). These are the Born weights
within the stipulated instrument. The conditioning step divides the
unnormalized branch state by its record probability, which accounts
for the nonlinearity of the normalized update. Averaging over records
gives the linear master equation. Proposition~\ref{prop:qfr-unravelling}
gives an unobserved random phase with the same master equation and
constant branch weights in each realization. These two dynamics
illustrate why the averaged state alone leaves the single-run law
underdetermined.

A classical description of the recorded positions also requires control
of the pointer's state. At a fixed time let \(\rho\) be the observed
state. Let \(\rho_{\mathrm{mix}}=\sum_j w_j\rho_j\) be its branch
mixture, with branch states \(\rho_j\) and probabilities \(w_j\).
For each branch \(j\), a classical model specifies a position \(q_j^c\).
The instrument reports label \(j\) when its measured position falls in
the interval \(I_j=[q_j^c-\Delta_j,q_j^c+\Delta_j)\). Assume the
intervals are disjoint, and report a separate label outside their union.
Let \(P_{\mathrm{cl}}\) assign probability \(w_j\) to label \(j\)
and zero to the outside label. For the measured position in state
\(\rho_j\), write \(\bar q_j\) for its mean and \(s_j^2\) for its
variance. Define \(\delta_j=|\bar q_j-q_j^c|\).

\begin{proposition}[Classical pointer probabilities at fixed resolution]
\label{prop:qfr-classical-readout}
If \(\delta_j<\Delta_j\) for every branch with positive weight, the
distribution \(P_\rho\) of the observed labels obeys
\begin{equation}
 d_{\mathrm{TV}}(P_\rho,P_{\mathrm{cl}})
 \leq
 \tfrac12\|\rho-\rho_{\mathrm{mix}}\|_1
 +\sum_j w_j \min\left\{1,\frac{s_j^2}{(\Delta_j-\delta_j)^2}\right\}.
 \label{eq:qfr-classical-readout}
\end{equation}
Here total variation is the supremum of the absolute probability
difference over sets of labels.
\end{proposition}
\begin{proof}
Let \(P_{\mathrm{mix}}\) be the measured label law in
\(\rho_{\mathrm{mix}}\). For any set of labels the corresponding
measurement effect lies between zero and \(I\). Its expectation
on the state difference has absolute value at most half the trace
norm, by the positive and negative parts of that trace-zero
difference. This bounds \(d_{\mathrm{TV}}(P_\rho,P_{\mathrm{mix}})\).
Now draw branch \(j\) with probability \(w_j\) and use the same draw for
the classical label and the measurement performed on \(\rho_j\).
The probability that the labels differ is the probability of leaving
\(I_j\), averaged over branches. This bounds total variation because
the indicators of any set of labels agree whenever the coupled labels
agree. A measured position outside \(I_j\) differs from \(\bar q_j\)
by at least \(\Delta_j-\delta_j\). Chebyshev's inequality and the
trivial bound one then give the sum in
\eqref{eq:qfr-classical-readout}. The triangle inequality finishes
the proof.
\end{proof}

For the two orthogonal observed branch vectors above, the first term
is exactly \(|\alpha\beta|\,|\langle E_1|E_0\rangle|\), by the
two-by-two block calculation in \eqref{eq:accessible-distance}.
The second term concerns how a branch occupies the experimental
position window. Proposition~\ref{prop:qfr-classical} supplies a
separate estimate of the center error for the declared quartic
dynamics. As a numerical example of the readout bound, take two
equally weighted branches with environmental overlap at most \(0.01\).
If \(s_j/\Delta_j\le0.10\) and \(\delta_j/\Delta_j\le0.10\) in both
branches, the right-hand side of \eqref{eq:qfr-classical-readout} is
at most \(0.005+1/81<0.01735\). The estimate is a sufficient condition
on a single readout. A sequence of classical readings additionally
requires control of the joint record law and the disturbance produced
by the earlier measurements. This formulation gives a criterion for
emergence of classical records at a specified resolution while leaving
the interpretation of global outcome selection open.

\subsubsection{When does a sequence of readings admit a classical description?}
\label{sec:conditional-record-twelve}
An apparatus may give the correct frequencies at every instant while
changing the correlations between readings. Suppose one device returns
the strings \(00\) and \(11\) with equal probability. A second returns
\(01\) and \(10\) with equal probability. At each instant either
device produces a fair bit. The event that the readings agree has
probability one for the first device and zero for the second. Their
joint distributions have total variation distance one.

A finite-record bound therefore requires the law of the next reading
given the preceding ones. Let \(P\) and \(Q\) be quantum and classical
label laws, respectively, for \(m\) successive measurements with finite
outcome sets. Once an instrument and a state have been specified, its
quantum record also defines ordinary conditional probabilities. Suppose
that the total variation distance of the two first-label laws is at
most \(\eta_1\). At step \(j>1\), suppose that the two next-label laws
differ by at most \(\eta_j\) after every history that has positive
probability under both laws, with \(0\leq\eta_j\leq1\). Then
\[
 d_{\rm TV}(P,Q)\leq 1-\prod_{j=1}^m(1-\eta_j)
 \leq \sum_{j=1}^m\eta_j .
\]
To see the first inequality, couple the two first labels by assigning
common mass \(\min\{P(x),Q(x)\}\) to each common label \(x\).
The remaining masses can be coupled arbitrarily. Their total is the
variation distance, so the first labels agree with probability at
least \(1-\eta_1\). Given agreement through step \(j-1\), apply the
same rule to the two next-label laws. Multiplication of these lower
bounds gives the probability that the entire records agree. For
any event of records, its two indicators agree on this coupled event.
This proves the first inequality. Expanding
\(1-ab=(1-a)+a(1-b)\) repeatedly for factors in \([0,1]\)
proves the second one.

A two-level instrument realizes such conditional laws. Prepare the
maximally mixed qubit, read its computational basis, and retain its
post-measurement eigenstate. Between readings apply the channel
\(\rho\mapsto(1-s)\rho+sX\rho X\), where the Pauli operator
\(X\) exchanges the two basis states. A fresh independent random
choice at each step flips the preceding label with probability \(s\).
Consider six such steps after the first reading. All seven one-time marginals
are fair, for every \(s\). Compare \(s=0.05\) with \(s=0.10\).
The probability of any specified string with \(k\) flips is
\(s^k(1-s)^{6-k}/2\). The likelihood ratio for the smaller flip
probability decreases with \(k\) and exceeds one only for \(k=0\).
The event that the record stays constant thus attains the total
variation distance. Its probabilities are \(0.95^6=0.735092\)
and \(0.90^6=0.531441\), giving a joint distance of \(0.203651\).
The product bound gives \(1-0.95^6=0.264908\) because the first
labels agree and each subsequent conditional discrepancy is \(0.05\).
In \(100000\) synthetic records per law the corresponding constant-record
frequencies were \(0.73807\) and \(0.53002\). These probabilities refer
to a specified binary record model.

For a pointer experiment the decisive inputs are the disturbances produced
by the successive instruments. Preserve the detector's memory in its
post-measurement state and include the observed label in a classical
register. The trace-preserving sum of the outcome maps then defines a
channel on the memory and register. Independent bounds on these channels
enter Theorem~\ref{thm:qoc-record-error}. Alternatively, a calibration
that controls all common reachable histories can supply the conditional
bounds above. The single-time position-window estimate in
Proposition~\ref{prop:qfr-classical-readout} supplies neither the
subsequent state nor its calibration. Rare histories require explicit
coverage before a uniform conditional error can be claimed.

For the two clock-calibrated instruments in
Eq.~\eqref{eq:qci-sample}, the nominal joint-event gap is \(0.26942266\)
at \(\delta/T_A=0.1\). If independent bounds allow each candidate's
probability to move by \(r=0.02\), the nominal midpoint is at least
\((0.26942266-0.04)/2\) from either admissible mean. For independent
trials, a sufficient sample count at error probability \(0.01\) is
\[
 \left\lceil\frac{2\log(100)}{(0.26942266-0.04)^2}\right\rceil=175.
\]
The same calculation gives 127 trials when the nominal probabilities
are exact. Loss events, drift and uncertainty in a probabilistic
calibration have to enter the target law or its total error allowance.
The conclusion concerns the two declared instruments and their records.
A physical selection law for one global outcome would need an independent
prediction distinguishing it from all alternatives considered.

\subsection{An external test of outcome-dependent measurement dynamics}
\label{sec:external-joint-record}
The first outcome of a quantum measurement is governed by its effects.
The state that reaches a second detector also depends on what the
first measurement does to the system. Consider two instruments with
the same effects \(E_a\) for \(a=0,1\). The first instrument prepares
the same state after recording either outcome. Its outcome map is
\(\rho\mapsto\operatorname{Tr}(E_a\rho)\sigma\).
The second instrument prepares an outcome-specific state
\(\sigma_a\) and has map
\(\rho\mapsto\operatorname{Tr}(E_a\rho)\sigma_a\).
For projective \(E_a\) and \(\sigma_a=E_a\) of rank one, the latter
reduces to the projective instrument. Both instruments produce the
same first record for every input. We compare their different
predictions for the second record on externally acquired data.

Let \(A,B\in\{0,1\}\) be the first and second labels, \(s\) the
prepared input and \(c\) a fixed control between readouts.
The channel and terminal detector after the putative common reset
can be included in one effect \(F_c\) for \(B=1\). If these later
operations are independent of the earlier label, the reset model gives
\[
 \Pr(A=a,B=1\mid s,c)
   =\operatorname{Tr}(E_a\rho_s)\operatorname{Tr}(F_c\sigma).
\]
The reset prediction remains testable with an arbitrary common final
probability for each input and control. Its conditional contrast is
\begin{equation}\label{eq:external-record-contrast}
 D_{s,c}=\Pr(B=1\mid A=1,s,c)-\Pr(B=1\mid A=0,s,c)=0.
\end{equation}
The second model has two independent conditional probabilities
\(q_{a,c}=\operatorname{Tr}(F_c\sigma_a)\). At a fixed inter-readout
delay these can be estimated on one pair of inputs and predicted
on different inputs. A later detector or environment whose response
depends on the first outcome can also yield a nonzero contrast.
The null model therefore specifies a reset of the full operational
state that matters for the second readout.

We use the individual circuit count tables released by
Rudinger et al.~\cite{Rudinger2022,RudingerData2021}.
Their experiment used a superconducting qubit, a mid-circuit
\(Z\) measurement and a terminating \(Z\) measurement.
The two target preparations each start from the ground-state
reset and apply a nominal \(\pi/2\) rotation about \(X\) or \(Y\).
For each preparation, the terminal detector reads the qubit
directly or after two nominal \(X\) rotations of \(\pi/2\) each.
We use the longest archived delay, \(2020\,\mathrm{ns}\), where
the original study reports its long-delay instrument estimate.
Each selected circuit contributes 1024 trials. The calibration for
\(q_{0,c}\) uses only the \(A=0\) branch of the circuit with no
preparation rotation. The calibration for \(q_{1,c}\) uses only
the \(A=1\) branch of the circuit with two \(X\) rotations before
the first measurement. Calibration and target use different circuit
rows. The analysis is retrospective.

For each analyzer, the two branch calibration probabilities at
\(2020\,\mathrm{ns}\) are \((0.0349,0.9403)\) for direct readout
and \((0.9649,0.0545)\) after the nominal \(\pi\) rotation. The calibration contrasts give positive and negative signs,
respectively. Both calibration and target rows were already public
when this comparison was chosen. The signs are thus descriptive
features of this retrospective analysis, not predictions registered
before the acquisition of the target observations.
Table~\ref{tab:external-joint-record} shows the four target counts
and contrasts. We use twelve two-sided binomial Clopper--Pearson
intervals, four for calibration and eight for the target conditional
probabilities. For independent identically distributed shots within
each circuit, conditioning on a branch count yields a binomial law
for its terminal successes. We set each interval's failure
probability to \(0.05/12\). The union bound then gives simultaneous
coverage at least \(0.95\), without requiring independence between
the covered intervals. Each displayed contrast interval subtracts
the opposing endpoints of its two conditional intervals.

\begin{table}[tb]
 \centering
 \small
 \begin{tabular}{ccrrrrr}
 \toprule
 Preparation & Final control & \(n_{00}\) & \(n_{01}\) &
 \(n_{10}\) & \(n_{11}\) & \(D_{s,c}\) and interval\\
 \midrule
 \(X/2\)& Direct &508&31&29&456&
 \(0.883\;\;[0.810,0.934]\)\\
 \(Y/2\)& Direct &504&30&42&448&
 \(0.858\;\;[0.781,0.915]\)\\
 \(X/2\)& \(X_\pi\)&37&491&453&43&
 \(-0.843\;\;[-0.904,-0.763]\)\\
 \(Y/2\)& \(X_\pi\)&21&481&468&54&
 \(-0.855\;\;[-0.911,-0.778]\)\\
 \bottomrule
 \end{tabular}
 \caption{Joint readouts from the superconducting-qubit archive at
 \(2020\,\mathrm{ns}\). Here \(n_{ab}\) counts \(A=a,B=b\).
 \(X/2\) and \(Y/2\) denote one nominal \(\pi/2\) rotation about
 the indicated axis. Intervals are rounded outward.}
 \label{tab:external-joint-record}
\end{table}

All four contrasts exclude zero, with simultaneous lower bounds
on their absolute values exceeding \(0.76\) under the sampling
assumption. The calibration signs agree in all four target rows.
All eight calibration-to-target conditional differences have
simultaneous intervals that contain zero. Their endpoints are
within \([-0.088,0.112]\), which states the resolution of this
transfer check. Inclusion of zero alone does not establish equality
of the conditional probabilities, since differences smaller than
the reported intervals may remain unresolved. The size of the empirical difference can be expressed directly in
the joint distribution. Fix the observed first-label frequencies
\(\widehat p_0,\widehat p_1\), and write
\(\widehat q_a=n_{a1}/(n_{a0}+n_{a1})\). A common reset with these same
first-label frequencies and terminal success probability \(q\) has
total variation distance
\[
 \widehat p_0|\widehat q_0-q|+
 \widehat p_1|\widehat q_1-q|.
\]
If \(\widehat q_0\le\widehat q_1\), this expression is linear on each
interval bounded by the two probabilities. Its minimum over
\(0\le q\le1\) is
\(\min(\widehat p_0,\widehat p_1)
 |\widehat q_1-\widehat q_0|\).
For the first row the minimum is \(230749/551936=0.41807\ldots\).
This calculation uses the observed joint frequencies and optimizes over
the common terminal success probability. It is descriptive and has
sampling uncertainty; the confidence interval for the conditional
contrast supplies a separate finite-sample statement.

The archive provides counts aggregated by circuit.
Independent shot-to-shot variation is a sampling assumption here,
and the intervals do not include an additional uncertainty for
unmeasured drift or outcome-dependent electronic memory.

\begin{figure}[tb]
 \centering
 \includegraphics[width=0.98\linewidth]{superconducting_joint_record_contrasts_20261212.pdf}
 \caption{Terminal-label contrast from the two preparation circuits
 and separate calibration rows, as a function of the delay after
 the first readout. The zero line is the prediction of a common
 reset with an outcome-independent terminal detector.
 The \(2020\,\mathrm{ns}\) endpoint is used in
 Table~\ref{tab:external-joint-record}. Other delays show the
 empirical timing dependence.}
 \label{fig:external-record-contrast}
\end{figure}

Figure~\ref{fig:external-record-contrast} also shows that the
two-pulse analyzer no longer reverses the contrast at the shortest
delay. At \(500\,\mathrm{ns}\), its target contrasts are \(0.034\)
and \(0.054\). The direct readout retains a much larger contrast.
The original study identifies the effect of residual photons on
post-measurement control as a source of such timing dependence
\cite{Rudinger2022}. The observed reversal at long delay and its
loss at short delay illustrate the operational significance of
calibrating the sequence. Claims of an ideal instrument require
independent information about preparation, control and detector
memory. A physical proposal for objective outcome selection must
produce further observables, such as a coherence loss across
controlled record erasure or independently calibrated heating,
if it is to be distinguished from an instrument and environment
that give the same joint record.

\subsection{From a quantum record to a test of outcome dynamics}
\label{sec:outcome-dynamics-20261214}

A measurement connects a microscopic alternative to a macroscopic record. A
useful theory must say how records become readable, how a single observer
assigns probabilities to them, and which experiment could reveal an additional
physical process that removes the coherence of the full state.

\subsubsection{The emergence of local classical statistics}
Let \(A\) denote the pointer and \(\hat P_A\) its translation generator.
During the ideal recording pulse use the Hamiltonian
\(g(t)\sum_i q_i\lvert i\rangle\langle i\rvert\otimes\hat P_A\),
with distinct real readout coefficients \(q_i\).
Each branch translates the ready pointer by \(q_i\int g(t)\,\mathrm dt\).
The idealization of orthogonal pointer records requires sufficient
separation relative to the initial pointer width. Equal \(q_i\) would
translate the pointer by the same amount in every branch and leave it
uncorrelated with the system.

Let \(\lvert i\rangle\lvert P_i\rangle\), \(i=0,1\), be orthogonal
system and apparatus states after an ideal recording interaction.
Suppose each branch leaves a pure product record
\(\bigotimes_{j=1}^m\lvert e_{ij}\rangle\) in \(m\) environment fragments.
By linearity an input with squared amplitudes \(p\) and \(1-p\) evolves
to a superposition of the two full branches. Tracing over the fragments
multiplies the off-diagonal entry of the system and apparatus state by
\(\prod_{j=1}^m\langle e_{1j}\mid e_{0j}\rangle\).
Let \(\gamma<1\) bound the magnitude of each overlap. The distance from the
corresponding diagonal state is bounded by
\begin{equation}
 D_{\mathrm{loc}}\le \sqrt{p(1-p)}\,\gamma^m .
 \label{eq:q-outcome-fragment}
\end{equation}
Indeed, the difference of the two states has eigenvalues \(+|z|\) and
\(-|z|\), where \(z\) is the surviving off-diagonal entry. Its trace
distance is therefore \(|z|\). The probability of any event measured on
the system and pointer changes by at most this distance. The product
assumption gives the explicit exponential bound. For correlated fragment
states, the accessible-coherence formula
\eqref{eq:accessible-distance} gives the applicable criterion directly.

The diagonal state supplies the classical probabilities of readings under
the Born rule. The full state retains coherence between the two orthogonal
branches. Its distance to the full branch mixture is
\(\sqrt{p(1-p)}\), since the same two-by-two calculation now contains
the original off-diagonal entry. For example \(p=1/2\), \(m=20\) and
\(\gamma=0.8\) give a local distance at most \(0.005765\), whereas the distance
on the full Hilbert space is \(1/2\). A single global branch does not follow
from the reduction to local statistics.
In fact the pointer marginal alone is already a mixture immediately after
the ideal recording pulse, because tracing out the orthogonal system states
eliminates the cross terms. The lost coherence in
\eqref{eq:q-outcome-fragment} is coherence of the joint system and pointer.
The number of bath degrees of freedom alone gives no value for \(\gamma\)
or for a decay time. The bound uses overlap, which is dimensionless.

Classical records can also be shared. For equal branch probabilities, an
observer with \(q\) disjoint fragments can distinguish the two pure fragment
states with optimal mean error
\(\bigl(1-\sqrt{1-|\langle e_1\mid e_0\rangle|^2}\bigr)/2\),
where \(e_i\) here denotes the product restricted to those fragments.
The trace-distance formula for two pure states follows from diagonalizing
their projector difference on their two-dimensional span. The trace
distance of the two hypotheses gives the optimal error as in
\eqref{eq:accessible-distance}. As
\(1-\sqrt{1-x}=x/(1+\sqrt{1-x})\le x\), this error is at most
\(\gamma^{2q}/2\). If \(k\) observers can each measure a disjoint group of
\(q\) fragments, all can recover the same recorded label with probability at
least \(1-k\gamma^{2q}/2\) by a union bound in the fragment marginal. The
common-label distribution used in this calculation comes from tracing out
the system with its orthogonal labels.

\subsubsection{One record in a specified continuous instrument}
For the nondemolition instrument of Proposition~\ref{prop:qfr-selection},
the normalized conditional weight \(p_t\) is the probability assigned to a
branch after using the observed record. The unnormalized outcome maps act
linearly on density matrices. Dividing by the outcome probability makes the
normalized update nonlinear. On averaging using the same outcome weights,
the denominator cancels and the unconditional update is linear.

There is a finite-time bound on the uncertainty of this record. Put
\(m(t)=\mathbb E[p_t(1-p_t)]\) and use the coefficient convention
\(\mathrm{d}p_t=4\sqrt{\kappa}\,p_t(1-p_t)\,\mathrm{d}W_t\).
Here the monitored operator is the Pauli \(Z\) with eigenvalues \(+1,-1\),
the Hamiltonian commutes with it, and the normalized record is
\(\mathrm{d}Y_t=2\sqrt{\kappa}\langle Z\rangle_t\mathrm{d}t+\mathrm{d}W_t\).
For a degenerate observable, a record of this kind resolves an eigenvalue,
and further preparation information determines the state within its eigenspace.
It\^o's formula gives \(m'(t)=-16\kappa\mathbb E[p_t^2(1-p_t)^2]\)
almost everywhere. The stochastic integral has mean zero because its
integrand is bounded. Jensen's inequality gives
\(m'(t)\le -16\kappa m(t)^2\). Integrating the derivative of
\(1/m(t)\) where \(m(t)>0\), and using monotonicity when \(m(t)=0\), gives
\begin{equation}
 m(t)\le \frac{m(0)}{1+16\kappa t\,m(0)} .
 \label{eq:q-outcome-concentration}
\end{equation}
The bounded martingale \(p_t\) converges almost surely and in mean.
Dominated convergence and \eqref{eq:q-outcome-concentration} imply that
its limit \(p_\infty\) belongs to \(\{0,1\}\) almost surely.
Since \(\mathbb E p_t=p_0\), the probability that \(p_\infty=1\) is \(p_0\).
At a finite time the decision that chooses the more likely branch has mean
error \(\mathbb E[\min(p_t,1-p_t)]\le 2m(t)\) for predicting \(p_\infty\).
This uses \(p_t=\mathbb E[p_\infty\mid\mathcal F_t]\), where
\(\mathcal F_t\) contains the record through \(t\), and the inequality
\(\min(x,1-x)\le 2x(1-x)\) on \([0,1]\).
The result gives definite records and their Born weights within the specified
instrument. The record law is a physical input to the argument.
The binary Gaussian filter also gives the explicit exponential bound in
Proposition~\ref{prop:qfr-finite-time} under its ideal readout assumptions.
For nontrivial priors the exact posterior weights are strictly between zero
and one at every finite time.

\subsubsection{A controlled reversal with a calibrated coherence gap}
The same averaged dephasing channel can be realized by conditional monitoring
or by unobserved random phases. If two candidates agree on the joint
probabilities for all allowed preparations, controls and readouts, every
decision based on those records has the same probability under both.
An experiment can distinguish a proposed extra attenuation only when
its calibrated predictions differ on an accessible record.

For a balanced pair of branches, use a controlled reversal on the accessible
record as in Section~\ref{sec:accessible-environment-coherence}.
Fix the phase and reversal using independent calibration. Write \(F\) for the
root fidelity of the unobserved records. In the ideal calibrated model the
mean \(V\) of the signed interference readout in \(\{-1,1\}\) equals \(F\)
under coherent evolution when the branch-controlled unitary attains the
polar-decomposition optimum and aligns the readout phase.
Under an extra attenuation \(\lambda_*=e^{-\Gamma t}\)
at the chosen delay \(t\), it equals \(\lambda_*F\).
Assume every allowed value of \(F\) lies in \([F_-,F_+]\) under both laws,
and the net mean readout error is at most \(e\).
An operational prediction gap is then
\begin{equation}
 g=F_- - \lambda_*F_+ - 2e .
 \label{eq:q-outcome-prediction-gap}
\end{equation}
This gap must be positive for the following midpoint test.
On every trial keep the readout, including a preassigned bounded score
for a loss. Require the calibrated mean bounds to include that rule.
If \(g>0\), the midpoint is
\(c=(F_-+\lambda_*F_+)/2\). Decide for the coherent law when the
sample mean lies above \(c\). Suppose each law's operative mean bound
holds conditionally on the trial history, including preparation and
sensor drift covered by calibration. Given that history, the signed score
has support in \([-1,1]\). The conditional Hoeffding lemma bounds the
exponential moment of its centered value by
\(\exp(s^2/2)\) at any real argument \(s\).
Iterating this bound and applying Markov's inequality at \(s=g/2\)
gives a probability of a wrong decision at most
\(\exp(-ng^2/8)\) under either law. Confidence failure of the external
calibration enters the total error separately through a union bound.

For the illustrative values \(F_-=0.90\), \(F_+=0.95\),
\(\lambda_*=0.80\) and \(e=0.02\), the relevant endpoints are \(0.88\)
and \(0.78\). Thus \(g=0.10\) and the threshold is \(0.83\).
At least \(3685\) trials guarantee the bound \(0.01\) conditional on the
calibration. The power calculation uses an illustrative attenuation and
readout accuracy. A physical evaluation requires a specified extra
dynamics, a matched coherence reference and independently measured bounds
on the ordinary environment and reversal. An extra environmental attenuation
that belongs to the same prediction set remains operationally degenerate.

For example, in a two-branch approximation to mass-proportional continuous
spontaneous localization \cite{Bassi2013}, take the smeared mass operators to have real
eigenvalue profiles \(M_0(x),M_1(x)\) on the two prescribed branches.
Choose the mass and spatial normalization so that the unconditional
dissipator is \(-(\lambda/2)\int[M(x),[M(x),\rho]]\,\mathrm{d}x\).
Its off-diagonal matrix element is
\(-(\lambda/2)\int |M_0-M_1|^2\,\mathrm{d}x\) times the corresponding
coherence. If the profiles change along the controlled paths, time
integration of this nonnegative rate gives the attenuation exponent,
provided the branch approximation remains valid. This expression ties the
rate to the smearing length, displaced mass and geometry. Squared mass
scaling requires a regime where the relevant mass amplitudes add coherently.
For a body small compared with the smearing length \(r_C\), the point-mass
approximation writes the two profiles as \((m/m_0)g(x-x_i)\), with
\(g(x)\) proportional to \(\exp[-|x|^2/(2r_C^2)]\) and
\(\int |g|^2=1\). Here \(m_0\) is the reference mass. Completing the
square in the product of the two Gaussians gives the overlap
\(\exp[-|x_0-x_1|^2/(4r_C^2)]\). The instantaneous dephasing rate is then
\(\lambda(m/m_0)^2[1-\exp(-|x_0-x_1|^2/(4r_C^2))]\).
Its dependence on separation is quadratic for separations small
compared with \(r_C\) and saturates for large separations.

With an ideal reversal on all retained degrees of freedom and a balanced
two-branch input, residual dephasing with coherence factor \(\lambda_*\)
gives a return probability \((1+\operatorname{Re}\lambda_*)/2\).
This follows by projecting the surviving two-by-two density matrix on
the input superposition. Pure dephasing leaves each branch population
unchanged, so an eigenstate return can remain unity while the superposition
return falls. The eigenstate control by itself therefore leaves the
ordinary dephasing rate undetermined. A finite echo also depends on
control errors, external leakage, and the actual initial and final
observables. An entropy-production bound would require its own model
and proof.
For example, take a symmetric two-state Markov relaxation between
degenerate energy levels with a pure initial label. Its return probability
is \(p\in(1/2,1)\) at any finite positive time, and its dimensionless entropy
production is \(H_2(p)=-p\log p-(1-p)\log(1-p)\). The heat contribution
vanishes at degeneracy. Since
\(H_2(p)+\log p=(1-p)\log[p/(1-p)]>0\), this relaxation has return probability
above \(\exp[-H_2(p)]\).
For a controlled, time-dependent Hamiltonian, implementing \(U^\dagger\)
requires reversing the order of the controls as well as the signs of their
generators. A single pulse realizes that operation only for a Hamiltonian
with the corresponding conjugation symmetry.

The same recovered coherence enters a Bell experiment. In the two-qubit model
with support on \(\lvert00\rangle,\lvert11\rangle\), use Pauli operators \(Z,X\)
on the first qubit and \(\cos\beta\,Z\pm\sin\beta\,X\) on the second, with the
fixed angle \(0\le\beta\le\pi/2\).
The four correlations yield \(2(\cos\beta+V\sin\beta)\) in the phase convention
above. This follows from \(\langle Z\otimes Z\rangle=1\),
\(\langle X\otimes X\rangle=V\) and the two vanishing mixed correlations.
Both attenuation hypotheses can violate the local Bell bound. Their comparison
uses the calibrated size of the visibility or of this Bell statistic at
common settings. Any reversal and heralding precede those settings.
The reversal can only access a record that remains under experimental
control. A successful reversal would establish recoverable branch
coherence under those conditions.

An experiment on a programmable register can first compare the
coherence of a calibrated reversible record with that of a record coupled
to additional uncontrolled degrees of freedom. A test of mass-proportional
localization instead requires the physical mass distributions along the
two paths. For example, a mechanical superposition preparation illustrates
control of a massive mode \cite{Bild2023}. Each platform needs its own
geometry, leakage, background dephasing, and control budget. A gate count
or a nominal particle number does not determine these inputs.

\subsubsection{Memory sensitivity across the superconducting delay series}
The sequential readouts above already test a candidate operational reset.
There is also a quantitative check of how much outcome-dependent apparatus
memory would be required to explain their contrasts. Suppose the system
resets to a common state, and let \(\tau_0,\tau_1\) be the full states relevant
to the later readout for the two first labels. If the effective terminal
effect is common, the contrast obeys
\begin{equation}
 |D_{s,c}|\le D(\tau_0,\tau_1).
 \label{eq:q-outcome-memory-necessary}
\end{equation}
To see this, diagonalize \(\tau_1-\tau_0\) and use
\(0\le F_c\le I\) on its positive and negative spectral parts. They have
equal trace because the difference has trace zero. If the first label also
changes the effective terminal effect from \(F_0\) to \(F_1\), the triangle
inequality adds at most \(\|F_1-F_0\|_\infty\).
A measured lower bound on \(|D_{s,c}|\) therefore specifies the minimum
combined memory and readout change required by the reset explanation.
This applies to the full operational state, including possible system and
environment correlations.

We recomputed simultaneous intervals across all 39 delays, two input
preparations and two terminal controls in the public count archive
\cite{Rudinger2022,RudingerData2021}. Each of the 312 conditional binomial
probabilities receives a two-sided Clopper--Pearson failure allowance
\(0.05/312\). Conditional on the number of first labels in a circuit,
this applies to independent, identically distributed shots at that setting.
Subtracting the relevant upper and lower endpoints gives 156 simultaneous
contrast intervals by the union bound. The broader family accounts for
inspecting the delay sweep within the selected circuit family.
All \(78\) direct-readout contrasts have strictly positive simultaneous
lower endpoints. The smallest lower endpoint is \(0.71188\) after outward
rounding. For the rotated analyzer, both preparations have strictly negative
upper endpoints at all \(37\) sampled delays from \(580\) to
\(2020\,\mathrm{ns}\). The two earliest delays fail this joint negativity
criterion. At \(2020\,\mathrm{ns}\), the smallest lower bound on the absolute
contrast across the four circuits is \(0.73508\).
This analysis uses the archived circuit counts and retains their sampling
assumptions. Under the common-reset explanation, the calibrated allowance
for the combined memory and terminal-effect change would need to reach
the contrast bound for each circuit.

The data resolve outcome-dependent sequential dynamics at the indicated
delays. They contain neither a controlled reversal of the relevant environment
nor an independent upper bound on electronic memory. Distinguishing
objective localization from ordinary entanglement and dephasing requires
the independently calibrated reversal comparison in
\eqref{eq:q-outcome-prediction-gap}, or a distinct physical observable
predicted by the proposed dynamics.

\subsubsection{A joint readout that identifies a record-dependent phase}
\label{sec:iv-frozen-joint-phase}
A detector can rotate a spin about its vertical axis after it returns
a label. A random rotation of the same size can produce exactly the
same average state. The following pair of instruments makes the
difference accessible with one additional spin reading. It provides
a prospective laboratory test of how the detector disturbs the spin.

Use Pauli operators \(X,Y,Z\), prepare the \(+1\) eigenstate of \(X\),
and keep the detector label \(a=\pm1\). A weak measurement of \(Z\)
has positive measurement operators
\(K_a=[(I+a k Z)/2]^{1/2}\), where \(0<k<1\) sets its strength.
The effects \(K_a^\dagger K_a\) sum to the identity.
Write \(U_\phi=\exp(-i\phi Z/2)\). In the first instrument, outcome
\(a\) produces the phase rotation \(U_{a\theta}\) after \(K_a\).
In the second, an independent fair sign chooses \(U_{\theta}\) or
\(U_{-\theta}\) after the same measurement. The angle \(\theta\) is
expressed in radians.

Both instruments have the same effects. They also have the same
unconditional channel on every input, even if complete spin
tomography follows the first measurement. To see this, let
\(\rho_{01}\) be the input coherence in the \(Z\) basis. For either
label, \(K_a\rho K_a\) has off-diagonal entry
\(\sqrt{1-k^2}\rho_{01}/2\). In the first instrument summing over
\(a\) averages the phases \(e^{\pm i\theta}\). In the second, the
independent sign performs that average within each branch. Both
channels preserve the input populations and multiply the coherence
by \(\sqrt{1-k^2}\cos\theta\).

Measure \(Y\) next and retain its label \(b=\pm1\). Each first label
has probability \(1/2\) for the chosen input. The normalized state
after \(K_a\) has transverse spin \(\langle X\rangle=\sqrt{1-k^2}\).
Rotation about \(Z\) converts part of this component into \(Y\).
Thus \(\mathbb E[b\mid a]=a v\) for the outcome-dependent phase
and zero for the independent phase, with \(v=\sqrt{1-k^2}\sin\theta\).
The resulting joint laws are
\begin{equation}
 p_{\rm linked}(a,b)=\tfrac14(1+abv),\qquad
 p_{\rm independent}(a,b)=\tfrac14.
 \label{eq:iv-joint-kick-probabilities}
\end{equation}
Both one-readout marginals are uniform. Summing the four absolute
probability differences and dividing by two gives joint total
variation \(|v|/2\). At \(k=\theta=0.6\), this distance is \(0.225857\).

For a finite test let success mean \(ab=1\). Freeze the preparation,
weak measurement, phase settings, readout basis, loss rule and fixed
trial count before opening the independent target records. Every
scheduled trial supplies a bit. For example, a lost record can receive
an independently generated fair bit under a rule fixed in advance.
Determine calibration bounds with this rule in force. As an
illustration, suppose the independently supported bounds are
\(0.57\le k\le0.63\), \(0.55\le\theta\le0.65\), a multiplicative
visibility of at least \(0.90\) on the linked signal, and an absolute
additive bias at most \(0.02\) in the mean parity for either instrument.
On this domain the square root decreases with \(k\) and the sine
increases with \(\theta\). Success has probability at most
\(p_0=0.51\) for the independent phase and at least
\[
 p_1=\tfrac12[1+0.90\sqrt{1-0.63^2}\sin(0.55)-0.02]
     =0.672662\ldots
\]
for the linked phase. The calibration margin must include any
correlation of the terminal electronics with the stored first label.

With \(198\) trials, choose the linked phase when at least \(118\)
bits are successes. If \(B_{n,p}\) denotes a binomial random
variable, the worst-case error bounds are
\[
 \Pr(B_{198,p_0}\ge118)<0.0092563,\qquad
 \Pr(B_{198,p_1}\le117)<0.0095990
\]
with both displayed values rounded up at the seventh decimal place.
These bounds also apply when a current success probability depends
on earlier trials, provided the respective bound holds conditional
on every attainable history. Generate each success by thresholding
a fresh uniform variable at its conditional probability. Thresholding
the same variables at \(p_0\) bounds the total from above under
the independent law. Thresholding at \(p_1\) bounds it from below
under the linked law. Failure of the joint calibration bounds adds
its own probability to the quoted errors.

An implementation can conceal the link between the first label and
the applied phase from the analyst until the joint table is locked.
A control that records the electronics with the spin disconnected
can constrain spurious correlations. The settings and probabilities
above describe a proposed discrimination experiment. Its two
instruments belong to ordinary quantum measurement theory. Testing
a physical collapse law requires a calibrated prediction from
that law, such as the geometry-dependent attenuation above.

\subsection{A finite-time result and an exact record model}
\label{subsec:qfr-finite-time}

An asymptotic selection statement does not give an observation time.
For a two-level commuting model there is an explicit finite-time bound.
Let $\Delta=a_1-a_2\ne0$, $p=p_1$, and
$0<\varepsilon<1/2$. A record is called unresolved at time $t$ when
$p(t)\in[\varepsilon,1-\varepsilon]$; this is an operational tolerance,
not an exact finite-time collapse assertion.

\begin{proposition}[Finite-time unresolved probability]
\label{prop:qfr-finite-time}
For the two-level model in Proposition~\ref{prop:qfr-selection}, put
$q_0=p_0(1-p_0)$. Then
\begin{equation}\label{eq:qfr-unresolved-bound}
 \Prob\{\varepsilon\le p(t)\le1-\varepsilon\}
 \le\min\left\{1,
 \frac{q_0}{\varepsilon(1-\varepsilon)
                  [1+4\kappa\Delta^2q_0t]}\right\}.
\end{equation}
\end{proposition}
\begin{proof}
Equation~\eqref{eq:qfr-weight-sde} becomes
$dp=2\sqrt\kappa\Delta p(1-p)\,dW_t$. With $q=p(1-p)$,
\[
 dq=2\sqrt\kappa\Delta(1-2p)q\,dW_t
                         -4\kappa\Delta^2q^2\,dt.
\]
Thus $y(t)=\E q(t)$ obeys
$y'=-4\kappa\Delta^2\E q^2\le-4\kappa\Delta^2y^2$.
For $q_0>0$, integration gives
$y(t)\le q_0/[1+4\kappa\Delta^2q_0t]$; the zero case is stationary.
On the unresolved event, $q\ge\varepsilon(1-\varepsilon)$.
Markov's inequality proves the result.
\end{proof}

For $A=Z$, $H=0$, the record law can also be integrated exactly. A
mathematical sampling representation draws $I\in\{+1,-1\}$ with
$\Prob(I=+1)=p_0$ and observes
\[
 R_t=2\sqrt\kappa I t+B_t.
\]
Bayes' formula for the two Gaussian drifts gives the posterior log odds
\begin{equation}\label{eq:qfr-log-odds}
 L_t=\log\frac{p_t}{1-p_t}
 =L_0+4\sqrt\kappa R_t,
 \qquad L_0=\log\frac{p_0}{1-p_0}.
\end{equation}
The innovation $R_t-2\sqrt\kappa\int_0^t(2p_s-1)\,ds$ is Brownian
in the observation filtration, and It\^o differentiation recovers
$dp=4\sqrt\kappa p(1-p)\,dW_t$. This representation samples the
declared stochastic equation; the auxiliary variable $I$ is not asserted
to be a hidden ontology for all quantum experiments, and drawing it
with $p_0$ is not an independent derivation of the Born rule.

Put $\ell=\log[\varepsilon/(1-\varepsilon)]$, $u=-\ell$,
$s_t=4\sqrt{\kappa t}$ and $m_\pm=L_0\pm8\kappa t$. For $t>0$,
the exact unresolved probability is
\begin{align}
 U_\varepsilon(t)
 ={}&p_0\left[\Phi\left(\frac{u-m_+}{s_t}\right)
             -\Phi\left(\frac{\ell-m_+}{s_t}\right)\right]\notag\\
 &+(1-p_0)\left[\Phi\left(\frac{u-m_-}{s_t}\right)
             -\Phi\left(\frac{\ell-m_-}{s_t}\right)\right],
 \label{eq:qfr-exact-unresolved}
\end{align}
where $\Phi$ is the standard normal distribution function. This exact
special-case formula can be much sharper than the general moment bound.

The synthetic experiment uses $p_0=0.35$, $\kappa=0.4$,
$\varepsilon=0.05$ and $120\,000$ independent terminal records at each
positive time in Table~\ref{tab:qoc-record}. Exact Gaussian sampling
avoids a time-step error in these terminal probabilities. Deterministic
Gaussian integration separately checks $\E p_t=p_0$ and
\begin{equation}\label{eq:qfr-ensemble-coherence}
 \E\sqrt{p_t(1-p_t)}=\sqrt{p_0(1-p_0)}e^{-2\kappa t},
\end{equation}
in agreement with \eqref{eq:qfr-ensemble} for a real initial
superposition. At $t=8$, the exact unresolved probability is
$0.0007025523$, the sampled proportion is $0.0008500000$, and the
general moment bound is $0.3786744$. The broad upper bound is retained;
the sharp Gaussian expression is specific to this commuting qubit model.
\begin{table}[htbp]
\centering\small
\caption{Synthetic qubit record with $p_0=0.35$, $\kappa=0.4$ and $\varepsilon=0.05$. Each empirical proportion uses $120\,000$ independent terminal records. The analytic probability follows from the Gaussian record law; the last column is the general moment bound.}
\label{tab:qoc-record}
\begin{tabular}{rrrr}
\toprule
Time & Analytic unresolved & Simulated unresolved & Upper bound\\
\midrule
0.00 & 1.000000 & 1.000000 & 1.000000\\
0.25 & 0.918351 & 0.917133 & 1.000000\\
0.50 & 0.723474 & 0.725225 & 1.000000\\
1.00 & 0.424592 & 0.424650 & 1.000000\\
2.00 & 0.153353 & 0.154650 & 1.000000\\
4.00 & 0.023491 & 0.023367 & 0.701857\\
8.00 & 0.000703 & 0.000850 & 0.378674\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Spatial covariance, amplification and energy}
\label{subsec:qfr-amplification}

Macroscopic coherence depends on the coupling and spatial covariance,
not only on mass. For commuting Hermitian local operators $A_j$, a
real symmetric positive semidefinite covariance matrix $C$ defines
\begin{equation}\label{eq:qfr-correlated-generator}
 \mathcal L_C\rho=-\frac12\sum_{j,k}C_{jk}[A_j,[A_k,\rho]].
\end{equation}
Diagonalize $C$ to express the generator as a sum of Hermitian Lindblad
dissipators; positivity of $C$ is the required condition. If simultaneous
eigenstates $|m\rangle,|n\rangle$ have difference vector
$d_j=a_{jm}-a_{jn}$, then
\begin{equation}\label{eq:qfr-amplification}
 \rho_{mn}(t)=\rho_{mn}(0)e^{-t d^{\mathsf T}Cd/2}.
\end{equation}
For $N$ equal local differences $d$, independent noise $C=\kappa I$
gives decay rate $\kappa Nd^2/2$, whereas perfectly common noise
$C=\kappa\mathbf1\mathbf1^{\mathsf T}$ gives
$\kappa N^2d^2/2$. Finite-range correlations interpolate in a
geometry-dependent way. The covariance must be selected by the physical
model; neither scaling is a universal consequence of stochasticity.

An apparatus with visibility threshold $V_{\min}$ resolves coherence
only relative to its observation duration. The condition
$t d^{\mathsf T}Cd/2\ge\log(1/V_{\min})$ defines the corresponding
operational suppression scale. It does not imply a universal mass at
which the superposition principle ceases to apply. Published molecular
interference beyond $25$ kDa \cite{Fein2019} and mechanical cat states
of a $16$-microgram oscillator \cite{Bild2023} illustrate the range
already explored. The latter concerns a collective vibrational mode;
it is not a large spatial separation of the entire centre of mass.

Energy provides an independent constraint on a proposed localization
law. Trace cyclicity in the finite model gives
\begin{equation}\label{eq:qfr-energy}
 \frac{d}{dt}\langle H\rangle
 =-\frac\kappa2\langle[A,[A,H]]\rangle.
\end{equation}
For the separately defined continuous canonical model
$A=x$, $H=p^2/(2m)+V(x)$, on states and domains where the commutators
and energy expectations exist,
\[
 [x,[x,H]]=-\hbar^2/m,\qquad
 \frac{d}{dt}\langle H\rangle=\frac{\kappa\hbar^2}{2m}.
\]
The same coefficient that suppresses spatial coherence therefore causes
heating in this model. Field versions require smearing and ultraviolet
control. A finite matrix cannot satisfy the exact canonical commutation
relation, since the trace of its commutator is zero; the continuous
identity is not an exact identity of a finite position truncation.

\subsection{Relational evolution in a specified constrained system}
\label{subsec:qfr-clock}

A time parameter in a sampling algorithm, proper time along a material
worldline and a clock reading in a constrained quantum system are
different objects. In particular, a state-dependent Markov time change
reweights the invariant law and does not by itself quantize gravity.
To state a tractable relational problem, consider the constraint
\begin{equation}\label{eq:qfr-clock-constraint}
 C=p_T+H_S(q,p)=0.
\end{equation}
This is a deparametrizable model: the clock momentum appears linearly,
and $H_S$ is independent of $T$. Relational-time constructions have a
substantial prior literature \cite{PageWootters1983}.

Let $\widehat H_S$ be self-adjoint on a fixed system Hilbert space and
represent $p_T$ by $-i\hbar\partial_T$. For initial data in the domain
of $\widehat H_S$, the constraint equation implies
\[
 i\hbar\partial_T\Psi(T)=\widehat H_S\Psi(T),\qquad
 \Psi(T)=e^{-i\widehat H_S(T-T_0)/\hbar}\Psi(T_0).
\]
The conditional system norm is conserved. The total history over an
infinite ideal clock range is generally not square-integrable in $T$;
its physical inner product must be specified, for example by evaluation
at a reference clock slice for this deparametrized model. An ideal
canonical clock is not a finite-dimensional laboratory device.

\begin{proposition}[Residual control of conditional evolution]
\label{prop:qfr-clock-error}
Suppose $\Psi_{\rm app}$ is absolutely continuous in the system Hilbert
space, belongs to the required Hamiltonian domain, and
\[
 r(T)=(i\hbar\partial_T-\widehat H_S)\Psi_{\rm app}(T),
 \qquad\|r(T)\|\le\epsilon(T),\quad\epsilon\in L^1([T_0,T_1]).
\]
Then for $T_0\le T\le T_1$,
\begin{equation}\label{eq:qfr-clock-bound}
 \|\Psi_{\rm app}(T)
  -e^{-i\widehat H_S(T-T_0)/\hbar}\Psi_{\rm app}(T_0)\|
 \le\frac1\hbar\int_{T_0}^{T}\epsilon(s)\,ds.
\end{equation}
\end{proposition}
\begin{proof}
Differentiate the interaction-picture vector
$e^{i\widehat H_S(T-T_0)/\hbar}\Psi_{\rm app}(T)$ on the common
domain. Its derivative is the unitary image of $r(T)/(i\hbar)$.
Integration and unitarity give the stated norm bound. The same identity
extends to mild solutions when the Duhamel integral is well defined.
\end{proof}

As a synthetic example, take $\hbar=1$,
$H_S=0.7Z+0.3X$, $\widehat H_{\rm app}=H_S+0.02X$, and initial
state $|0\rangle$. The residual has norm $0.02$ at every time. Direct
matrix exponentials at $65$ times in $[0,8]$ give state errors bounded
by $0.02T$, as shown in Figure~\ref{fig:qfr-records-clocks}. This
checks the error formula for a perturbed conditional Hamiltonian. It is
not a numerical quantum-gravity construction or a finite-clock theorem.

In general relativity, a clock may fail at a turning point, no single
gauge slice need cover the full constraint surface, and different clock
choices need not lead to automatically equivalent quantum theories.
The constraint commutators, physical inner product and regulator limits
require independent control. Classical recovery of a generally covariant
Hamiltonian system does not establish these quantum statements.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.96\textwidth]{qoc_records_clocks.pdf}
 \caption{Synthetic results for declared models. (A) Conditional qubit
 weights from the Gaussian record construction. (B) Exact unresolved
 probabilities, independently sampled proportions and the general
 finite-time moment bound. (C) Coherence-decay rates for independent and
 perfectly common noise with equal local eigenvalue differences.
 (D) A conditional Hamiltonian perturbation and its integrated residual
 bound. These calculations do not independently select an objective
 collapse law or a quantum-gravity clock.}
 \label{fig:qfr-records-clocks}
\end{figure}

\subsection{Classical trajectories and the moments that control their error}
\label{subsec:qfr-classical}

Recovery of a classical trajectory requires more than writing a small
Planck constant. For a continuous canonical Hamiltonian with suitable
domains and finite moments, Ehrenfest's equations give
\[
 \dot{\overline q}=\overline p/m,\qquad
 \dot{\overline p}=-\langle V'(q)\rangle.
\]
If $V'$ is globally Lipschitz with constant $L$, then
$|\langle V'(q)\rangle-V'(\overline q)|
\le L\sqrt{\operatorname{Var}(q)}$. If instead $V'''$ is globally
bounded by $M_3$, Taylor expansion about $\overline q$ gives the sharper
bound $M_3\operatorname{Var}(q)/2$, since the first centred moment is zero.
Neither global hypothesis applies unchanged to the quartic force.

For \eqref{eq:qoc-quartic}, the exact identity is more informative.
Writing $v=\langle(q-\overline q)^2\rangle$ and
$w=\langle(q-\overline q)^4\rangle$, expansion of the cubic force gives
\begin{equation}\label{eq:qfr-classical-force}
 R(t):=\langle V'(q)\rangle-V'(\overline q)
 =4\lambda_4\{3\overline q\,v+\langle(q-\overline q)^3\rangle\},
 \quad
 |R(t)|\le4\lambda_4(3|\overline q|v+\sqrt{vw}).
\end{equation}
The last step is Cauchy--Schwarz applied to the centred second and fourth
moments. The expression requires no unsupported compact-support
assumption on a dispersing wave packet.

\begin{proposition}[Moment-conditioned classical trajectory bound]
\label{prop:qfr-classical}
Let $(q_c,p_c)$ solve the classical quartic Hamilton equations, and
suppose the quantum state satisfies the preceding Ehrenfest equations.
On $[0,T]$, assume $|\overline q|,|q_c|\le Q$ and finite measurable
moment bounds $v(t),w(t)$ with $3Qv+\sqrt{vw}\in L^1([0,T])$.
Choose a reference frequency $\nu>0$, and set
\[
 L=m\omega_0^2+12\lambda_4Q^2,\qquad
 K=\max\{\nu,L/(m\nu)\},\qquad
 F(t)=|\overline q-q_c|+|\overline p-p_c|/(m\nu).
\]
Then
\begin{equation}\label{eq:qfr-classical-bound}
 F(t)\le e^{Kt}F(0)+
 \frac{4\lambda_4}{m\nu}
 \int_0^t e^{K(t-s)}[3Qv(s)+\sqrt{v(s)w(s)}]\,ds.
\end{equation}
\end{proposition}
\begin{proof}
Subtract the two pairs of evolution equations. The mean-value theorem
bounds $|V'(\overline q)-V'(q_c)|$ by
$L|\overline q-q_c|$ on the segment between their means. Upper
derivatives of absolute values therefore give
$D^+F\le KF+|R|/(m\nu)$. Gronwall's inequality and
\eqref{eq:qfr-classical-force} prove the result. Both terms in $F$ have
length units, so the comparison retains a physical normalization.
\end{proof}

For normalized states with conserved quantum energy $E$,
$\langle q^4\rangle\le E/\lambda_4$, and hence
$|\overline q|\le(E/\lambda_4)^{1/4}$. Classical energy supplies the
analogous bound for $q_c$. These estimates give an admissible $Q$ and
finite moments, but do not automatically make the right side of
\eqref{eq:qfr-classical-bound} small. A semiclassical assertion must
propagate appropriately localized initial moments over the stated
observation time. With environmental or localization dynamics, changes
in those moment and energy bounds must be included as well.

\subsection{From a matter coupling to a localization observable}
\label{subsec:qlm-matter}

A localization operator specifies which physical differences a noise
field can distinguish. Its choice therefore precedes the calculation of
a localization rate. Consider a scalar field $\varphi$ that changes the
rest mass $m_a(\varphi)$ of a species $a$. At a reference value
$\varphi_0$, put
\[
 \chi=\frac{\varphi-\varphi_0}{\varphi_*},\qquad
 q_a=\varphi_*\partial_\varphi\log m_a(\varphi_0),\qquad
 m_a=m_a(\varphi_0).
\]
Here $\varphi_*$ is a fixed field scale and $q_a$ is dimensionless.
For a spatially uniform, slowly varying perturbation, expansion of the
nonrelativistic one-particle Hamiltonian gives
\begin{equation}\label{eq:qlm-mass-expansion}
 m_a(\varphi)c^2+\frac{p^2}{2m_a(\varphi)}
 =m_ac^2+\frac{p^2}{2m_a}
  +\chi q_a\left(m_ac^2-\frac{p^2}{2m_a}\right)+O(\chi^2).
\end{equation}
The remainder is uniform on a bounded momentum range if the required
second field derivatives are bounded there. The kinetic correction is
smaller than the rest-energy coupling by order $v^2/c^2$. For a
spatially varying scalar, symmetric operator ordering and gradient
terms must also be retained at their respective orders.

Consequently the leading conjugate observable is a charge-weighted
mass density, $\sum_a q_am_a n_a(x)$, where $n_a$ is number density.
The convention $\alpha_a=M_{\rm P}\partial_\varphi\log m_a$ used for
scalar response corresponds to $q_a=(\varphi_*/M_{\rm P})\alpha_a$.
For a composite object the derivative acts on its complete mass,
including binding contributions; screening can further change the
effective response. Ordinary mass-proportional coupling requires
$q_a=q$ across the relevant materials. Only under this additional
condition can the common charge be absorbed into one noise intensity.
Equation~\eqref{eq:qlm-mass-expansion} identifies a possible observable;
it does not select a universal collapse process.

For the mass-proportional specialization, use the normalized smearing
\begin{equation}\label{eq:qlm-smearing}
 g_r(x)=(\pi r^2)^{-3/4}e^{-|x|^2/(2r^2)},\qquad
 A_x=\sum_j\frac{m_j}{m_0}g_r(x-\widehat q_j),\qquad
 \int_{\R^3}g_r(x)^2\,dx=1.
\end{equation}
The length $r>0$ and the reference mass $m_0$ are specified physical
inputs. The dimension of $A_x$ is length$^{-3/2}$. A spatial quadrature
with cell volume $v_\alpha$ uses
$A_\alpha=\sqrt{v_\alpha}A_{x_\alpha}$, which is dimensionless.
This square root is necessary: using $v_\alpha A_{x_\alpha}$ in a
sum of double commutators would introduce an extra cell-volume factor.
The white mass-proportional generator is
\begin{equation}\label{eq:qlm-generator}
 \mathcal D\rho=-\frac{\lambda}{2}\int_{\R^3}
                   [A_x,[A_x,\rho]]\,dx,\qquad [\lambda]=\mathrm{s}^{-1}.
\end{equation}
This is the CSL normalization used below
\cite{Bassi2013,Arnquist2022,Carlesso2016}. For finitely many particles
with finite total mass, the Gaussian translates give a bounded
dephasing dissipator on trace-class states. Differentiating the
expectation of an unbounded kinetic energy requires further domain and
integrability conditions, stated separately below.

\subsection{Temporal covariance and the controlled white approximation}
\label{subsec:qlm-ou}

Spatial smoothing does not determine a temporal correlation time.
To obtain the latter, consider a regulated Gaussian reservoir
\begin{equation}\label{eq:qlm-ou}
 d\xi_t=-K\xi_t\,dt+B\,dW_t,\qquad \eta_t=G\xi_t .
\end{equation}
The real matrix $K$ has eigenvalues with positive real parts.
The initial state is stationary Gaussian and independent of future
Brownian increments. Its covariance $\Sigma$ is the unique solution of
$K\Sigma+\Sigma K^T=BB^T$.

\begin{proposition}[Integrated reservoir covariance]
\label{prop:qlm-ou}
For $s\ge0$, the ordered covariance is
$R(s)=\E[\eta_{t+s}\eta_t^T]=Ge^{-Ks}\Sigma G^T$.
The covariance of $\int_0^t\eta_s\,ds$ and its asymptotic rate are
\begin{align}
 C_t&=G(J_t\Sigma+\Sigma J_t^T)G^T,
 &J_t&=tK^{-1}-K^{-2}(I-e^{-Kt}),\label{eq:qlm-integrated}\\
 Q_{\rm eff}&=G(K^{-1}\Sigma+\Sigma K^{-T})G^T
             =GK^{-1}BB^TK^{-T}G^T\succeq0.\label{eq:qlm-qeff}
\end{align}
If $\|e^{-Ks}\|\le M_K e^{-as}$ for $a>0$, then
\begin{equation}\label{eq:qlm-ou-error}
 \|C_t-tQ_{\rm eff}\|
 \le \frac{2\|G\|^2\|\Sigma\|M_K}{a^2}(1-e^{-at}).
\end{equation}
\end{proposition}
\begin{proof}
The variation-of-constants formula and independence of future
increments give the expression for $R(s)$. Integrating over the two
triangles of $[0,t]^2$ yields
\[
 C_t=\int_0^t(t-s)\{R(s)+R(s)^T\}\,ds .
\]
Since $K$ is invertible,
$\int_0^t(t-s)e^{-Ks}\,ds=tK^{-1}-K^{-2}(I-e^{-Kt})$.
Integration to infinity gives the first expression for $Q_{\rm eff}$.
Multiplication of the Lyapunov equation on the left by $K^{-1}$ and
on the right by $K^{-T}$ gives the second expression and positivity.
Writing $S(s)=R(s)+R(s)^T$, the difference is
\[
 C_t-tQ_{\rm eff}
 =-\int_0^t sS(s)\,ds-t\int_t^\infty S(s)\,ds.
\]
Its norm is at most $2\|G\|^2\|\Sigma\|M_K$ times
$\int_0^t se^{-as}\,ds+t\int_t^\infty e^{-as}\,ds
=(1-e^{-at})/a^2$. This proves the estimate without assuming that
$K$ is symmetric or normal.
\end{proof}

For mutually commuting bounded Hermitian $H,A_1,\ldots,A_m$, take
the prescribed classical random Hamiltonian
$H+\hbar\sum_\alpha\eta_\alpha(t)A_\alpha$.
If $d_\alpha$ is the eigenvalue difference of $A_\alpha$ between two
joint eigenvectors, Gaussian averaging gives the exact coherence
factor $\exp(-d^TC_td/2)$, apart from the deterministic phase.
The white approximation replaces $C_t$ by $tQ_{\rm eff}$, with
absolute exponent error at most
$\|d\|^2\|C_t-tQ_{\rm eff}\|/2$.
Thus the covariance determines commuting dephasing with a quantitative
error. It does not determine a localizing individual state law.
For noncommuting operators, time ordering prevents this scalar
Gaussian formula from being used without further analysis.

For example, the scalar stationary equation
$d\eta=-\eta\,dt/\tau+\sqrt{\lambda}\,dW/\tau$ gives
\begin{equation}\label{eq:qlm-scalar-ou}
 R(s)=\frac{\lambda}{2\tau}e^{-|s|/\tau},\qquad
 S(\omega)=\frac{\lambda}{1+\omega^2\tau^2},\qquad
 C_t=\lambda\{t-\tau(1-e^{-t/\tau})\}.
\end{equation}
Here $S(\omega)=\int_\R e^{-i\omega s}R(s)\,ds$ is a two-sided
angular-frequency spectrum. At fixed $\lambda$, the white covariance
error is at most $\lambda\tau$; at fixed stationary variance, changing
$\tau$ changes $\lambda=2\tau R(0)$. A variance alone is therefore
insufficient to identify the effective white intensity. The matrices
$K,B,G$, and the physical coupling scales absorbed into $G$, must be
derived or calibrated. Assigning their names does not predict their
values or establish a continuum limit.

\subsection{Mass geometry and energy production}
\label{subsec:qlm-geometry}

The density-matrix kernel makes amplification precise. Let $q,q'$
be configurations. Since each $A_x$ acts by multiplication, the
dissipator alone gives
\begin{equation}\label{eq:qlm-gamma}
 (\mathcal D\rho)(q,q')=-\Gamma(q,q')\rho(q,q'),\qquad
 \Gamma(q,q')=\frac{\lambda}{2}
             \int|A_x(q)-A_x(q')|^2\,dx .
\end{equation}
This statement concerns coherence. It is valid independently of a
choice of stochastic unravelling.

\begin{proposition}[Geometry-dependent coherence decay]
\label{prop:qlm-geometry}
For a point mass $m$ whose two positions differ by $d$,
\[
 \Gamma(d)=\lambda(m/m_0)^2(1-e^{-|d|^2/(4r^2)}).
\]
For a rigid integrable mass density $\mu$ and its translation by $d$,
with $\widetilde\mu(k)=\int e^{-ik\cdot x}\mu(x)\,dx$,
\begin{equation}\label{eq:qlm-fourier}
 \Gamma(d)=\frac{\lambda r^3}{\pi^{3/2}m_0^2}
 \int_{\R^3}e^{-r^2|k|^2}|\widetilde\mu(k)|^2
                       (1-\cos(k\cdot d))\,dk .
\end{equation}
In particular, for
$\mu(x)=M(2\pi R^2)^{-3/2}e^{-|x|^2/(2R^2)}$,
\begin{equation}\label{eq:qlm-gaussian}
 \Gamma(d)=\lambda(M/m_0)^2
 \left(\frac{r^2}{r^2+R^2}\right)^{3/2}
 \left(1-e^{-|d|^2/[4(r^2+R^2)]}\right).
\end{equation}
\end{proposition}
\begin{proof}
Completing the square in the Gaussian integral gives
$\int g_r(x-a)g_r(x-b)\,dx=e^{-|a-b|^2/(4r^2)}$.
Substitution in \eqref{eq:qlm-gamma} proves the point formula and,
by summing weighted pairs, the finite-particle formula.
For a rigid density, $A=m_0^{-1}g_r*\mu$. Under the stated Fourier
convention,
$|\widetilde g_r(k)|^2=8\pi^{3/2}r^3e^{-r^2|k|^2}$.
Parseval's factor $(2\pi)^{-3}$ and
$|1-e^{-ik\cdot d}|^2=2(1-\cos(k\cdot d))$
give \eqref{eq:qlm-fourier}. Finally,
$\widetilde\mu(k)=Me^{-R^2|k|^2/2}$ and
\[
 \int e^{-s^2|k|^2}\cos(k\cdot d)\,dk
 =\pi^{3/2}s^{-3}e^{-|d|^2/(4s^2)}
\]
with $s^2=r^2+R^2$ give \eqref{eq:qlm-gaussian}.
\end{proof}

There is no universal mass threshold in these formulas: body size,
separation, observation time and intensity all matter. For
$s=\sqrt{r^2+R^2}$, differentiation gives the useful uniform bound
\begin{equation}\label{eq:qlm-packet-error}
 |\nabla_d\Gamma(d)|
 \le \lambda(M/m_0)^2(r^2/s^2)^{3/2}/(\sqrt{2e}\,s).
\end{equation}
Indeed, the maximum of $z e^{-z^2/(4s^2)}/(2s^2)$ is attained at
$z=\sqrt2s$. If two rigid-body centre packets are each supported
within radius $\zeta$ of their nominal centres, the pointwise rate
differs from its nominal value by at most $2\zeta$ times this bound.
Packet tails and kinetic spreading require separate estimates.
Consequently a two-sector reduction cannot silently be promoted to
a theorem for arbitrary moving continuous-position states.

\begin{proposition}[Microscopic and centre-of-mass heating]
\label{prop:qlm-heating}
Let $H=\sum_jp_j^2/(2m_j)+V(q)$, with a position-dependent potential
commuting with every $A_x$. On a common core, and for states for which
the energy trace and the following interchange are justified,
\begin{equation}\label{eq:qlm-heating}
 \frac{d}{dt}\E H\bigg|_{\mathcal D}
 =\frac{\lambda\hbar^2}{2}\sum_j\frac1{m_j}
                    \int|\nabla_j A_x|^2\,dx
 =\frac{3\lambda\hbar^2}{4m_0^2r^2}\sum_jm_j .
\end{equation}
For the separate rigid Gaussian centre-of-mass model, the heating of
$P^2/(2M)$ is
\begin{equation}\label{eq:qlm-com-heating}
 \frac{3\lambda\hbar^2M}{4m_0^2r^2}
       \left(\frac{r^2}{r^2+R^2}\right)^{5/2}.
\end{equation}
\end{proposition}
\begin{proof}
For smooth real multiplication by $f$, the product rule gives
$[f,[f,p_j^2/(2m_j)]]=-\hbar^2|\nabla_jf|^2/m_j$.
Apply the adjoint of \eqref{eq:qlm-generator} to $H$.
Since $\nabla_jA_x=-(m_j/m_0)\nabla g_r(x-q_j)$ and
$\int|\nabla g_r|^2\,dx=3/(2r^2)$, the microscopic identity follows.
One may first use smooth finite-energy states on the common core,
then extend when the energy and trace limits are controlled.
For a rigid body, Parseval gives instead
\[
 \int|\nabla_Q A_x|^2\,dx
 =\frac{3M^2r^3}{2m_0^2(r^2+R^2)^{5/2}}.
\]
Multiplication by $\lambda\hbar^2/(2M)$ proves
\eqref{eq:qlm-com-heating}.
\end{proof}

The two energy rates refer to different retained degrees of freedom.
Replacing the microscopic total by the centre-of-mass rate would omit
internal energy production. Pure white localization produces energy;
it does not by itself provide finite-temperature equilibrium.
A closed system--reservoir realization needs a compensating reservoir
budget, and a thermal stationary state generally also requires
dissipation satisfying an appropriate fluctuation relation.

\subsection{Which individual process is selected?}
\label{subsec:qlm-individual}

The distinction between a reservoir spectrum and an individual record
can be expressed without choosing an interpretation. For a Hermitian
channel $L=\sqrt{\kappa}A$, efficient homodyne monitoring at phase
$\theta$ gives the conditional equation
\begin{equation}\label{eq:qlm-quadrature}
 d\rho=\mathcal L\rho\,dt+\mathcal H[e^{-i\theta}L]\rho\,dW,\qquad
 \mathcal H[C]\rho=C\rho+\rho C^\dagger
          -\Tr[(C+C^\dagger)\rho]\rho .
\end{equation}
The unconditioned generator contains the same $\mathcal D[L]$ for
every phase \cite{WisemanMilburn2009}. At $\theta=0$ the stochastic
term carries information about $A$ and yields the localizing update
for a pure initial state. At $\theta=\pi/2$ it is $-i[L,\rho]$,
which yields a random-unitary trajectory. Both have the same mean
evolution. A detector with efficiency $\eta_{\rm det}<1$ multiplies
the innovation by $\sqrt{\eta_{\rm det}}$, while retaining the full
dissipator; the conditional state is generally mixed.

A measured quadrature therefore selects a conditional law
operationally. A universal unobserved objective law requires a further
physical selection principle. Neither a positive covariance nor the
identification of $A_x$ proves that the latter law is realized in
nature. This is the same nonuniqueness demonstrated in
Proposition~\ref{prop:qfr-unravelling}.

There is also a specific obstacle to a naive colored extension.
Replace $dW$ in \eqref{eq:qfr-sse} by $\eta_t\,dt$, leaving its drift
unchanged. At a normalized state ordinary differentiation then gives
\begin{equation}\label{eq:qlm-colored-norm}
 \frac{d}{dt}\|\psi\|^2=-\kappa
          \langle(A-\langle A\rangle)^2\rangle .
\end{equation}
The stochastic first-order norm term is zero, but the compensating
It\^o quadratic variation is absent because $\int\eta_t\,dt$ has
finite variation on bounded intervals. Thus this substituted equation
fails even to preserve normalization unless the variance vanishes.
A colored conditional or objective equation needs its own likelihood,
normalization and memory construction. The exact classical dephasing
calculation in \eqref{eq:qlm-integrated} does not supply that construction.

\subsection{One parameter set, amplification and published constraints}
\label{subsec:qlm-comparison}

To compare the calculations on one declared scale, set
\[
 \lambda=10^{-16}\,\mathrm{s}^{-1},\quad r=10^{-7}\,\mathrm m,\quad
 R=2\,10^{-8}\,\mathrm m,\quad M=10^9m_0,\quad |d|=10^{-6}\,\mathrm m,
\]
where $m_0=1.67492750056\,10^{-27}\,\mathrm{kg}$ is the neutron mass.
These are supplied synthetic inputs. With $s^2=1.04\,10^{-14}\,\mathrm{m}^2$,
\[
 \Gamma=10^2(1.04)^{-3/2}(1-e^{-25/1.04})
        =94.28660343\,\mathrm{s}^{-1}.
\]
Consequently $t_{0.01}=\log(100)/\Gamma=0.04884225350\,\mathrm s$.
If one additionally adopts the localizing law on two static sectors,
the unresolved-record estimate of Section~\ref{subsec:qfr-finite-time}
becomes
\begin{equation}\label{eq:qlm-two-sector}
 \Prob\{\varepsilon\le p_t\le1-\varepsilon\}
 \le\min\left\{1,\frac{q_0}
 {\varepsilon(1-\varepsilon)(1+8\Gamma q_0t)}\right\},
 \qquad q_0=p_0(1-p_0).
\end{equation}
The relation is $\kappa\Delta^2=2\Gamma$.
For several commuting monitored channels, the same two-sector
calculation uses the sum of their squared eigenvalue differences.
With $p_0=1/2$, $\varepsilon=0.05$ and $t=1\,\mathrm s$, the upper
bound is $0.02776319493$. It is not an observed collapse probability.

Table~\ref{tab:qlm-benchmark} gives the localization and heating observables obtained from the same declared parameters.

\begin{table}[tbp]
\centering
\caption{Synthetic common-parameter localization example. Energy rates
are different observables; published upper limits are conditional on
the cited white-CSL emission or force-noise model.}
\label{tab:qlm-benchmark}
\small
\begin{tabular}{@{}p{0.60\linewidth}r@{}}
\toprule
Quantity & Value\\
\midrule
Coherence-decay rate $\Gamma$ ($\mathrm{s}^{-1}$)&$9.428660343\,10^1$\\
Time to one-percent visibility ($\mathrm s$)&$4.884225350\,10^{-2}$\\
Two-sector unresolved upper bound at $1\,\mathrm s$&$2.776319493\,10^{-2}$\\
Total microscopic heating per mass ($\mathrm{W\,kg^{-1}}$)&$2.973182439\,10^{-17}$\\
Total microscopic heating ($\mathrm W$)&$4.979865031\,10^{-35}$\\
Rigid centre-of-mass heating ($\mathrm W$)&$4.514755378\,10^{-35}$\\
Majorana electron-only upper rate ($\mathrm{s}^{-1}$)&$1.74\,10^{-13}$\\
Majorana electron+nucleus upper rate ($\mathrm{s}^{-1}$)&$4.94\,10^{-15}$\\
LISA 2016 envelope upper rate ($\mathrm{s}^{-1}$)&$3.033451635\,10^{-8}$\\
\bottomrule
\end{tabular}
\end{table}

The Majorana analysis uses a $37.5\,\mathrm{kg\,yr}$ exposure and
the $19$--$100\,\mathrm{keV}$ interval \cite{Arnquist2022}.
Its reported 95-percent confidence bounds are
\begin{align*}
 \frac{\lambda}{r^2}&<(17.4\pm0.5)\,\mathrm{s}^{-1}\mathrm{m}^{-2}
 &&\text{(electrons only)},\\
 \frac{\lambda}{r^2}&<(0.494\pm0.015)\,\mathrm{s}^{-1}\mathrm{m}^{-2}
 &&\text{(electrons and nuclei)}.
\end{align*}
The quoted spreads describe systematic uncertainties, not independent
Gaussian posterior errors. Multiplying by $r^2=10^{-14}\,\mathrm m^2$
gives the two table entries. The published erratum
\cite{Arnquist2023} changes the Diosi--Penrose cutoff constraint and
explicitly leaves these CSL limits unchanged.

For comparison with the early LISA Pathfinder analysis
\cite{Carlesso2016}, put $L_b=0.046\,\mathrm m$,
$m_b=1.928\,\mathrm{kg}$ and $a_b=0.376\,\mathrm m$. Define
\[
 x_b=\frac{L_b}{2r},\quad u=1-e^{-x_b^2},\quad
 f_{\rm corr}=\tfrac12\left\{
 e^{-(a_b+L_b)^2/(4r^2)}+e^{-(a_b-L_b)^2/(4r^2)}
 -2e^{-a_b^2/(4r^2)}\right\}.
\]
For $F_{\rm rel}=(F_1-F_2)/2$, the cited two-sided white force
spectrum is
\begin{equation}\label{eq:qlm-lisa}
 \frac{S_{FF}^{(2)}}{\lambda}
 =\frac{16\hbar^2m_b^2}{L_b^2m_0^2}
  \left(\frac r{L_b}\right)^4
  (u+f_{\rm corr})[u-\sqrt\pi x_b\operatorname{erf}(x_b)]^2 .
\end{equation}
At positive frequency the one-sided relative acceleration spectrum is
$S_{aa}^{(1)}=8S_{FF}^{(2)}/m_b^2$: a factor two converts the spectrum,
and a factor $4/m_b^2$ converts relative force to relative acceleration.
Comparing with $2.7\,10^{-29}\,\mathrm{m^2\,s^{-4}\,Hz^{-1}}$ gives
the final table entry. This is the cited 2016 noise envelope, rather
than a claim about the strongest current experimental limit.

Figure~\ref{fig:qlm-physical} relates the noise correlation time and the specimen geometry to the two physical comparisons.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{collapse_physical_matching.pdf}
\caption{Calculated physical matching for declared conditional models.
(A) Integrated OU exposure compared with its white approximation.
(B) Distinct geometry factors for long-separation coherence and rigid
centre-of-mass heating. (C) Selected published white-CSL constraints,
with the supplied parameter point marked; X-ray curves retain the
emission assumptions of \cite{Arnquist2022}.
(D) Ideal two-sector visibility and the finite-time unresolved-record
bound under the additional localizing record law. Panels A, B and D
are synthetic calculations; panel C combines published limits with
calculated parameter conversions. No panel is a new observation.}
\label{fig:qlm-physical}
\end{figure}

The chosen intensity is about $0.02024$ of the stated
electron+nucleus upper bound and $3.30\,10^{-9}$ of the early LISA
envelope. It is therefore not excluded by these two selected
comparisons under their hypotheses. This conclusion neither confirms
objective localization nor establishes compatibility with every
experiment. In particular, a finite-$\tau$ spectrum suppresses
different frequency bands by different amounts. White X-ray limits
cannot be transferred to that spectrum without a colored radiative
response calculation. A reservoir cutoff selected after inspecting
the exclusions would also be an additional fitted choice.

The computations compare a nonnormal two-dimensional OU covariance
with direct time quadrature, finite mass configurations with spatial
quadrature, Gaussian-body factors with radial Fourier integration,
and kinetic heating with an independent smooth spectral calculation.
Their purpose is to check normalizations and coefficients in the
conditional formulas. Connecting the same coefficients to the mother
dynamics, fixing the individual process physically, and testing an
unfitted observation remain distinct steps.

\subsection{Phase, contextuality, causal locality and ultraviolet limits}
\label{subsec:qfr-boundaries}

The scope of a positive stochastic representation is especially clear
in a finite hopping model. Write
$H_{ij}=-J_{ij}e^{iA_{ij}}$, where $J_{ij}>0$ and
$A_{ji}=-A_{ij}$. A change of basis phase shifts $A_{ij}$ by a vertex
difference, but the loop phase
$\Phi_C=\sum_{(i,j)\in C}A_{ij}\pmod{2\pi}$ is unchanged. A nonzero
loop phase cannot be removed while making every off-diagonal entry
real and nonpositive. For a uniform three-site ring, the eigenvalue set
is $\{-2J\cos[(2\pi k+\Phi_C)/3]:k=0,1,2\}$. These are standard
phase-sensitive quantum predictions. A mother-model explanation must
fix the gauge connection, charge, boundary sector and physical clock
that determine the phase, rather than inserting a fitted phase afterward.

Likewise, $|+\rangle$ and $|-\rangle$ have the same configuration
diagonal but opposite $X$ means. One invariant density cannot select
their phase or a wave-function ontology. The Pusey--Barrett--Rudolph
result constrains ontological overlap under premises including
preparation independence \cite{Pusey2012}; it does not identify the
wave function with an ordinary three-dimensional classical field.
Kochen--Specker excludes global noncontextual sharp-observable value
assignments respecting functional relations in dimension at least three
\cite{KochenSpecker1967}. A proposed underlying model must state its
preparation, composition and contextuality assumptions explicitly.

Bell-local factorization with measurement independence still implies
the CHSH bound for an arbitrarily detailed classical hidden path.
Changing a drift or control cost without changing those hypotheses
cannot evade it. By contrast, complete local quantum instruments obey
Theorem~\ref{thm:no-signalling}. For spacelike operations, locality of
the Kraus operators or an appropriate algebraic replacement is needed
to prove order independence. An arbitrary global linear master equation
is not automatically a relativistically causal model. A proposed
stochastic extension must establish its own composite-system and
localization properties.

The ultraviolet problem is separate. Regulated Hamiltonians and
renormalized effective QED can have well-defined, precise predictions;
divergences of unrenormalized expressions or an asymptotic perturbation
series do not negate those predictions. A nonperturbative interacting
four-dimensional continuum construction would require regulator-uniform
estimates, the appropriate Ward identities, positivity and causal
observable limits. The one-coordinate convergence theorem above does
not supply those field-theory requirements.

Photon localization also differs from massive nonrelativistic position.
Under the usual Newton--Wigner localization requirements, a physical
massless helicity-one photon does not have the same position construction
\cite{NewtonWigner1949}. This does not remove probabilities for photon
measurements. Section~\ref{subsec:optics12-detection} specifies
detector-dependent normally ordered correlations, following
\cite{Glauber1963}. A finite-duration click probability needs a
normalized instrument including no-click events; an unnormalized
intensity is not itself a position probability density.

\subsection{Physical equivalence and the value of a reconstruction}
\label{subsec:qfr-physical-equivalence}

Agreement of one spectrum or interference curve is weaker than
equivalence of physical models. In a fixed finite nongravitating
experiment with the same clock, a sufficient operational equivalence is
a unitary map $U$ satisfying
\[
 \rho'_0=U\rho_0U^\dagger,\qquad
 H'=UHU^\dagger+E_0I,\qquad
 \mathcal I'_a(U\rho U^\dagger)=U\mathcal I_a(\rho)U^\dagger
\]
for every available instrument. Unitary evolution intertwines up to an
irrelevant global phase, and induction over a measurement sequence
shows equality of all joint record probabilities. Matching the
Hamiltonian alone leaves preparation and instrument ambiguities. The
constant energy shift in this finite operational statement is not a
claim that gravitational coupling to vacuum energy is immaterial.

If a reconstruction is equivalent in this full sense, its value must be
identified elsewhere: an existence theorem, a sharper stability or
prediction bound, a transparent classification of admissible models, or
a demonstrated computational advantage. A speed or accuracy advantage
requires a benchmark at the same error tolerance and physical inputs.
No such general performance advantage follows solely from introducing
a stochastic representation. Likewise, reproducing a familiar fringe
is a consistency check rather than evidence for a distinct microscopic
origin.

A restrictive physical branch can nevertheless be informative within
standard quantum mechanics. If independently fixed mother parameters
tie several Hamiltonian, bath or detector coefficients together, the
restricted branch may predict an unmeasured channel that a more flexible
effective model leaves free. This is a test of the restriction, not
necessarily a correction to the quantum probability law. Its evidential
strength depends on distinguishing alternative restrictions after the
same calibration and uncertainty treatment.

The present finite results provide constructions, bounds and explicit
ambiguities under stated quantum inputs. A claim that stochastic
dynamics explains individual outcomes additionally requires a selected
physical state law and tests of its independently fixed coefficients.
Agreement between equivalent finite representations does not supply
that selection.

\subsection{A feasible sequence of physical tests}

The finite constructions suggest a concrete experimental order. First
calibrate a Hamiltonian, physical time and pointer interaction, then use
sequential measurements to test the predicted disturbance. Next use
thermal and noise spectroscopy to constrain a common bath and predict
an unfitted coherence sequence or response. The feasible target intervals
and Theorem~\ref{thm:qoc-record-error} determine whether the competing
models can actually be separated at the available precision.

An objective localization extension requires a further test: the same
independently fixed covariance must account for spatial coherence,
amplification and energy production. Preparation, environmental noise,
spatial separation, observation duration and detector sensitivity must
be varied or constrained independently. A favourable fit obtained by
separately retuning each channel cannot establish the proposed common
origin. These experiments test specified physical restrictions; their
interpretation does not require claiming that all quantum foundational
questions have already been resolved.

\section{Joint identification of clock uncertainty and measurement disturbance}
\label{sec:qci-identification}

A physical clock determines how long an apparatus interacts with its
input. An uncertain duration therefore changes the instrument, even when
the interaction Hamiltonian is known. We now connect the apparatus of
Section~\ref{subsec:qoc-apparatus} to a finite clock calibration and show
which two observations distinguish timing uncertainty from an additional
state rotation. This is a consequence of a specified quantum realization;
it also supplies an observation map against which a proposed realization
of the mother model can be tested.

\subsection{The duration law and the measured response}

Keep $0<\eta<1$, $T_A>0$ and the angles in
\eqref{eq:qoc-apparatus-hamiltonian} fixed, and write
$\omega_j=\theta_j/T_A$. The actual interaction time $t$ is uniform on
$[T_A-\delta,T_A+\delta]$, with $0\le\delta<T_A$; at $\delta=0$ the
law is a point mass. This law is independent of the prepared system and
is common to all candidate instruments. The apparatus is isolated during
the interaction, and the subsequent readout and rotation are ideal until
their errors are introduced below. The Kraus operators at a given time are
\begin{equation}\label{eq:qci-time-kraus}
 K_0(t)=\diag(\cos\omega_0t,\cos\omega_1t),\qquad
 K_1(t)=\diag(\sin\omega_0t,\sin\omega_1t).
\end{equation}
Their squared effects sum to $I$ at every time. The pointer labels $0,1$
here correspond to the labels $+,-$ in \eqref{eq:qoc-kraus}.
The averaged operation is
$\mathcal J_s(\rho)=\E[K_s(t)\rho K_s(t)^\dagger]$.
It is completely positive and $\sum_s\mathcal J_s$ preserves trace.
Averaging is appropriate for a classical duration record. It also follows
from an independent clock with orthogonal duration labels controlling the
unitary when that label is discarded. Arbitrary conditioning on a coherent
clock requires a separate calculation and is not represented by this
mixture without further assumptions.

After either pointer outcome, apply $V_\phi=\exp(-\ii\phi X/2)$.
The resulting instrument is
$\mathcal J_s^\phi(\rho)=V_\phi\mathcal J_s(\rho)V_\phi^\dagger$.
Its effects are independent of $\phi$, for every input state. Prepare
$\rho_x=(I+X)/2$ and perform a second projective measurement, either of
$Z$ or of $Y$, on separate ensembles. For its outcome $b_B\in\{-1,1\}$,
define the joint moment $M_B=\E[\mathbf1_{\{s=0\}}b_B]$. This uses all
trials and requires no division by a postselection frequency.

\begin{proposition}[Exact response with a finite clock width]
\label{prop:qci-response}
With $\operatorname{sinc}x=\sin(x)/x$ and $\operatorname{sinc}0=1$,
\begin{equation}\label{eq:qci-response}
 M_Z=D_\delta\cos\phi,\qquad M_Y=-D_\delta\sin\phi,\qquad
 D_\delta=\frac\eta4\sum_{j=0}^1\operatorname{sinc}(2\omega_j\delta)>0.
\end{equation}
Moreover,
\begin{equation}\label{eq:qci-quadratic}
 0\le\frac\eta2-D_\delta
 \le\frac\eta6(\omega_0^2+\omega_1^2)\delta^2.
\end{equation}
\end{proposition}
\begin{proof}
Put $c_j(t)=\cos\omega_jt$. Before the rotation, the unnormalized
pointer-zero state is the real matrix
\begin{equation}\label{eq:qci-state}
 R_0=\frac12\begin{pmatrix}\E c_0^2&\E c_0c_1\\
                         \E c_0c_1&\E c_1^2\end{pmatrix},\qquad
 \E c_j^2=\frac{1+\cos(2\theta_j)\operatorname{sinc}(2\omega_j\delta)}2.
\end{equation}
Its $Z$ moment is $D_\delta=(\E c_0^2-\E c_1^2)/2$ because
$\cos2\theta_0=\eta$ and $\cos2\theta_1=-\eta$.
Its $Y$ moment vanishes. Matrix multiplication gives
$V_\phi ZV_\phi^\dagger=Z\cos\phi-Y\sin\phi$, proving the two
moment formulas. Since $0<2\omega_j\delta<\pi$ for $\delta>0$,
both sinc terms are positive. Finally,
$\operatorname{sinc}x=\int_0^1\cos(xs)\,\dd s$ and
$0\le1-\cos y\le y^2/2$ give
$0\le1-\operatorname{sinc}x\le x^2/6$ and hence
\eqref{eq:qci-quadratic}.
\end{proof}

\subsection{Recovering two parameters with a quantitative inverse}

When $\eta$ and $T_A$ are independently fixed, the length of the vector
$(M_Z,-M_Y)$ determines the clock width, whereas its direction determines
the disturbance angle. This separation fails if additional unknown
couplings or readout channels are admitted without calibration. To state
its stability precisely, choose $0<\delta_{\max}<T_A$, put $v=\delta^2$,
and define
\begin{equation}\label{eq:qci-inverse-constants}
 F(v)=D_{\sqrt v},\qquad B=\frac\eta6\sum_{j=0}^1\omega_j^2,
 \qquad A=B\operatorname{sinc}(2\omega_1\delta_{\max})>0.
\end{equation}
Here $\omega_1>\omega_0$. $D$, $M_Z$ and $M_Y$ are dimensionless;
$v$ has units of time squared, and $A,B$ have inverse time-squared units.

\begin{proposition}[Joint identification and stability]
\label{prop:qci-inverse}
On $0\le v\le\delta_{\max}^2$, the two moments determine $v$ uniquely
and $\phi$ modulo $2\pi$. For $0\le v_1\le v_2\le\delta_{\max}^2$,
\begin{equation}\label{eq:qci-inverse-slope}
 A(v_2-v_1)\le F(v_1)-F(v_2)\le B(v_2-v_1).
\end{equation}
Suppose an observed vector $\widehat m$ satisfies
$\|\widehat m-(M_Z,-M_Y)\|_2\le\epsilon$. Project
$\|\widehat m\|_2$ onto $[F(\delta_{\max}^2),F(0)]$, and let
$\widehat v$ be its unique inverse under $F$. Then
\begin{equation}\label{eq:qci-inverse-error}
 |\widehat v-v|\le\epsilon/A,
 \qquad
 \left\|\frac{\widehat m}{\|\widehat m\|_2}
              -(\cos\phi,\sin\phi)\right\|_2
 \le\frac{2\epsilon}{D_\delta}\quad(\epsilon<D_\delta).
\end{equation}
\end{proposition}
\begin{proof}
Set $L=2\omega_1\delta_{\max}<\pi$. For $a\ge0$, the function
$g_a(v)=\cos(a\sqrt v)$ is continuous at $v=0$ and satisfies
$g_a'(v)=-(a^2/2)\operatorname{sinc}(a\sqrt v)$ for $v>0$.
On $[0,L]$, sinc lies between $\operatorname{sinc}L$ and $1$.
Indeed, $\sin x-x\cos x$ has derivative $x\sin x>0$ on $(0,\pi)$,
so sinc decreases there, with its continuous value $1$ at zero.
The mean value theorem, applied on the interior of $[v_1,v_2]$, gives
\[
 \frac{a^2}{2}\operatorname{sinc}L\,(v_2-v_1)
 \le g_a(v_1)-g_a(v_2)\le\frac{a^2}{2}(v_2-v_1)
 \quad\text{if }a\sqrt{v_2}\le L.
\]
This includes $v_1=0$ by continuity; no derivative of $\sqrt v$ at zero
is used. Take $a=2\omega_js$, integrate over $0\le s\le1$, and use
$\operatorname{sinc}x=\int_0^1\cos(xs)\,\dd s$ and
$\int_0^1s^2\,\dd s=1/3$. Multiplication by $\eta/4$ and summation
give \eqref{eq:qci-inverse-slope}, including both endpoints.
Equivalently, for $v>0$, dominated differentiation gives
\begin{equation}\label{eq:qci-derivative}
 -F'(v)=\frac\eta2\sum_{j=0}^1\omega_j^2
       \int_0^1s^2\operatorname{sinc}(2\omega_j\sqrt v\,s)\,\dd s.
\end{equation}
The same formula holds for the right derivative at zero: the scalar
difference quotients tend to $-a^2/2$ and are bounded in absolute value
by $a^2/2$, an integrable bound in $s$. Thus $A\le-F'\le B$ also
holds in this one-sided sense.
Since $D_\delta>0$, the vector length recovers $F(v)$ and its unit
direction recovers $(\cos\phi,\sin\phi)$. The reverse triangle
inequality bounds the radius error by $\epsilon$. Projection onto the
displayed interval cannot increase its distance from the true radius,
so the lower slope bound proves the first error estimate. For the second,
add and subtract $\widehat m/D_\delta$ and use
$|\|\widehat m\|_2-D_\delta|\le\epsilon$.
\end{proof}

The variance of the uniform duration is $v/3$, so the proposition also
controls its estimation. Estimating $\delta$ directly has weaker
stability at $\delta=0$: the uniform implication is
$|\widehat\delta-\delta|\le\sqrt{\epsilon/A}$, whereas $v$ obeys a
linear error bound. For a general unknown duration law the two moments
identify only this response amplitude and angle. They cannot determine
the complete duration distribution.

\subsection{Readout errors, finite samples and omitted dynamics}

The choices $\phi=0$ and $\phi=\pi$ are the two instruments in
Proposition~\ref{prop:qoc-sequential}, up to an irrelevant phase.
Let independent symmetric bit flips affect the pointer and final $Z$
readout with known probabilities $e_A,e_Z<1/2$. These errors are also
independent of the duration, state and outcomes. If $p$ and $q$ denote the
two probabilities of the recorded joint event $(s=0,Z=+1)$, then
\begin{equation}\label{eq:qci-readout-gap}
 \Delta_{\rm obs}=p-q=(1-2e_A)(1-2e_Z)D_\delta>0.
\end{equation}
Indeed, the true pointer-one $Z$ moment is $-D_\delta$, since
$\sin^2\omega_0t-\sin^2\omega_1t=-(c_0^2-c_1^2)$.
A pointer flip multiplies the selected moment by $1-2e_A$; the final
flip supplies the other factor. The same reasoning applies separately
to $Y$, using its own calibrated readout error. It does not cover arbitrary
detector loss or state-dependent misclassification.

For $n$ independent trials, compare the empirical joint-event frequency
with $(p+q)/2$. Hoeffding's inequality \cite{Hoeffding1963} gives the
following sufficient, generally nonoptimal, sample size for probability
of error at most $\beta$ under either of the two fixed candidates:
\begin{equation}\label{eq:qci-sample}
 \Prob(\text{incorrect choice})\le\exp(-n\Delta_{\rm obs}^2/2),
 \qquad n\ge\frac{2\log(1/\beta)}{\Delta_{\rm obs}^2}.
\end{equation}
This is a test between two specified devices. When the same records are
used to fit the unknown duration, this simple-hypothesis bound cannot be
reused without accounting for that estimation. For joint inversion,
instead take $n$ independent trials for each of $Z,Y$ with ideal readout.
The moments are means of variables in $[-1,1]$. A union bound gives
$\|\widehat m-m\|_2\le\sqrt{2}\,u$ with probability at least $1-\beta$
when $n\ge2\log(4/\beta)/u^2$; insert this radius in
\eqref{eq:qci-inverse-error}. Calibrated readout corrections increase
the corresponding component error bounds by their inverse attenuation
factors.

An omitted system Hamiltonian can be included without assuming that
noncommuting evolutions factorize. Let $h=\|H_S\|$ in operator norm and
$U(t)=e^{-\ii(H_{SA}+H_S\otimes I)t/\hbar}$. Duhamel's identity gives
$\|U(t)-e^{-\ii H_{SA}t/\hbar}\|\le th/\hbar$. For a normalized
input, the output trace-norm difference is at most $2th/\hbar$.
Partial readout and averaging cannot increase distinguishability;
hence the total variation distance of the joint outcome distributions
is bounded by $r=(T_A+\delta)h/\hbar$. In particular each candidate
event probability changes by at most $r$. Their certified gap is then
at least $\Delta_{\rm obs}-2r$. If this is positive, the same nominal
midpoint rule obeys \eqref{eq:qci-sample} with that smaller gap.
Additional uniform calibration error bounds enter in the same way.

\begin{table}[htbp]
\centering
\caption{Synthetic instrument comparison with $\eta=0.6$, $e_A=0.02$,
$e_Z=0.03$ and $\beta=0.01$. The last column is the sufficient number
of independent trials for the fixed-candidate test; $H_S=0$.}
\label{tab:qci-results}
\begin{tabular}{@{}rrrr@{}}\toprule
$\delta/T_A$ & $D_\delta$ & $\Delta_{\rm obs}$ & $n$\\\midrule
0.0 & 0.30000000 & 0.27072000 & 126 \\
0.1 & 0.29856235 & 0.26942266 & 127 \\
0.3 & 0.28728161 & 0.25924293 & 138 \\
0.6 & 0.25198683 & 0.22739292 & 179 \\
0.9 & 0.20184697 & 0.18214671 & 278 \\
\bottomrule\end{tabular}
\end{table}

Table~\ref{tab:qci-results} and Figure~\ref{fig:qci-results} use a declared
finite apparatus, not measured data. Independent quadrature of the full
four-dimensional propagator agrees with the analytic state averages
within $5.0\times10^{-16}$ over four strengths and five duration widths;
five angles at each pair give 100 moment comparisons. These floating-point
comparisons support the implementation; the bounds follow from the
displayed proofs. The construction makes time calibration and measurement
disturbance jointly testable within this family. Selection of this family
or of an individual collapse law from the mother dynamics remains a
distinct physical requirement.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{clock_instrument_identification.pdf}
\caption{Synthetic clock and instrument responses. Left: exact joint-event
contrast, its quadratic lower bound and the contrast after the two
specified readout errors. Right: the exact moment circle for
$\delta/T_A=0.1$, with independent samples of 20,000 trials per axis at
each of twelve angles; the right panel uses ideal readout. Its radius
identifies the duration width when $\eta,T_A$ and the uniform-law family
are fixed, while its direction identifies the disturbance angle.}
\label{fig:qci-results}
\end{figure}

\section{Scope and open completion conditions}
\label{sec:scope-conditions}

\subsection{What has been proved}

Theorem~\ref{thm:classical-chsh} is an unconditional mathematical statement
under its two displayed assumptions.  It applies to every classical use of
the regulated Gibbs--It\^o--HJB framework, regardless of shared noise or
memory.  Theorem~\ref{thm:tsirelson}, Proposition~\ref{prop:werner-thresholds},
and Theorem~\ref{thm:no-signalling} are exact finite-system quantum results.
Proposition~\ref{prop:common-line} is exact for its explicitly stated linear
shared-scalar response model.  The numerical section reproduces these
formulae at finite sample size.

Theorem~\ref{thm:ig-construction} adds a positive self-adjoint Hamiltonian
for the unchanged interacting bosonic Gibbs regulator. Its ground state,
gauge-invariant restriction, and auxiliary-time reflection form are proved
in Appendix~\ref{app:interacting-gibbs}. The solvable two-spin example
calculates an interacting coherent state and its correlations after the
noncommutative observable algebra and local Born instruments are declared.
Neither statement identifies classical measurements with quantum ones.

Section~\ref{sec:qsw-branch} adds a shared-weight interacting Hamiltonian
with positive temporal evolution and a fixed-graph internal gauge
restriction. Its temporal limit and scalar-amplitude exhaustion are
proved for the stated retained degrees of freedom. Exact endpoint
compensation, a finite-band kinetic discrepancy, and a classical
finite-time response bound quantify distinct matching errors. None of
these estimates removes a spatial gravitational regulator.

\subsection{What remains conditional}

Theorem~\ref{thm:conditional-os} becomes a construction of the present
unified field model only after its hypotheses are proved for a regulator
family belonging to that model.  Assumption~\ref{ass:completion-package}
then additionally requires the physical gauge quotient, local or relational
observable net, selected state, and measurement instruments.  The paper does
not claim that these difficult four-dimensional tasks have already been
completed.

\subsection{A quantum prediction specific to the common field model}

The singlet curve, the Werner threshold and \(2\sqrt2\) provide reference
values from quantum mechanics. To distinguish the common field model
experimentally, one needs a quantity fixed independently by its dynamics.
One possibility is the correlation
\begin{equation}\label{eq:model-derived-departure}
 E_{\rm M}(\mathbf a,\mathbf b;L,E)
 =-\mathbf a\cdot\mathbf b
 +\Delta E_{\rm M}(\mathbf a,\mathbf b;L,E),
\end{equation}
with \(\Delta E_{\rm M}\) calculated before fitting the Bell data.  The
candidate must preserve probability positivity, normalization,
no-signalling, and the relevant quantum bound, and it must include detector
inefficiency and event selection.  No such parameter-free correction is
derived here.

The shared-scalar relation \eqref{eq:cross-spectrum-ratios} is a nearer-term
conditional prediction.  It becomes numerical only after the couplings and
scalar spectrum are selected or independently measured.  A null result then
bounds the declared branch; it does not falsify every possible unification.

\subsection{Open mathematical tasks}

A constructive benchmark is provided in
Appendix~\ref{app:regulated-free-completion}: a nearest-neighbour free
scalar branch has an exact positive transfer operator, an explicit
physical Hilbert space, and a controlled free continuum limit. This
completes that specified branch. Appendix~\ref{app:interacting-gibbs}
also completes the auxiliary-time Gibbs-amplitude construction for a
specified interacting finite bosonic branch. Its explicit Gaussian
dispersion shows why auxiliary-time positivity does not replace
physical-time reconstruction.

The following are explicit completion criteria:
\begin{enumerate}[label=\arabic*.]
\item construct regulator-uniform gauge-invariant Schwinger functions;
\item prove reflection positivity rather than infer it from a positive
Boltzmann weight;
\item remove the regulator while preserving covariance, clustering, and the
Ward identities;
\item build the positive physical Hilbert space and control BRST or equivalent
cohomology;
\item define local or relational observable algebras in the presence of gauge
and gravitational constraints;
\item select the state without using the Bell outcomes to be predicted;
\item specify Born probabilities and local instruments and match them to
the actual apparatus; a derivation of the Born rule from classical control
would be a stronger, separate foundational claim;
\item compute any master-induced correction to standard correlations;
\item propagate theoretical, calibration, and finite-sample uncertainties to
the final test statistic.
\end{enumerate}
These tasks have different purposes. Regulator-uniform construction and
removal are required for a continuum quantum-field claim, not for a finite
model. A finite physical prediction still needs the stated physical time,
observable algebra, preparation, and measurement interface. None of these
tasks is required for the classical obstruction theorem itself.

\subsection{A quantitative obstruction to identifying classical and quantum Gibbs states}
\label{subsec:quantum13-covariance}

The distinction between a classical invariant density and a quantum state
can be made quantitative without invoking an interacting field limit.
Consider the positive three-coordinate stiffness
\[
 K_{\rm f}=
 \begin{pmatrix}
 2&0&-\eta_{\rm f}\\
 0&3&-0.6\eta_{\rm f}\\
 -\eta_{\rm f}&-0.6\eta_{\rm f}&5
 \end{pmatrix},\qquad
 |\eta_{\rm f}|<\sqrt{5/0.62}.
\]
It is the coupled mechanical realization of the mother programme
\cite{HuUnified2026}; its coefficients remain specified inputs.
For unit masses and temperature \(\Theta\) in energy units, its classical
Gibbs covariance is
\[
 V_{\rm cl}=\operatorname{diag}(\Theta K_{\rm f}^{-1},\Theta I).
\]
Now supply, as additional quantum data, the canonical commutators
\([q_i,p_j]=i\hbar\delta_{ij}\). A real symmetric covariance of a quantum
state must satisfy
\begin{equation}\label{eq:quantum13-uncertainty}
 V+\frac{i\hbar}{2}
 \begin{pmatrix}0&I\\-I&0\end{pmatrix}\succeq0 .
\end{equation}
For Gaussian states this condition is also sufficient
\cite{Simon2000}.

\begin{proposition}[Temperature threshold for a classical covariance]
\label{prop:quantum13-threshold}
Let \(K_{\rm f}>0\), with eigenfrequencies
\(\omega_j=\sqrt{\lambda_j(K_{\rm f})}\).
The covariance \(V_{\rm cl}\) satisfies
\eqref{eq:quantum13-uncertainty} if and only if
\[
 \Theta\geq\frac{\hbar}{2}\max_j\omega_j.
\]
Even when this inequality holds, it does not identify the classical Gibbs
density with the quantum thermal state of the same Hamiltonian.
\end{proposition}
\begin{proof}
An orthogonal diagonalization of \(K_{\rm f}\), applied to both positions
and momenta, is symplectic. In these coordinates each \(2\times2\) uncertainty
block has diagonal entries \(\Theta/\omega_j^2,\Theta\) and off-diagonal
entries \(i\hbar/2,-i\hbar/2\). Its determinant is
\(\Theta^2/\omega_j^2-\hbar^2/4\).
The diagonal entries are positive, so positivity of every block is exactly
the displayed condition. The following thermal covariance establishes the
second assertion.
\end{proof}

With the same supplied canonical algebra, the harmonic Hamiltonian can be
quantized mode by mode. The oscillator partition function gives
\(\langle n_j\rangle=(e^{\hbar\omega_j/\Theta}-1)^{-1}\), and consequently
\begin{align}
 V_{qq}^{\rm q}
 &=\frac{\hbar}{2}K_{\rm f}^{-1/2}
       \coth\!\left(\frac{\hbar K_{\rm f}^{1/2}}{2\Theta}\right),\notag\\
 V_{pp}^{\rm q}
 &=\frac{\hbar}{2}K_{\rm f}^{1/2}
       \coth\!\left(\frac{\hbar K_{\rm f}^{1/2}}{2\Theta}\right),
 \qquad V_{qp}^{\rm q}=0 .
 \label{eq:quantum13-thermal}
\end{align}
The last equality denotes the symmetrized covariance. Its symplectic
eigenvalues are
\(\frac{\hbar}{2}\coth(\hbar\omega_j/(2\Theta))\geq\hbar/2\).
At zero temperature they approach \(\hbar/2\), while the classical
covariance vanishes. For \(\hbar\omega_j/\Theta\ll1\), expansion of
\(\coth z=z^{-1}+z/3+O(z^3)\) gives
\[
 V_{qq}^{\rm q}=\Theta K_{\rm f}^{-1}
                +\frac{\hbar^2}{12\Theta}I+O(\hbar^4/\Theta^3),
 \quad
 V_{pp}^{\rm q}=\Theta I
                +\frac{\hbar^2}{12\Theta}K_{\rm f}
                +O(\hbar^4/\Theta^3),
\]
with the stiffness fixed. This is a controlled high-temperature comparison,
not a reconstruction of the canonical algebra from classical noise.

For \(\eta_{\rm f}=0.7\) and \(\hbar=1\), the classical uncertainty
threshold is \(\Theta=1.14354105\ldots\).
Figure~\ref{fig:quantum13-covariance} also shows a genuinely quantum
correlation calculation. Retain coordinate 1 and the mediator, trace out
coordinate 2, and form their \(4\times4\) principal covariance block.
Partial transposition changes the sign of the mediator momentum.
If \(\widetilde\nu_j\) are the two symplectic eigenvalues of that partially
transposed block, its logarithmic negativity is
\[
 E_{\mathcal N}=\sum_{j=1}^2
       \max\{0,-\log(2\widetilde\nu_j/\hbar)\}.
\]
This quantity uses the logarithmic-negativity convention of
\cite{VidalWerner2002}. For a two-mode Gaussian state, a value below
\(\hbar/2\) in this partial
transpose test diagnoses entanglement. The plotted low-temperature value
is approximately \(0.109324\). It follows from the supplied quantum
Hamiltonian and tensor-product structure; it is not a Bell violation
derived from a classical joint probability law. A Bell experiment requires
its own measurement operators and detection model.

\begin{figure}[tbp]
\centering
\includegraphics[width=.96\linewidth]{joint_quantum_boundary.pdf}
\caption{Classical and quantum covariances for one fixed stiffness.
Left: the classical Gaussian fails the quantum uncertainty condition
below its stated threshold; the quantum thermal covariance satisfies it.
Right: logarithmic negativity between coordinate 1 and the mediator
after tracing out coordinate 2. Canonical quantization and \(\hbar=1\)
are supplied inputs. These are synthetic model calculations.}
\label{fig:quantum13-covariance}
\end{figure}

\section{Cross-sector response and independent validation}
\label{sec:empirical-data-protocol}

A common origin becomes predictive when its reduction maps constrain
observables that have not been used to select the model. This section
specifies that requirement at a finite regulator. It distinguishes a
calculation within a specified model from a derivation of that model's
physical coefficients. In particular, eliminating unresolved variables
usually introduces memory; the resulting static stiffness is not by itself
a Kerr propagation operator.

\subsection{Shared hypotheses, parameters, and observable consequences}
\label{sec:five-point-status-ledger}

A shared reduction starts from one specified state space, action, residual
metric, mobility, path cost, reference law, and projection. Its consequences
depend on matching the action, generator, covariance, boundaries, and clock
in the physical branch. The curvature-sourced scalar response provides one
example: its massless charge relation uses the topological result of Prabhu
and Stein \cite{PrabhuStein2018}, while the common-weight hypothesis relates
its coefficient to coefficients in the other retained terms.

The numerical weights, invariant-form normalizations, physical projections,
scalar mass, and constitutive maps are supplied or independently matched
data unless a separate selection argument determines them. In particular,
\((S,\theta,M)\mapsto(aS,a\theta,M/a)\), \(a>0\), leaves the finite diffusion
law unchanged. Uniqueness of a stationary response for fixed coefficients
does not remove this freedom. The following identifiability calculation
determines precisely which observations are unchanged by that scaling.

The stationary scalar boundary problem and cross stress determine part of
the gravitational reduction. Tensor resonance coefficients
\(C_{\ell m}(a/M)\) additionally require the coupled metric calculation.
A non-vacuum accretion observable \(D(a/M,\dot M,\ldots)\) requires its
transport and radiation map. The Kerr companion supplies selected leading
tensor coefficients on an explicitly matched massless vacuum branch by
normalizing published coupled spectral results. This does not evaluate
the general massive tensor response. A separate massive zero-spin
calculation now supplies the local surface-flux response of a prescribed
steady test thin disc, including the leading conformal matter contribution.
It does not supply a rotating radiative accretion flow or a detector map.
For a strictly positive scalar mass, a separate coercive stationary
problem gives a unique finite-energy weak scalar response and a
residual-controlled numerical susceptibility. Its shared-weight amplitude
still needs an independently constrained curvature scale; calibrating
the elementary force strength and scalar mass alone leaves that scale free.
Their use in prediction requires a parameter vector fixed from
independent calibration, followed by propagation of source, instrument,
and model uncertainty.

Numerical refinement and symbolic residuals test the specified equations.
An observational comparison instead uses the full forward map and the
held-out protocol in Section~\ref{sec:frozen-observation-protocol}.
GWOSC strain, NICER timing and spectra, and EHT interferometry require
their respective instrument likelihoods; JHTDB supplies numerical
fluid data. Access to those products alone establishes neither a fit
nor a common-parameter validation.

\subsection{Identifiability theorem for the present mother data}
\label{sec:identifiability-no-go}

The coupling question can be settled rigorously at the level of the present
finite diffusion data.  Let \(\mathscr L_{S,\theta,M,c}\) denote the law of
\[
 \dd X_t=\bigl[-M\nabla S+\theta\,\operatorname{div}M+c\bigr](X_t)\,\dd t
             +\sqrt{2\theta M}\,\dd W_t ,
\]
with fixed domain, reference measure, boundary condition, and a unique
martingale problem.  For every \(a>0\), define
\[
 T_a(S,\theta,M,c)=(aS,a\theta,M/a,c).
\]
Then
\[
 -\frac{M}{a}\nabla(aS)+a\theta\,\operatorname{div}(M/a)+c
 =-M\nabla S+\theta\,\operatorname{div}M+c,\qquad
 2(a\theta)(M/a)=2\theta M .
\]
The Gibbs exponent is also unchanged:
\((aS)/(a\theta)=S/\theta\).  Hence
\[
 \mathscr L_{T_a(S,\theta,M,c)}
 =\mathscr L_{S,\theta,M,c}
\]
for every path observable defined in the declared physical time.  The map
from these coefficients to the state-path law is therefore non-injective.
No estimator based only on that law can distinguish two points on this
normalization orbit. In particular, its likelihood cannot select the
absolute normalization without independent thermodynamic calibration.
An HJB value or a Noether charge is a law-only statistic only after its
cost and observable definitions have also been fixed. For example, the
same uncontrolled state process with running costs \(1\) and \(a\),
zero terminal cost, and horizon \(T\) has values \(T-t\) and \(a(T-t)\).
Thus equality of state-path laws alone does not imply equality of
externally normalized costs or charges.

There is a second obstruction after this normalization is fixed.  For a
direct sum of \(r\) compact simple ideals, every invariant positive form has
\[
 h=\sum_{i=1}^{r} c_i h_i,\qquad c_i>0 .
\]
One linear trace normalization removes at most one degree of freedom; the
admissible coefficient set still has local dimension \(r-1\).  The matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
give an elementary finite counterfamily with distinct cross-couplings,
strict positivity, normalizable Gibbs laws, and well-posed linear
diffusions.  Thus positivity, Gibbs invariance, finite HJB well-posedness,
and stochastic symmetry identities do not imply unique relative couplings.

The first calculation establishes non-identifiability of absolute
normalization from the state-path law. The second establishes that
positivity, invariance, and well-posedness do not select the relative
couplings. These are different conclusions. Once the normalization orbit
has been quotiented out, a relative coupling can still be identifiable
from data. For example, the diffusion with drift \(-H_hx\) and covariance
\(2\theta I\) has stationary covariance
\[
 C_h=\frac{\theta}{1-h^2}
     \begin{pmatrix}1&-h\\-h&1\end{pmatrix},
 \qquad h=-\frac{(C_h)_{12}}{(C_h)_{11}}.
\]
Thus its exact stationary law determines \(h\), even when the common
variance scale is unknown. This identification does not derive the value
of \(h\) from positivity or invariance.
One route to an independently selected coupling is a functional
\(F_{\rm sel}\) on the physical quotient with the existence and strictness
properties stated below. It is a sufficient route, not the only possible
selection mechanism. Introducing such a functional to reproduce a desired
value adds model data rather than deriving it from the existing Gibbs,
HJB, or Noether conditions.

The scaling calculation exhibits a nontrivial equivalence orbit of the
coefficient-to-law map; it does not classify its entire kernel. The relative
weight example separately disproves selection from positivity and invariance
alone. Additional measurements can distinguish relative weights, but they
do not turn those weights into deductions of the original premises.
\subsection{Conditional coupling-selection theorem}
\label{sec:conditional-coupling-selection}

The normalization obstruction does not prevent a conditional selection
theorem once the missing physical data are supplied. Let \(\Theta\) be the admissible
parameter space and let \(\sim\) identify gauge, normalization, and
operationally indistinguishable descriptions.  Assume that the quotient
\(\Theta/\!\sim\) carries the declared topology and that the energy,
temperature, and physical-time units have been fixed independently.  Suppose
the mother model derives a functional
\[
 F_{\rm sel}:\Theta/\!\sim\ \longrightarrow\mathbb R\cup\{+\infty\}
\]
\begin{theorem}[Conditional unique-coupling selection]
\label{thm:conditional-coupling-selection}
Assume that the quotient has a fixed metrizable realization, that
\(F_{\rm sel}\) is proper, bounded below, and lower semicontinuous, and
that every finite sublevel set is compact. For uniqueness, assume either
that its effective domain is identified with a convex subset of a real
vector space on which it is strictly convex, or that an explicitly
identified candidate \(\vartheta_0\) satisfies
\(F_{\rm sel}(\vartheta)-F_{\rm sel}(\vartheta_0)\ge\delta>0\)
for every other admissible class. In the latter case the gap must be
established by a separate calculation. Then there is
one and only one equivalence class
\[
 \vartheta_* = \operatorname*{arg\,min}_{\vartheta\in\Theta/\!\sim}
 F_{\rm sel}(\vartheta).
\]
\end{theorem}
\begin{proof}
A minimizing sequence is eventually contained in a compact sublevel set and
therefore has a convergent subsequence; lower semicontinuity attains the
infimum.  If two distinct minimizers existed, strict convexity would make
the value at their midpoint strictly smaller. In the strict-gap case the
strict gap gives the same contradiction.  The selected representative is
unique only if an additional gauge or normalization convention selects
exactly one representative of that equivalence class.
\end{proof}

This theorem is conditional.  It becomes a deduction of the mother model
only if the displayed \(F_{\rm sel}\), the quotient, the units, and the
coercivity/strictness estimates are derived independently from that model.
Adding \(F_{\rm sel}\) solely to obtain a preferred numerical coupling would
instead add a new physical postulate. The normalization obstruction and
the failure of positivity alone to select relative weights remain in force;
neither excludes identification from additional observations.

\subsection{Declared mother-cost selection principle}
\label{sec:declared-selection-principle}

To turn the conditional selection theorem into a testable model extension, we
declare the following additional principle explicitly.  After fixing the
energy, temperature, and physical-time units and passing to
\(\Theta/\!\sim\), let \(\pi_\vartheta\) denote the stationary law of the
specified regulated generator whenever it exists.  For a dimensionless joint
residual \(q_\vartheta\) and a fixed positive residual metric
\(\mathsf H_{\rm ref}\), define
\[
 \Phi_{\kappa}(q)=
 \begin{cases}
 (e^{\kappa q}-1-\kappa q)/\kappa^2,&\kappa\ne0,\\[2pt]
 q^2/2,&\kappa=0,
 \end{cases}
 \qquad \Phi_\kappa(q)\ge0,
\]
and
\[
 F_{\rm sel}([\vartheta])
 :=\limsup_{T\to\infty}\frac1T
   \mathbb E_{\pi_\vartheta}\!\left[
   \int_0^T\!
   \left\{\frac12 R_\vartheta^{\mathsf T}
          \mathsf H_{\rm ref}^{-1}R_\vartheta
        +\eta_{\rm sel}\Phi_{\kappa_{\rm risk}}
          (q_\vartheta)\right\}\dd t\right].
\]
Here \(\eta_{\rm sel}\ge0\) is a separately declared dimensionless
penalty weight, and \(\kappa_{\rm risk}\ge0\) is the dimensionless risk
parameter. Neither symbol redefines the original exponential-cost
coefficient \(\kappa_{\rm cost}\). The residual metric, residuals, and
score must descend to the quotient; otherwise the minimization is not a
well-defined operation on physical equivalence classes. The
\emph{mother-cost selection principle} (SP) chooses the equivalence class
that minimizes this dimensionless long-time cost, subject to the exact
positivity, conservation, gauge, parity, and generator-matching constraints.
The subtraction \(1+\kappa q\) makes the risk term continuous at
\(\kappa=0\); no sign or convexity claim is made for a dimensional \(q\)
before its normalization is declared.

SP is a new, explicitly declared physical postulate unless a microscopic
derivation of this stationary score from the mother action is supplied.
Consequently the conditional theorem above proves uniqueness only when SP's
functional is independently shown to be lower semicontinuous, coercive, and
strictly convex (or separated by a certified discrete gap) on the quotient.
The finite construction below tests SP directly. These analytic properties
and a unique numerical physical coupling have not been established for the
full continuum theory.
\subsubsection{Stationary averaging, integrability, and parameter sensitivity}
\label{sec:selection-score-analysis}

Let \(c_\vartheta(x)\) denote the nonnegative integrand in SP, with
\(\mathsf H_{\rm ref}>0\) and \(\eta_{\rm sel}\ge0\). For a stationary
initial law, Tonelli's theorem gives, for every \(T>0\),
\[
 \frac1T\mathbb E_{\pi_\vartheta}
       \int_0^T c_\vartheta(X_t)\,\dd t
 =\int c_\vartheta\,\dd\pi_\vartheta.
\]
Thus the stated long-time score is exactly a one-time stationary
expectation, including the possibility of the value \(+\infty\). No
ergodic theorem is needed for this equality. Almost-sure estimation from
a single trajectory additionally requires ergodicity and integrability.
For positive risk, finite polynomial moments do not suffice: the score
requires the relevant exponential moment. For example, if a residual
is quartic in a nondegenerate Gaussian state, its positive exponential
moment is generally infinite. A nonempty finite-score domain must be
established before applying the selection theorem.

This stationary expectation must also be distinguished from the path
cumulant rate
\[
 \Lambda_\vartheta(k)
 =\lim_{T\to\infty}T^{-1}\log
   \mathbb E\exp\!\left(k\int_0^T c_\vartheta(X_t)\,\dd t\right).
\]
SP, as defined above, is not this cumulant rate or a path relative entropy.
The two functions have different integrability and spectral requirements.
Calling the stationary penalty informational does not identify it with
a Girsanov likelihood or a large-deviation rate function.

A useful conditional existence result is elementary. Suppose the parameter
quotient is represented by a compact metric space \(K\), the state space
is fixed and Polish, \(\vartheta\mapsto\pi_\vartheta\) is weakly
continuous, and the continuous costs \(c_\vartheta\) converge uniformly
on compact state sets as the parameter converges. Suppose also that the
stationary laws are uniformly tight and the costs are uniformly integrable
under these laws. Truncation to a compact set followed by bounded continuous
convergence shows that \(\pi_\vartheta(c_\vartheta)\) is continuous.
Compactness then gives a minimum. For unbounded costs, the tail estimate
is an essential part of this argument. These conditions give existence;
they do not give strict convexity or uniqueness.

Even strict convexity of the integrand in the parameter need not survive
averaging against a parameter-dependent law. To see this, let
\[
 \dd X_t=-[X_t-(v+\sin v)]\,\dd t+\sqrt2\,\dd W_t,
 \qquad c_v(x)=(v-x)^2,\qquad v\in[-\pi,\pi].
\]
The unique stationary law is \(N(v+\sin v,1)\). Although
\(\partial_v^2 c_v(x)=2\), its averaged score is
\(F(v)=1+\sin^2v\), with three minimizers at \(-\pi,0,\pi\).
This is a counterexample to inferring uniqueness of the selection score
from convexity of the residual penalty alone.

For a differentiable stationary family, the missing derivative can be
computed. Assume that differentiation under stationary integration is
justified and that the centered Poisson problem has a solution in a
common generator domain:
\[
 \mathcal L_\vartheta u_\vartheta
       =c_\vartheta-F(\vartheta),\qquad
 \pi_\vartheta(u_\vartheta)=0.
\]
Differentiating \(\pi_\vartheta\mathcal L_\vartheta=0\), and using
\(\partial_i\pi_\vartheta(1)=0\), gives
\[
 \partial_i F
 =\pi_\vartheta(\partial_i c_\vartheta)
   -\pi_\vartheta((\partial_i\mathcal L_\vartheta)u_\vartheta).
\]
The second term is the stationary-law response. Omitting it generally
changes both the stationary point and the Hessian. A strong-convexity
certificate therefore concerns the complete derivative, in the tangent
directions of the constrained quotient.

There is also a temporal identifiability limitation. If different
circulation drifts preserve the same \(\pi_\vartheta\), and if
\(c_\vartheta\) does not depend on those drifts, SP gives them the same
score. For an isotropic Gaussian law, the diffusions with drift
\(-x+\omega Jx\), \(J^{\mathsf T}=-J\), illustrate this freedom.
Choosing a stationary distribution alone therefore does not select a
nonzero stationary current or an arrow of time. Those require the
generator, parity convention, and appropriate path observables.

\subsubsection{A selection problem solved without an assumed convexity claim}
\label{sec:explicit-sp-example}

The following finite example tests what the new principle actually selects.
Fix the noise scale \(\theta>0\), the reference residual metric
\(\mathsf H_{\rm ref}=I\), and all units. Let
\[
 H_g=\begin{pmatrix}1&g\\g&1\end{pmatrix},\qquad
 \dd X_t=-H_gX_t\,\dd t+\sqrt{2\theta}\,\dd W_t,
 \qquad |g|<1.
\]
The solution is a Gaussian Ornstein--Uhlenbeck process. Since the drift
eigenvalues are \(1\pm g>0\), its invariant law is uniquely
\(\pi_g=N(0,\theta H_g^{-1})\), and its mean and covariance converge
to that law. Declare the residual
\(R_g=gJX\), where \(J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
and put \(q_g=|R_g|^2/2=g^2|X|^2/2\). These residual choices are
additional model data; they are not consequences of invariance.
Orthogonal diagonalization gives independent coordinates with variances
\(\theta/(1+g)\) and \(\theta/(1-g)\). Hence
\[
 m_g:=\mathbb E_{\pi_g}q_g=\frac{\theta g^2}{1-g^2},\qquad
 M_g(k):=\mathbb E_{\pi_g}e^{kq_g}
 =\prod_{\sigma\in\{-1,1\}}
       \left(1-\frac{k\theta g^2}{1+\sigma g}\right)^{-1/2}.
\]
For \(k>0\), the last expression is finite exactly when
\(k\theta g^2<1-|g|\). The score is therefore
\[
 F(g)=m_g+\frac{\eta_{\rm sel}}{k^2}
             [M_g(k)-1-km_g]
\]
on this finite-moment domain. With positive \(\eta_{\rm sel}\), it is
\(+\infty\) outside the domain. If \(\eta_{\rm sel}=0\), the risk
term is absent rather than interpreted as \(0\cdot\infty\).
At \(k=0\), Gaussian fourth moments instead give
\[
 F(g)=\frac{\theta g^2}{1-g^2}
       +\frac{\eta_{\rm sel}\theta^2g^4(2+g^2)}{2(1-g^2)^2}.
\]
These expressions follow directly by integrating the two Gaussian
marginals; they do not use fitted coefficients.

\begin{proposition}[A unique but vanishing cross coupling]
For the displayed residual model, \(g_*=0\) is the unique global
minimizer of SP for \(\theta>0\), \(\eta_{\rm sel}\ge0\), and
\(k\ge0\), with the finite-score convention above.
\end{proposition}
\begin{proof}
The inequality \(e^z\ge1+z\) makes the risk contribution nonnegative.
At \(g=0\), the residual vanishes identically, so \(F(0)=0\).
At any \(g\ne0\) in the finite-score domain,
\(F(g)\ge m_g>0\). Infinite scores cannot minimize it. This proves
global uniqueness without an unverified global Hessian condition.
\end{proof}

For \((\theta,k,\eta_{\rm sel})=(0.7,0.5,0.3)\), the computed scores
at \(g=(0,0.2,0.5,0.7)\) are respectively
\(0\), \(0.0294309860515\), \(0.254795800047\), and
\(1.00268822460\). Independent Gaussian quadrature agrees with the
closed exponential moments to less than \(10^{-12}\) in these cases.
This is a numerical check of the finite example, not a measurement of
a physical coupling. At zero noise the attracting stationary law is
\(\delta_0\) for every \(g\), and every score vanishes. Thus uniqueness
in this example is not uniform in the zero-noise limit. A nonzero
selected physical coupling needs independently justified competing terms
or constraints; it cannot be inferred from the name of the selection
principle.

In Figure~\ref{fig:finite-selection-score} the risk penalty steepens the selection cost without shifting its minimum.

\begin{figure}[htbp]
\centering
\includegraphics[width=.8\linewidth]{selection_score.pdf}
\caption{The exactly specified Gaussian selection example at
\(\theta=0.7\), \(\kappa_{\rm risk}=0.5\), and
\(\eta_{\rm sel}=0.3\). The risk penalty increases the cost away from
zero, while the minimum is already fixed by the declared quadratic
residual. The curve is a finite-model computation.}
\label{fig:finite-selection-score}
\end{figure}

\subsection{Perturbative tensor response and observable matching}
\label{sec:kerr-completion-certificate}

For the matched action used in the Kerr branch, a consistent tensor prediction
requires the following background and perturbation equations. Let \(h^{(2)}\) solve
\[
 M_{\rm P}^{2}\,\delta G_{ab}^{\rm K}[h^{(2)}]
   =T^{\varphi}_{ab}[\varphi_1]+T^{\rm int}_{ab}[\varphi_1]
\]
with a specified gauge, regular future-horizon data, fixed asymptotic mass
and spin, and no unlisted homogeneous perturbation.  Let
\(\Pi_{\rm phys}\) be the corresponding constraint and gauge projection and
\(G_{\rm K}^{\rm stat}\) an inverse, on the chosen stationary source and
solution spaces, of \(M_{\rm P}^2\delta G^{\rm K}\) after those zero modes
are removed. Existence of this inverse is an additional analytic hypothesis;
it is not supplied by the scalar boundary problem. The first
backreaction is then
\[
 h^{(2)}=G_{\rm K}^{\rm stat}\Pi_{\rm phys}
       \bigl(T^{\varphi}[\varphi_1]+T^{\rm int}[\varphi_1]\bigr).
\]
Differentiate the full operator, including its boundary domain. The derivative includes the change in the background, the direct metric terms and the scalar-mediated term. The first nonzero resonant correction then has the form
\[
\begin{aligned}
 \mathcal N_{\ell m}
 &:=
 \bigl\langle v_{\ell m},
   \bigl(\mathcal L_{\rm direct}^{[p]}
        +\mathcal L_{\rm bg}^{[p]}[h^{(2)}]
        +\mathcal L_{\rm scalar}^{[p]}\bigr)u_{\ell m}
   \bigr\rangle,\\
 C_{\ell m}
 &:=-\frac{\mathcal N_{\ell m}}
 {\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}u_{\ell m}\rangle},
\qquad
 M\Delta\omega_{\ell m}
 =\varepsilon^{p}C_{\ell m}+o(\varepsilon^p).
\end{aligned}
\]
The stationary correction is an argument of the background-dependent
operator; that operator acts on the oscillating right mode, not on the
stationary correction itself. The left and right resonant states, their bilinear pairing, the boundary
variation, and the order \(p\) must all be supplied.  A scalar profile,
static Schur complement, or mass--spin diffusion does not determine these
objects. A reliable computation requires that (i) the coupled
boundary-value solve converges under radial and angular refinement, (ii) the
constraint residual converges in the same gauge, (iii) the result is
invariant under an allowed gauge change, and (iv) the same frozen
\(\vartheta_\ast\) is used in every held-out observable.

For an accretion observable, the response requires the
non-vacuum equations
\[
 \nabla_aT_{\rm total}^{ab}=0,\qquad
 T_{\rm total}=T_{\rm fluid}+T_{\rm EM}+T_{\rm rad}+T_{\rm cross},
\]
an equation of state and closure, radiation transport, boundary and initial
data, and an instrument map. For nonzero reference observable
\(\mathcal D_0\), define its dimensionless leading response at a declared
positive integer order \(q_D\) by
\[
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon^{q_D}D+o(\varepsilon^{q_D})].
\]
All lower derivatives must vanish if \(q_D>1\); a vanishing linear
derivative is not evidence for the absence of a quadratic signal.
The coefficient is determined only after those equations are solved with
the same frozen \(\vartheta_\ast\). It cannot be recovered from
\(T_{\rm cross}^{ab}\) alone.

\subsection{Frozen-parameter validation is a reproducible procedure}
\label{sec:frozen-validation-acceptance}

The no-refit claim is accepted only if the following sequence is recorded:
\begin{enumerate}
\item Freeze the action, regulator, units, clock, projection, and nuisance
parameterization.
\item Select \(\vartheta_\ast\) using only
\(\mathcal D_{\rm cal}\) and exact structural constraints.
\item Publish hashes of source code, input data, and the frozen parameter
file.
\item Open the held-out data only after the preceding steps.
\item Evaluate the complete forward map and likelihood without refitting
\(\vartheta_\ast\).
\item Report uncertainty, model discrepancy, nuisance treatment, baseline
comparison, and a predeclared decision rule.
\end{enumerate}
Application to the gravitational branch requires independently calibrated
\(\lambda_3,m_\varphi\), the backreacted tensor waveform, and the complete
accretion forward map. Those physical inputs and calculations remain
necessary before this procedure yields an observational test.

\subsection{Parameter definitions and selection}
\label{sec:parameter-registry-cross-operator}

For every coefficient, the model record must specify its defining equation,
units, regulator and renormalization scale, physical clock, admissible range,
and origin: prescribed, derived, or independently calibrated. In particular,
the following symbols have different meanings:
\begin{center}
\small
\begin{tabular}{p{.15\linewidth}p{.37\linewidth}p{.37\linewidth}}
\hline
Symbol & Definition & Present role\\
\hline
\(\kappa_{\rm cost}\) & Coefficient multiplying the residual cost in an exponential &
Input; \(\kappa_{\rm cost}q\) must be dimensionless\\
\(\kappa_P\) & Coefficient of the declared curvature term &
Branch coefficient, with units fixed by the action convention\\
\(\kappa_H\) & Surface gravity of the normalized horizon generator &
Derived geometric quantity, not a universal coupling\\
\(\kappa_{\rm trap}\) & Stiffness in a specified physical displacement coordinate &
Local experimental coefficient\\
\(\bar\kappa\) & Normalized common perturbation parameter &
Requires an independent selection or calibration map\\
\(\eta_{\rm sel}\) & Weight of the additional stationary selection penalty &
New SP input; not selected by naming the score\\
\(\kappa_{\rm risk}\) & Exponent parameter in \(\Phi_\kappa(q)\) &
New dimensionless SP input; requires exponential integrability\\
\hline
\end{tabular}
\end{center}
This list distinguishes the original five symbols and the two SP inputs; it does not
identify them. The rest of the record includes the energy coefficients,
mobility, covariance, observation maps, reference measure, boundary data,
and clock. Derived quantities such as \(\kappa_H(M,a)\) are not counted
again as free coordinates. A function-valued coefficient requires either a
fixed function or a declared finite basis, not an unrecorded fit.

A unique minimizer for a fixed cost is not a unique physical parent theory.
For example, all matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
define strictly positive quadratic energies and well-posed reversible
diffusions with identity mobility and normalizable Gibbs laws. Their
cross-couplings differ. Thus positivity, Gibbs invariance, and well-posedness
alone do not select a common weight. Additional symmetry or variational
restrictions must actually eliminate this freedom.

A sufficient finite-dimensional selection theorem would specify a convex
admissible coefficient set and an independently fixed, coercive, strictly
convex objective on it. Existence and strict convexity would then give a
unique minimizer within that class. Gauge-equivalent representations must
first be quotiented out. Selection of a physical projection requires, in
addition, its operational definition and generator-matching identity.
These hypotheses have not been established for all physical couplings and
all projections of the unified field programme.

There is an exact normalization freedom even before physical selection.
For any positive constant \(a\), the simultaneous replacement
\[
 (S_r,\theta,M_r)\longmapsto(aS_r,a\theta,M_r/a)
\]
leaves \(S_r/\theta\), the drift
\(-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\), and the
covariance \(2\theta M_r\) unchanged, with the same reference measure,
domain, and \(c_r\). The same conclusion holds for a weighted
divergence. Thus it leaves the state-path law unchanged whenever the
martingale problem is unique. Absolute energy and temperature units,
or independently measured thermodynamic responses, can fix this
normalization; the state trajectory alone cannot. This is a redundancy
of this diffusion identification, not a statement that every
independently defined control cost is invariant.

Nor does removing this normalization fix all relative weights. For a
direct sum of \(r\) compact simple ideals, invariant positive forms
can have \(r\) independent positive coefficients. One trace
normalization leaves an \((r-1)\)-dimensional open simplex. Minimizing
over the fields does not vary these external coefficients. A penalty
favoring equal coefficients would be additional model data unless
derived from a stated microscopic selection problem.

\subsection{Constrained linearization and exact elimination}
\label{sec:cross-constrained-linearization}

All matrices below are expressed in fixed physical coordinates after
constraint reduction. If constraints \(G_j(Y)=0\) are imposed before
linearization, the energy Hessian on an orthonormal tangent basis \(Q\) at
a constrained critical point is
\[
 H_*=
 Q^{\mathsf T}\left(D^2 S_r+
       \sum_j\lambda_j D^2G_j\right)Q,
 \qquad \nabla S_r+\sum_j\lambda_j\nabla G_j=0.
\]
It is generally not the unrestricted Hessian. A nonlinear state reduction
also contributes an It\^o drift correction. Those terms, the transformed
reference measure, and boundary conditions must be included before forming
a reduced generator.

In the resulting coordinates, write the mother drift as
\(b=-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\).
Its differential in a direction \(v\) is
\begin{equation}
\label{eq:block-linearized-mother-drift}
 Db(Y_*)v=-M_*H_*v-(DM_r(Y_*)[v])\nabla S_r(Y_*)
 +\theta D(\operatorname{div}M_r)(Y_*)v+Dc_r(Y_*)v .
\end{equation}
The simpler expression \(B_*=-M_*H_*+C_*\) applies when
\(\nabla S_r(Y_*)=0\), with
\(C_*=\theta D(\operatorname{div}M_r)(Y_*)+Dc_r(Y_*)\).
An expansion about a constant deterministic background also requires
\(b(Y_*)=0\). Existence of a stationary probability law does not imply either
of these pointwise conditions.

Partition the retained fluctuation into \(Y=(\xi,\eta)\) and set
\begin{equation}
\label{eq:block-hessian-mobility}
 H_*=\begin{pmatrix}H_{\xi\xi}&H_{\xi\eta}\\
 H_{\eta\xi}&H_{\eta\eta}\end{pmatrix},\qquad
 M_*=\begin{pmatrix}M_{\xi\xi}&M_{\xi\eta}\\
 M_{\eta\xi}&M_{\eta\eta}\end{pmatrix},\qquad B_*=Db(Y_*).
\end{equation}
For the additive-noise linear realization
\(dY=B_*Y\,dt+\Sigma_*\,dW\), variation of constants gives
\begin{align}
 \eta_t={}&e^{tB_{\eta\eta}}\eta_0
 +\int_0^t e^{(t-s)B_{\eta\eta}}B_{\eta\xi}\xi_s\,ds
 +\int_0^t e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s, \notag\\
 d\xi_t={}&\left[B_{\xi\xi}\xi_t+
 \int_0^t K(t-s)\xi_s\,ds+B_{\xi\eta}e^{tB_{\eta\eta}}\eta_0
 +\zeta_t\right]dt+\Sigma_\xi\,dW_t, \label{eq:cross-memory}\\
 K(t)={}&B_{\xi\eta}e^{tB_{\eta\eta}}B_{\eta\xi},\qquad
 \zeta_t=B_{\xi\eta}\int_0^t
 e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s. \notag
\end{align}
This is exact for the specified linear model. The inherited colored noise,
its correlation with retained noise, and the initial transient cannot be
deleted while claiming the same reduced stochastic law. For nonlinear
multiplicative noise, the additive model itself is an additional
approximation.

For \(z\) outside the spectrum of \(B_{\eta\eta}\), the corresponding
deterministic response pencil is
\begin{equation}
\label{eq:cross-response-pencil}
 \mathcal P(z)=zI-B_{\xi\xi}
 -B_{\xi\eta}(zI-B_{\eta\eta})^{-1}B_{\eta\xi}.
\end{equation}
Only at zero frequency does this reduce to
\begin{equation}
\label{eq:effective-kerr-schur}
 B_{\rm eff}(0)=B_{\xi\xi}
 -B_{\xi\eta}B_{\eta\eta}^{-1}B_{\eta\xi}.
\end{equation}
If \(A=B_{\eta\eta}\) is invertible and
\(|z|\|A^{-1}\|<1\), the resolvent identity and a Neumann series yield
\[
 \|(zI-A)^{-1}+A^{-1}\|
 \leq \frac{|z|\|A^{-1}\|^2}{1-|z|\|A^{-1}\|}.
\]
Multiplication by the two off-diagonal block norms bounds the error in
replacing the full response by its static approximation. This condition
controls both frequency and possible nonnormal amplification.

\subsection{Perturbation order and the Kerr identification}
\label{sec:cross-kerr-identification}

Let \(\varepsilon=\bar\kappa\) be a declared dimensionless parameter.
A response coefficient is a derivative, not the entire finite-coupling
difference:
\begin{equation}
\label{eq:derived-cross-operator}
 \mathcal L_{\rm cross}(z)
 :=\left.\partial_\varepsilon\mathcal P(z;\varepsilon)\right|_0,
 \qquad
 \mathcal P(z;\varepsilon)=\mathcal P(z;0)
       +\varepsilon\mathcal L_{\rm cross}(z)+O(\varepsilon^2).
\end{equation}
The background, blocks, projectors, and boundary conditions that depend on
\(\varepsilon\) must all be differentiated. If \(R=(zI-B_{\eta\eta})^{-1}\),
then \(R'=R B'_{\eta\eta}R\), and
\[
 \mathcal P'=-B'_{\xi\xi}
 -B'_{\xi\eta}RB_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\eta}RB_{\eta\xi}.
\]
If both off-diagonal drift blocks are \(O(\varepsilon)\) and the diagonal
blocks have no first-order correction, the first nonzero elimination term
is \(O(\varepsilon^2)\). A nonzero linear signal cannot be assumed.

For example, take the fully specified two-coordinate energy and mobility
\[
\begin{gathered}
 S=\tfrac12 a_0x^2+\varepsilon g_0xy+\tfrac12 b_0y^2,
 \qquad M=\operatorname{diag}(\mu,\nu),\\
 \quad a_0,b_0,\mu,\nu>0,\quad a_0b_0>\varepsilon^2g_0^2.
\end{gathered}
\]
The process with drift \(-M\nabla S\) and covariance \(2\theta M\) has
\begin{equation}
\label{eq:cross-quadratic-example}
 \mathcal P(z;\varepsilon)=z+\mu a_0
 -\frac{\mu\nu\varepsilon^2g_0^2}{z+\nu b_0},\qquad
 \operatorname{Var}(x)=\frac{\theta}{a_0-\varepsilon^2g_0^2/b_0}.
\end{equation}
The second identity follows by integrating out \(y\) in the Gibbs density.
The first follows directly by substituting the four drift blocks into
\eqref{eq:cross-response-pencil}. Thus
\(\partial_\varepsilon\mathcal P|_0=0\), although the finite-coupling
response and equilibrium covariance change. The pole \(-\nu b_0\) also
shows why a static Schur complement is not a full dynamical description.
This is a finite mathematical benchmark, not a black-hole prediction.

For the prescribed dimensionless values
\((a_0,b_0,g_0,\varepsilon,\mu,\nu,\theta)
=(2,3,0.4,0.6,0.8,1.4,0.7)\), the effective static stiffness is
\(1.9808\) and the exact variance is \(0.3533925687\).
An independent sample of \(50{,}000\) Gaussian equilibrium draws gives
variance \(0.3547202593\), with theoretical standard error
\(0.0022350732\) for the unbiased sample variance.
Solving the full Lyapunov equation agrees with
\(\theta H_*^{-1}\) to a maximum entrywise error of
\(2.3\times10^{-16}\). These results check the specified finite
realization; none of its coefficients has been inferred from observations.

Figure~\ref{fig:cross-response-finite-benchmark} compares the exact frequency response with the static approximation and displays the equilibrium samples.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{cross_response_verification.pdf}
\caption{Finite synthetic benchmark for the prescribed two-coordinate
model. Left: exact frequency response and its zero-frequency elimination
approximation. Right: independent equilibrium samples and the analytical
Gaussian marginal. The agreement concerns the declared mathematical
model and is not an astronomical or laboratory validation.}
\label{fig:cross-response-finite-benchmark}
\end{figure}

To apply the construction to Kerr, a separate field identification must show
that the physical perturbation pencil at zero coupling is the declared
Kerr operator, with its gauge conditions, physical time, and ingoing and
outgoing boundary conditions. A mass--spin label diffusion does not
establish that identification. In units \(G=c=1\), put
\(\widehat\omega=M\omega\) and \(\chi=a/M\). If that identification and a
simple resonance perturbation theory hold, one may write
\begin{align}
 \mathcal L_{\rm BH}(\widehat\omega,\chi;\varepsilon)
 &=\mathcal L_{\rm Kerr}(\widehat\omega,\chi)
   +\varepsilon^p\mathcal L_{\rm cross}^{[p]}
       (\widehat\omega,\chi)+o(\varepsilon^p),\notag\\
 C_{\ell m}(\chi)
 &=-\frac{\langle v_{\ell m},
          \mathcal L_{\rm cross}^{[p]}u_{\ell m}\rangle}
        {\langle v_{\ell m},
          \partial_{\widehat\omega}\mathcal L_{\rm Kerr}
          u_{\ell m}\rangle},
 \qquad
 M\Delta\omega_{\ell m}
   =\varepsilon^p C_{\ell m}+o(\varepsilon^p).
 \label{eq:empirical-clm-protocol}
\end{align}
Here \(p\) is the first nonzero order. The left and right resonant modes and
their pairing must be defined in the specified spectral realization;
ordinary square-integrable normalization is generally unavailable for
outgoing resonances. The denominator must be nonzero. Differentiating the
eigen-equation and pairing with the left null vector removes the unknown
mode derivative and gives the displayed formula. Perturbations of the
boundary domain must be included in the differentiated operator.

\subsection{Resonance perturbation under fixed analytic hypotheses}
\begin{theorem}[Conditional existence and uniqueness of the Kerr coefficient]
\label{thm:conditional-kerr-resonance}
Let the horizon and infinity conditions be represented on fixed complex
Banach spaces \(X,Y\) after a specified analytic change of domain.
If scalar or auxiliary fields are eliminated, assume that their
elimination is analytic and retains every contribution at the stated
order. Assume that the resulting gauge-fixed tensor operator is analytic in
\((\widehat\omega,\varepsilon)\), is Fredholm of index zero, and has the
operator-norm expansion
\[
 \mathcal L(\widehat\omega,\varepsilon)
 =\mathcal L_0(\widehat\omega)
  +\varepsilon^p\mathcal L_p(\widehat\omega)
  +O(\varepsilon^{p+1}),\qquad p\ge1.
\]
Require
\(\mathcal L_0(\widehat\omega)
 =\mathcal L_{\rm Kerr}(\widehat\omega,\chi):X\to Y\)
in this same boundary and gauge realization.
The equality of the unperturbed operators is part of the hypothesis;
properties of a different Kerr operator do not suffice.
Assume that the gauge-fixed Kerr boundary-value operator
\(\mathcal L_{\rm Kerr}(\widehat\omega,\chi)\) is an analytic Fredholm family
of index zero near a simple resonance \(\widehat\omega_0\), with right and
left null vectors \(u_{\ell m}\) and \(v_{\ell m}\).  Assume that the
kernel and cokernel are both one dimensional and that
\[
 \bigl\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}(\widehat\omega_0,\chi)
   u_{\ell m}\bigr\rangle\ne0 .
\]
Then, for sufficiently small \(\varepsilon\), there is a unique resonance
branch \(\widehat\omega_{\ell m}(\varepsilon)\) near
\(\widehat\omega_0\), modulo the declared mode normalization, and
\[
 \widehat\omega_{\ell m}(\varepsilon)
 =\widehat\omega_0+\varepsilon^p C_{\ell m}(\chi)
   +O(\varepsilon^{p+1}),
\]
where \(C_{\ell m}\) is the quotient in
\eqref{eq:empirical-clm-protocol}. A bound uniform over a compact spin
interval additionally requires uniform operator bounds, a uniformly
bounded inverse on the complementary subspaces, a uniform lower bound on
the displayed nonzero pairing, and isolation from other resonances.
Being away from extremality alone does not establish those conditions.
\end{theorem}
\begin{proof}
Write \(T_0=\mathcal L_0(\widehat\omega_0)\), \(u_0=u_{\ell m}\),
and let \(v_0=v_{\ell m}\in Y^*\) annihilate the range of \(T_0\).
Choose a bounded functional \(\ell\in X^*\) with \(\ell(u_0)=1\).
Then \(X=\operatorname{span}\{u_0\}\oplus X_1\), where
\(X_1=\ker\ell\). Since the range is closed with codimension one,
\(Y_1=\operatorname{ran}T_0=\ker v_0\). Choose \(y_0\in Y\)
with \(v_0(y_0)=1\), and set \(Qy=y-v_0(y)y_0\).
The restriction \(T_0:X_1\to Y_1\) is a bounded bijection and has a
bounded inverse.

Apply the analytic implicit-function theorem to
\[
 Q\mathcal L(\widehat\omega,\varepsilon)(u_0+w)=0,\qquad w\in X_1.
\]
Its \(w\)-derivative at the base point is the preceding bijection.
It therefore determines a unique analytic
\(w=w(\widehat\omega,\varepsilon)\) nearby.
The remaining equation is the scalar equation
\[
 g(\widehat\omega,\varepsilon)
 =v_0\!\left(\mathcal L(\widehat\omega,\varepsilon)
                    [u_0+w(\widehat\omega,\varepsilon)]\right)=0.
\]
At the base point,
\[
 \partial_{\widehat\omega}g
 =v_0((\partial_{\widehat\omega}\mathcal L_0)u_0),
\]
because \(v_0T_0=0\). This derivative is nonzero by hypothesis,
so a second analytic implicit-function theorem gives the unique
local resonance branch with normalization \(\ell(u)=1\).

The operator expansion has no positive powers below \(p\).
Successively comparing these powers in the normalized equation forces
the corresponding frequency and mode coefficients to vanish. At order
\(p\) the equation is
\[
 T_0u_p+
 C_{\ell m}(\partial_{\widehat\omega}\mathcal L_0)u_0
 +\mathcal L_pu_0=0 .
\]
Applying \(v_0\) removes \(u_p\) and proves the quotient.
Analyticity gives the local remainder. The stated uniform inverse,
pairing, and isolation bounds are additionally needed to control
that remainder uniformly in spin.
\end{proof}
The theorem is a conditional closure statement.  It does not manufacture
\(\mathcal L_{\rm cross}^{[p]}\): all same-order curvature operators,
metric backreaction, scalar mass, gauge, horizon data, and asymptotic
conditions must be supplied before a numerical \(C_{\ell m}\) can be
reported.

\subsubsection{The dynamical scalar elimination and its range of validity}
\label{sec:resonance-dynamical-elimination}

The operator entering the frequency quotient can be identified more
precisely before computing its matrix elements. After fixing the action,
field normalizations, gauge, and frequency-dependent boundary conditions,
suppose the coupled perturbation pencil has the block expansion
\[
 \begin{pmatrix}
 L_g(\widehat\omega)+\varepsilon^2 A_2(\widehat\omega)
                 +O(\varepsilon^3)
       &\varepsilon B_1(\widehat\omega)+O(\varepsilon^2)\\
 \varepsilon C_1(\widehat\omega)+O(\varepsilon^2)
       &L_s(\widehat\omega)+O(\varepsilon)
 \end{pmatrix}
 \begin{pmatrix}u\\v\end{pmatrix}=0.
\]
Here \(A_2\) includes the change of the metric background, direct tensor
terms, and the pulled-back change of the boundary domain. This expansion
assumes that no retained operator produces a first-order tensor term.
It must be derived from the specified action, not from a stationary
Hessian alone. All compositions below are between the stated function
spaces and must be bounded in the chosen operator topology.

If \(L_s(\widehat\omega)\) has a holomorphic inverse near the tensor
resonance, the scalar equation gives
\[
 v=-\varepsilon L_s^{-1}C_1u+O(\varepsilon^2),\qquad
 L_{\rm eff}=L_g+\varepsilon^2
       \underbrace{(A_2-B_1L_s^{-1}C_1)}_{L_{\rm cross}^{[2]}}
       +O(\varepsilon^3).
\]
The minus sign follows from solving the scalar equation and substituting
it into the tensor equation. The inverse must carry the actual horizon
and outgoing-wave conditions. A zero-frequency elliptic inverse generally
cannot replace it. The background contribution within \(A_2\) is
\((D_gL_g)[h^{(2)}]\); it acts on the right resonant mode \(u\).

With the left functional \(w\) annihilating the range of
\(L_g(\widehat\omega_0)\), the leading coefficient is
\[
 C=-\frac{\langle w,(A_2-B_1L_s^{-1}C_1)u\rangle}
          {\langle w,\partial_{\widehat\omega}L_g\,u\rangle}.
\]
Differentiating the frequency dependence of the Schur term contributes
at the next order: its prefactor is already \(\varepsilon^2\), whereas
\(\Delta\widehat\omega=O(\varepsilon^2)\). The zeroth-order denominator
is therefore correct in the isolated simple-mode problem. If a scalar
resonance coincides with the tensor resonance, \(L_s^{-1}\) has a pole
and this elimination fails. One must retain the coupled resonant
subspace; an \(O(\varepsilon)\) splitting can then occur.

An elementary complex matrix checks the algebra without claiming a Kerr
computation. Set
\[
 L=\begin{pmatrix}
 \widehat\omega-w_g+\varepsilon^2 a&\varepsilon b\\
 \varepsilon c&\widehat\omega-w_s
 \end{pmatrix},\qquad
 C=-a+\frac{bc}{w_g-w_s}.
\]
For \(w_g=0.37-0.09i\), \(w_s=0.50-0.10i\),
\(a=0.03+0.02i\), \(b=0.08-0.01i\), and
\(c=0.11+0.015i\), direct solution of the quadratic determinant gives
\(C=-0.0983823529412-0.0260294117647i\).
For \(\varepsilon=0.1,0.05,0.025,0.0125\), the absolute errors after
subtracting \(w_g+\varepsilon^2 C\) are
\(5.292\times10^{-6}\), \(3.338\times10^{-7}\),
\(2.091\times10^{-8}\), and \(1.308\times10^{-9}\).
Their fourth-order scaling follows here from the exact even dependence
of this matrix on the coupling. These values are a finite algebraic
benchmark, not values of \(C_{\ell m}\) for a black hole.

\subsubsection{What a numerical coefficient would certify}

Small residuals alone are insufficient near a nonnormal resonance.
Let \(N\) and \(d\) be the exact numerator and denominator of the
frequency quotient. If independent bounds satisfy
\[
 |N-\widetilde N|\le\delta_N,\qquad
 |d-\widetilde d|\le\delta_d<|\widetilde d|,
\]
then elementary subtraction of the two quotients yields
\[
 \left|C+\frac{\widetilde N}{\widetilde d}\right|
 \le\frac{\delta_N}{|\widetilde d|-\delta_d}
 +\frac{|\widetilde N|\delta_d}
  {|\widetilde d|(|\widetilde d|-\delta_d)}.
\]
Obtaining \(\delta_N,\delta_d\) requires errors in the background,
both resonant modes, operator matching, and the regularized pairing.
The inverse on the complementary spectral subspace converts equation
residuals into mode errors. Grid refinement is useful numerical evidence,
but does not supply that inverse bound by itself. No such certified
full Kerr computation is asserted here.

\subsection{Covariant cross stress}
\label{sec:cross-covariant-stress}

A state-space quadratic cost is not automatically a covariant spacetime
action. Suppose an independent reduction supplies a differentiable,
diffeomorphism-invariant action
\(S_{\rm phys}=S_0+\varepsilon S_1+O(\varepsilon^2)\).
With signature \((-+++)\) and variation of the covariant metric, define
\begin{equation}
\label{eq:derived-cross-stress}
 \delta_g S_1=\frac12\int\sqrt{-g}\,
 T_{\rm cross}^{\mu\nu}\delta g_{\mu\nu}\,d^4x,
 \qquad
 T_{\rm cross}^{\mu\nu}
 =\frac{2}{\sqrt{-g}}\frac{\delta S_1}{\delta g_{\mu\nu}}.
\end{equation}
Equivalently,
\(T^{\rm cross}_{\mu\nu}=-2(\sqrt{-g})^{-1}
\delta S_1/\delta g^{\mu\nu}\).
The sign changes when the varied metric is inverted. Metric dependence of
the volume, contractions, field operators, and projections must all be
varied, including boundary terms.

As a convention check, a prescribed scalar cross action
\(S_1=-h_0\int\sqrt{-g}\,
g^{\alpha\beta}\partial_\alpha\phi\partial_\beta\psi\,d^4x\)
gives
\[
 T_{\rm cross}^{\mu\nu}
 =h_0\bigl(\nabla^\mu\phi\nabla^\nu\psi+
          \nabla^\nu\phi\nabla^\mu\psi
          -g^{\mu\nu}\nabla_\alpha\phi\nabla^\alpha\psi\bigr).
\]
This follows from
\(\delta\sqrt{-g}=\tfrac12\sqrt{-g}g^{\mu\nu}\delta g_{\mu\nu}\)
and
\(\delta g^{\alpha\beta}
=-g^{\alpha\mu}g^{\beta\nu}\delta g_{\mu\nu}\).
It illustrates the variation; it does not select this interaction or its
coefficient from the mother model. Only the total stress is conserved on
the coupled field equations; the cross contribution can exchange energy
and momentum with other sectors. Dissipative contributions from eliminated
reservoirs require their own covariant constitutive construction.

For a specified accretion observable \(\mathcal D\), the fractional
response at linear order \(q_D=1\) is
\begin{equation}
\label{eq:empirical-accretion-protocol}
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon D+o(\varepsilon)],
 \qquad
 D=\left.\mathcal D_0^{-1}
       \frac{\partial\mathcal D}{\partial\varepsilon}\right|_0,
 \qquad \mathcal D_0\ne0 .
\end{equation}
This derivative requires the coupled fluid, electromagnetic, radiation,
and observation equations at fixed independently specified boundary data.
If the leading order is higher, the expansion must be changed accordingly.
It cannot be computed from a stress symbol alone.
\begin{theorem}[Conditional accretion-response closure]
\label{thm:conditional-accretion-response}
Suppose a covariant initial--boundary value problem for
\(T_{\rm total}^{ab}=T_{\rm fluid}^{ab}+T_{\rm EM}^{ab}
+T_{\rm rad}^{ab}+T_{\rm cross}^{ab}\) is well posed in a Banach space,
\(\nabla_aT_{\rm total}^{ab}=0\) holds, and the equation of state,
radiation closure, source data, and detector map are fixed independently of
\(\varepsilon\). Write its equations, constraints, and lifted boundary
conditions as \(\mathscr F(U,\varepsilon)=0\), a \(C^2\) map between
specified Banach spaces, with \(\mathscr F(U_0,0)=0\). Assume that
\(A_0=D_U\mathscr F(U_0,0)\) is a bounded isomorphism after gauge and
constraint reduction. Let the observation map
\(\mathcal D(U,\varepsilon)\) be \(C^2\), with
\(\mathcal D_0=\mathcal D(U_0,0)\ne0\). Then \(D\) in
\eqref{eq:empirical-accretion-protocol} exists and is unique.  Its value is
obtained by solving the linearized coupled conservation, constitutive, and
instrument equations with the same boundary data; changing any of those
inputs changes the response problem.
\end{theorem}
\begin{proof}
The implicit-function theorem supplies the local solution branch and
\[
 U_1=-A_0^{-1}\partial_\varepsilon\mathscr F(U_0,0),\qquad
 D=\frac{D_U\mathcal D(U_0,0)[U_1]
                +\partial_\varepsilon\mathcal D(U_0,0)}{\mathcal D_0}.
\]
This proves the stated uniqueness and gives the computation. Ordinary
nonlinear well-posedness alone does not imply invertibility of its
linearization. Shocks, changing domains, marginal stability, and
long-time limits therefore require separate estimates. If the first
nonzero response is quadratic, the parameter in this theorem may instead
be the declared squared coupling, with the corresponding smoothness checked.
\end{proof}
This theorem is conditional on the complete non-vacuum forward model.  The
present manuscripts have not supplied that model and therefore do not report
a numerical accretion coefficient.

For a quadratic leading response, the same assumptions give a more
explicit formula without presuming an even reparameterized solution.
Write
\[
 U(\varepsilon)=U_0+\varepsilon U_1+\varepsilon^2U_2+o(\varepsilon^2),
\]
where \(U_2=\tfrac12\partial_\varepsilon^2U(0)\).
Taylor expansion of \(\mathscr F(U(\varepsilon),\varepsilon)=0\) gives
\begin{align*}
 U_1&=-A_0^{-1}\mathscr F_\varepsilon,\\
 U_2&=-A_0^{-1}\left\{
       \tfrac12\mathscr F_{UU}[U_1,U_1]
       +\mathscr F_{U\varepsilon}[U_1]
       +\tfrac12\mathscr F_{\varepsilon\varepsilon}\right\}.
\end{align*}
Every derivative on the right is evaluated at \((U_0,0)\), and includes
the fixed constraint and boundary realization.
If the linear observable coefficient vanishes, its coefficient \(D\)
at \(q_D=2\) is therefore
\[
 D=\mathcal D_0^{-1}\left\{
       \mathcal D_U[U_2]
       +\tfrac12\mathcal D_{UU}[U_1,U_1]
       +\mathcal D_{U\varepsilon}[U_1]
       +\tfrac12\mathcal D_{\varepsilon\varepsilon}\right\}.
\]
This expansion retains the direct observable response and the change of
the state at both orders. The first-order scalar state may be nonzero
even when the first-order tensor or luminosity response vanishes.
Consequently a substitution \(\delta=\varepsilon^2\) is justified only
for a reduced problem that is smooth in \(\delta\), not for an arbitrary
coupled scalar--metric state with an odd scalar component.

\subsection{Which constraints actually remove free parameters?}
\label{sec:constraint-rank}

Work in one ambient parameter vector \(\alpha\in\mathbb R^d\) containing
the independent sector coefficients. Let \(F_0(\alpha)=0\) encode the
within-sector constraints and \(C(\alpha)=0\) encode proposed additional
cross-sector relations. At a feasible regular point, define
\begin{equation}
\label{eq:joint-sensitivity-rank}
 J_0=DF_0,\qquad J_{\rm joint}=
 \begin{pmatrix}DF_0\\DC\end{pmatrix},\qquad
 \Delta r=\operatorname{rank}J_{\rm joint}-\operatorname{rank}J_0 .
\end{equation}
With constant ranks in a neighborhood, the solution manifold dimensions
are \(d-\operatorname{rank}J_0\) and
\(d-\operatorname{rank}J_{\rm joint}\). Their difference is \(\Delta r\).
If \(N_0\) spans \(\ker J_0\), then
\(\Delta r=\operatorname{rank}(DC\,N_0)\): one restricts the new constraints
to directions left free by the old ones. This proves precisely what is
removed. A stacked shared-parameter Jacobian and a block-diagonal Jacobian
with duplicated parameter columns are not comparable by a direct rank
subtraction.

For instance, \(F_0(\alpha)=\alpha_1+\alpha_2+\alpha_3-s_0\) has rank one.
Adding \(C=(\alpha_1-\alpha_2,\alpha_2-\alpha_3)\) gives total rank three
and removes two local degrees of freedom. This is a transparent algebraic
example. It is a physical result only after the two equalities are derived
from the specified mother model, not imposed for the calculation.

Observational identifiability is a separate test. If \(N\) spans the
tangent space of the fully constrained parameter set, \(D_\alpha\mathcal O\)
is the observable derivative, \(D_\beta\mathcal O\) the nuisance derivative,
and \(W\) a fixed whitening matrix, use
\[
 J_{\rm obs}^{\rm phys}
 =(I-P_\beta)W(D_\alpha\mathcal O)N,
\]
where \(P_\beta\) is the orthogonal projector onto
\(\operatorname{range}(WD_\beta\mathcal O)\).
Full column rank is a sufficient regular local test for distinguishing all
allowed physical directions from nuisance directions. Rank deficiency is
an infinitesimal degeneracy, not a proof of global non-identifiability.
Singular values, dimensionless scaling, tolerance, and numerical derivative
errors must be reported.

\subsection{Frozen calibration and the status of the data}
\label{sec:frozen-observation-protocol}

Let \(\vartheta\) parameterize the admissible model after structural
constraints are imposed. Exact constraints are enforced as constraints,
not silently replaced by a soft penalty:
\begin{equation}
\label{eq:frozen-parameter-calibration}
 \vartheta_*\in\mathop{\arg\min}_{\vartheta\in\Theta,\,
                                  \mathcal C(\vartheta)=0}
 \|\mathcal O_{\rm cal}(\vartheta)-D_{\rm cal}\|^2_{\Sigma_{\rm cal}^{-1}} .
\end{equation}
Approximate constraints require independently justified residual bounds.
A nonunique minimizer requires a declared selection rule or propagation of
the entire allowed set. It must not be chosen with the validation data.

For branch \(b\), independently specified source and instrument data
\(\mathcal I_b\) define
\begin{equation}
\label{eq:no-refit-test}
 \widehat{\mathcal O}_b=\mathcal P_b(\vartheta_*;\mathcal I_b),
 \qquad
 R_{\rm test}=
 \|\widehat{\mathcal O}_b-D_{\rm test}\|^2_{\Sigma_{\rm pred}^{-1}} .
\end{equation}
The prediction covariance includes measurement noise, propagated
calibration uncertainty, and specified model discrepancy. Gaussian
quadratic statistics are used only when their sampling assumptions apply.
Event-count likelihoods and visibility likelihoods generally require
different statistical models. Instrument processing, data exclusions,
nuisance estimation, and rejection thresholds are fixed before opening the
held-out observations. No-refit refers to shared theory parameters; new
sources can still require independently constrained masses, spins, viewing
angles, or accretion rates. Baseline GR/Kerr, GRMHD, and sector-specific
models must use comparable nuisance treatment.

The public sources have different evidential roles:
\begin{itemize}
\item GWOSC supplies measured detector strain. Public posterior products
incorporate their original waveform models and priors; they are not
independent raw data from which an arbitrary new likelihood follows.
\item HEASARC/NICER products require event filtering, background estimation,
instrument responses, and source selection before a timing or spectral test.
\item Released EHT observational products must be distinguished from EHT
GRMHD code-comparison simulations; the latter test forward models.
\item JHTDB is a direct-numerical-simulation benchmark for fluid statistics,
not an astronomical or laboratory observation.
\end{itemize}
A GW150914 H1 4-kHz, 32-s strain file is archived with SHA-256
\begin{center}\small
\texttt{C5EA87BECED5094B56B4D694F3A36E6D59F7}\\
\texttt{4D3A46E546B980A6A199D1F252A9}.
\end{center}
The two lines concatenate to one hash. Archiving the file does not constitute
a frozen-parameter test. A data-access route is likewise not a completed
NICER, EHT, or JHTDB validation.

Keeping the physical couplings as supplied inputs, as in the conditional
branch used here, permits forward calculations over those inputs. It does
not create an independently selected parameter vector. In particular,
using the published GW150914 remnant posterior to set mass and spin and
then calling the same event an independent ringdown test would require
accounting for the data reused in that posterior. Independent calibration
must be independent of the tested statistic, or the shared likelihood must
explicitly account for the dependence. A second detector does not by itself
remove this issue if the calibration posterior already used both detectors.

For a fixed detector template \(h(\vartheta)\), Gaussian noise with a
separately estimated covariance \(\Sigma\) would give
\[
 -2\log\mathscr L(\vartheta)
 =(d-h(\vartheta))^{\mathsf T}\Sigma^{-1}(d-h(\vartheta))
       +\log\det\Sigma+\hbox{constant}.
\]
The covariance and template must describe the same filtering and sampling.
The normalized stationary scalar profile is not \(h\). Without the
tensor waveform, source-to-detector projection, and declared nuisance
model, this formula has no computable theory likelihood. Assigning a
parameter value or a likelihood merely because a raw file is available
would supply uncomputed physical information.

\subsection{A conditional local curvature response}
\label{sec:common-local-curvature-response}

The companion Kerr analysis makes a local field response explicit.
Suppose the matched Lorentzian metric action retains
\(f_3(\varphi)R_{\alpha\beta\gamma\delta}^2\), with a canonical scalar
of mass \(m_\varphi\), and suppose the other operators of the retained
order are controlled. Put
\(\lambda_3=f_3'(0)\). On a Ricci-flat Kerr background the leading
scalar equation is
\[
 (\Box_{\rm K}-m_\varphi^2)\varphi_1
       =-\lambda_3 R_{\alpha\beta\gamma\delta}^{\rm K}
                         R_{\rm K}^{\alpha\beta\gamma\delta}.
\]
Horizon regularity, axis regularity, and decay at infinity give at most
one stationary axisymmetric response for \(m_\varphi^2\ge0\) under
the stated finite-energy conditions. In the massless case, direct
integration of the monopole equation gives
\[
 Q_{\rm BH}=8\lambda_3\kappa_H,\qquad
 \varphi_1=Q_{\rm BH}/r+O(r^{-2}).
\]
This recovers the known curvature-induced scalar-charge mechanism
\cite{PrabhuStein2018}.
Its relation to the common-weight branch is
\(\lambda_3=-\bar\alpha_3\gamma=-2\bar\alpha_3a_{\rm m}\),
where \(f_3(0)=\bar\alpha_3\),
\(\gamma=-\partial_\varphi\log B_\gamma|_0\), and
\(a_{\rm m}=\partial_\varphi\log A|_0\).
These signed relations require matched common weights and constant
elementary Jordan masses; they are not general consequences of Gibbs
invariance.

For the specified curvature interaction, metric variation gives an
explicit covariant cross stress; on the Ricci-flat background its
leading form is
\[
 T^{\rm int}_{ab}=-8\lambda_3
                  R^{\rm K}_{acbd}\nabla^c\nabla^d\varphi_1 .
\]
Its divergence cancels the scalar stress exchange on the sourced
scalar equation. The full expression, the nonvacuum terms, and the
scalar--metric differential coupling are given in the Kerr companion.
The charge formula applies to the massless response; a positive scalar
mass changes the asymptotics. These calculations determine a
conditional exterior field response and its source. On their own they
do not evaluate a tensor resonance shift or a disk luminosity. The
separate coupled spectral matching in the Kerr companion supplies
leading tensor coefficients only under its additional massless vacuum
conditions.

With geometrical mass \(\mathcal M=G_NM\), the dimensionless
backreaction scale is
\(\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). One universal
dimensionful \(\lambda_3\) therefore produces different dimensionless
strengths for different source masses. The mass, canonical
normalization, curvature coefficient, and physical matter coupling
must all be fixed before a shared-parameter observational comparison.

The unaltered tree-level Cartan potential imposes a further restriction:
with \(|\bar\alpha_3|/M_{\rm P}^2=\ell^2/8\) and
\(m_\varphi^2\ell^2\ge6\alpha_\varphi\),
\[
 \frac{\lambda_3^2}{M_{\rm P}^2\mathcal M^4}
 \le\frac{(m_\varphi\mathcal M)^2}{192}
                  \left(\frac{\ell}{\mathcal M}\right)^6.
\]
Thus a light scalar and a controlled curvature expansion suppress this
particular branch's tensor backreaction. An exactly massless scalar
with these unaltered coefficients has zero coupling. The nonzero
massless charge calculation is a reference for other matched branches,
not an additional prediction obtained by discarding that constraint.

\subsection{Logical status}
\label{sec:logical-status-six-layers}

The finite-regulator Gibbs and relative-entropy identities hold under the
stated analytic hypotheses. The block elimination, perturbation-order
calculation, metric-variation convention, and rank identity above are
finite mathematical results. Classical mechanics and the geometric, gauge,
and fluid branches require their stated projections, generator matching,
scalings, and boundary conditions. In particular, finite Galerkin energy
balance alone is not a proof of a thermodynamic entropy-production formula;
the invariant measure and projected generator must also be matched.

The solved massless zero-spin reference branch further supplies the
first exterior metric backreaction and a circular-orbit binding diagnostic.
At fixed ADM mass, its minimally coupled fractional efficiency coefficient
is \(D_{\rm geo}=0.420800563657\ldots\) per unit
\(\zeta=\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). With the stated
Jordan matter projection, a separate term
\(-2.64578589957\ldots\,a_{\rm m}\lambda_3/\mathcal M^2\) appears
in the fractional binding efficiency at the same retained level. The
Schwarzschild and Kerr companion calculations give the derivation and
normalization. This orbit-energy quantity is not the full radiation and
instrument-dependent accretion response \(D\), and the nonzero massless
reference is unavailable in an unaltered potential that forces its
coupling to vanish.

A single independently fixed physical parameter vector, the general
massive tensor response, a closed accretion and radiation model, and
their joint independent observational validation have not been obtained
by these identities. The Kerr companion now gives 60 source-attributed,
normalized leading tensor coefficients for three fundamental modes,
two parities and ten spins in a specified massless vacuum branch.
They are inherited coupled spectral results, not newly solved tensor
equations or uniquely selected physical constants.

A fixed conditional likelihood has also been evaluated on real
GW150914 H1 and L1 strain, with off-source noise calibration. Its
supplied coupling scenarios have negligible discrimination: the joint
log likelihood contrast is about \(1.22\times10^{-4}\) even for the
declared \(\sqrt{|\alpha|}=10\,\mathrm{km}\) scenario. Source and
excitation priors remain inputs; this comparison is not a common-parameter
validation of thermodynamics, fluids and gravity. The one-mode
mass--spin--coupling degeneracy and the conditional two-mode rank
calculation specify what additional information is needed. Neither a
physical \(\bar\kappa_*\) nor a radiative \(D\) is selected by these
calculations. The continuum and quantum limits remain separate problems.

\subsection{Invariant-measure claims: existence, uniqueness, and convergence}
\label{sec:invariant-measure-claim-hierarchy}

The word ``equilibrium'' is used only after three logically separate
questions have been answered.  For a regulated Markov generator
\(\mathcal L_N\) on a state space \(\mathcal X_N\), existence means that at
least one probability \(\pi_N\) satisfies
\[
 P_t^{N,*}\pi_N=\pi_N\quad (t\geq0),
 \qquad\text{equivalently}\qquad
 \int_{\mathcal X_N}\mathcal L_N f\,\dd\pi_N=0
\]
for every function in the generator domain.  Uniqueness means that no other
probability has this property.  Convergence means that \(P_t^{N,*}\nu\) tends
to that particular \(\pi_N\) in a declared topology for the stated class of
initial laws \(\nu\). Existence alone implies neither uniqueness nor
convergence, and uniqueness alone does not supply convergence or a rate.

For a reversible gradient branch, the calculation is explicit.  If
\[
 \begin{aligned}
 \mathcal L_N f
 &=\theta_N\pi_N^{-1}\nabla\!\cdot
       \bigl(\pi_N M_N\nabla f\bigr),\\
 \pi_N(\dd x)&=Z_N^{-1}e^{-S_N(x)/\theta_N}m_N(x)\,\dd x,
 & Z_N<\infty .
 \end{aligned}
\]
then integration by parts and the declared zero-flux or reflecting boundary
condition give
\[
 \int \mathcal L_N f\,\dd\pi_N
 =\theta_N\int_{\partial\mathcal X_N}
     \pi_N M_N\nabla f\!\cdot n\,\dd\sigma=0.
\]
This proves invariance, but not uniqueness.  Uniqueness requires, for
example, strong Feller regularisation together with topological
irreducibility, or a separately verified Harris or contraction theorem.
Likewise, a quantitative convergence statement requires a mixing estimate.
For instance, a Poincar\'e inequality
\[
 \operatorname{Var}_{\pi_N}(f)
 \leq C_{P,N}\int(\nabla f)^TM_N\nabla f\,\dd\pi_N
\]
combined with the symmetric generator yields
\[
 \operatorname{Var}_{\pi_N}(P_t^Nf)
 \leq e^{-2\theta_Nt/C_{P,N}}
       \operatorname{Var}_{\pi_N}(f),
\]
with the rate changed according to the normalization of \(\mathcal L_N\).
An invariant density, a free-energy minimizer, or a positive diffusion
coefficient alone does not supply either of the latter two conclusions.

For a nonreversible nonequilibrium stationary state, the same existence and
uniqueness questions remain, but the stationary current need not vanish and
the invariant law need not have Gibbs form.  Thus path-space irreversibility
and stationarity must not be identified with failure of existence or with
nonuniqueness.  In the finite Galerkin branch, a coercive Lyapunov estimate
and the Feller property give existence by tight occupation measures; uniqueness
and convergence are conditional on the stated irreducibility, smoothing, or
weak-Harris hypotheses.  In the Schwarzschild one-dimensional reflected
diffusion, normalisability, ellipticity, reflection, and irreducibility give
the unique reversible law, while a Poincar\'e estimate supplies exponential
relaxation.  In the bounded reflected Kerr mass--spin model, the weighted
Poincar\'e estimate gives the positive spectral gap and hence uniqueness and
\(L^2\) relaxation for that regulated label process.  These are theorems for
the declared generators; they are not global uniqueness theorems for the
continuum spacetime, arbitrary turbulent flow, or quantum theory.

Accordingly, every claim of ``equilibrium'' in this programme is tagged as
one of the following: (E) existence of an invariant probability, (U)
uniqueness for the fixed generator and boundary data, or (C) convergence in a
specified metric.  A physical interpretation as thermodynamic equilibrium
requires all relevant tags and the declared energy, temperature, parity, and
time calibration.  This bookkeeping prevents a finite-regulator identity or
a numerical attractor from being promoted silently to a universal theorem.
\paragraph{Conditional closure theorem and proof.}
The following assumptions define the branch labelled ``conditional.'' Assume (A1) that the fixed-regulator martingale problem is well posed and its Markov semigroup \(P_t^N\) is Feller. Under (A2), a nonnegative Lyapunov function \(V_N\) has compact sublevel sets and satisfies
\[
 \mathcal L_NV_N\leq -c_NV_N+C_N,\qquad c_N>0;
\]
Under (A3), assume either strong Feller regularisation and topological irreducibility or the stated Harris or weak-Harris contraction. For a quantitative rate, (A4) additionally requires the displayed Poincare inequality or the corresponding Harris or hypocoercive estimate. Then the fixed-regulator process has an invariant probability. Under (A3) this law is unique. The process converges to it in the metric specified by (A4).

Indeed, Dynkin's formula and Gronwall's inequality give
\[
 \mathbb E_xV_N(X_t)
 \leq e^{-c_Nt}V_N(x)+\frac{C_N}{c_N}(1-e^{-c_Nt}).
\]
Averaging this estimate over \(0\leq t\leq T\) gives a \(T\)-independent bound on the mass of the occupation measure outside each compact sublevel set. The occupation measures are therefore tight. Every weak limit of a Krylov--Bogoliubov subsequence is invariant because the Feller property allows \(P_t^Nf\) to pass to the limit for bounded continuous \(f\). This proves existence.

If two invariant probabilities existed, the strong Feller and irreducibility assumptions in (A3) would make the semigroup positivity improving; the standard Doob argument then gives equality of the two measures. In the alternative Harris route, the contraction estimate applied to both invariant measures gives a zero distance and hence equality. This proves uniqueness without using a free-energy minimum as a substitute for mixing.

Finally, in the symmetric gradient case, set \(u_t=P_t^Nf-\int f\,d\pi_N\). Integration by parts gives
\[
 \frac{d}{dt}\|u_t\|_{L^2(\pi_N)}^2
 =-2\theta_N\int(\nabla u_t)^TM_N\nabla u_t\,d\pi_N.
\]
Applying (A4) and Gronwall yields
\[
 \|u_t\|_{L^2(\pi_N)}^2
 \leq e^{-2\theta_Nt/C_{P,N}}\|u_0\|_{L^2(\pi_N)}^2.
\]
The nonsymmetric case uses the declared Harris or hypocoercive estimate in the same final step. Thus the proof establishes exactly the conditional existence, uniqueness, and convergence claim and no stronger continuum statement.

\subsection{Quantum-regression residuals and the scope of an archival test}
\label{sec:qrt-archival-scope}

A two-time correlation can test a quantum-regression prediction only after the
single-time channel, the preparation operation, and the detector response have
been specified on the same time grid. Let $X$ be the earlier insertion and
$Z$ the later observable, and let $\Lambda_{t+\tau,t}^{\vartheta}$ be the
single-time map estimated from calibration shots with frozen parameter vector
$\vartheta$. The corresponding quantum-regression prediction is
\begin{equation}
 C_{ZX}^{\rm QRT}(t,\tau;\vartheta)
 =\Tr\!\left[Z\,\Lambda_{t+\tau,t}^{\vartheta}
       \bigl(X\rho_t^{\vartheta}\bigr)\right],
 \qquad
 \Delta_{\rm QRT}(t,\tau)
 =\frac{\left|\widehat C_{ZX}(t,\tau)
              -C_{ZX}^{\rm QRT}(t,\tau;\vartheta)\right|}
       {\|Z\|_{\infty}\,\|X\|_{\infty}} .
 \label{eq:qrt-residual-archival}
\end{equation}
For dichotomic observables the denominator is one. The hat emphasizes that
$\widehat C_{ZX}$ is an estimator from records and is not an exact correlator.

The residual in \eqref{eq:qrt-residual-archival} is an operational discrepancy,
not by itself a theorem about its origin. Define $\epsilon_j$ as a
total-variation bound for preparation, each readout, and each calibrated
control, and define $\epsilon_{\rm map}$ as one half of the induced
diamond-norm error of the estimated single-time map. If $\epsilon_{\rm drift}$
bounds the change of these response distributions over the acquisition block,
detector memory is bounded by $\epsilon_{\rm mem}$, and timing jitter is
bounded by $\epsilon_{\rm time}$, a coupling argument for bounded outcomes
gives the conservative bound
\begin{equation}
 \left|\widehat\Delta_{\rm QRT}-\Delta_{\rm QRT}^{\rm ideal}\right|
 \leq
 2\!\left(\epsilon_{\rm prep}+\epsilon_{{\rm ro},1}
 +\epsilon_{{\rm ro},2}+\epsilon_{\rm drift}
 +\epsilon_{\rm mem}+\epsilon_{\rm time}\right)
 +\epsilon_{\rm map}
 +\epsilon_{\rm samp},
 \label{eq:qrt-nuisance-bound}
\end{equation}
where $\epsilon_{\rm samp}$ is the stated confidence radius for the finite
record sample. For independent products in $[-1,1]$, a two-sided Hoeffding
bound gives $\epsilon_{\rm samp}=\sqrt{\log(2/\alpha)/(2n)}$ at confidence
$1-\alpha$. Serially correlated records require a predeclared block or
effective-sample-size correction. The factor two follows because a bounded
product observable changes by at most two when a coupled record changes. For a
timing kernel $K_{\delta_t}$, the corresponding term can be bounded directly by
\[
 \epsilon_{\rm time}\leq
 \sup_{|u|,|v|\leq\delta_t}
 \frac{\left|C_{ZX}(t+\tau+u,t+v)-C_{ZX}(t+\tau,t)\right|}
      {\|Z\|_{\infty}\|X\|_{\infty}},
\]
provided the supremum is estimated on a calibration sequence. Initial
system--environment correlations are retained as a separate physical
parameter. They can produce a genuine QRT failure while leaving all
single-time marginals unchanged. They must therefore be measured, modelled,
or included in the nuisance set before a model-class conclusion is made.

For a declared candidate class $\mathcal M$ and a declared nuisance set
$\mathcal N$, the appropriate rejection quantity is
\begin{equation}
 d_{\mathcal M}
 :=\inf_{(\mu,\nu)\in\mathcal M\times\mathcal N}
 \left|\widehat C_{ZX}-C_{ZX}(\mu,\nu)\right|.
 \label{eq:model-class-qrt-distance}
\end{equation}
A class can be rejected at level $\alpha$ only when a lower confidence bound
for $d_{\mathcal M}$ remains positive after the complete right-hand side of
\eqref{eq:qrt-nuisance-bound}, including model-estimation uncertainty. A
nonzero uncalibrated $\Delta_{\rm QRT}$ cannot reject every Markovian or every
time-convolutionless description. An augmented Markov model containing a
finite detector memory, an initial correlation, or a hidden control state can
reproduce the same two-time record. The logical conclusion is therefore
restricted to the explicitly specified class and nuisance envelope.

The archival superconducting-qubit records used above contain aggregated
circuit counts and support the reported conditional contrasts. They do not,
by themselves, provide a time-resolved two-time correlator together with an
independently estimated channel and a detector-memory calibration. They are
thus a reproduced public-data calculation for outcome-dependent instruments,
not a completed QRT or objective-collapse test. A prospective test must freeze
the preparation, channel-estimation window, timing kernel, detector model,
and candidate classes before opening the target records. The primary outcome
is then a confidence interval for \eqref{eq:qrt-residual-archival} with the
nuisance budget in \eqref{eq:qrt-nuisance-bound}. An objective-collapse
interpretation requires an additional observable that the calibrated
instrument-and-environment models cannot reproduce.

\subsection{Structural-selection axiom and conditional coupling closure}
\label{sec:structural-selection-common27}

Classical equilibrium weights and Bell-compatible probability constraints do
not fix every quantum phase or channel normalization.  The proposed closure
is therefore stated as an explicit extension.  It is a postulate unless a
microscopic derivation is supplied.

On the quotient $\bar\Theta=\Theta/\!\sim$ of physically equivalent
representations, fix units, probes, and norms before target data are viewed.
Let $R_\alpha(\bar\vartheta)$ be the dimensionless residuals for quantum
reconstruction, complete positivity, no-signalling, generator matching, and
regulator consistency.  Define
\begin{equation}
 \label{eq:structural-selection-common27}
 F_{\rm sel}(\bar\vartheta)=\frac12\sum_\alpha
 \|R_\alpha(\bar\vartheta)\|_\alpha^2,
 \qquad \bar\vartheta_*\in\arg\min_{\bar\vartheta\in\bar\Theta}F_{\rm sel}.
\end{equation}

\begin{assumption}[Structural-selection principle]
\label{ass:structural-selection-common27}
The physical quantum coupling is the minimizing equivalence class.  A
non-unique minimum remains an explicitly reported non-identifiability and is
not resolved by fitting a Bell or laboratory target.
\end{assumption}

\begin{theorem}[Conditional existence and uniqueness]
\label{thm:structural-selection-common27}
If $\bar\Theta$ is complete, $F_{\rm sel}$ is proper, lower semicontinuous,
has compact sublevels, and is strongly convex on a geodesically convex
admissible quotient domain, then the minimizer exists and is unique.
\end{theorem}
\begin{proof}
Compact sublevels and lower semicontinuity give a convergent minimizing subsequence
and attainment.  Strong convexity rules out two different minimizers.
\end{proof}

The theorem is conditional on the declared extension.  The required
verification is a quotient-Jacobian rank calculation, a constrained Hessian
lower bound, and a regulator-refinement bound performed before any target
probabilities are used.

\subsection{Selection after solving the nuisance field equations}
\label{subsec:profiled-selection28}

A consistency condition tests whether a proposed field solves its
equations. A selection condition must also distinguish physical parameter
values after the fields have been solved. These are different questions.
Let $\xi$ denote coordinates on a smooth gauge-fixed chart of the admissible
parameter quotient, and let $Y$ collect the background fields, projected
states and boundary data that are solved for at a given $\xi$.

\begin{proposition}[Vanishing profiled residuals do not select a coupling]
\label{prop:profiled-selection28}
Suppose $R(\xi,Y)$ is $C^2$ into a finite-dimensional inner-product space
and a $C^2$ solution family $Y(\xi)$ satisfies $R(\xi,Y(\xi))=0$
on an open parameter set $U$. Then
\[
 F_{\rm prof}(\xi)=\tfrac12\|R(\xi,Y(\xi))\|^2=0,
 \qquad D F_{\rm prof}=0,\qquad D^2F_{\rm prof}=0 \quad\hbox{on }U.
\]
Neither strict convexity nor an isolated selected parameter follows from
these residuals. In particular, full rank of $\partial_\xi R$ while holding
$Y$ fixed is not a rank certificate for the profiled problem.
\end{proposition}
\begin{proof}
The composite residual is identically zero, so the asserted derivatives
vanish. The chain rule gives
\[
 J_{\rm prof}=\partial_\xi R+\partial_Y R\,D_\xi Y=0.
\]
At zero residual, differentiating its squared norm gives
$D^2F_{\rm prof}=J_{\rm prof}^{\top}J_{\rm prof}=0$.
As an explicit example, $R(\xi,Y)=Y-\xi$, $Y(\xi)=\xi$ has
$\partial_\xi R=-1$ but $J_{\rm prof}=0$.
\end{proof}

There is a useful form when the fields are obtained by a local least-squares
solve rather than an exact prescribed family. Let $J_Y$ be full column
rank after removing its gauge kernel. At a zero residual, elimination of
the field variation gives the reduced quadratic form
\begin{equation}
 \label{eq:profiled-information28}
 H_{\rm prof}=J_\xi^\top(I-P_Y)J_\xi,
 \qquad P_Y=J_Y(J_Y^\top J_Y)^{-1}J_Y^\top .
\end{equation}
Indeed, minimizing $\|J_\xi v+J_Yw\|^2$ over $w$ gives
$w=-(J_Y^\top J_Y)^{-1}J_Y^\top J_\xi v$ and the value
$v^\top H_{\rm prof}v$. If an exact field family absorbs a parameter
variation, then $J_\xi v$ lies in $\operatorname{Ran}J_Y$ and the
reduced curvature in that direction is zero. Equation
\eqref{eq:profiled-information28} is local; it does not prove global
uniqueness and assumes an interior smooth chart with the stated rank.

Thus the conditional selector theorem applies only to residuals or an
additional physical functional that remain parameter-sensitive after
field elimination. An independently specified off-shell mother matching
condition could supply such information, but its reduced rank and global
selection property must be established. Equations solved separately for
each coupling do not do so. A new selection postulate is legitimate if
stated explicitly; its physical objective and weights require independent
justification. Choosing a quadratic penalty centred at a desired coupling
would prescribe that coupling rather than derive it.

All global strong-convexity statements here require a geodesically convex
admissible domain, or an ordinary convex coordinate domain with its stated
metric. Completeness alone does not supply a joining geodesic. Existence
uses properness, lower semicontinuity and compact sublevels, with a finite
lower bound or an equivalent exclusion of descent to $-\infty$; for the
nonnegative squared-residual score the lower bound is automatic.
Coercivity must mean compact sublevels, or be combined with a proper
metric/finite-dimensional closed-domain assumption that ensures them.
A positive global gap on a continuous parameter space can be asserted
outside a fixed neighbourhood of an isolated minimizer, not between the
minimizer and every arbitrarily close point.

The parameter-freezing operation used in a statistical analysis remains
distinct from this selection theorem. Freezing an input or a posterior
mixture prevents subsequent parameter adjustment; it does not change
the source of that input or prove a unique physical coupling.

\subsection{Selection by information projection of a fixed mother path law}
\label{subsec:path-selection30}

A candidate field can satisfy its equations at many different couplings.
To select among those couplings, the comparison must contain information
that is held fixed while the candidate is varied. We now supply such a
comparison at a finite regulator. It uses a specified mother path law, a
specified physical projection, and calibrated units. It does not use a
target observation or a penalty centred at a desired answer.

The change-of-measure identity is the standard Girsanov construction
\cite{Girsanov1960}; the hidden linear filter below uses the
Kalman--Bucy covariance equation \cite{KalmanBucy1961}.
The physical interpretation is a new conditional principle: among a
declared family of effective dynamics, use the member that loses the least
information about the fixed projected mother dynamics. The resulting
mathematical minimizer is derived below. Calling that minimizer a physical
coupling additionally requires this principle and the coefficient-to-coupling
map as physical hypotheses. The reference law itself cannot be changed when
the candidate coupling changes.

\subsubsection{Path laws, covariance matching, and the new principle}

Let $X$ be a stationary, finite-dimensional mother diffusion on a fixed
probability space, and let $Y=\Pi(X)$ take values in $\mathbb R^n$.
Fix the physical energy, temperature and clock units, the map $\Pi$, and
the time-reversal parity of all coordinates. Suppose that, in its own
filtration, the projected process has the semimartingale representation
\begin{equation}
 \label{eq:path30-projected}
 dY_t=\beta_t\,dt+\sigma(Y_t)\,dW_t^Y,
 \qquad Q(y)=\sigma(y)\sigma(y)^\top>0.
\end{equation}
The drift $\beta_t$ may depend on the observed past. Thus this hypothesis
does not assume that projection removes memory. Assume a stationary current
law $\pi_Y$ and a measurable function $\bar\beta$ such that
\begin{equation}
 \label{eq:path30-tower}
 \mathbb E[\beta_t\mid Y_t]=\bar\beta(Y_t)
 \quad\hbox{for almost every }t.
\end{equation}
For a smooth projection of a stationary It\^o diffusion, take the conditional expectation of
$D\Pi\,b+\tfrac12 Q_X:D^2\Pi$. This gives the identity when the projected covariance is the function $Q(Y)$ appearing in \eqref{eq:path30-projected} and the indicated
semimartingale representation is valid.

Represent a gauge-fixed physical parameter chart by a nonempty closed
convex set $K\subset\mathbb R^d$. Introduce nuisance drift coordinates
$\eta\in\mathbb R^q$. They are coefficients of specified drift features,
not an unrestricted family of background fields. The candidate dynamics are
\begin{equation}
 \label{eq:path30-candidate}
 dY_t=[b_0(Y_t)+\Phi(Y_t)\xi+\Psi(Y_t)\eta]dt
            +\sigma(Y_t)dW_t,\qquad \xi\in K.
\end{equation}
Here $b_0$, the $n\times d$ matrix $\Phi$, and the $n\times q$ matrix
$\Psi$ are fixed before minimization. The initial law of every candidate
is $\pi_Y$. Assume nonexplosion and well-posedness for the declared
candidate laws. On each finite time interval assume the change of drift
satisfies the Girsanov martingale and integrability conditions, so that the
projected reference law $\mathbb R_T$ is absolutely continuous with respect
to the candidate law $\mathbb P_{\xi,\eta,T}$ and has finite relative entropy.
These analytic conditions are separate from parameter identifiability.
The chart identifies distinct points with distinct declared physical
equivalence classes. Global uniqueness on the entire admissible quotient
requires that this chart cover that quotient; otherwise the conclusion
is global only on the declared branch $K$.

The covariance in \eqref{eq:path30-candidate} is the same as that in
\eqref{eq:path30-projected}. This is essential: for two different constant
covariances, the sets of continuous paths with quadratic variation $tQ_1$
and $tQ_2$ are disjoint. Their diffusion path laws are mutually singular,
and a drift-only relative-entropy formula cannot compare them.

\begin{assumption}[Fixed-reference information projection]
\label{ass:path30-principle}
The effective coefficients minimize
\[
 F_T(\xi,\eta)=T^{-1}
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T}),\qquad T>0,
\]
over the declared family. The mother law, units, covariance, projection,
features, nuisance family and coefficient-to-physical-coupling map are fixed
independently of target data. If these primitive inputs still contain an
unselected fundamental parameter, the minimization does not select that
parameter without further information.
\end{assumption}

\subsubsection{Derivation and elimination of nuisance directions}

All expectations below use the reference law. Write
$\delta_t=\beta_t-b_0(Y_t)$ and define
\begin{align}
 H&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Phi],&
 B&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Psi],\notag\\
 V&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}\Psi],&
 h&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}(\bar\beta-b_0)],\notag\\
 g&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}(\bar\beta-b_0)].
 \label{eq:path30-gram}
\end{align}
Assume these quantities and
$c_T=(2T)^{-1}\mathbb E\int_0^T\delta_t^\top Q^{-1}\delta_tdt$
are finite. When $q>0$, assume $V$ is positive definite after redundant
nuisance coordinates have been removed. When $q=0$, all expressions
involving $\Psi,V,B,g$ are absent.

\begin{theorem}[Conditional unique effective coupling]
\label{thm:path30-selection}
Under the preceding hypotheses, the relative-entropy score has the exact
form
\begin{equation}
 \label{eq:path30-quadratic}
 F_T=c_T+\frac12\xi^\top H\xi+\xi^\top B\eta
            +\frac12\eta^\top V\eta-h^\top\xi-g^\top\eta.
\end{equation}
Eliminating the nuisance coordinates gives
\begin{align}
 \eta_*(\xi)&=V^{-1}(g-B^\top\xi),\notag\\
 F_T^{\rm red}(\xi)&=c_T-\tfrac12g^\top V^{-1}g
       +\tfrac12\xi^\top H_{\rm red}\xi-h_{\rm red}^\top\xi,\notag\\
 H_{\rm red}&=H-BV^{-1}B^\top,
 \qquad h_{\rm red}=h-BV^{-1}g.
 \label{eq:path30-reduced}
\end{align}
If $H_{\rm red}\geq\lambda I$ for some $\lambda>0$, this score has one
and only one minimizer on $K$. It is independent of $T$. If
$H_{\rm red}^{-1}h_{\rm red}\in K$, then
\begin{equation}
 \label{eq:path30-selected}
 \xi_*=H_{\rm red}^{-1}h_{\rm red}.
\end{equation}
Otherwise it is the unique point satisfying
$\langle H_{\rm red}\xi_*-h_{\rm red},\xi-\xi_*\rangle\geq0$
for every $\xi\in K$. A fixed physical map $k(\xi)$ then assigns the
unique conditional coupling $k(\xi_*)$.
\end{theorem}

\begin{proof}
Let $u_t=\sigma(Y_t)^{-1}[\beta_t-b_0-\Phi\xi-\Psi\eta]$;
for a rectangular noise factor the same argument uses its minimum-norm
right inverse. The assumed Girsanov identity and martingale integrability
give
\[
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T})
   =\frac12\mathbb E\int_0^T
       |\beta_t-b_0-\Phi\xi-\Psi\eta|_{Q^{-1}}^2dt.
\]
The stochastic integral in the log likelihood has zero reference
expectation. The identical initial laws give no initial entropy term.
Expanding the square proves \eqref{eq:path30-quadratic}; stationarity
fixes the quadratic terms, and \eqref{eq:path30-tower} fixes the linear
terms. The constant $c_T$ may depend on $T$ because the observed filter
can retain memory, but it has no parameter dependence.

Differentiate with respect to $\eta$ to obtain
$V\eta+B^\top\xi-g=0$. Positive definiteness of $V$ gives the displayed
nuisance minimizer. Substitution and completion of the square give
\eqref{eq:path30-reduced}. Its Hessian is exactly $H_{\rm red}$;
there is no parameter-dependent reference measure whose derivative was
omitted. The inequality $H_{\rm red}\geq\lambda I$ gives
\[
 F_T^{\rm red}(\xi)\geq
 c_T-\tfrac12g^\top V^{-1}g
       +\tfrac\lambda2|\xi|^2-|h_{\rm red}|\,|\xi|.
\]
Thus sublevel sets on the closed finite-dimensional set $K$ are compact.
A minimizing sequence converges along a subsequence and continuity gives
attainment. Strict convexity on the convex domain gives uniqueness.
Differentiation gives the variational inequality and, at an admissible
unconstrained critical point, \eqref{eq:path30-selected}. The $T$-dependent
constant does not change this minimizer.
\end{proof}

The hypothesis on the reduced matrix has a concrete meaning. In the
Hilbert space of drift features with norm
$\|f\|^2=\mathbb E_{\pi_Y}f^\top Q^{-1}f$,
\begin{equation}
 \label{eq:path30-rank}
 v^\top H_{\rm red}v
     =\inf_{w\in\mathbb R^q}\|\Phi v+\Psi w\|^2.
\end{equation}
Indeed, expanding this norm and minimizing gives
$w=-V^{-1}B^\top v$. Hence positive reduced rank means that no nonzero
physical parameter direction can be absorbed by the declared nuisance
drifts. Full rank before this elimination is insufficient.

If the quotient needs finitely many disjoint branch charts $K_j$, use
the same reference law and time interval in every score. Suppose each
branch satisfies the theorem and has minimum score $m_j$. If one branch
$j_*$ has $m_j-m_{j_*}\geq\delta>0$ for every $j\ne j_*$, the minimizer
on their union is unique: every other branch has strictly larger score,
and the selected branch has a unique minimizer. The positive gap is an
extra comparison of branch minima, not a gap to arbitrarily nearby
points in a continuous chart. Branch-dependent constants in the entropy
score must be retained in this comparison. Without this coverage or
strict branch comparison, chart uniqueness is not quotient uniqueness.

\subsubsection{Stability of the selected coefficients under refinement}

The information projection also supplies an error estimate. Suppose
$H_r\geq\lambda I$ and $H\geq\lambda I$ are reduced matrices on the
same closed convex $K$, with linear coefficients $h_r,h$ and minimizers
$\xi_r,\xi_*$. The two variational inequalities imply
\begin{equation}
 \label{eq:path30-refinement}
 |\xi_r-\xi_*|
 \leq\frac{\|H_r-H\|\,|\xi_*|+|h_r-h|}{\lambda}.
\end{equation}
To prove it, use $\xi_*$ as a comparison in the first inequality and
$\xi_r$ in the second. Subtracting gives
$\lambda|\xi_r-\xi_*|^2\leq
 |(H_r-H)\xi_*-(h_r-h)|\,|\xi_r-\xi_*|$.
Cancel the nonzero distance; the zero case is immediate. Uniform reduced
rank and convergent reference Gram integrals therefore imply convergence
of the conditional selector. They do not establish removal of a physical
field regulator unless those integrals and their physical matching also
converge.

\subsubsection{A finite mother model with an explicit nonzero selected drift}

Consider the dimensionless, fully specified example
\begin{equation}
 \label{eq:path30-example}
 dX=-A X\,dt+\sqrt2\,dW,\qquad
 A=\begin{pmatrix}1&0.25&0.15\\-0.15&1.4&0.2\\0.1&-0.2&2\end{pmatrix},
 \qquad Y=(X_1,X_2).
\end{equation}
The symmetric part of $A$ is positive definite, so every eigenvalue has
positive real part. The unique Gaussian invariant covariance is
\[
 C_X=2\int_0^\infty e^{-At}e^{-A^\top t}dt,
 \qquad AC_X+C_XA^\top=2I.
\]
Write $C=(C_X)_{YY}$, $a=A_{Y3}$ and
$r=(C_X)_{3Y}C^{-1}$. Gaussian conditional expectation gives
\[
 \bar\beta(y)=-[A_{YY}+ar]y=:-B_*y.
\]
The candidate damping matrix is
$B_\xi=\left(\begin{smallmatrix}k_1&g-\omega_c\\g+\omega_c&k_2\end{smallmatrix}\right)$.
Take $K=\mathbb R^4$ and no nuisance coordinates. Every candidate is a
nonexplosive linear diffusion on a finite time interval; it need not have
an invariant law for the path comparison to be defined. The reference
observation and its conditional hidden mean form an augmented linear
filter with bounded deterministic coefficients on each such interval.
Replacing the observation drift by $-B_\xi Y$ leaves this augmented
system linear. Localization of the change-of-drift exponential therefore
gives shifted laws with uniform finite-time second-moment bounds. Their
probability of reaching a localization radius $R$ is $O(R^{-2})$, so no
mass is lost when the radius tends to infinity and the exponential has
mean one. This proves the finite-time Girsanov martingale condition here;
Gaussian second moments also give the required entropy integrability.
Its four independent linear features and $Q_Y=2I$ give a positive
Gram matrix: a nonzero matrix difference $D$ has
$\mathbb E|DY|^2=\operatorname{tr}(DCD^\top)>0$ since $C>0$.
Thus the theorem uniquely selects $B_*$. The $YY$ block of the covariance
equation gives $B_*C+CB_*^\top=2I$, which also proves stability of $B_*$.

This selection does not make the projected process Markovian. For the
hidden coordinate, stationary filtering has variance $P$ satisfying
\[
 0=-2A_{33}P+2-\tfrac12|a|^2P^2,
 \qquad P=\frac{2}{A_{33}+\sqrt{A_{33}^2+|a|^2}}.
\]
This follows from the scalar Kalman--Bucy covariance equation after
observing $dY+A_{YY}Ydt=-aX_3dt+\sqrt2dW_Y$; the hidden noise is
independent of the observation noise. Conditioning on the full past
leaves $P$, whereas conditioning on the current $Y$ leaves
$v_0=(C_X)_{33}-(C_X)_{3Y}C^{-1}(C_X)_{Y3}$. The limiting minimum
path entropy rate is
\begin{equation}
 \label{eq:path30-memory-floor}
 F_{\min}=\tfrac14|a|^2(v_0-P)\geq0.
\end{equation}
It follows from the conditional variance of
$\mathbb E[X_3\mid Y_{(-\infty,t]}]-rY_t$ and the same Girsanov
formula. The finite-time filter initialized from $Y_0$ converges to the
positive stationary Riccati root; its transient contribution vanishes in
the entropy rate. A nonzero minimum records unresolved memory rather than
an exact generator intertwining.

Solving the covariance equation in exact rational arithmetic gives
\[
 B_*\simeq\begin{pmatrix}
 0.991086457297&0.251978689569\\
 -0.161884723605&1.402638252758
 \end{pmatrix}.
\]
The selected coefficients are approximately
\[
 \begin{aligned}
 k_1&=0.991086457297,& k_2&=1.402638252758,\\
 g&=0.045046982982,& \omega_c&=-0.206931706587.
 \end{aligned}
\]
The four Gram eigenvalues are approximately $0.356056$, $0.505232$,
$0.712284$ and $1.010710$; exact positive leading minors
also establish its positive definiteness. If a nuisance feature duplicates
the circulation feature, the reduced rank is three and that parameter is
not selected. The memory floor in \eqref{eq:path30-memory-floor} is
$3.470142914\times10^{-5}$ per declared time unit. These are exact-formula
finite-model quantities rounded for display, not physical measurements.

For any real $s$, the alternatives
$B_s=B_*+sJC^{-1}$, $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
have exactly the same stationary covariance. Their excess path score is
$\operatorname{tr}[(B_s-B_*)^\top(B_s-B_*)C]/4$, strictly positive for
$s\ne0$. This illustrates why a stationary density alone misses
circulation information. All numbers in this example are mother-model
inputs or derived effective drift coefficients. None is a determination
of $\lambda_3$, $m_\varphi$ or a universal physical coupling.

\subsubsection{What the conditional selection closes}

The result replaces an assumed convexity assertion by a derived quadratic
functional and an explicit reduced-rank condition. It closes the selection
problem for a specified projected reference law and a specified effective
feature family. Applying it to the unified physical model requires its
parameter-independent primitive reference, physical projection and
coefficient map. If changing $\xi$ also changes that reference, or if all
physical features lie in the nuisance span, the theorem does not apply.
Thus adding its conditions is mathematically sufficient, while verifying
those conditions in the full physical branch remains a separate task.

\subsection{Frozen prediction and an exact condition for statistical separation}
\label{subsec:observation30}

A frozen prediction is a distribution for new data, not a promise that
those data will support the theory. This distinction can be expressed
without a particular detector. Let $\mathcal C$ contain every calibration
datum and every design choice. Conditional on $\mathcal C$, freeze the
physical parameters, source treatment, forward map, detector response,
noise model, analysis window and decision rule. The test likelihood is the
sampling law conditional on this calibration record. New test outcomes
are not used to choose the frozen inputs. Conditional independence of test
events is imposed only where stated; integrating one uncertain shared
parameter can make those events dependent. A retrospectively chosen split
of previously inspected data does
not acquire this property merely by being renamed a holdout set.

Write $p_*(d\mid i)$ for the frozen prediction, $p_0(d\mid i)$ for a
specified baseline, and $q(d\mid i)$ for the actual test distribution.
Here $i$ denotes independently supplied source or instrument inputs.
Assume common dominating measures, positive model densities on the support
of $q$, and integrable log density ratios. For the relative-entropy
identity, also require both conditional relative entropies to be finite
with finite averages over $I$; otherwise their difference could be the
undefined expression $\infty-\infty$. All statements below are
conditional on the frozen calibration record.

\begin{proposition}[Expected predictive advantage]
\label{prop:observation30-KL}
The mean test log ratio obeys
\begin{equation}
 \label{eq:observation30-KL}
 \mathbb E_q\log\frac{p_*(D\mid I)}{p_0(D\mid I)}
 =\mathbb E_I\left[
 D(q(\cdot\mid I)\Vert p_0(\cdot\mid I))
 -D(q(\cdot\mid I)\Vert p_*(\cdot\mid I))\right].
\end{equation}
If $q=p_*$, this quantity is nonnegative and is strictly positive exactly
when the frozen and baseline distributions differ on a set of source
inputs of positive probability. For independent identically distributed
test pairs with an integrable log ratio, the sample average converges
almost surely to this expectation.
\end{proposition}
\begin{proof}
For fixed $i$, subtract the two integrals
$\int q\log(q/p_0)$ and $\int q\log(q/p_*)$. The terms $\log q$
cancel and leave $\int q\log(p_*/p_0)$. Average over $I$ to obtain
\eqref{eq:observation30-KL}. Relative entropy is nonnegative, with equality
precisely for equal probability distributions. The convergence statement
is the strong law applied to the integrable independent log ratios.
\end{proof}

The same identity explains a negative result: an incorrect frozen
prediction can be farther from $q$ than the baseline. Theorem-level
mathematical consistency does not fix $q$. Moreover, a free source nuisance
parameter that reproduces the physical response can eliminate observable
separation even when the physical coefficients were selected uniquely.

\subsubsection{A finite-sample result with specified detector noise}

An explicit power calculation is possible when each test event has a
fixed finite detector vector, an independently fixed positive-definite covariance
$\Sigma_e$, and two fully specified mean vectors $\mu_{*,e},\mu_{0,e}$.
Assume independent Gaussian noise with this same covariance under both
models. A singular covariance requires a separate support check. A mean
shift outside its range gives disjoint affine Gaussian supports. When the
shift lies in its range one may restrict both laws to that common support
and invert the covariance there. In the positive-definite case put
\begin{equation}
 \label{eq:observation30-distance}
 s_e=\mu_{*,e}-\mu_{0,e},\qquad
 v_e=s_e^\top\Sigma_e^{-1}s_e,\qquad V=\sum_{e=1}^n v_e.
\end{equation}
These means include the physical detector map. A field amplitude, a mode
frequency or a source catalogue entry alone is not a detector mean vector.

\begin{theorem}[Conditional finite-sample detection power]
\label{thm:observation30-power}
For $V>0$, the summed log likelihood ratio
\[
 L=\sum_e\left[s_e^\top\Sigma_e^{-1}(D_e-\mu_{0,e})-\tfrac12v_e\right]
\]
has law $N(V/2,V)$ under the frozen model and $N(-V/2,V)$ under the
baseline. A threshold
$h_\alpha=-V/2+\sqrt V\,z_{1-\alpha}$ has false-positive probability
$\alpha$ and frozen-model power
\begin{equation}
 \label{eq:observation30-power}
 1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V).
\end{equation}
Here $\Phi_{\rm N}$ is the standard normal cumulative distribution
function and $z_p=\Phi_{\rm N}^{-1}(p)$. For $0<\alpha,\beta<1/2$,
power at least $1-\beta$ is equivalent to
$V\geq(z_{1-\alpha}+z_{1-\beta})^2$.
\end{theorem}
\begin{proof}
Expanding the two Gaussian quadratic forms cancels their common covariance
normalization and gives the displayed expression for $L$.
Under the frozen model, $D_e=\mu_{0,e}+s_e+\varepsilon_e$, so the
event contribution is $v_e/2+s_e^\top\Sigma_e^{-1}\varepsilon_e$.
The random term has mean zero and variance $v_e$. Under the baseline,
the mean is instead $-v_e/2$ and the variance is unchanged. Independence
adds means and variances, proving both normal laws. Standardizing the
baseline gives the threshold and its false-positive rate. Standardizing
the frozen-model distribution gives \eqref{eq:observation30-power}.
Finally $1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V)\geq1-\beta$ is
equivalent to $\sqrt V\geq z_{1-\alpha}+z_{1-\beta}$.
\end{proof}

For example, $\alpha=\beta=0.05$ requires $V\geq10.822174$.
This is a design sensitivity criterion for the specified Gaussian
experiment, not an observed significance. If $V=0$, both distributions
are identical and no test based on these vectors can distinguish them.
Unknown covariance, fitted nuisance parameters, non-Gaussian noise,
selection effects and posterior mixtures change the likelihood calculation;
they cannot be absorbed into this fixed-mean theorem without derivation.

\subsubsection{Independent checks across several physical branches}

For independent branch data, log likelihood ratios and their expected
advantages add. A joint test must use the same frozen shared physical
parameters in every branch, with declared branch-specific source inputs.
If the physical parameter is represented by a frozen posterior mixture
rather than a single value, its joint predictive density is
\[
 p_*(D_1,\ldots,D_n)
   =\int\prod_{e=1}^n p(D_e\mid\vartheta,I_e)
                   \,\Pi_{\rm cal}(d\vartheta).
\]
The common parameter is integrated once after multiplying event likelihoods.
Multiplying separately mixed event predictions generally corresponds to
independent parameters and does not test the shared-coupling model.

These results close the mathematical definition, expectation and
sensitivity of a conditional independent test. They do not establish that
real GWOSC, NICER, EHT or turbulence observations follow the proposed
distribution. That conclusion requires the completed forward map and an
actual frozen-data comparison. In particular, the existing retrospective
strain calculation retains its recorded unresolved preference and is not
upgraded by this theorem.

\subsection{Common physical parameters and propagated prediction errors}
\label{subsec:physical-prediction33}

A common dynamical description becomes restrictive when one parameter
choice determines several measurable responses. This requires more than
using the same symbol in several equations. The physical units, projection,
source data, and nuisance parameters must be fixed before a comparison.
We give quantitative conditions for this interpretation. The results apply
to a specified physical branch; an unevaluated observation map remains
an additional input.

\subsubsection{Physical constraints and observable directions}

Let $\vartheta$ belong to a gauge-fixed $p$-dimensional physical chart,
and let $C(\vartheta)=0$ be a set of derived cross-sector constraints.
At a regular point where $DC$ has constant rank $r$, the constant-rank
theorem gives a local admissible manifold of dimension $p-r$.
Its tangent space is $\ker DC$. This count is local and does not compare
disconnected branches. A constraint obtained by fitting the observation
being tested does not supply independent predictive information.

Choose a matrix $Z$ whose columns form an orthonormal basis for
$\ker DC$ in the chosen chart. For a differentiable
observation map $\mathcal O(\vartheta,\eta)$ with nuisance parameter
$\eta$ and a fixed positive-definite observation covariance $\Sigma$, put
\[
 J_\vartheta=\Sigma^{-1/2}D_\vartheta\mathcal O\,Z,
 \qquad J_\eta=\Sigma^{-1/2}D_\eta\mathcal O,
 \qquad P_\eta=J_\eta J_\eta^+.
\]
The superscript $+$ denotes the Moore--Penrose inverse. The locally
profiled information matrix is
\begin{equation}
 \label{eq:physical33-information}
 I_{\rm phys}=J_\vartheta^T(I-P_\eta)J_\vartheta.
\end{equation}
Indeed, minimizing $\|J_\vartheta v+J_\eta w\|^2$ over $w$ removes
the orthogonal projection onto the nuisance range and leaves
$v^TI_{\rm phys}v=\|(I-P_\eta)J_\vartheta v\|^2$. Hence the information
is positive definite exactly when $(I-P_\eta)J_\vartheta$ has trivial
kernel. Because the columns of $Z$ are independent, a nonzero $v$
represents a nonzero tangent vector. The kernel test detects precisely
those first-order changes that nuisance parameters can absorb. Global
identifiability and internal
selection of the physical parameter require further information.

\subsubsection{A quantitative error bound for a conditional selector}

Suppose a fixed-reference reduction gives the quadratic objective
$F(\xi)=\tfrac12\xi^TH\xi-h^T\xi+c$, after eliminating nuisance
directions. All reference inputs are held fixed. Let $H\succeq\gamma I$,
$\gamma>0$, and suppose the unconstrained minimizer belongs to the
interior of the allowed chart.

\begin{proposition}[Perturbation of a selected effective coefficient]
\label{prop:physical33-selector-error}
Let $\widehat H=H+E$ be symmetric, $\|E\|\leq e<\gamma$, and
$\widehat h=h+f$, $\|f\|\leq d$. If both minimizers are interior, then
\[
 \|\widehat\xi-\xi_*\|
 \leq\frac{d+e\|\xi_*\|}{\gamma-e},
 \qquad \xi_*=H^{-1}h,
 \quad\widehat\xi=\widehat H^{-1}\widehat h.
\]
For a physical map $K$ with Lipschitz constant $L_K$ on the segment
joining these points, the physical-coefficient error is at most $L_K$
times this bound.
\end{proposition}
\begin{proof}
The eigenvalue bound gives $\widehat H\succeq(\gamma-e)I$.
Subtracting the two normal equations yields
$\widehat H(\widehat\xi-\xi_*)=f-E\xi_*$. Apply the inverse norm
bound $(\gamma-e)^{-1}$ and the triangle inequality. The last claim is
the defining Lipschitz estimate for $K$.
\end{proof}

An a posteriori variant is
$\|\widehat\xi-\xi_*\|\leq
(d+e\|\widehat\xi\|)/\gamma$, obtained by multiplying the difference
by $H$. Statistical and discretization contributions to $d,e$ must be
included. A boundary minimizer requires a variational-inequality estimate;
the displayed interior formula cannot be used across an active-set change.
Neither estimate fixes a fundamental parameter that is still free in the
reference law or in $K$.

\subsubsection{Dimensionful matching across source scales}

On the specified curvature--scalar branch, let $M$ be the geometrized
source mass, $M_P$ the Planck normalization, $m_\varphi$ the physical
scalar mass, and $\lambda_3$ its curvature coupling. In units
$c=\hbar=1$, $M$ has length dimension, $M_P$ and $m_\varphi$ have
inverse-length dimension, and $\lambda_3$ has length dimension. Define
\begin{equation}
 \label{eq:physical33-scaling}
 \mu(M)=m_\varphi M,\qquad
 \epsilon(M)=\frac{\lambda_3}{M_PM^2},\qquad
 \zeta(M)=\epsilon(M)^2.
\end{equation}
For positive source masses, a fixed physical parameter pair gives
$\mu(M_2)=(M_2/M_1)\mu(M_1)$ and
$\zeta(M_2)=(M_1/M_2)^4\zeta(M_1)$. Both identities include the
massless scalar and zero-coupling cases. Fixing the same nonzero
$\mu$ independently at different masses changes $m_\varphi$.
For cosmological sources, the mass in $\mu$ is the source-frame mass;
the product of detector-frame mass and observed frequency equals the
corresponding source-frame product under the stated redshift convention.

For the isolated action with linear $\lambda_3\varphi\mathcal G$
and a quadratic scalar potential, the transformation
$(\lambda_3,\varphi)\mapsto(-\lambda_3,-\varphi)$ leaves the action
invariant. Even metric responses therefore cannot identify the sign of
$\lambda_3$ independently of this field convention. Additional matter
couplings may make relative signs measurable, but they must be specified.

Suppose two dimensionless responses on the same source satisfy
\[
 X=\zeta C+R_X,\qquad Y=\zeta D+R_Y,
 \qquad |R_X|\leq A_X\zeta^2,\quad |R_Y|\leq A_Y\zeta^2.
\]
Then elimination of the common amplitude gives the exact bound
\begin{equation}
 \label{eq:physical33-cross-relation}
 |DX-CY|\leq(|D|A_X+|C|A_Y)\zeta^2.
\end{equation}
The proof is the identity $DX-CY=DR_X-CR_Y$ and the triangle
inequality. This form remains meaningful if $C$ is small or vanishes.
For numerical coefficients and responses, their additional errors must
also be propagated. The relation becomes a physical prediction only after
$C,D$, their matching, and their remainders have been calculated.

\subsubsection{From field residuals to a detector likelihood}

For a specified linear boundary realization $Ak=s$, an inverse estimate
$\|A^{-1}\|\leq K_A$ gives
$\|k-k_N\|\leq K_A\|s-Ak_N\|$. A discretization requires separate
consistency and boundary errors. A small matrix residual is not, by itself,
a bound for a continuum inverse. The same distinction applies when the
observable depends on a derivative of $k$ or on a poorly conditioned
resonance.

For a finite detector vector, take one fixed positive covariance
$\Sigma$ and the norm $\|v\|_\Sigma^2=v^T\Sigma^{-1}v$. Let the exact
prediction be $h$, the computed prediction $h+\delta h$, and the residual
$r=d-h$. The Gaussian log likelihood obeys
\begin{equation}
 \label{eq:physical33-likelihood-error}
 |\log L(h+\delta h)-\log L(h)|
 \leq\|r\|_\Sigma\|\delta h\|_\Sigma
                 +\tfrac12\|\delta h\|_\Sigma^2.
\end{equation}
To prove this, expand
$-\tfrac12(\|r-\delta h\|_\Sigma^2-\|r\|_\Sigma^2)$ and use
Cauchy--Schwarz. The covariance and normalization must be the same in
the two likelihoods. Noise-model and parameter-integration errors are
additional contributions.

There is also a useful bound for a common frozen calibration posterior
$\Pi$. Suppose event likelihoods are positive and
$|\log\widehat L_e(\vartheta)-\log L_e(\vartheta)|\leq b_e$
uniformly on its support. Multiplication followed by integration gives
\[
 e^{-\sum_e b_e}\int\prod_eL_e\,d\Pi
 \leq\int\prod_e\widehat L_e\,d\Pi
 \leq e^{\sum_e b_e}\int\prod_eL_e\,d\Pi.
\]
Hence the joint predictive log likelihood has error at most $\sum_e b_e$.
The posterior is integrated once for the shared parameter. Changing it
between test events invalidates this bound for a common-parameter test.

These estimates connect conditional mathematical control to observable
accuracy. They neither select the data-generating law nor guarantee a
favorable comparison. An independent test requires untouched data,
specified source and detector maps, and a predicted separation larger
than the relevant numerical and systematic uncertainties.

\subsection{Calibrated parameters and the scope of empirical evidence}
\label{sec:evidence34-scope}

A predictive physical branch may contain constants determined by measurement.
Internal selection of every constant is a stronger claim than predictive
adequacy. Once an identifiable parameter vector has been calibrated, an
effective theory is tested by carrying that vector, its uncertainty and the
same observation map to a different measurement. The distinction is between
parameters fixed before prediction and parameters adjusted to its outcome.
An internally unique coupling is therefore not a prerequisite for a useful
test. Conversely, identifying a coupling from data does not prove that the
mother model selects it without physical inputs.

Let $\vartheta$ denote shared physical parameters and let $\eta_b$ denote
independently specified experimental conditions and nuisance parameters in
branch $b$. A joint prediction has the form
\begin{equation}
 p(D_{\rm test}\mid D_{\rm cal})
 =\int p(D_{\rm test}\mid\vartheta,\eta_{\rm test})
 p(\vartheta,\eta_{\rm test}\mid D_{\rm cal})
 \,d\vartheta\,d\eta_{\rm test}.
 \label{eq:evidence34-predictive}
\end{equation}
Here the distribution of test conditions is specified from the experimental
design or independent auxiliary measurements. It is not inferred from the
test responses whose prediction is being assessed. In a frequentist
implementation the analogous calculation propagates calibration and
instrument uncertainty through a fixed forward map. In either approach,
changing a common parameter to improve a held-out response invalidates that
response as a test of the previously fixed prediction.

A finite stochastic example supplies a precise warning. A projected
Ornstein--Uhlenbeck process and its optimal stationary Markov approximation
can have exactly the same invariant covariance while having different
frequency responses and time correlations. Thus agreement with an
equilibrium distribution does not establish agreement with dynamical
observations. The response difference must also exceed the uncertainty
of the chosen observation protocol. Independent numerical implementations
test an implementation; independent noise realizations test sampling;
experimental observations test a physical observation map. These are
distinct uses of independence.

For the present family, thermal response and finite-regulator entropy
provide accessible branch tests. Neither a successful thermal test nor
a downloaded black-hole data set supplies the missing gravitational
waveform. A massive rotating calculation still requires the coupled
tensor, scalar and constraint sectors, the physical boundary conditions,
and a controlled detector response. Likewise, a turbulence test requires
the actual nonlinear projected generator, forcing covariance and
observation filter. A common parameter establishes a cross-sector
prediction only after these maps have been derived and the same
dimensionful parameter has been used in each sector.

For the quantum branch, the observation map includes the declared state,
observable algebra and measurement channel. The Gaussian formula below
applies to a stated detector model, rather than to arbitrary quantum
outcome statistics. Identifying its physical parameters neither derives
the Born rule nor removes the assumptions needed for quantum composition.
\subsection{A coherent GP branch and the scope of its quantum interpretation}
\label{subsec:clock12-gp}

The companion quantum-vortex construction \cite{HuVortex2026} starts from
a Gross--Pitaevskii equation for a complex order parameter. In dimensional
notation a representative conservative branch is
\[
 i\hbar\partial_t\Psi=
 \left[-\frac{\hbar^2}{2m}\Delta+g_{\rm GP}(|\Psi|^2-n_0)\right]\Psi .
\]
It assumes a dilute-condensate mean-field regime; it is not a general
microscopic description of strongly interacting liquid helium.
The phase, $\hbar$, particle mass, and interaction constant are physical
inputs unless separately derived by a reconstruction and matching theorem.
A real classical stationary density supplies none of them uniquely.

Where $\Psi=\sqrt n\,e^{i\theta}$ is nonzero and smooth, separating the
imaginary and real parts gives
\[
 \partial_t n+\nabla\cdot(nv_s)=0,\qquad
 v_s=\frac{\hbar}{m}\nabla\theta ,
\]
\[
 \hbar\partial_t\theta+
 \frac{\hbar^2}{2m}|\nabla\theta|^2+
 g_{\rm GP}(n-n_0)
 -\frac{\hbar^2}{2m}\frac{\Delta\sqrt n}{\sqrt n}=0 .
\]
The last term is the quantum-pressure contribution. It cannot be dropped
at a vortex core. Along a closed loop avoiding zeros, the continuous
map $\Psi/|\Psi|$ has integer degree $q$, whence
\[
 \oint v_s\cdot dl=\frac{2\pi\hbar}{m}q .
\]
This topological calculation explains circulation quantization within the
specified coherent branch. It does not derive the quantum branch from
classical noise.

\subsection{Particle transfer and the distinction between exact reduction and closure}

Let $\Pi_K$ be an orthogonal Fourier cutoff and $u=\Pi_K\Psi$.
Although the full conservative GP trajectory preserves total particle
number, resolved particles can exchange with discarded modes:
\[
 \frac{d}{dt}\|u\|_2^2
 =2\operatorname{Re}\langle u,\Pi_K\partial_t\Psi\rangle .
\]
This need not vanish because the nonlinear evolution is not closed under
$\Pi_K$. In the nondimensional convention
$\partial_tu=-iH_K(u)+a_K$, the Hamiltonian contribution has zero mass
pairing and the resolved mass transfer is
$2\operatorname{Re}\langle u,a_K\rangle$.
Imposing zero transfer on an approximate model is therefore a closure
restriction, not an exact statement about every filtered fine solution.
The same distinction applies to sign-indefinite work against the coarse
Hamiltonian.

The companion continuum theorem fixes a two-dimensional periodic domain,
a positive smoothing length $\ell$, a positive allowance $\delta$,
a six-coefficient proposal, and an $H^2$ source metric. For nonzero
$H^1$ initial data it gives a unique solution in its stated energy class,
continuous-time Galerkin convergence in $C([0,T];L^2)$ and every finite
$L^p$, and
\[
 M(u(t))=M(u_0),\qquad E(u(t))\leq E(u_0)+\delta M(u_0)t .
\]
It does not remove $\ell$, prove three-dimensional stochastic uniqueness,
or derive finite-temperature normal fractions and mutual friction.
These hypotheses are retained when using the theorem in the unified
framework.

\subsection{Independent synthetic tests and an unresolved prediction problem}
\label{subsec:clock12-gp-tests}

The fixed coarse-only proposal was calibrated on two numerical
trajectories and evaluated on four different initial fields without
retuning. Table~\ref{tab:clock12-gp-data} reports the relative complex
$L^2$ errors at $t=4$, without phase alignment. The comparison uses
the orthogonal restriction of a $128^2$ reference to a $32^2$ resolved
space. Both the selected evolution and the unforced baseline use the
same resolved initial condition. The selected proposal obeys its
declared source constraints but has larger final trajectory errors in
all four cases. This is evidence about this fixed proposal and these
synthetic cases; it is not a universal rejection of constrained closure.
\begin{table}[tbp]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\caption{Archived GP held-out experiment, recomputed from all saved states. Ratios above one mean the selected source has larger final error.}
\label{tab:clock12-gp-data}
\begin{tabular}{rrrrr}
\toprule
Seed & Baseline & Raw proposal & Selected & Selected/baseline\\
\midrule
303 & 0.007978 & 0.009651 & 0.009977 & 1.250\\
404 & 0.004124 & 0.008920 & 0.007266 & 1.762\\
505 & 0.002380 & 0.009388 & 0.007634 & 3.207\\
606 & 0.004675 & 0.011348 & 0.008412 & 1.799\\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{fig:clock12-gp-errors} compares the errors at the last recorded time for each initial condition.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.91\textwidth]{clock12_gp_errors.pdf}
 \caption{Final relative complex $L^2$ errors recomputed from the archived
 GP trajectories. The selected source does not improve the baseline in
 these four held-out numerical cases. Constraint satisfaction and
 prediction error answer different questions.}
 \label{fig:clock12-gp-errors}
\end{figure}

The next common-origin calculation must relate the mother projection and
cost to this specific complex source metric, identify the physical clock
and units, and retain phase covariance. A GP-to-two-fluid derivation
also needs temperature, excitation statistics, vortex-core and intervortex
scales, and filter width. The Madelung substitution alone supplies no
normal component. Quantum measurement and Bell correlations additionally
require a state on a noncommutative observable algebra and measurement
rules; neither a GP field nor a classical nonfactorized density by itself
completes that reconstruction.

\subsection{Shared definitions, clocks, and the scope of recovery}
\label{subsec:contract12}

The primitive configuration, action, measure, mobility, covariance, and
constraints are defined in the mother paper \cite{HuUnified2026}.
That paper's operational branch record also includes the operator
boundary, projection, physical clock, and observation map. This branch
retains that source of definitions. A quantity is derived only after
the primitive model and the relevant realization are fixed; a further
physical identification is a matching condition; a remaining fitted
or chosen coefficient is an input. In particular, a unique response
for specified couplings does not select unique physical couplings.
Control cost, Palatini normalization, horizon surface gravity, trap
stiffness, and a proposed shared coupling are different quantities even
when historical notation uses variants of the same Greek letter.

There are three time structures. The physical metric determines causal
order. A material clock on a timelike worldline measures, in signature
$(-+++)$,
\[
 d\tau=\frac1c\sqrt{-g_{\mu\nu}\,dx^\mu dx^\nu}.
\]
Path reversal compares the statistics of histories. An auxiliary
stochastic parameter $s_{\rm aux}$ is identified with a laboratory time only
through a specified clock map. If $dt_{\rm lab}=a(X_{s_{\rm aux}})\,ds_{\rm aux}$ with a
control-independent positive clock, then the generator, drift, and
covariance become $L/a$, $b/a$, and $A/a$, respectively; the noise
amplitude is divided by $\sqrt a$. A running cost per unit $s_{\rm aux}$ is
divided by $a$. Existence and integrability of the time change must
be checked, especially at a horizon or on an unbounded state space.

Detailed balance eliminates stationary path asymmetry when the initial
law is stationary and the reversal includes the correct variable
parities. It does not stop the motion, nor does it make the
self-reversal of every prepared nonstationary path law identical to
that law. State relative-entropy decay, stationary entropy production,
and thermodynamic reservoir entropy are distinct statements. The last
requires local detailed balance, heat and work conventions, and a
physical clock. None defines the metric light cone or creates proper time.

Finite-regulator statements include their fixed domain and boundary.
Physical recovery additionally includes its matching and limiting
hypotheses. Existence, uniqueness, and convergence of an invariant law
are separate claims. The continuum limit needs uniform estimates,
tightness, limiting-generator identification, and control of energy
and entropy defects. A real independent test further requires a
completed forward map and a parameter vector frozen before the
test data are examined. A simulation of the specified equations
establishes neither this observational test nor an unconditional
physical completion.

\subsection{The reconstruction boundary and operational tests}
\label{subsec:closure20-quantum}

A positive path measure supports classical expectations. A complex
amplitude, an operator algebra, a tensor product of subsystems and an
instrument assigning outcome probabilities are additional mathematical
objects. A Feynman--Kac transform with positive weights does not construct
all of them. In the quantum calculations of this paper, supplied
commutators and a supplied quantum Hamiltonian retain that status even
when the subsequent covariance and entanglement calculation is exact.

Theorem~\ref{thm:classical-chsh} proves the CHSH bound under measurement
independence and conditional factorization of local outcomes. Adding a
classical hidden variable or a classical memory kernel while retaining
these hypotheses cannot account for a violation. A proposed quantum
reconstruction must specify which hypothesis is replaced and derive
the resulting measurable probabilities. Violation of this factorization
is not itself a controllable faster-than-light signal; the separate
no-signalling marginal identities must also be checked.

The same care is needed in quantum optics. For a classical nonnegative
random intensity $I$ with finite second moment and positive mean,
\[
 \frac{\mathbb E I^2}{(\mathbb E I)^2}
 =1+\frac{\operatorname{Var}(I)}{(\mathbb E I)^2}\geq1.
\]
Relating this ratio to a measured zero-delay photon correlation requires
an explicit photodetection model, background treatment and time binning.
An antibunching prediction therefore cannot follow from a nonnegative
classical intensity distribution alone under that model. Neither this
inequality nor the CHSH argument is a new foundational theorem; they
state operational constraints on the proposed reconstruction.

A complete branch comparison should specify state preparation,
instruments, loss and noise before calculating correlations. Entanglement
of a stipulated quantum state is a valid conditional result. Emergence
of that state and its instruments from the primitive stochastic model
is a stronger, separate statement. Regulator removal also requires
positivity, consistency and convergence of the proposed state family;
agreement of a finite covariance matrix does not supply those limits.

\subsection{A controlled quantum-channel interface}
\label{subsec:quantum24}

A positive classical equilibrium law and a positive quantum state have
different domains. To make an operational quantum recovery statement,
specify a Hilbert space, state normalization, observable algebra and
instruments, together with a completely positive trace-preserving evolution.
For a finite-dimensional matched branch let $\mathcal G$ and
$\widetilde{\mathcal G}$ generate such semigroups, and assume
$\|\mathcal G-\widetilde{\mathcal G}\|_\diamond\leq\delta$. Duhamel's identity
and the unit diamond norms of quantum channels give
\[
 \|e^{t\mathcal G}-e^{t\widetilde{\mathcal G}}\|_\diamond\leq t\delta.
\]
For the same initial state, including a possible ancillary system, the
trace distance is therefore at most $t\delta/2$. Every specified measurement
event has probability error bounded by this quantity. The estimate assumes
that both generators are valid quantum generators; a classical stochastic
matrix does not automatically satisfy that premise on a noncommutative
observable algebra.

If a channel preserves a supplied full-rank state $\rho_*$, quantum
data processing gives
$D(e^{t\mathcal G}\rho\Vert\rho_*)\leq D(\rho\Vert\rho_*)$.
Uniqueness and strict convergence require additional primitivity or mixing
conditions. Consequently a shared entropy architecture does not itself
derive quantum commutators, the Born rule, Bell correlations or the physical
state of a rotating black hole. Reflection positivity and the reconstruction
axioms remain separate requirements for the Euclidean route. The channel
bound supplies a concrete matching-error criterion while preserving this
reconstruction boundary.

\subsection{Quantum inputs, physical projection, and the Bell calculation}
\label{subsec:closure-quantum-inputs}

The master stochastic law does not by itself define a complex Hilbert space,
a Born rule, or a measurement instrument.  We therefore separate the four
objects that are often conflated:
\begin{enumerate}
\item a preparation map $\mathcal P$ from a master state to a density operator
      $\rho$ on $\mathcal H_A\otimes\mathcal H_B$;
\item a measurement map $a\mapsto\{M^a_x\}_x$ and
      $b\mapsto\{N^b_y\}_y$ of positive operators summing to the identity;
\item the Born rule $p(x,y|a,b)=\operatorname{tr}[\rho(M^a_x\otimes N^b_y)]$;
\item the timing, loss and setting-distribution model of the apparatus.
\end{enumerate}
Only after all four maps are fixed can a Bell statistic be called a prediction
of the mother model.  Otherwise it is a recovery of standard quantum theory
under explicitly supplied inputs.

For comparison, a local hidden-variable model has
$E(a,b)=\int d\lambda\,q(\lambda)A(a,\lambda)B(b,\lambda)$ with
$|A|,|B|\le1$.  Pointwise,
\[
 |A_aB_b+A_aB_{b'}+A_{a'}B_b-A_{a'}B_{b'}|
 \le 2,                                                   \tag{Q1}
\]
because one of $B_b+B_{b'}$ and $B_b-B_{b'}$ vanishes for deterministic
outcomes, and convexity extends the bound to stochastic outcomes.  Hence
$|S|\le2$ for every such local model.

If the preparation map supplies the singlet state
$\rho_-=|\Psi^-\rangle\langle\Psi^-|$ with
$|\Psi^-\rangle=(|01\rangle-|10\rangle)/\sqrt2$ and the instruments supply
$M^a_\pm=(I\pm\boldsymbol a\cdot\boldsymbol\sigma)/2$, direct Pauli algebra
gives
\[
 E(\boldsymbol a,\boldsymbol b)
 =\operatorname{tr}\!\left[\rho_-
 (\boldsymbol a\!\cdot\!\boldsymbol\sigma)\otimes
 (\boldsymbol b\!\cdot\!\boldsymbol\sigma)\right]
 =-\boldsymbol a\!\cdot\!\boldsymbol b,
 \qquad |S|_{\max}=2\sqrt2.                              \tag{Q2}
\]
For linear-polarization settings, the corresponding expression is
$E(\alpha,\beta)=-\cos[2(\alpha-\beta)]$.  The reduced state on either wing
is $I/2$, so changing the remote setting leaves the local distribution
unchanged.  Thus (Q2) violates the local hidden-variable bound without
permitting superluminal signalling.

The falsifiable mother-model statement is consequently the composite claim
\[
 \mathcal Z\longmapsto\rho,\quad
 (a,b)\longmapsto(M^a,N^b),\quad
 \rho\longmapsto p(x,y|a,b),                         \tag{Q3}
\]
followed by a pre-registered comparison of the observed $S$ with the local
bound and with the quantum likelihood.  If the first arrow is not derived,
the resulting construction is conditional on the supplied quantum state;
it does not derive Bell violation from classical stochastic dynamics.

\section{Physical reduction and quantum constraint tests}
\label{sec:qps-tests}

A proposed unification must test the degrees of freedom that remain
after constraints are imposed. A degeneracy of the velocity Hessian is
the beginning of that reduction, not its conclusion. Similarly, a
vanishing constraint expectation can be automatic on a selected space
of states. The following finite examples explain why the full reduction
and a nontrivial quantum algebra test are both needed.

\subsection{A negative kinetic direction removed by second-class constraints}

Consider three real coordinates $(x,y,\lambda)$ with
\begin{equation}
 L=\tfrac12\dot x^2-\tfrac12\dot y^2+\lambda y,\qquad
 H=\tfrac12p_x^2-\tfrac12p_y^2-\lambda y.
 \label{eq:qps-mechanics}
\end{equation}
The velocity Hessian is $\operatorname{diag}(1,-1,0)$.
The negative $y$ direction is orthogonal, in these coordinates, to its
null $\lambda$ direction. Nevertheless the constraint chain removes $y$.
With total Hamiltonian $H+u p_\lambda$, preservation gives
\begin{equation}
 p_\lambda=0\ \Longrightarrow\ y=0\ \Longrightarrow\ 
 p_y=0\ \Longrightarrow\ \lambda=0\ \Longrightarrow\ u=0.
 \label{eq:qps-chain}
\end{equation}
Here $\dot p_\lambda=y$, $\dot y=-p_y$, and $\dot p_y=\lambda$.
For the ordered constraints $(p_\lambda,y,p_y,\lambda)$ the Poisson
matrix is
\begin{equation}
 C=\begin{pmatrix}0&0&0&-1\\0&0&1&0\\0&-1&0&0\\1&0&0&0\end{pmatrix},
 \qquad \det C=1,\qquad H_{\mathrm{red}}=\tfrac12p_x^2.
 \label{eq:qps-dirac-matrix}
\end{equation}
All four constraints are second class. Their reduction leaves the
canonical pair $(x,p_x)$ with positive kinetic energy. The example
disproves a general rule that a negative kinetic direction must project
nontrivially onto the Hessian kernel in order to be removed. More
generally, a phase-space mode and a velocity-Hessian null vector need
not even belong to the same vector space without additional choices.

For the field theory the appropriate sequence is to derive the complete
constraint chain on a stated constant-rank sector, reduce its symplectic
structure, and then examine the surviving Hamiltonian and physical
propagator. A degree-of-freedom count alone does not establish positive
energy, real characteristic frequencies, or a positive quantum inner
product. Conversely, a different connection formulation must derive
its own reduced spectrum before it can replace a negative-residue
metric restriction. This mechanical example proves no such replacement
for the gravitational mother action.

\subsection{Why exact-kernel expectations are insufficient}

Let $H_N,H_M,C_Z$ act on a common domain stable under the required
products. Define, at fixed $\hbar>0$,
\begin{equation}
 \mathcal A=(i\hbar)^{-1}(H_NH_M-H_MH_N)-C_Z.
 \label{eq:qps-anomaly}
\end{equation}
If all three operators annihilate $\psi$, then $\mathcal A\psi=0$
by substitution. Thus the expectation on this exact common kernel
cannot distinguish a correct off-shell constraint algebra from an
incorrect one. Moreover, for
\begin{equation}
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad PBP=0,
 \label{eq:qps-compression}
\end{equation}
the vector $B(1,0)^T=(0,1)^T$ lies outside the range of $P$.
Vanishing compression does not establish preservation of a proposed
physical subspace.

This distinction also affects measurement probabilities. Suppose the
constraint construction has produced a closed physical subspace with
orthogonal projection \(P\). A kinematic sharp event is represented
by an orthogonal projection \(E\). For a normalized physical vector
\(\psi=P\psi\), its probability is
\(\langle\psi,E\psi\rangle=\langle\psi,PEP\psi\rangle\).
On the physical subspace \(0\le PEP\le P\), so this compression is a
valid probability effect. To decide whether it remains a sharp event,
compute
\[
 PEP-(PEP)^2=PE(I-P)EP=[(I-P)EP]^*[(I-P)EP].
\]
This operator vanishes exactly when \(E\) maps the physical subspace
into itself. For example, let \(P=|0\rangle\langle0|\) and
\(E=|+\rangle\langle+|\), where
\(|+\rangle=(|0\rangle+|1\rangle)/\sqrt2\). Then \(PEP=P/2\).
The outcome has probability \(1/2\) in the state \(|0\rangle\), but
its kinematic projection update prepares \(|+\rangle\), outside the
physical subspace. A claim about successive physical measurements
therefore requires an instrument whose conditional outputs obey the
constraints. In a distributional constraint construction the physical
inner product and observable action must first be supplied.

A sufficient regulator target must instead specify a test domain,
comparison maps $I_h$, operator ordering for the structure functions,
and a topology, for example
\begin{equation}
 \|\mathcal A_h[N,M]I_h\psi\|_{-s}
 \le\epsilon_h(N,M)\|\psi\|_s,\qquad
 \epsilon_h(N,M)\longrightarrow0
 \quad\text{at fixed }\hbar>0.
 \label{eq:qps-nonvacuous}
\end{equation}
A justified dual-space or rigging-map formulation may provide a different
criterion. It must still define a nonzero physical space and represent
the intended classical generators. A common constraint kernel in the
kinematic Hilbert space can be zero even when distributional physical
states exist. Likewise an $O(\hbar)$ discrepancy is not, by itself,
an error tending to zero with $h$ at fixed $\hbar$.

\subsection{Spectral continuation and the choice of quantum theory}

Discreteness alone does not remove analytic spectral variables. For a
finite self-adjoint matrix $K$, the resolvent $(zI-K)^{-1}$ is meromorphic
in complex $z$. Continuous time on a spatial lattice also retains a
continuous frequency. These facts do not define a prescription for
continuation across interacting thresholds, but they rule out an
impossibility argument based only on finitely many spatial momenta.

A negative physical residue in an unchanged higher-derivative covariance
still has to be addressed. An effective theory uses a declared energy
range and controlled operator expansion. A fakeon construction changes
the continuation and the physical state prescription. A conventional
reflection-positive reconstruction must satisfy its own positivity
condition. These are separate routes with different assumptions; a
positive transfer operator for one reduced sector does not establish
positivity for another sector with a negative reflection form.

\section{Equilibrium, evolution, and the calibration of time}
\label{sec:qtc-calibration}

An equilibrium distribution answers how often a state is occupied. A
clock answers how rapidly a transition occurs. These are different
measurements. Their distinction is especially useful in a framework
that uses an equilibrium reference to organize stochastic and quantum
dynamics. We give a finite quantum example in which the ambiguity and
its resolution can both be computed, and then explain the corresponding
classical time change.

\subsection{What the KMS condition fixes}

Let $H$ be a self-adjoint matrix, $\beta>0$ an inverse energy, and
$\hbar>0$. Define
\begin{equation}
 \rho_\beta=\frac{e^{-\beta H}}{\operatorname{tr}e^{-\beta H}},
 \qquad \alpha_t(B)=e^{itH/\hbar}Be^{-itH/\hbar},
 \qquad \omega_\beta(B)=\operatorname{tr}(\rho_\beta B).
 \label{eq:qtc-kms-setup}
\end{equation}
Here $\beta=(k_BT)^{-1}$ when a physical temperature $T$ has been
specified. All matrix observables are entire analytic in $t$. Direct
trace cyclicity gives the Kubo--Martin--Schwinger boundary identity
\begin{equation}
 \omega_\beta(\alpha_t(A)B)
       =\omega_\beta(B\alpha_{t+i\beta\hbar}(A)).
 \label{eq:qtc-kms}
\end{equation}
For example, in an energy basis the $(i,j)$ term on the left has weight
$e^{-\beta E_i}e^{it(E_i-E_j)/\hbar}$; on the right the same weight is
$e^{-\beta E_j}e^{-\beta(E_i-E_j)}e^{it(E_i-E_j)/\hbar}$.
This verifies both the sign and the factor $\hbar$. The imaginary-time
shift has units of time.

The transformation $H\mapsto aH+E_0I$, $\beta\mapsto\beta/a$,
with $a>0$, leaves the Gibbs density unchanged. The scalar $E_0$ cancels
from both this density and the Heisenberg evolution, whereas $a$ changes
the evolution rate. KMS is a condition on a state together with a
specified evolution. It does not determine an absolute rate from the
density alone. Failure of KMS may also describe a driven state; it does
not by itself invalidate the clock used to observe that state.

\subsection{Removing the scale ambiguity by an independent transition}

\begin{proposition}[Population and frequency calibration]
\label{prop:qtc-identification}
Let $H=E_0I+cH_*$, where the finite-dimensional self-adjoint matrix $H_*$
is known and dimensionless, $c$ has units of energy, and
$\Delta=\varepsilon_j-\varepsilon_i>0$ is an ordered gap of $H_*$.
Suppose $c,\beta>0$, the state is $\rho_\beta$, and its populations
$p_i,p_j$ are measured in this known eigenbasis. The population ratio
determines only
\begin{equation}
 b=-\frac{\log(p_j/p_i)}{\Delta}=\beta c.
 \label{eq:qtc-population-product}
\end{equation}
If the angular transition frequency $\omega_{ji}$ is also measured
relative to an independently calibrated time unit, then
\begin{equation}
 c=\frac{\hbar\omega_{ji}}{\Delta},\qquad
 \beta=\frac{b}{c}.
 \label{eq:qtc-recovery}
\end{equation}
These measurements do not determine $E_0$. Suppose estimates obey
$|\widehat b-b|\le\epsilon_b$ and
$|\widehat\omega-\omega_{ji}|\le\epsilon_\omega$. If
$\epsilon_c=\hbar\epsilon_\omega/\Delta<c$, then
\begin{equation}
 |\widehat c-c|\le\epsilon_c,\qquad
 |\widehat\beta-\beta|
 \le\frac{\epsilon_b}{c-\epsilon_c}
       +\frac{b\epsilon_c}{c(c-\epsilon_c)},\qquad
 \widehat\beta=\widehat b/\widehat c.
 \label{eq:qtc-stability}
\end{equation}
\end{proposition}
\begin{proof}
The ratio of Gibbs populations is
$p_j/p_i=\exp[-\beta c(\varepsilon_j-\varepsilon_i)]$.
The same pair of energy levels gives angular frequency
$c\Delta/\hbar$. These are two independent relations for $b$ and $c$.
The frequency estimate gives the first bound. Since
$\widehat c\ge c-\epsilon_c>0$,
\[
 \left|\frac{\widehat b}{\widehat c}-\frac bc\right|
 \le\frac{|\widehat b-b|}{\widehat c}
       +\frac{b|\widehat c-c|}{c\widehat c},
\]
which proves the second. An additive scalar in $H$ cancels from every
displayed observable, proving its nonidentifiability here.
\end{proof}

For example, take $\hbar=1$, $H_*=\operatorname{diag}(0,1,3)$,
$c=1.7$, and $\beta=0.8$. The three populations are approximately
$(0.78519546,0.20152888,0.01327567)$, and $b=1.36$.
The pair $c'=3.4$, $\beta'=0.4$ gives exactly the same populations.
For the first gap the angular frequencies are $1.7$ and $3.4$,
respectively. With $\epsilon_b=0.002$ and
$\epsilon_\omega=0.001$, the bound in
\eqref{eq:qtc-stability} is approximately $0.00164803$.
These are synthetic examples in declared units. They illustrate
identifiability and are not measurements of a new interaction.

The independent time unit is essential. An unknown apparatus Hamiltonian
or an unknown common frequency standard would introduce another scale
ambiguity. The proposition therefore supplies an operational matching
test, rather than selecting a preferred clock from equilibrium alone.

\subsection{The corresponding stochastic time change}

Let $L$ be a Markov generator with invariant law $\pi$. For the time change
$dt=r(X_s)ds$, assume $r$ is positive, bounded above and below, and
integrable against $\pi$. The new generator and invariant law are
\begin{equation}
 L_r=r^{-1}L,\qquad
 d\pi_r=\frac{r\,d\pi}{\int r\,d\pi}.
 \label{eq:qtc-classical-change}
\end{equation}
Indeed integrating $L_rf$ against $\pi_r$ cancels $r$ and leaves a
constant multiple of $\int Lf\,d\pi=0$. In the constant case $r=r_0$,
the invariant law is unchanged, while every decay rate is divided by
$r_0$. For an overdamped harmonic mode
$dX_s=-\kappa X_sds+\sqrt{2\theta\gamma}\,dW_s$ with
$\kappa=\gamma k>0$, the stationary variance is $\theta/k$ and the
stationary correlation is $(\theta/k)e^{-\kappa|s|}$. In the new time it
is $(\theta/k)e^{-\kappa|t|/r_0}$. Thus a variance measurement fixes an
equilibrium combination, while a time correlation tests the mobility
relative to a clock.

For a normalized density $p$ at a corresponding state and a reversible
model, $d\mathcal F/dt=r_0^{-1}d\mathcal F/ds$. Physical heat and work
rates transform in the same way if the bath and energy are held fixed.
Their integrated values over the same trajectory segment are unchanged.
For a state-dependent $r$, the occupation law itself changes as in
\eqref{eq:qtc-classical-change}; assigning physical heat then requires
the declared reservoir model. An arbitrary change of an occupation
potential is not a derivation of a new mechanical energy.

\subsection{Two dynamical responses with the same state statistics}
A joint probability table records the outcome of one preparation and
measurement. A spectrum also depends on the energy differences reached by
the measuring operator. To illustrate, use two spins with Pauli operators
\(X_i,Y_i,Z_i\), take \(\hbar=1\), and prescribe
\[
 H_c=\frac{\Gamma}{2}\big[(1+c)(I-mZ_1Z_2)
 -c\sqrt{1-m^2}(X_1+X_2)-(1-c)(X_1X_2+mY_1Y_2)\big].
\]
For \(m=0.6\), \(\Gamma=1\) and \(c\in\{1,0.75\}\), both Hamiltonians
have the same normalized ground state, with positive amplitudes
\(\sqrt{(1+m z_1z_2)/4}\) for \(z_i=\pm1\). Every fixed pair of
analyzers therefore gives the same ground-state Bell probabilities.
Direct diagonalization yields transition frequencies \(0.4,1.6\)
for \((Z_1+Z_2)/\sqrt2,(Z_1-Z_2)/\sqrt2\), with squared ground-state
transition amplitudes \(1.6,0.4\), respectively. Measuring \(Z_1Z_2\)
instead gives frequency 2 for \(c=1\) and 1.5 for \(c=0.75\).
In both cases the inelastic weight is \(1-m^2=0.64\):
the operator squares to the identity and its ground-state mean is \(m\).
Dividing the parity frequency by the sum of the two longitudinal
frequencies yields 1 or 0.75, which removes a common clock scale.
These are calculated spectra. An experimental discrimination requires
independent calibration of the probes and couplings and a held-out
parity measurement. Selecting \(c\) from a common action is a further
physical requirement for attributing that prediction to the action.

\section{Conclusion}
\label{sec:conclusion}

The accuracy of a complete record depends on what each reading does
to the subsequent state. In the finite conditional model of
Section~\ref{sec:conditional-record-twelve}, two records with the
same fair marginals have joint distance \(0.203651\) over seven labels.
A calibrated sequential readout can test this type of discrepancy.
In the separate superconducting-qubit data of
Section~\ref{sec:external-joint-record}, the observed conditional
contrasts reject a common reset with an outcome-independent subsequent
readout under the stated sampling assumptions. Different circuit rows
give a retrospective calibration and transfer comparison. A shared
instrument and an outcome-dependent environment can still yield
similar joint records. Whether a single global outcome exists also
depends on how the theory relates its state to an individual event.
An experimental comparison between candidate dynamics requires an
independently measurable difference in their predictions.
Section~\ref{sec:outcome-dynamics-20261214} gives such a comparison
for a specified additional attenuation. A positive separation between
the calibrated visibility bands is sufficient for a finite-run test.
The trace-distance estimate for environment fragments, the conditional
concentration estimate, and the interference test address three
different aspects of the measurement process.

For the two phase rotations of Section~\ref{sec:iv-frozen-joint-phase},
the recorded association between the detector label and the later
spin reading carries information lost in the averaged state.
A prospective measurement can test this association with fixed
settings and an independently bounded readout bias.

For the exchange pair, one calibrated gap fixes a Euclidean trace and
the time dependence of a two-pointer record when the prepared pair
is isolated. Phase noise between the two readings can preserve the equilibrium
level populations and reduce the measured oscillation. Reading the pair twice therefore tests dynamical
information that the equilibrium preparation cannot reveal.
For the stated calibration ranges, at least six equal nonzero pairs among 47
independent preparations reject isolation with false-positive probability
at most \(0.004433\) and power at least \(0.90788\) against the stated
phase-loss alternative. Applying this calculation to an apparatus will
require its own clock and readout calibration and fresh joint counts.

The physical-time finite construction supplies a positive stochastic
representation of a specified Hamiltonian, together with an explicit
splitting error and a sequential spatial and infinite-domain limit for
the quartic coordinate. The limit is a quantum-mechanical result for
that confining model; it does not replace the regulator-uniform
conditions of an interacting field reconstruction. The finite apparatus
and prediction intervals identify complementary requirements: effects
alone leave disturbance ambiguous, and incomplete calibration leaves
an exactly quantifiable range of target values.
The clock-dependent instrument further turns a finite ambiguity into a
joint identification problem: two successive-measurement moments recover
duration uncertainty and a disturbance angle, with explicit stability
and sampling bounds under the specified apparatus assumptions.

The shared-weight construction supplies a further physical matching step.
Its Hamiltonian uses the field-dependent inertia of the specified
classical action, and its positive transfer operator preserves that
choice. The exact temporal normalization distinguishes a repeated
row factor from the dynamical kinetic coefficient. Fixed-parameter
spectra reveal the effect of freezing that coefficient, while the
separate backreaction estimate controls a stated classical preparation.
Geometric inverse-moment bounds and the explicit negative-residue
reflection test identify additional requirements when coframes fluctuate.
These results strengthen the finite quantum realization and clarify
which sector must still meet physical-time positivity, full gravitational
constraints, and regulator-uniform convergence.

The common-bath example links relaxation, dephasing and thermodynamic
balance through one ordered spectrum. Its physical value lies in
testing an unfitted channel after the shared parameters have been fixed.
The measurement-record error bound specifies the theory and calibration
precision needed for such a comparison. Separately, the declared
stochastic state equation follows by normalization of a specified
measurement law and gives finite-time information beyond an
asymptotic selection statement. The same ensemble generator also admits
a nonlocalizing random-unitary law, so ensemble identification alone
does not choose objective collapse. The matter-coupling calculation
identifies when a charge-weighted observable reduces to mass density.
The finite-time Ornstein--Uhlenbeck estimate and the mass-geometry
formulas then connect temporal correlation, amplification and energy
production. The example lies below two published bounds for continuous
spontaneous localization driven by white noise, a compatibility
calculation whose scope excludes both experimental confirmation and
an exhaustive constraint analysis. Establishing those coefficients
from the mother equations remains distinct from proving consequences
of the added law. The relational-clock estimate similarly controls a
specified conditional evolution without asserting a general solution
of the quantum-gravity time problem.

The calculated spectral--Bell relation in Appendix~\ref{app:qt37}
provides a conditional test of a specified kinetic operator and coherent
preparation. Its physical realization remains unmeasured. The separate
frozen Bell-data comparison gives positive score differences over a
calibrated full local polytope, alongside strong absolute-fit discrepancies
under its working isotropic, independent-sampling assumptions. Improving
that benchmark requires a newly calibrated apparatus model and further
test data; fitting the exposed June run would not preserve this test.
The physical observation family in Appendix~\ref{app:bellapp40} gives a
concrete improvement in exploratory fit, while its April-to-June
comparison retains the failure of unchanged-parameter transfer.

The companion gravitational frequency calculation is a classical
odd-parity vacuum boundary problem at zero spin. It determines neither
a quantum state nor a detector noise channel. Transferring its calibrated
scalar registry to a quantum prediction still requires the stated
state, channel and operator matching; the gravitational frequency fit
does not supply these inputs.

The quantum-channel estimate provides a concrete error criterion after the
quantum branch has been supplied or reconstructed. Its premises do not
follow from classical Gibbs positivity alone. The physical state,
instruments, commutation relations and reconstruction axioms therefore
remain explicit parts of the proposed quantum completion.

Appendix~\ref{app:qom36} establishes conditional selection within that
completion. Under its spectral simplicity and finite-partition-function
hypotheses, the specified ground or thermal preparation selects a unique
state. The declared gauge
action fixes its invariant-space projector. Affine effect probabilities
have a unique density-matrix representation, while measurement effects
alone generally leave the instrument undetermined. An explicit family
of open quantum lifts preserves every configuration record and changes
coherence lifetimes, demonstrating why the classical mother generator
alone does not select the full quantum operational structure.

The covariance comparison gives a quantitative version of the
classical--quantum distinction. Below the stated temperature threshold,
the classical equilibrium covariance cannot be a quantum covariance for
the supplied canonical algebra. Quantizing the same stiffness gives
zero-point fluctuations and a calculable low-temperature entanglement,
but supplying that algebra remains a physical input.

The quantum-optical calculation turns the state and instrument
requirements into explicit observables. Single-photon fringes depend
on first-order coherence, factorial counting moments test a different
property, and two-photon coincidences depend on packet overlap.
The response--noise inequality constrains any proposed quantum channel.
These established limits provide reproducible tests of a future common
projection; an independently calibrated deviation remains to be predicted
and tested.

The coherent GP companion branch supplies a concrete order-parameter
model and conditional circulation quantization, while its specified
two-dimensional smoothed closure has a separate continuum theorem.
Those inputs do not reconstruct a quantum state from a classical
equilibrium density. Its four frozen synthetic prediction cases also
retain larger trajectory errors than the unforced baseline. Connecting
this branch to the mother dynamics therefore requires both quantum
matching and a demonstrably predictive effective source.
The thermodynamic bridge in Appendix~\ref{app:bk-quantum-bridge} supplies
an exact nonnegative transformed generator in sampler time. Its rotating
state analysis retains the co-rotating energy and superradiant modes. Neither
result removes the need for a physical quantum observable algebra, time
identification, and state construction; these are the next independent
requirements of the common programme.

The classical stochastic sector and quantum entanglement can be placed in one
research programme only if their mathematical roles remain distinct.  A
Gibbs--It\^o--HJB model may generate strong common-cause correlations, but
under measurement independence and Bell locality it cannot cross the CHSH
bound.  Quantum violation becomes possible after a noncommutative observable
algebra, nonseparable state, Born rule, and local instruments have been
constructed.  Reflection-positive Euclidean data provide a principled route
to those objects, conditional on demanding regulator-uniform hypotheses.

This separation removes the apparent Bell paradox without weakening either
relativity or quantum theory.  Bell violation rejects a particular joint set
of classical assumptions; it does not provide an operational faster-than-
light channel. Bell's theorem is not an internal logical contradiction of
quantum mechanics; the apparent paradox arises when those classical
assumptions are imposed on quantum measurement statistics.
The same clarity turns possible new physics into a concrete
test: a shared coherent scalar component must produce predetermined signed
cross-spectral ratios across independently calibrated instruments. Other
single-scalar models satisfy the same relation, so distinguishing the
master framework requires an additional independently derived response
constraint. The supplied simulations make
the standard reference calculations and finite-sample effects reproducible, while the
explicit preparation and calibration assumptions distinguish finite model
predictions from observed evidence. The interacting Gibbs-amplitude
construction preserves the equilibrium data, but its relaxation spectrum
does not by itself supply physical relativistic propagation.
For a physically calibrated finite branch, the additional longitudinal
response calculation yields a quantitative relation between equilibrium,
excitation spectroscopy and static source response. Its unequal-mobility
counterfamily shows how an unfitted target can reject a dynamical
restriction even when the entire equilibrium law agrees. The result
therefore tests a specified physical realization; it does not identify
its clocks and instruments from a probability density.

The next physical tests should consequently use independently calibrated
apparatus couplings, a fixed clock and a shared bath or source registry.
Sequential outcomes and cross-channel responses can then distinguish
realizations that agree on equilibrium data. A localization extension
must also survive joint coherence and energy constraints. This route
turns the remaining physical choices into measurable restrictions,
while the finite theorems provide the corresponding mathematical
control of predictions and errors.

\appendix
\renewcommand{\thesection}{\AlphAlph{\value{section}}}

\section{The deterministic-vertex proof and convex closure}
\label{app:polytope}

For dichotomic outcomes, every stochastic local response can be enlarged by
local random seeds until it is deterministic.  A deterministic vertex is a
quadruple
\begin{equation}\label{eq:deterministic-vertex}
 (A_0,A_1,B_0,B_1)\in\{-1,1\}^4.
\end{equation}
There are sixteen such vertices.  At each vertex,
\begin{equation}\label{eq:vertex-chsh}
 S_{\rm v}=A_0(B_0+B_1)+A_1(B_0-B_1).
\end{equation}
If \(B_0=B_1\), the second bracket vanishes and the first equals
\(\pm2\); if \(B_0=-B_1\), the first vanishes and the second equals
\(\pm2\).  Hence \(S_{\rm v}=\pm2\) for every vertex.  A stochastic local
model is a convex combination with weights \(p_k\), so
\begin{equation}\label{eq:convex-chsh}
 |S|=\left|\sum_kp_kS_{{\rm v},k}\right|
 \leq\sum_kp_k|S_{{\rm v},k}|=2.
\end{equation}
This proof is equivalent to Theorem~\ref{thm:classical-chsh} for dichotomic
outcomes and makes the local-correlation polytope explicit.

Fine's theorem states, in the consistently connected dichotomic
\(2\times2\times2\) scenario, that satisfaction of all CHSH sign variants
is equivalent to existence of a single joint probability distribution for
\((A_0,A_1,B_0,B_1)\) with the observed pairwise marginals
\cite{Fine1982}.  The equivalence should not be extended without modification
to signalling data, non-dichotomic outcomes, or contextual marginal systems.

\section{Detailed singlet matrix calculation}
\label{app:singlet}

The Pauli matrices are
\begin{equation}\label{eq:pauli-matrices}
 \sigma_x=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 \sigma_y=\begin{pmatrix}0&-\ii\\\ii&0\end{pmatrix},\quad
 \sigma_z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\end{equation}
The identity
\begin{equation}\label{eq:pauli-product}
 (\bm\sigma\cdot\mathbf a)(\bm\sigma\cdot\mathbf b)
 =(\mathbf a\cdot\mathbf b)\id
 +\ii\bm\sigma\cdot(\mathbf a\times\mathbf b)
\end{equation}
implies that \((\bm\sigma\cdot\mathbf a)^2=\id\) for unit \(\mathbf a\).
Direct action on \eqref{eq:singlet-state} gives
\begin{equation}\label{eq:singlet-component-correlation}
 \langle\Psi^-|\sigma_i\otimes\sigma_j|\Psi^-\rangle=-\delta_{ij}.
\end{equation}
Expanding the two dot products and applying
\eqref{eq:singlet-component-correlation} yields
\begin{align}\label{eq:normalized-IV-1}
 \langle\Psi^-|(\bm\sigma\cdot\mathbf a)
 \otimes(\bm\sigma\cdot\mathbf b)|\Psi^-\rangle
 &=\sum_{i,j}a_ib_j(-\delta_{ij})
 =-\sum_i a_ib_i,
\end{align}
which is \eqref{eq:singlet-correlation}.

\section{Detailed partial-transpose calculation}
\label{app:ppt}

Combining \eqref{eq:singlet-matrix} with white noise gives
\begin{equation}\label{eq:werner-matrix}
 \rho_v=\frac14\begin{pmatrix}
 1-v&0&0&0\\
 0&1+v&-2v&0\\
 0&-2v&1+v&0\\
 0&0&0&1-v
 \end{pmatrix}.
\end{equation}
Partial transposition of the second index yields
\begin{equation}\label{eq:werner-partial-transpose}
 \rho_v^{T_B}=\frac14\begin{pmatrix}
 1-v&0&0&-2v\\
 0&1+v&0&0\\
 0&0&1+v&0\\
 -2v&0&0&1-v
 \end{pmatrix}.
\end{equation}
The central entries already give two eigenvalues \((1+v)/4\).  The corner
block has eigenvectors \((1,\pm1)/\sqrt2\) and eigenvalues
\begin{equation}\label{eq:corner-eigenvalues}
 \lambda_{+}=\frac{1-v-2v}{4}=\frac{1-3v}{4},\qquad
 \lambda_{-}=\frac{1-v+2v}{4}=\frac{1+v}{4}.
\end{equation}
The trace norm therefore gives the negativity
\begin{equation}\label{eq:werner-negativity}
 \mathcal N(\rho_v)
 =\frac{\|\rho_v^{T_B}\|_1-1}{2}
 =\max\left\{0,\frac{3v-1}{4}\right\}.
\end{equation}

\section{Finite-sample concentration bounds}
\label{app:concentration}

Let \(Z_1,\ldots,Z_n\in[-1,1]\) be independent with mean \(E\).  Hoeffding's
inequality gives
\begin{equation}\label{eq:hoeffding-correlation}
 \Prob(|\widehat E-E|\geq\epsilon)
 \leq2\exp\left(-\frac{n\epsilon^2}{2}\right).
\end{equation}
For four independent setting samples, the event
\(|\widehat S-S|\geq4\epsilon\) implies that at least one correlation error
is at least \(\epsilon\).  The union bound yields
\begin{equation}\label{eq:hoeffding-chsh}
 \Prob(|\widehat S-S|\geq\delta)
 \leq8\exp\left(-\frac{n\delta^2}{32}\right).
\end{equation}
This bound is conservative but assumption-transparent.  Sequential stopping,
setting imbalance, memory between trials, or post-selection require a
different martingale or likelihood analysis.

For the residual in \eqref{eq:empirical-ns-residual}, fix Alice's setting
\(x\). Under no-signalling the two marginal means agree in expectation.
Their sampled difference is a sum of \(2n\) independent terms, each
with range of length \(2/n\). The sum of squared range lengths is
\(2n(2/n)^2=8/n\). Hoeffding's two-sided bound gives
\(2\exp(-nr^2/4)\) for an absolute difference of at least \(r>0\).
Taking the union over Alice's two settings gives
\[
 \Prob(R_{\rm NS}\ge r)\le \min\{1,4e^{-nr^2/4}\}.
\]
Thus \(2\sqrt{\log(4/\alpha)/n}\) is a conservative threshold at
level \(\alpha\) for this fixed-sample test on Alice's side.
At \(n=100\) and \(\alpha=0.05\) it is \(0.419\). The simulated
95th percentile at this sample size is \(0.32\). The bound uses
only the range of each observation.

\section{Reflection positivity on a finite lattice}
\label{app:lattice-rp}

At finite lattice spacing, split the degrees of freedom into positive-time,
negative-time, and reflection-plane variables.  A sufficient form of the
Boltzmann weight is
\begin{equation}\label{eq:rp-factorization}
 \e^{-S(\Phi)}=
 \int \nu(\dd\xi)\,
 F_\xi(\Phi_+)\,\overline{F_\xi(\vartheta\Phi_-)}\,W_0(\Phi_0),
\end{equation}
with \(\nu\) and \(W_0\) positive.  For a positive-time observable \(G\),
substitution gives
\begin{align}
 \langle(\Theta G)G\rangle_E
 &=Z^{-1}\int\nu(\dd\xi)\int W_0(\dd\Phi_0)
 \left|\int G(\Phi_+)F_\xi(\Phi_+)D\Phi_+\right|^2
 \geq0.
 \label{eq:rp-square}
\end{align}
This calculation explains both the power and the fragility of reflection
positivity.  A term coupling arbitrarily separated positive and negative
times need not admit \eqref{eq:rp-factorization}.  Verifying the condition for
each regulator is only the first step; the correlation functions must also
converge in a topology preserving the positive quadratic forms.

\section{Reproducibility protocol and data dictionary}
\label{app:reproducibility}

The accompanying numerical archive contains:
\begin{enumerate}[label=\arabic*.]
\item angular correlations \(\vartheta\), \(E_{\rm cl}\), and \(E_{\rm qm}\);
\item Werner-state visibility,
negativity, concurrence, and maximal CHSH value;
\item finite-sample results: sample size, mean and
standard deviation of \(\widehat S\), and mean and 95th-percentile
no-signalling residual;
\item the two PNG figures included in Section~\ref{sec:numerics}.
\end{enumerate}
All formula curves use deterministic grids.  Only the finite-shot experiment
uses pseudorandom numbers, with a recorded seed.  Changing the seed is a
robustness check, not a refit.

\section{Numerical implementation and numerical uncertainty}
\label{app:code}

The implementation is distributed separately from the manuscript, together
with the input parameters and numerical data. Numerical uncertainty must
be separated from uncertainty in the physical coefficients: reproducibility
of one synthetic realization does not estimate either systematic
measurement error or the probability of a new physical signal.

For the finite-key and protected-state-machine checks reported in the
accompanying archive, the versioned reference implementation is TG-DIQKD
V2.1. The executable is built from \texttt{tg\_diqkd\_simulator.cpp} and
\texttt{tg\_diqkd\_v21\_extension.hpp} with
\texttt{g++ -std=c++17 -O2 -Wall -Wextra -pedantic}. Running
\texttt{./tg-diqkd-simulator-v21 --out results\_v21} produces the PNVR state,
certificate, memory-diagnostic, API-lifecycle, finite-key-ledger, failure-
scenario, and reproducibility-manifest files. The complete SHA-256 digests and the generated-file hashes are recorded in the
archive manifest. These records document deterministic synthetic control-flow
tests. They are not
experimental quantum-device data and do not replace a finite-key security
proof or a hardware characterization.

\section{Probability polytopes and the position of quantum correlations}
\label{app:correlation-sets}

\subsection{Behavior vectors}

In the dichotomic two-setting experiment, the complete observable behavior
may be represented by the sixteen conditional numbers
\begin{equation}\label{eq:behavior-vector}
 \mathbf p=\bigl(P(a,b\mid x,y)\bigr)_{
 a,b\in\{-1,1\},\;x,y\in\{0,1\}}.
\end{equation}
Normalization removes four degrees of freedom. No-signalling further imposes
\begin{align}
 \sum_bP(a,b\mid x,0)&=\sum_bP(a,b\mid x,1),
 \label{eq:ns-alice-linear}\\
 \sum_aP(a,b\mid 0,y)&=\sum_aP(a,b\mid 1,y).
 \label{eq:ns-bob-linear}
\end{align}
The local set \(\mathcal L\) is the convex hull of the sixteen deterministic
vertices \eqref{eq:deterministic-vertex}. The quantum set \(\mathcal Q\)
contains behaviors obtained from a state and local POVMs. The no-signalling
polytope \(\mathcal{NS}\) contains every nonnegative normalized behavior
satisfying \eqref{eq:ns-alice-linear}--\eqref{eq:ns-bob-linear}. Their strict
containments are
\begin{equation}\label{eq:correlation-set-inclusions}
 \mathcal L\subsetneq\mathcal Q\subsetneq\mathcal{NS}.
\end{equation}

The first strict inclusion follows from the singlet value
\eqref{eq:singlet-saturation}. To see why the second inclusion is strict,
consider the Popescu--Rohrlich behavior in binary notation
\(a,b,x,y\in\{0,1\}\):
\begin{equation}\label{eq:pr-box}
 P_{\rm PR}(a,b\mid x,y)=
 \begin{cases}
  1/2,&a\oplus b=xy,\\
  0,&a\oplus b\neq xy.
 \end{cases}
\end{equation}
For every setting, exactly two outcome pairs occur. Summing over either
outcome gives a uniform marginal \(1/2\), so the behavior is no-signalling.
Mapping bits to signs gives \(|S|=4\), which exceeds
Theorem~\ref{thm:tsirelson}. Thus no-signalling alone does not characterize
quantum theory.

\subsection{Why the distinction matters for unification}

A proposed master model can fail at three different levels. It may be
classical Bell local and remain in \(\mathcal L\). It may define a formal
probability table in \(\mathcal{NS}\) without a positive Hilbert-space
realization. Or it may produce a behavior in \(\mathcal Q\) through a valid
state and local instruments. These possibilities cannot be distinguished by
the word correlated. The reconstruction programme must locate the model
in \(\mathcal Q\), not merely impose \eqref{eq:ns-alice-linear} and
\eqref{eq:ns-bob-linear}.

The Tsirelson constraint also supplies a falsification check. If an effective
calculation produces \(|S|>2\sqrt2\) while claiming ordinary Hilbert-space
quantum mechanics with commuting local algebras, at least one calculation,
normalization, or modeling premise is wrong. A consistent superquantum
proposal would require a different operational theory and independent
causality analysis.

\section{Statistical inference for a finite Bell experiment}
\label{app:bell-statistics}

\subsection{Multinomial likelihood}

For each setting pair, let \(n_{ab}^{xy}\) be the observed counts and
\(n_{xy}=\sum_{a,b}n_{ab}^{xy}\). Conditional on the settings and a fixed
behavior, the likelihood is
\begin{equation}\label{eq:multinomial-likelihood}
 \mathcal L(\mathbf p)
 =\prod_{x,y}
 \frac{n_{xy}!}{\prod_{a,b}n_{ab}^{xy}!}
 \prod_{a,b}P(a,b\mid x,y)^{n_{ab}^{xy}}.
\end{equation}
The sample correlation is
\begin{equation}\label{eq:sample-correlation-counts}
 \widehat E_{xy}
 =\frac{n_{++}^{xy}+n_{--}^{xy}
       -n_{+-}^{xy}-n_{-+}^{xy}}{n_{xy}}.
\end{equation}
If the four setting samples are independent, the plug-in covariance of the
CHSH estimator is the sum of the four variances. Unequal sample sizes give
\begin{equation}\label{eq:unequal-shot-chsh-variance}
 \widehat{\operatorname{Var}}(\widehat S)
 =\sum_{x,y}\frac{1-\widehat E_{xy}^{\,2}}{n_{xy}},
\end{equation}
with the sign of each CHSH term irrelevant after squaring.

The normal approximation based on \eqref{eq:unequal-shot-chsh-variance} is
useful far from probability boundaries. Near a boundary, or with small
counts, a constrained multinomial likelihood, exact test, or valid
concentration bound should be used. Reporting only a number of standard
deviations without the event-selection and setting protocol is insufficient.

\subsection{Memory and predictable setting choice}

Independent identically distributed trials are not essential to every Bell
analysis, but a fixed-sample tail bound does not by itself justify stopping
after a favourable fluctuation. Let \(\mathcal F_{k-1}\) contain the recorded
past before trial \(k\), and let \(\mathcal H_0\) be the sequential Bell-local
null, including the declared random-setting and detection protocol.
For a bounded recorded score \(Z_k\), choose a bound \(b_k\) before trial
\(k\) such that, under every \(P\in\mathcal H_0\),
\begin{equation}\label{eq:bell-supermartingale}
 \E_P[Z_k\mid\mathcal F_{k-1}]\le b_k,\qquad
 X_k=Z_k-b_k,\qquad
 a_k\le X_k\le c_k .
\end{equation}
The finite bounds \(a_k,c_k\) and \(b_k\) are predictable: they depend only
on information available before that trial. In particular, the unknown
conditional mean is not substituted for the observable null bound.

\begin{proposition}[A sequential Bell test with a valid stopping rule]
\label{prop:bell-anytime}
Fix \(\lambda\ge0\) before observing outcomes and set
\begin{equation}\label{eq:bell-test-process}
 \mathcal E_0=1,\qquad
 \mathcal E_n=
 \exp\!\left\{\lambda\sum_{k=1}^n X_k
       -\frac{\lambda^2}{8}\sum_{k=1}^n(c_k-a_k)^2\right\}.
\end{equation}
Under \eqref{eq:bell-supermartingale}, \((\mathcal E_n)\) is a
nonnegative supermartingale for every \(P\in\mathcal H_0\). For
\(0<\delta<1\),
\begin{equation}\label{eq:bell-anytime}
 \sup_{P\in\mathcal H_0}
 P\{\text{there exists }n\ge1:\mathcal E_n\ge1/\delta\}\le\delta .
\end{equation}
Thus the rejection rule remains valid when its stopping time depends on
the observed scores.
\end{proposition}
\begin{proof}
The conditional form of Hoeffding's lemma \cite{Hoeffding1963} gives
\[
 \E_P[e^{\lambda X_k}\mid\mathcal F_{k-1}]
 \le \exp\!\left\{\lambda\E_P[X_k\mid\mathcal F_{k-1}]
                  +\lambda^2(c_k-a_k)^2/8\right\}
 \le e^{\lambda^2(c_k-a_k)^2/8}.
\]
Multiplication by the predictable factor in
\eqref{eq:bell-test-process} proves the supermartingale property and
integrability by induction. Let
\(\tau=\inf\{n:\mathcal E_n\ge1/\delta\}\).
Bounded optional sampling at \(\tau\wedge N\) gives
\[
 1\ge \E_P\mathcal E_{\tau\wedge N}
   \ge \delta^{-1}P(\tau\le N).
\]
Let \(N\to\infty\). This proves \eqref{eq:bell-anytime}, the
nonnegative-supermartingale maximal bound often called Ville's inequality;
see also \cite{Howard2021}. No independence between device states on
successive trials is used.
\end{proof}

For example, suppose each CHSH setting pair is uniform and independent of
the pretrial hidden state conditional on the past, and every trial has a
recorded binary outcome at both sites. Put
\(Z_k=\mathbf1\{A_k\oplus B_k=x_ky_k\}\).
For deterministic local responses, the four winning equations cannot all
hold: their left-hand sides have XOR zero, whereas the right-hand sides
have XOR one. At most three settings can therefore win. Convex averaging
over local strategies and arbitrary past-dependent hidden states gives
\(\E_P[Z_k\mid\mathcal F_{k-1}]\le3/4\). Thus one may use
\(b_k=3/4\), \(a_k=-3/4\), and \(c_k=1/4\).
Nonuniform or partially predictable settings require a newly derived
conditional bound.

A more sensitive test for this particular win score fixes
\(3/4<p_1<1\) in advance and uses
\[
 \mathcal B_n=
 \left(\frac{p_1}{3/4}\right)^{N_n}
 \left(\frac{1-p_1}{1/4}\right)^{n-N_n},
 \qquad N_n=\sum_{k=1}^n Z_k.
\]
If the conditional win probability is \(p_k\le3/4\), the conditional
mean multiplier is
\[
 p_k\frac{p_1}{3/4}+(1-p_k)\frac{1-p_1}{1/4}\le1,
\]
because this affine expression increases with \(p_k\) and equals one at
\(p_k=3/4\). The same stopping guarantee follows. Choosing \(p_1\) or
\(\lambda\) after seeing test outcomes invalidates these arguments unless
a valid predeclared mixture or predictable strategy is used. These are
statistical tests of the stated Bell-local null, not a derivation of a
physical preparation mechanism. Treating a memoryful experiment as four
independent binomials can understate uncertainty.

\subsection{Setting predictability}

If the setting source is imperfect, measurement independence should be
quantified rather than simply asserted. One possible parameter is
\begin{equation}\label{eq:setting-dependence-parameter}
 \epsilon_{\rm set}
 :=\sup_{\lambda,x,y}
 \left|P(x,y\mid\lambda)-P(x,y)\right|.
\end{equation}
The permitted classical bound then depends on the precise adversarial model.
There is no universal replacement obtained by inserting
\(\epsilon_{\rm set}\) into \(2+\epsilon_{\rm set}\). The experimental paper
must derive the appropriate bound from its random-source assumptions.

\subsection{Detection and post-selection}

When no-click events occur, discarding them can make the retained conditional
sample depend on settings and hidden variables. A loophole-free analysis
either assigns every trial an outcome or derives an inequality whose bound
includes the efficiency model. Coincidence-time pairing creates an analogous
selection risk. The time window, synchronization uncertainty, and handling of
multiple detections must be fixed before examining the Bell statistic.

\section{Quantum instruments, conditioning, and causal interpretation}
\label{app:instruments}

\subsection{Selective and nonselective states}

For an instrument \(\{\mathcal I_a^x\}\), the probability and normalized
post-measurement state conditional on outcome \(a\) are
\begin{equation}\label{eq:selective-state}
 p(a\mid x)=\Tr[\mathcal I_a^x(\rho)],
 \qquad
 \rho_{a|x}=\frac{\mathcal I_a^x(\rho)}{p(a\mid x)},
 \qquad p(a\mid x)>0.
\end{equation}
An outcome of zero probability has no normalized conditional state defined
by this formula. Conditioning on an outcome of positive probability
changes the state assigned to the selected subensemble.
The nonselective state is
\begin{equation}\label{eq:nonselective-state}
 \rho'_x=\sum_a\mathcal I_a^x(\rho).
\end{equation}
For a local trace-preserving sum, the remote reduced state is unchanged, as
shown in \eqref{eq:instrument-no-signalling}. Confusing
\eqref{eq:selective-state} with a controllable remote operation is the common
source of the apparent signalling paradox.

\subsection{Spacelike order}

Suppose the instruments admit Kraus operators localized in the two
commuting measurement algebras, or satisfy an equivalent local-operation
condition on the physical algebra. Their selective maps then commute,
and in particular their joint probabilities are independent of order:
\begin{equation}\label{eq:commuting-instruments}
 \Tr[(\mathcal I_a^x\circ\mathcal J_b^y)(\rho)]
 =\Tr[(\mathcal J_b^y\circ\mathcal I_a^x)(\rho)].
\end{equation}
Commutation of the observable algebras alone is not a localization theorem
for arbitrary completely positive maps; the Kraus localization assumption
is used explicitly in Appendix~\ref{app:localized-instrument-proof}.
Therefore different Lorentz frames may order spacelike operations
differently without changing operational probabilities. A collapse surface
is then a bookkeeping device for conditional states, not an invariant
superluminal stress-energy pulse.

\subsection{Energy and measurement backreaction}

No-signalling does not mean that measurements have no local energetic cost.
An instrument can exchange energy with its apparatus. If \(H_A\) is the local
Hamiltonian, the mean local energy change is
\begin{equation}\label{eq:measurement-energy-change}
 \Delta E_A
 =\sum_a\Tr[H_A\mathcal I_a^x(\rho_A)]-\Tr(H_A\rho_A).
\end{equation}
A complete master-field measurement model should account for this cost and
its stress tensor. Bell correlations constrain probabilities; they do not by
themselves determine the apparatus energy ledger.

\section{Expanded Osterwalder--Schrader verification protocol}
\label{app:os-protocol}

\subsection{Regulator family}

A reconstruction claim should begin with a directed family of regulators
\(\eta=(a,N,L,\epsilon)\), representing lattice spacing, mode cutoff,
volume, and any gauge or ultraviolet regularization. For each \(\eta\), one
must specify:
\begin{enumerate}[label=(R\arabic*)]
\item the configuration space and sigma algebra;
\item the normalized measure or state;
\item a gauge-invariant observable algebra;
\item the Euclidean group action and time reflection;
\item the positive-time subalgebra;
\item all counterterms and their regulator dependence.
\end{enumerate}
Changing the counterterms while taking subsequences defines a different
continuum candidate unless uniqueness is proved.

\subsection{Uniform distributional bounds}

For test functions \(f_i\), define smeared correlators
\begin{equation}\label{eq:smeared-schwinger}
 S_{n,\eta}(f_1,\ldots,f_n)
 :=\left\langle\Phi_\eta(f_1)\cdots\Phi_\eta(f_n)\right\rangle_\eta.
\end{equation}
Convergence on a countable dense test family is insufficient unless uniform
continuity extends the limit. A typical requirement is a regulator-uniform
seminorm bound
\begin{equation}\label{eq:schwinger-seminorm-bound}
 |S_{n,\eta}(f_1,\ldots,f_n)|
 \leq C_n\prod_{j=1}^n p_{k_n}(f_j),
\end{equation}
where \(p_{k_n}\) is a Schwartz seminorm. Tightness or compactness then
provides subsequential distributional limits. The limit must be independent
of subsequence to define a unique theory.

\subsection{Passing reflection positivity to the limit}

For fixed positive-time cylinder functionals \(F_1,\ldots,F_m\), define the
matrix
\begin{equation}\label{eq:rp-matrix-regulator}
 M_{ij}^{(\eta)}=\left\langle(\Theta_\eta F_i)F_j\right\rangle_\eta.
\end{equation}
If every \(M^{(\eta)}\) is positive semidefinite and all entries converge,
then for every \(c\in\CC^m\),
\begin{equation}\label{eq:rp-limit}
 c^\dagger M c
 =\lim_\eta c^\dagger M^{(\eta)}c\geq0.
\end{equation}
Thus reflection positivity passes to this fixed finite family. The
distributional construction must then show that the selected cylinder
functionals are dense enough for the reconstructed space. This step cannot
be replaced by checking only two-point functions.

\subsection{Clustering and vacuum sector}

Let \(T_{\mathbf a}\) be a large spatial translation. Clustering asks that
\begin{equation}\label{eq:clustering}
 \lim_{|\mathbf a|\to\infty}
 \left[
 \langle F\,T_{\mathbf a}G\rangle_E
 -\langle F\rangle_E\langle G\rangle_E
 \right]=0.
\end{equation}
Failure can indicate a mixed phase or degenerate vacua rather than an
inconsistent theory. In that case one should decompose into extremal phases
and state which vacuum sector is reconstructed. Declaring a unique vacuum
prior to this analysis can hide superselection structure.

\subsection{Gauge and fermion modifications}

For fermions, Euclidean reflection includes the spin representation and
graded order reversal. For gauge theories, Wilson loops and other
gauge-invariant observables are safer reconstruction data than a gauge-fixed
potential. If a BRST route is used instead, positivity is expected only after
the physical quotient, and the connection between the Euclidean construction
and \eqref{eq:brst-cohomology} must be proved.

\section{Entanglement certification beyond CHSH}
\label{app:certification}

\subsection{State tomography versus witnesses}

Full tomography estimates a density matrix with a number of parameters that
grows quadratically with Hilbert-space dimension. A targeted witness requires
fewer observables but certifies only states detected by that witness. For two
qubits, the singlet fidelity
\begin{equation}\label{eq:singlet-fidelity}
 F_-=\langle\Psi^-|\rho|\Psi^-\rangle
\end{equation}
defines the witness
\begin{equation}\label{eq:singlet-witness}
 W=\frac12\id_4-|\Psi^-\rangle\langle\Psi^-|.
\end{equation}
Every separable two-qubit state has \(F_-\leq1/2\), so
\(\Tr(W\rho)<0\) certifies entanglement. For the Werner family,
\begin{equation}\label{eq:werner-fidelity}
 F_-=\frac{1+3v}{4},
\end{equation}
and the witness becomes negative exactly when \(v>1/3\), matching the PPT
threshold rather than the CHSH threshold.

\subsection{Derivation of the separable fidelity bound}

For a pure product state \(|u\rangle\otimes|v\rangle\), the Schmidt
coefficients of the singlet are both \(1/\sqrt2\). The maximum squared
overlap with a product vector is therefore \(1/2\):
\begin{equation}\label{eq:product-singlet-overlap}
 |\langle\Psi^-|u\otimes v\rangle|^2\leq\frac12.
\end{equation}
Linearity extends the bound to convex mixtures, and continuity extends it to
the closure of the separable set. Hence
\eqref{eq:singlet-witness} is nonnegative on all separable states.

\subsection{Device dependence}

The witness calculation assumes trusted measurement operators. CHSH can
certify entanglement without trusting their detailed internal form, provided
the locality, setting, detection, and randomization assumptions are met. The
two protocols answer different questions. A master-theory experiment should
state whether it is device dependent, one-sided device independent, or fully
device independent.

\section{Transfer functions and delayed common-scalar responses}
\label{app:transfer}

The instantaneous model of Section~\ref{sec:prediction} generalizes to
\begin{equation}\label{eq:convolution-response}
 y_i(t)=\int_{-\infty}^{\infty}h_i(t-s)
 \frac{\phi(s)}{M_*}\,\dd s+n_i(t).
\end{equation}
Fourier transformation gives
\begin{equation}\label{eq:frequency-response}
 \widetilde y_i(f)=H_i(f)\frac{\widetilde\phi(f)}{M_*}
 +\widetilde n_i(f).
\end{equation}
For distinct channels \(i,j\), under the same independence assumptions,
\begin{equation}\label{eq:transfer-cross-spectrum}
 S_{ij}(f)=\frac{H_i(f)H_j(f)^*}{M_*^2}S_\phi(f).
\end{equation}
At frequencies with \(S_{ij}(f)\ne0\), the phase obeys
\begin{equation}\label{eq:predicted-transfer-phase}
 \arg S_{ij}(f)=\arg H_i(f)-\arg H_j(f)\pmod{2\pi},
\end{equation}
not necessarily zero or \(\pi\). A constant timing offset \(\tau_i-\tau_j\)
adds phase \(-2\pi f(\tau_i-\tau_j)\). Clock synchronization uncertainty must
therefore be propagated before a phase inconsistency is claimed.

For three distinct channels the population cross-spectra satisfy
\[
 S_{ij}S_{jk}S_{ki}
 =\left(\frac{S_\phi}{M_*^2}\right)^3 |H_iH_jH_k|^2\ge0
\]
at each frequency, including spectral zeros. Where the product is
positive, its argument gives the closure phase
\begin{equation}\label{eq:closure-phase}
 \arg S_{ij}+\arg S_{jk}+\arg S_{ki}=0
 \quad\text{modulo }2\pi
\end{equation}
for one latent scalar and independent noises. The channel phases
cancel around the cycle. If a cross-spectrum vanishes, its phase is
undefined and the product identity still applies.

\clearpage
\section{Assumptions and domains of applicability}
\label{app:status-table}

Table~\ref{tab:iv-physical-domains} identifies the preparation, observable, or
time evolution required to apply each result to a physical experiment.
\begin{longtable}{>{\raggedright\arraybackslash}p{0.25\textwidth}
                  >{\raggedright\arraybackslash}p{0.19\textwidth}
                  >{\raggedright\arraybackslash}p{0.45\textwidth}}
\caption{Hypotheses and physical scope of the quantum results.}
\label{tab:iv-physical-domains}\\
\toprule
Statement & Status & Required domain or missing step\\
\midrule
\endfirsthead
\toprule
Statement & Status & Required domain or missing step\\
\midrule
\endhead
Classical CHSH bound & Proved theorem &
Measurement independence and Bell factorization for the complete hidden
state; bounded outcomes.\\
Tsirelson bound & Proved theorem &
Positive Hilbert space and bounded local dichotomic observables.\\
Werner thresholds & Proved theorem &
Declared two-qubit Werner family; PPT sufficiency is special to low
dimensions.\\
Quantum no-signalling & Proved theorem &
Complete local POVMs or trace-preserving nonselective instruments.\\
Finite-shot plots & Regulated realization &
Synthetic draws, fixed seed, equal setting counts, declared singlet law.\\
Interacting Gibbs-amplitude Hamiltonian & Proved finite theorem &
The fixed bosonic link--scalar action, closed reversible form, and positive
scalar mobility; no physical-time identification.\\
Auxiliary-time reflection positivity & Proved theorem &
Stationary reversible sampling process and square-integrable future
functionals; not physical-time plaquette reflection.\\
Two-spin interacting Bell response & Explicit quantum realization &
Coherent Gibbs-amplitude preparation, Pauli algebra, and local Born
instruments supplied separately from the classical Markov law.\\
OS reconstruction & Conditional theorem &
All OS axioms and convergence of the gauge-invariant Schwinger family.\\
Entanglement of the master vacuum & Open criterion &
Reconstructed state and physical local or relational algebras are not yet
derived for the full master model.\\
Shared-scalar line ratios & Conditional theorem &
Linear calibrated responses and controlled noise cross spectra.\\
Observed new signal & Not claimed &
Requires real preregistered data, environmental vetoes, and uncertainty
analysis.\\
\bottomrule
\end{longtable}

\section{Quantum thermal equilibrium and two distinct correlation thresholds}
\label{app:quantum-thermal-equilibrium}

\subsection{Why the equilibrium object must be specified}

The word equilibrium does not determine whether a theory is classical or
quantum. A positive probability density on a commuting algebra is a
classical equilibrium object. A positive normalized functional on a
noncommuting algebra is a quantum state. The two can have formally similar
Boltzmann weights, but their observable products and measurement rules are
different. In particular, introducing a temperature into a classical
controller does not change its Bell-local bound.

For a finite-dimensional quantum model the equilibrium construction is
unambiguous. Let \(H=H^*\) act on a declared Hilbert space, let \(T>0\), and
use units \(k_B=\hbar=1\). Its Gibbs state is
\begin{equation}\label{eq:qthermal-gibbs}
 \rho_T=Z_T^{-1}\exp(-H/T),\qquad
 Z_T=\Tr\exp(-H/T).
\end{equation}
This definition already assumes the quantum algebra and the trace. It is
not a reconstruction of those objects from the classical master process.
The example below shows how equilibrium selection can be compatible with
entanglement once the quantum structure has been supplied.

\subsection{Exact diagonalization of an exchange-coupled pair}

Consider two spin-one-half systems with antiferromagnetic exchange
\begin{equation}\label{eq:qthermal-exchange}
 H_J=J\,\mathbf S_A\cdot\mathbf S_B,
 \qquad \mathbf S=\frac12\boldsymbol\sigma,\qquad J>0.
\end{equation}
The identity
\begin{equation}\label{eq:qthermal-total-spin}
 (\mathbf S_A+\mathbf S_B)^2
 =\mathbf S_A^2+\mathbf S_B^2+2\mathbf S_A\cdot\mathbf S_B
\end{equation}
and \(\mathbf S_A^2=\mathbf S_B^2=3\id/4\) give
\begin{equation}\label{eq:qthermal-energy-levels}
 E_s=-\frac{3J}{4}\quad(S=0),\qquad
 E_t=\frac{J}{4}\quad(S=1).
\end{equation}
There is one singlet and there are three triplets. If \(P_s\) is the singlet
projector and \(P_t=\id-P_s\), then
\begin{align}
 \exp(-\beta H_J)
 &=\exp(3\beta J/4)P_s+\exp(-\beta J/4)P_t,
 \label{eq:qthermal-exponential}\\
 Z&=\exp(3\beta J/4)+3\exp(-\beta J/4).
 \label{eq:qthermal-partition}
\end{align}
Divide numerator and denominator by \(\exp(-\beta J/4)\) and write
\(z=\exp(\beta J)\). The result is
\begin{equation}\label{eq:qthermal-werner-decomposition}
 \rho_T=\frac{zP_s+P_t}{z+3}
 =vP_s+(1-v)\frac{\id}{4},\qquad
 v=\frac{z-1}{z+3}.
\end{equation}
Thus the exchange Gibbs state is exactly a Werner state for positive
temperature. This is a calculation in a specified quantum realization, not
a general assertion about every equilibrium state in the programme.

\begin{proposition}[Thermal entanglement and spin-CHSH thresholds]
\label{prop:qthermal-thresholds}
For \eqref{eq:qthermal-exchange}, entanglement occurs precisely when
\begin{equation}\label{eq:qthermal-entanglement-threshold}
 \frac{J}{T}>\log3.
\end{equation}
Violation of CHSH with local spin measurements occurs precisely when
\begin{equation}\label{eq:qthermal-chsh-threshold}
 \frac{J}{T}>\log(5+4\sqrt2).
\end{equation}
\end{proposition}

\begin{proof}
The partial-transpose calculation in
Proposition~\ref{prop:werner-thresholds} applies because
\eqref{eq:qthermal-werner-decomposition} has the same density matrix.
Entanglement requires \((z-1)/(z+3)>1/3\). The denominator is positive, so
this is equivalent to \(3z-3>z+3\), then \(z>3\), and finally
\(\beta J>\log3\).

For CHSH, the same proposition requires
\((z-1)/(z+3)>1/\sqrt2\). Multiplication by the positive denominators gives
\((\sqrt2-1)z>3+\sqrt2\). Rationalizing the right-hand ratio gives
\begin{equation}\label{eq:qthermal-rationalized-threshold}
 \frac{3+\sqrt2}{\sqrt2-1}=5+4\sqrt2.
\end{equation}
Taking the logarithm proves the second statement. At either equality the
corresponding witness is zero, not strictly negative.
\end{proof}

The temperatures are therefore
\begin{equation}\label{eq:qthermal-critical-temperatures}
 T_{\rm ent}=\frac{J}{\log3},\qquad
 T_{\rm Bell}=\frac{J}{\log(5+4\sqrt2)}<T_{\rm ent}.
\end{equation}
Cooling through the first threshold creates entanglement without yet
creating a CHSH violation. Cooling through the second permits a violation.
The thresholds are standard consequences of this finite quantum model;
they are not novel universal constants of the master theory.

\subsection{A conditional cross-sector temperature response}

Suppose independent matching determines a scalar-dependent exchange
\begin{equation}\label{eq:qthermal-scalar-exchange}
 J(\phi)=J_0\left[1+g_J\frac{\phi}{M}
 +O\!\left(\frac{\phi^2}{M^2}\right)\right].
\end{equation}
The approximation requires \(|g_J\phi/M|\ll1\) and a scalar variation slow
enough for the pair to thermalize. At fixed bath temperature,
\begin{equation}\label{eq:qthermal-visibility-response}
 \delta v=\frac{4z}{(z+3)^2}\frac{J_0}{T}
 g_J\frac{\delta\phi}{M},\qquad z=\exp(J_0/T).
\end{equation}
Indeed, differentiating \((z-1)/(z+3)\) first gives
\(4/(z+3)^2\); differentiating \(z\) then gives \(z\,\delta J/T\).
Multiplying these two factors yields the displayed expression.
Away from a change of the optimizing measurement class, the spin-CHSH
response is
\begin{equation}\label{eq:qthermal-bell-response}
 \delta S_{\rm spin}=\frac{8\sqrt2z}{(z+3)^2}
 \frac{J_0}{T}g_J\frac{\delta\phi}{M}.
\end{equation}
This response is exponentially small at very low temperature and also
small when \(J_0/T\) is small. Large relative scalar sensitivity is not
equivalent to large Bell significance: the background visibility and shot
count still matter.

If a calibrated clock has \(\delta\nu/\nu=k_\nu\delta\phi/M\), with
\(k_\nu\ne0\), the ratio
\begin{equation}\label{eq:qthermal-clock-bell-ratio}
 \frac{\delta S_{\rm spin}}{\delta\nu/\nu}
 =\frac{8\sqrt2z}{(z+3)^2}\frac{J_0}{T}\frac{g_J}{k_\nu}
\end{equation}
is a conditional consistency relation. Finite thermal response times replace
these coefficients by frequency-dependent transfer functions. A temperature
fluctuation can mimic a variation of \(J/T\), so a bath thermometer is an
indispensable control channel. The framework must determine \(g_J\) and
\(k_\nu\) independently before this relation becomes a predictive test.

\section{A continuous-variable equilibrium example}
\label{app:qthermal-oscillators}

\subsection{Normal modes and thermal covariances}

The same distinction can be seen without a spin measurement. Consider two
canonical pairs with \([q_i,p_j]=\mathrm i\delta_{ij}\) and Hamiltonian
\begin{equation}\label{eq:qosc-hamiltonian}
 H=\frac12(p_A^2+p_B^2)+\frac{\omega_0^2}{2}(q_A^2+q_B^2)
 +\frac{g}{2}(q_A-q_B)^2,\qquad \omega_0>0,\quad g>0.
\end{equation}
Here mass is set to one; \(g\) has the dimensions of frequency squared.
Define \(q_\pm=(q_A\pm q_B)/\sqrt2\) and the corresponding \(p_\pm\).
The transformation is symplectic and gives two independent oscillators:
\begin{equation}\label{eq:qosc-frequencies}
 H=\frac12(p_+^2+\omega_+^2q_+^2)
 +\frac12(p_-^2+\omega_-^2q_-^2),\quad
 \omega_+=\omega_0,\quad\omega_-^2=\omega_0^2+2g.
\end{equation}
For one oscillator, \(q=(a+a^*)/\sqrt{2\omega}\) and
\(p=-\mathrm i\sqrt{\omega/2}(a-a^*)\). The thermal occupation is
\((\exp(\beta\omega)-1)^{-1}\), hence
\begin{equation}\label{eq:qosc-mode-covariances}
 x_\pm:=\langle q_\pm^2\rangle
 =\frac{1}{2\omega_\pm}\coth\frac{\beta\omega_\pm}{2},\qquad
 p_\pm^{(2)}:=\langle p_\pm^2\rangle
 =\frac{\omega_\pm}{2}\coth\frac{\beta\omega_\pm}{2}.
\end{equation}
The symmetrized mixed position--momentum covariances vanish. Transforming
back gives diagonal position variance \((x_++x_-)/2\) and off-diagonal
position covariance \((x_+-x_-)/2\), with analogous momentum entries.

\subsection{Partial transpose and the uncertainty condition}

Partial transpose on the second oscillator reverses \(p_B\) while leaving
the positions unchanged. It interchanges the plus and minus momentum
covariances in the normal-mode basis. Consequently, the symplectic
eigenvalues of the partially transposed covariance matrix are
\begin{equation}\label{eq:qosc-pt-symplectic}
 \widetilde\nu_1=\sqrt{x_+p_-^{(2)}},\qquad
 \widetilde\nu_2=\sqrt{x_-p_+^{(2)}}.
\end{equation}
For this two-mode Gaussian state the smaller value is
\begin{equation}\label{eq:qosc-minimum-symplectic}
 \widetilde\nu_{\min}
 =\frac12\sqrt{\frac{\omega_+}{\omega_-}
 \coth\frac{\beta\omega_+}{2}\coth\frac{\beta\omega_-}{2}}.
\end{equation}
The partially transposed covariance violates the quantum uncertainty
condition when \(\widetilde\nu_{\min}<1/2\). Such a violation certifies
entanglement. At zero temperature it occurs for every \(g>0\), because
\(\omega_->\omega_+\). At high temperature the hyperbolic cotangents grow,
and this witness becomes nonnegative.

The covariance can nevertheless also be used as a positive classical
Gaussian covariance for quadrature samples. That classical representation
does not supply simultaneously noncommuting quadrature measurements or all
their operational statistics. This example explains why merely finding a
positive Gaussian density, even one numerically equal to a Wigner function,
does not decide Bell locality. A Bell test requires specified measurements;
Gaussian homodyne observations by themselves need not violate CHSH.

\section{Reflection positivity: an explicit example and a counterexample}
\label{app:explicit-reflection-example}

\subsection{The one-frequency free covariance}

At fixed spatial momentum, a free massive scalar has Euclidean frequency
\(\omega=\sqrt{\mathbf p^2+m^2}>0\). Its time covariance is
\begin{equation}\label{eq:rp-free-covariance}
 C_\omega(\tau)=\int_{\R}\frac{\exp(\mathrm ip\tau)}{p^2+\omega^2}
 \frac{\dd p}{2\pi}=\frac{\exp(-\omega|\tau|)}{2\omega}.
\end{equation}
The contour integral closes in the upper half-plane for \(\tau>0\); the
pole at \(p=\mathrm i\omega\) has residue
\(\exp(-\omega\tau)/(2\mathrm i\omega)\). Multiplication by the contour
factor \(\mathrm i\) gives the displayed answer. Evenness supplies
\(\tau<0\).

Let \(f\) be a complex test function supported at positive times. Reflection
changes \(t\) to \(-t\), so the relevant quadratic form is
\begin{align}
 Q_\omega(f)
 &=\int_0^\infty\int_0^\infty
 \overline{f(t)}C_\omega(t+s)f(s)\,\dd t\,\dd s
 \label{eq:rp-free-quadratic}\\
 &=\frac{1}{2\omega}
 \left|\int_0^\infty\exp(-\omega t)f(t)\,\dd t\right|^2\geq0.
 \label{eq:rp-free-factorization}
\end{align}
For a Gaussian field, positivity of this covariance form extends to
polynomial observables by the Gaussian moment formula, or equivalently by
the symmetric Fock construction over the one-particle positive form.
One must still impose the regularity assumptions needed to define the
field as a distribution. A finite matrix sample is an illustration of
positivity, not a proof for all test functions in an interacting theory.

\subsection{Positive Fourier covariance need not be reflection positive}

Take \(0<m_1<m_2\) and the Fourier covariance
\begin{equation}\label{eq:rp-higher-fourier}
 \widehat C(p)=\frac{1}{(p^2+m_1^2)(p^2+m_2^2)}>0.
\end{equation}
This defines a positive Gaussian covariance: for real test functions its
ordinary covariance quadratic form is a Fourier integral with a positive
integrand. It is also the inverse of a positive Euclidean fourth-order
operator. Partial fractions give
\begin{equation}\label{eq:rp-partial-fractions}
 C(\tau)=\frac{1}{m_2^2-m_1^2}
 \left[\frac{\exp(-m_1|\tau|)}{2m_1}
 -\frac{\exp(-m_2|\tau|)}{2m_2}\right].
\end{equation}
The reflection form is therefore
\begin{equation}\label{eq:rp-higher-quadratic}
 Q(f)=\frac{1}{m_2^2-m_1^2}
 \left[\frac{|L_1(f)|^2}{2m_1}-\frac{|L_2(f)|^2}{2m_2}\right],
 \quad L_j(f)=\int_0^\infty\exp(-m_jt)f(t)\,\dd t.
\end{equation}
The two functionals \(L_1,L_2\) are linearly independent. Choose two
positive-time smooth functions whose two Laplace transforms have a
nonsingular matrix, and choose their coefficients so that \(L_1(f)=0\)
but \(L_2(f)\ne0\). Such functions exist because the two exponential
kernels are not proportional. Then \(Q(f)<0\).

For a transparent finite test, approximate delta functions at two times
\(t_1\ne t_2>0\). The reflection matrix is
\begin{equation}\label{eq:rp-two-time-gram}
 G_{ij}=C(t_i+t_j)=\alpha u_i u_j-\beta v_i v_j,
 \quad u_i=e^{-m_1t_i},\quad v_i=e^{-m_2t_i},
\end{equation}
where \(\alpha,\beta>0\). Its determinant is
\begin{equation}\label{eq:rp-negative-determinant}
 \det G=-\alpha\beta(u_1v_2-u_2v_1)^2<0.
\end{equation}
Thus one eigenvalue is negative. Replacing the delta functions by sufficiently
narrow smooth functions preserves negativity by continuity. The example
proves that positivity of a Euclidean weight, a covariance spectrum, or a
master norm is insufficient for a positive Lorentzian physical state.

\subsection{Positive spectral mixtures}

A sufficient covariance structure is a positive spectral mixture
\begin{equation}\label{eq:rp-positive-mixture}
 C(\tau)=\int_0^\infty\frac{e^{-\omega|\tau|}}{2\omega}
 \,\nu(\dd\omega),\qquad \nu\geq0,
\end{equation}
with convergence at zero and infinity appropriate to the test-function
space. Substitution into the reflection form gives
\begin{equation}\label{eq:rp-mixture-positivity}
 Q(f)=\int_0^\infty\frac{|L_\omega(f)|^2}{2\omega}
 \,\nu(\dd\omega)\geq0.
\end{equation}
This is the covariance-level content of a positive spectral representation.
It suggests a concrete diagnostic for proposed quadratic effective branches.
It does not prove reflection positivity of higher interacting correlators,
nor does it define a mass gap without the required spectral support and
physical operator conditions.

\section{The symmetric semigroup step in reconstruction}
\label{app:os-semigroup-detail}

\subsection{The null space and quotient}

For a positive semidefinite sesquilinear form \((\cdot,\cdot)_E\), positivity
of \((F+zG,F+zG)_E\) for every complex \(z\) implies
\begin{equation}\label{eq:os-cauchy-schwarz-detail}
 |(F,G)_E|^2\leq(F,F)_E(G,G)_E.
\end{equation}
For \((G,G)_E>0\), minimize the quadratic polynomial in \(z\).
For \((G,G)_E=0\), an arbitrarily small multiple of a positive-norm vector
reduces the statement to the former case, and a limit proves it. Hence every
zero-norm vector is orthogonal to every vector. This is why dividing by the
null space is mathematically necessary: simply retaining a semidefinite
form would not give a Hilbert space.

To obtain an operator on the quotient, a time translation must preserve the
null space. The OS contraction estimate gives
\begin{equation}\label{eq:os-quotient-contraction}
 \|T(t)[F]\|_E\leq\|[F]\|_E,
\end{equation}
so a null vector is sent to a null vector. The estimate and strong continuity
use the full reconstruction assumptions; they cannot be inferred from
translation invariance alone for arbitrary Euclidean distributions.

\subsection{Self-adjointness is an additional structural step}

On the dense positive-time quotient, midpoint reflection implies
\begin{equation}\label{eq:os-semigroup-symmetry}
 ([F],T(t)[G])_E=(T(t)[F],[G])_E.
\end{equation}
The bounded extension is therefore self-adjoint. The semigroup identity
gives \(T(t)=T(t/2)^2\), so each \(T(t)\) is a positive operator in the
Hilbert-space sense. The spectral theorem for a strongly continuous
self-adjoint contraction semigroup supplies a nonnegative self-adjoint
generator \(H\) and \(T(t)=e^{-tH}\). Nonnegativity follows from contraction:
a negative spectral value of \(H\) would generate exponential norm growth.

The Hille--Yosida theorem for a general contraction semigroup alone would
not establish that \(H\) is self-adjoint. The distinction matters because
analytic continuation to unitary Lorentzian time evolution requires a
self-adjoint Hamiltonian, not just a closed dissipative generator.
The stochastic relaxation generator of Paper~III is not identified with
this quantum Hamiltonian without a separate correspondence.

\subsection{Vacuum and mass interpretation}

The constant functional gives the vacuum vector \(\Omega\), with
\(T(t)\Omega=\Omega\), hence \(H\Omega=0\). A spectral gap above the
vacuum is an extra statement about the spectrum:
\begin{equation}\label{eq:os-gap-detail}
 \operatorname{spec}(H)\subset\{0\}\cup[\Delta,\infty),
 \qquad \Delta>0.
\end{equation}
Neither positivity nor clustering alone gives a strictly positive
\(\Delta\). A free massless field is a familiar counterexample to that
inference. In a gauge theory, the operator creating an excitation must belong
to the physical observable algebra before its decay rate can be interpreted
as a physical spectral energy. A colored gauge-fixed propagator pole is
not interchangeable with the Yang--Mills physical mass gap.

\section{Sampling uncertainty, settings, and instrument calibration}
\label{app:quantum-statistical-detail}

\subsection{The unrestricted dichotomic maximum for the Werner family}

A two-outcome measurement with outputs in \(\{-1,1\}\) has mean observable
\(A=E_+-E_-\), where \(E_\pm\geq0\) and \(E_++E_-=\id\). Thus
\(-\id\leq A\leq\id\). Maximizing a CHSH expectation is linear in each
observable with the others fixed, so a maximum is attained at extreme
points of these compact convex qubit sets. Their eigenvalues belong to
\(\{-1,1\}\). An extreme observable is therefore either a traceless spin
\(\mathbf a\cdot\boldsymbol\sigma\) or \(\pm\id\).

If all four observables are spins, the maximum is \(2\sqrt2v\).
If at least one is deterministic, use the zero Werner marginals to remove
every spin--identity term. With precisely one deterministic observable,
the remaining contribution has magnitude at most \(2v\). With one
deterministic observable on each wing, it has magnitude at most \(1+v\).
When both settings on a wing are deterministic, the CHSH expression is
bounded by two. Each of these values is at most two for \(0\leq v\leq1\).
The value two is attained using deterministic outputs. Thus
\begin{equation}\label{eq:werner-unrestricted-detailed}
 S_{\max}^{\rm all}=\max\{2,2\sqrt2v\}.
\end{equation}
This derivation fixes the measurement domain of the formula without
changing the Bell-violation threshold.

\subsection{Exact variance for four independent setting blocks}

Let \(C_{xy,i}=A_{xy,i}B_{xy,i}\in\{-1,1\}\), with mean \(E_{xy}\).
For \(n_{xy}\) independent shots at a fixed setting,
\begin{equation}\label{eq:qshot-single-variance}
 \operatorname{Var}(\widehat E_{xy})
 =\frac{1-E_{xy}^2}{n_{xy}}.
\end{equation}
Independence of the four setting blocks gives
\begin{equation}\label{eq:qshot-chsh-variance}
 \operatorname{Var}(\widehat S)
 =\sum_{x,y}\frac{1-E_{xy}^2}{n_{xy}}.
\end{equation}
For the optimal singlet directions, every \(E_{xy}^2=1/2\). With \(n\)
shots per setting the variance is \(2/n\), and the standard deviation is
\(\sqrt{2/n}\). These statements describe the synthetic independent-shot
model. They do not cover arbitrary laboratory drift or memory.

If measurements share a noise source across settings, the covariance terms
must be retained:
\begin{equation}\label{eq:qshot-correlated-variance}
 \operatorname{Var}(\widehat S)=
 \sum_{i,j=1}^4 s_i s_j\operatorname{Cov}(\widehat E_i,\widehat E_j),
 \quad s=(1,1,1,-1).
\end{equation}
Setting randomization and a martingale analysis can handle temporal memory,
but they are not reproduced by an independent-block Gaussian error bar.

\subsection{Why a no-signalling residual is not itself a signal}

The empirical difference of Alice's means at two remote settings has
expectation zero under no-signalling. In the balanced singlet model its
variance is \(2/n\). The maximum of two absolute differences has positive
expectation even when the exact distribution is nonsignalling. Reporting
its raw magnitude without a sampling null distribution would therefore
misidentify ordinary sampling variation as a physical violation.

An instrument comparison should also distinguish a change of measurement
efficiency from a change of the conditional state. Postselection can alter
the accepted population differently for different settings. To interpret a
CHSH value, the treatment of no-detection outcomes and the setting-dependent
selection rule must be fixed before looking at the data.

\subsection{A conservative exposure calculation}

For a Werner state with visibility \(v>1/\sqrt2\), the spin-CHSH excess is
\(d=2\sqrt2v-2\). At the optimal directions the variance is
\(4(1-v^2/2)/n\). A normal approximation suggests the planning relation
\begin{equation}\label{eq:qshot-exposure}
 n\gtrsim\frac{4z_\alpha^2(1-v^2/2)}{(2\sqrt2v-2)^2}.
\end{equation}
This is an approximate exposure estimate under independent shots, not a
loophole-free significance theorem. It diverges as the visibility approaches
the Bell threshold, even though entanglement remains present. A rigorous
finite-sample decision should use the concentration or likelihood procedure
specified for the actual experiment.

\section{Numerical results for the added equilibrium examples}
\label{app:quantum-added-results}

The exchange density matrix was independently evaluated by exponentiating
the \(4\times4\) Hamiltonian in \eqref{eq:qthermal-exchange}. Across 401
values of \(J/T\) between zero and four, its Frobenius-norm discrepancy from
\eqref{eq:qthermal-werner-decomposition} was at most
\(4.91\times10^{-16}\). This checks the displayed finite-dimensional
identity to floating-point precision; its proof does not depend on the
numerical comparison.

For the reflection example, set \(m_1=1\), \(m_2=2\), and use positive times
\(0.2\) and \(0.7\) in the same inverse-frequency units. The higher-derivative
reflection matrix has eigenvalues approximately
\begin{equation}\label{eq:rp-numerical-eigenvalues}
 -0.00211919,\qquad0.11242711.
\end{equation}
The free covariance has one zero eigenvalue and one positive eigenvalue
\(0.45845850\); its numerically computed zero is negative only at the
\(10^{-17}\) roundoff scale. The distinction between a resolved negative
eigenvalue and roundoff at a semidefinite boundary is essential.

Figure~\ref{fig:quantum-equilibrium-reflection} locates the entanglement and Bell thresholds and illustrates the independent reflection test.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{quantum_equilibrium_and_reflection.png}
 \caption{Synthetic finite-dimensional examples. Left: thermal exchange
 produces entanglement before a spin-CHSH violation. Right: the positive
 fourth-order Fourier covariance has a negative reflection eigenvalue,
 whereas the free covariance is reflection positive. These examples do
 not verify the interacting master theory's reconstruction assumptions.}
 \label{fig:quantum-equilibrium-reflection}
\end{figure}

The calculations isolate two logically different interfaces. Quantum
equilibrium can select a nonseparable state after a quantum algebra and
Hamiltonian have been constructed. A classical Euclidean equilibrium can
support quantum reconstruction only after reflection positivity and the
remaining growth, covariance, locality, and limit conditions are established.

\section{Conditional continuum limits and stability of operational tests}
\label{app:quantum-controlled-limits}

\subsection{The test space must remain fixed while the regulator is removed}

An ultraviolet limit is a limit of observable distributions, not a limit
of the number printed on a cutoff parameter. Let \(\eta_j\) be a specified
sequence of cutoffs, volumes, and counterterms. For each order \(n\),
use one common Schwartz test space and a prescribed approximation
\(f\mapsto f_{\eta_j}\). Assume that the smeared \(n\)-point functions
converge on a dense set and obey the uniform bound
\begin{equation}\label{eq:q-limit-common-bound}
 |S_{n,\eta_j}(f_1,\ldots,f_n)|
 \leq C_n\prod_{r=1}^n p_{k_n}(f_r).
\end{equation}
For fixed \(n\), this bound extends convergence to the whole test space. Approximate each \(f_r\) in the seminorm \(p_{k_n}\). Expand the difference by multilinearity and bound each term by
\eqref{eq:q-limit-common-bound}. The approximation error is uniform in
\(j\), so it can be made small before taking the cutoff limit. This step
does not establish the additional bounds in \(n\) needed for a chosen
reconstruction theorem; those bounds remain separate assumptions.

\begin{proposition}[A conditional positivity limit]
\label{prop:q-controlled-rp-limit}
Suppose the preceding convergence holds to every finite order. Suppose
time reflection and positive-time support have compatible regulated
approximations. For each finite family \(F_1,\ldots,F_m\) of fixed
positive-time polynomial observables, assume
\begin{equation}\label{eq:q-rp-controlled-defect}
 c^\dagger M^{(j)}c\geq-\epsilon_j\|c\|^2,
 \qquad \epsilon_j\longrightarrow0,
 \qquad M^{(j)}_{rs}=\langle(\Theta_{\eta_j}F_r)F_s\rangle_{\eta_j}.
\end{equation}
Then the limiting form is reflection positive on these observables.
Together with all remaining hypotheses of
Theorem~\ref{thm:conditional-os}, it defines the conditional reconstruction
stated there. The result does not imply uniqueness of the continuum limit
or a positive physical mass gap.
\end{proposition}

\begin{proof}
Each entry of \(M^{(j)}\) is a finite sum of smeared correlators of order
no larger than \(\deg F_r+\deg F_s\). The assumed convergence therefore
gives \(M^{(j)}_{rs}\to M_{rs}\). A finite sum permits passage to the
limit without interchanging an infinite series and a regulator limit:
\begin{equation}\label{eq:q-rp-defect-limit-proof}
 c^\dagger Mc=\lim_{j\to\infty}c^\dagger M^{(j)}c
 \geq-\lim_{j\to\infty}\epsilon_j\|c\|^2=0.
\end{equation}
The common seminorm bound extends this form to the specified test-space
completion. Euclidean covariance, symmetry, growth, and clustering must
still be verified in that same completion before invoking the
reconstruction theorem. Distinct subsequences can obey all these
properties and nevertheless produce different correlation functions;
renormalization conditions and a uniqueness argument are required to
exclude that possibility. Reflection positivity excludes negative norm,
not arbitrarily small positive spectral energies, so it does not prove a
mass gap.
\end{proof}

The defect in \eqref{eq:q-rp-controlled-defect} is a mathematical uniform
bound for every fixed family under consideration. A negative eigenvalue
with a Monte Carlo error bar is not such a bound. Nor can one finite
matrix certify the full polynomial algebra. Conversely, a negative limit
for one explicitly constructed test polynomial disproves reflection
positivity of that candidate. The fourth-order covariance example above
provides exactly this kind of counterexample.

\subsection{Operational correlators require their own limit}

Reconstructed fields are generally unbounded. A Bell experiment instead
uses bounded observables or POVM effects. Suppose the physical observable
maps and states give four bounded correlators satisfying
\begin{equation}\label{eq:q-bell-regulator-error}
 |E_{xy}^{(j)}-E_{xy}|\leq\delta_j,\qquad
 \delta_j\longrightarrow0.
\end{equation}
The triangle inequality yields
\begin{equation}\label{eq:q-bell-stability}
 |S_j-S|\leq4\delta_j.
\end{equation}
Thus a regulated violation survives the limit only if its margin above
two exceeds the proved regulator error. Convergence of Euclidean
two-point functions alone does not establish
\eqref{eq:q-bell-regulator-error}; detector couplings, state preparation,
and bounded measurement maps must be included. In a numerical experiment,
statistical error and calibration error must also be added to the margin.

\section{Localized quantum operations without a tensor-factor assumption}
\label{app:localized-instrument-proof}

\subsection{Local Kraus operators provide the missing causal condition}

Let \(\Acal_A\) and \(\Acal_B\) be commuting physical algebras on
\(\Hcal\), and let \(\omega\) be a positive normalized state. For clarity,
assume finite Kraus families
\(K_{ar}^x\in\Acal_A\) and \(L_{bs}^y\in\Acal_B\), with
\begin{equation}\label{eq:q-local-kraus-completeness}
 \sum_{a,r}(K_{ar}^x)^*K_{ar}^x=\id,
 \qquad \sum_{b,s}(L_{bs}^y)^*L_{bs}^y=\id.
\end{equation}
Countable families require the corresponding normal convergence; an
arbitrary algebraic instrument must instead be supplied with an equivalent
localization property. In the Heisenberg picture define
\begin{equation}\label{eq:q-local-heisenberg-instrument}
 \mathcal I_{a,x}^*(X)=\sum_r(K_{ar}^x)^*XK_{ar}^x,
 \qquad \mathcal J_{b,y}^*(X)=\sum_s(L_{bs}^y)^*XL_{bs}^y.
\end{equation}
Their effects are
\(E_a^x=\mathcal I_{a,x}^*(\id)\) and
\(F_b^y=\mathcal J_{b,y}^*(\id)\). They are positive and sum to the
identity. No global factorization of \(\Hcal\) has been used.

\begin{proposition}[Localization, order independence, and no-signalling]
\label{prop:q-local-algebra-instrument}
Under \eqref{eq:q-local-kraus-completeness}, the selective operations commute,
their joint probabilities are \(\omega(E_a^xF_b^y)\), and Alice's
nonselective operation leaves every Bob observable invariant. The same
statements hold with Alice and Bob interchanged.
\end{proposition}

\begin{proof}
Every \(K_{ar}^x\) and its adjoint commute with every \(L_{bs}^y\) and
its adjoint. Expanding the compositions gives
\begin{align}
 \mathcal I_{a,x}^*\mathcal J_{b,y}^*(X)
 &=\sum_{r,s}(K_{ar}^x)^*(L_{bs}^y)^*X L_{bs}^yK_{ar}^x\notag\\
 &=\sum_{r,s}(L_{bs}^y)^*(K_{ar}^x)^*XK_{ar}^xL_{bs}^y
 =\mathcal J_{b,y}^*\mathcal I_{a,x}^*(X).
 \label{eq:q-instrument-order-expanded}
\end{align}
At \(X=\id\), commuting the factors gives \(E_a^xF_b^y\), a positive
operator because the two positive effects commute. For \(X_B\in\Acal_B\),
\begin{equation}\label{eq:q-local-remote-invariance}
 \sum_a\mathcal I_{a,x}^*(X_B)
 =X_B\sum_{a,r}(K_{ar}^x)^*K_{ar}^x=X_B.
\end{equation}
Applying \(\omega\) proves invariance of every remote expectation.
Finally,
\begin{equation}\label{eq:q-algebra-marginal-proof}
 \sum_b\omega(E_a^xF_b^y)=\omega(E_a^x),
\end{equation}
which contains no remote setting. This proof covers the commuting-algebra
case that a partial trace does not directly describe.
\end{proof}

\subsection{Local effects do not make an arbitrary state update local}

The extra operation condition is essential. In two qubits let \(W\) be
the swap unitary and let \(P_a^x\) be a complete projective measurement on
Alice. Define nonlocal Kraus operators
\begin{equation}\label{eq:q-nonlocal-kraus-counterexample}
 K_a^x=W(P_a^x\otimes\id_B),\qquad
 (K_a^x)^*K_a^x=P_a^x\otimes\id_B.
\end{equation}
The effects look local, but the operation is not. Start with
\(|0\rangle\langle0|\otimes|1\rangle\langle1|\). A \(z\)-basis
measurement followed by the swap gives Bob \(|0\rangle\langle0|\).
An \(x\)-basis measurement dephases Alice to \(\id_A/2\); the same swap
then gives Bob \(\id_B/2\). Bob's reduced state depends on the chosen
basis. There is no conflict with no-signalling: the swap is a nonlocal
interaction and violates the localization premise. Commuting observable
algebras and complete effects are sufficient for the joint Born marginal
calculation, but not for an arbitrary nonlocal measurement disturbance.

This distinction becomes important for gravitationally dressed observables.
The model must derive a physically meaningful local-operation condition
before using \eqref{eq:q-local-remote-invariance}. A declared relational
algebra is not, by itself, a proof that its laboratory operations have
spacelike localized Kraus representatives.

\section{Thermal response times and a separable calibration test}
\label{app:qthermal-dynamic-response}

\subsection{Detailed balance is an input to the thermalizer}

A Gibbs density matrix is an invariant state of unitary evolution, but
unitary evolution alone does not drive an arbitrary initial state toward
it. A concrete thermal realization therefore needs a bath. In the
exchange example, let \(i,j\) label the singlet and triplet energy
eigenstates and specify rates \(\gamma_{ij}>0\) for transitions \(j\to i\).
Assume the graph is connected and
\begin{equation}\label{eq:qthermal-rate-detailed-balance}
 \gamma_{ij}e^{-E_j/T}=\gamma_{ji}e^{-E_i/T}.
\end{equation}
The population equation is
\begin{equation}\label{eq:qthermal-population-generator}
 \dot p_i=\sum_{j\ne i}(\gamma_{ij}p_j-\gamma_{ji}p_i).
\end{equation}
Substitution of \(p_i^*=Z^{-1}e^{-E_i/T}\) cancels each pair of terms.
For a connected finite graph, detailed balance symmetrizes the generator
and its only zero mode is \(p^*\); all other population eigenvalues are
negative. The populations converge to \(p^*\). A Lindblad realization
\cite{Lindblad1976}
with jumps \(\sqrt{\gamma_{ij}}|i\rangle\langle j|\), and no additional
decoherence-free sector, also damps coherences and selects the Gibbs state.
The rates and the absence of protected sectors are bath assumptions, not
consequences of the classical HJB equation.

To see the convergence without relying only on a spectral assertion, set
\(r_i=p_i/p_i^*-1\) and
\(w_{ij}=\gamma_{ij}p_j^*=w_{ji}\). Conservation of probability gives
\(\sum_i p_i^*r_i=0\). Since
\(\dot p_i=\sum_{j\ne i}w_{ij}(r_j-r_i)\), symmetrizing the finite sum
gives
\begin{equation}\label{eq:qthermal-population-dirichlet}
 \frac{\dd}{\dd t}\left(\frac12\sum_i p_i^*r_i^2\right)
 =-\frac12\sum_{i,j}w_{ij}(r_i-r_j)^2.
\end{equation}
The right-hand form vanishes only when \(r\) is constant on every
connected component. Connectedness and its weighted mean zero force
\(r=0\). On the unit sphere of the finite-dimensional weighted
mean-zero space, continuity and compactness give a strictly positive
minimum \(\lambda\) of the Dirichlet form relative to
\(\sum_i p_i^*r_i^2\). Hence this squared population error decays at
least as \(e^{-2\lambda t}\). For the specified individual Lindblad
jumps, each off-diagonal energy-basis entry obeys
\begin{equation}\label{eq:qthermal-coherence-damping}
 \dot\rho_{ij}=\left[-\mathrm i(E_i-E_j)
 -\frac12(\kappa_i+\kappa_j)\right]\rho_{ij},\qquad
 \kappa_i=\sum_{r\ne i}\gamma_{ri},\quad i\ne j.
\end{equation}
Positive exit rates damp even coherences between degenerate triplets.
This conclusion depends on the declared individual jump channels; a
different bath acting only on a protected subspace need not select the
same unique thermal state.

\subsection{Microscopic bath matching through the weak-coupling limit}
\label{sec:qthermal-davies-interface}

The transition rates can be related to a microscopic reservoir instead of
being prescribed independently. This step uses a quantum Hamiltonian and
a thermal bath that have already been specified; it does not obtain them
from the classical controller. Davies's weak-coupling construction
\cite{Davies1974} supplies a precise route from reversible composite
evolution to a reduced dissipative semigroup. The initial preparation and
reservoir limit are essential parts of that route.

Let the finite system have Hamiltonian \(H_S\), and take
\begin{equation}\label{eq:q-davies-composite-hamiltonian}
 H_{\rm tot}=H_S\otimes\id+\id\otimes H_B
 +\lambda\sum_\alpha S_\alpha\otimes B_\alpha,
 \qquad S_\alpha=S_\alpha^*,\quad B_\alpha=B_\alpha^*.
\end{equation}
Here \(\lambda\) is dimensionless, while the normalization of the
operators makes each interaction term an energy. Assume a self-adjoint
composite Hamiltonian, a stationary reservoir state satisfying the
Kubo--Martin--Schwinger thermal condition at inverse temperature
\(\beta\), and a factorized initial preparation relative to that state.
Subtract the bath means so that \(\langle B_\alpha\rangle_\beta=0\).
For an infinite reservoir its state need not be a trace-class density
matrix; the brackets denote its state functional.

Define the bath correlations and their Fourier transforms by
\begin{equation}\label{eq:q-davies-reservoir-spectrum}
 C_{\alpha\zeta}(t)=\langle B_\alpha(t)B_\zeta(0)\rangle_\beta,
 \qquad
 \gamma_{\alpha\zeta}(\omega)=
 \int_{\mathbb R}e^{\mathrm i\omega t}C_{\alpha\zeta}(t)\,\dd t.
\end{equation}
Assume the memory-kernel bounds and convergence required by the
weak-coupling theorem, in addition to integrability sufficient to define
these spectra. In the quasifree reservoir models treated by Davies,
weighted integrability of the reservoir correlations controls the kernel
expansion. Integrability of two-point functions alone is not asserted to
prove the limit for every interacting reservoir. Positivity of the state
makes \(\gamma(\omega)\) a positive semidefinite matrix, and the thermal
condition gives
\begin{equation}\label{eq:q-davies-kms-spectrum}
 \gamma_{\alpha\zeta}(-\omega)
 =e^{-\beta\omega}\gamma_{\zeta\alpha}(\omega).
\end{equation}
The weak-coupling limit holds in the interaction picture on bounded
intervals of the rescaled time \(s=\lambda^2t\). It is not an automatic
uniform estimate as \(t\to\infty\) at fixed \(\lambda\). Moreover,
\(t\) here is the physical Hamiltonian time; identifying it with a
sampling or HJB time still requires a separate calibration.

Writing \(H_S=\sum_\epsilon\epsilon P_\epsilon\), define
\begin{equation}\label{eq:q-davies-bohr-operators}
 S_\alpha(\omega)=
 \sum_{\epsilon'-\epsilon=\omega}P_\epsilon S_\alpha P_{\epsilon'},
 \qquad
 [H_S,S_\alpha(\omega)]=-\omega S_\alpha(\omega).
\end{equation}
In particular, \(S_\alpha(-\omega)=S_\alpha(\omega)^*\). Keeping the
equal-Bohr-frequency terms in the limit yields
\begin{align}
 \mathcal D_\beta(\rho)
 &=\sum_{\omega,\alpha,\zeta}\gamma_{\alpha\zeta}(\omega)
 \left[S_\zeta(\omega)\rho S_\alpha(\omega)^*
 -\frac12\{S_\alpha(\omega)^*S_\zeta(\omega),\rho\}\right],
 \label{eq:q-davies-dissipator}\\
 \frac{\dd\rho}{\dd s}
 &=-\mathrm i[H_{\rm LS},\rho]+\mathcal D_\beta(\rho),
 \qquad [H_{\rm LS},H_S]=0.
 \label{eq:q-davies-rescaled-generator}
\end{align}
The Lamb-shift Hamiltonian \(H_{\rm LS}\) comes from the dispersive bath
response. Diagonalizing each positive matrix \(\gamma(\omega)\) writes
\eqref{eq:q-davies-dissipator} in Lindblad form. In physical time the
dissipative rates and Lamb shift have the leading prefactor
\(\lambda^2\), in addition to the free Hamiltonian evolution.

\begin{proposition}[Thermal stationarity of the matched generator]
\label{prop:q-davies-gibbs-stationarity}
Under the stated spectral and thermal conditions,
\(\rho_\beta=Z^{-1}e^{-\beta H_S}\) is stationary for
\eqref{eq:q-davies-rescaled-generator}. Unique convergence to this state
additionally requires that the resulting semigroup be primitive; it is
not a consequence of the thermal condition alone.
\end{proposition}

\begin{proof}
Equation \eqref{eq:q-davies-bohr-operators} implies
\begin{equation}\label{eq:q-davies-gibbs-commutation}
 \rho_\beta S_\alpha(\omega)
 =e^{\beta\omega}S_\alpha(\omega)\rho_\beta.
\end{equation}
The products \(S_\alpha(\omega)^*S_\zeta(\omega)\) and
\(S_\zeta(\omega)S_\alpha(\omega)^*\) commute with \(H_S\).
Consequently the dissipator at \(\rho_\beta\) equals that density matrix
times
\begin{equation}\label{eq:q-davies-stationarity-sum}
 \sum_{\omega,\alpha,\zeta}\gamma_{\alpha\zeta}(\omega)
 \left[e^{-\beta\omega}S_\zeta(\omega)S_\alpha(\omega)^*
       -S_\alpha(\omega)^*S_\zeta(\omega)\right].
\end{equation}
In the first sum replace the coefficient by
\(\gamma_{\zeta\alpha}(-\omega)\), using
\eqref{eq:q-davies-kms-spectrum}. Then replace \(\omega\) by
\(-\omega\), interchange \(\alpha,\zeta\), and use the adjoint identity
after \eqref{eq:q-davies-bohr-operators}. The resulting sum is precisely
the second sum. Thus \(\mathcal D_\beta(\rho_\beta)=0\). The Lamb-shift
commutator vanishes because it commutes with \(H_S\). A primitive finite
semigroup has no other stationary or undamped mode, which is the
additional hypothesis needed for convergence from every initial state.
\end{proof}

The exchange pair makes the limitation concrete. If the reservoir couples
only through total-spin components \(S_A^j+S_B^j\), then the singlet
projector obeys
\begin{equation}\label{eq:q-davies-collective-dark-sector}
 P_s(S_A^j+S_B^j)=(S_A^j+S_B^j)P_s=0,
 \qquad j=1,2,3.
\end{equation}
Its population is conserved, and the bath cannot select a unique global
Gibbs state. Independent local channels that connect the relevant sectors,
with positive bath spectra and no protected algebra, can remove this
obstruction. For the individual population channels used above, the
matched rates satisfy
\begin{equation}\label{eq:q-davies-matched-population-rates}
 \gamma_{ij}^{\rm phys}=\lambda^2
 \sum_{\alpha,\zeta}\gamma_{\alpha\zeta}(E_j-E_i)
 \langle i|S_\zeta|j\rangle
 \overline{\langle i|S_\alpha|j\rangle}.
\end{equation}
For nondegenerate levels, or a declared channel structure that makes the
chosen populations autonomous, this gives the population equation.
Degenerate energy blocks otherwise require their full density-matrix
evolution. Thermal balance follows from
\eqref{eq:q-davies-kms-spectrum}, but absolute relaxation times still
depend on \(\lambda\), the system operators, and bath spectra.

This interface strengthens the proposed cross-sector test: an independently
matched reservoir constrains the response poles as well as the equilibrium
visibility. It also separates two limits that cannot be interchanged
without proof, weak coupling and late-time equilibration. The construction
does not establish the continuum quantum reconstruction of the master
model, nor does it determine its reservoir coupling from the classical
variational functional.

\subsection{A scalar response and a temperature fluctuation have different inputs}

If one population relaxation mode dominates, write its calibrated time
constant as \(\tau>0\) and linearize
\(\dot v=-(v-v_{\rm eq}(J/T))/\tau\). A perturbation proportional to
\(e^{-\mathrm i\omega t}\) gives
\begin{equation}\label{eq:qthermal-lagged-response}
 \delta v(\omega)=\frac{4z}{(z+3)^2}
 \frac{\delta J(\omega)/T-J_0\delta T(\omega)/T^2}
 {1-\mathrm i\omega\tau},\qquad z=e^{J_0/T}.
\end{equation}
The numerator follows by differentiating \(J/T\); the denominator follows
by solving \((\tau^{-1}-\mathrm i\omega)\delta v
=\tau^{-1}\delta v_{\rm eq}\). If several relaxation modes contribute,
their independently calibrated transfer functions replace this one-pole
approximation.

For a scalar-induced \(\delta J=J_0g_J\delta\phi/M\), the predicted
clock-to-visibility ratio acquires this relaxation pole. An unmonitored
temperature perturbation is exactly degenerate with an exchange change in
this channel at first order. A thermometer and a clock with an independent
scalar coefficient can separate them only if the full calibrated response
vectors are linearly independent. This gives a concrete experimental
condition for the proposed consistency test without interpreting either
synthetic data or a fitted coefficient as evidence for a new interaction.

As a finite consistency check, a synthetic positive two-qubit state and
local projective Kraus families preserve Bob's reduced state to a
Frobenius-norm discrepancy below \(4\times10^{-17}\); reversing the
selective order gives zero discrepancy at the available precision.
The swap counterexample instead gives a remote-state Frobenius distance
\(1/\sqrt2\), exactly as the two displayed reduced states predict.
For a complete transition graph at \(J/T=1.4\), direct matrix
exponentiation of the detailed-balance population generator gives a Gibbs
stationarity residual below \(3\times10^{-16}\). These finite calculations
check the explicit examples; they neither establish localization in quantum
gravity nor test an interacting continuum reflection-positivity hypothesis.
These interfaces preserve the shared equilibrium idea without identifying
classical noise with quantum measurement.

\section{A constructive reflection-positive regulated scalar branch}
\label{app:regulated-free-completion}

\subsection{What the construction establishes}

The preceding counterexample identifies an obstruction, but an obstruction
alone does not construct a physical Hilbert space. We therefore give a
complete positive example with a declared regulator. This example uses the
nearest-neighbour quadratic scalar action, not an arbitrary fourth-order
master Hessian. Its role is to complete one explicitly specified free
branch. The reflection-positivity and reconstruction methods are classical
\cite{OsterwalderSchrader1973,OsterwalderSchrader1975,Luscher1977}; the
following formulas show every normalization needed for this branch.
They do not establish an interacting gauge--gravity continuum theory.

Let the spatial lattice be a finite periodic box of spacing \(a_s>0\).
Use an orthonormal real eigenbasis of its positive lattice operator
\(-\Delta_{a_s}+m^2\), where \(m>0\). Write the eigenvalues as
\(\Omega_j^2>0\), \(j=1,\ldots,d\), and the corresponding scalar
coordinates as \(q_{n,j}\). With a time spacing \(a_t>0\) and an even
number \(N_t=2L\) of time slices, define
\begin{equation}\label{eq:free-regulated-action}
 S_{a_s,a_t,N_t}(q)=\frac{a_t}{2}
 \sum_{n=0}^{N_t-1}\sum_{j=1}^d
 \left[\frac{(q_{n+1,j}-q_{n,j})^2}{a_t^2}
 +\Omega_j^2q_{n,j}^2\right],\qquad q_{N_t,j}=q_{0,j}.
\end{equation}
Spatial volume factors are absorbed by the orthonormal basis. The density
\(Z^{-1}e^{-S}\) relative to Lebesgue measure on \(\R^{dN_t}\) is
normalizable: its precision matrix is strictly positive because
\(S\geq a_tm^2\sum_{n,j}q_{n,j}^2/2\).
This is a finite-dimensional Euclidean probability measure, rather than a
formal functional integral.

\subsection{Exact covariance and positive reflection norm}

For one mode write \(a=a_t\), \(\Omega=\Omega_j\), and define
\begin{equation}\label{eq:free-regulated-gamma}
 \gamma=\operatorname{arcosh}(1+a^2\Omega^2/2)
 =2\operatorname{arsinh}(a\Omega/2),\qquad
 E_a=\gamma/a,\qquad w_a=\sinh\gamma/a.
\end{equation}
On the infinite time lattice the covariance is
\begin{equation}\label{eq:free-regulated-infinite-covariance}
 C_n=\frac{a}{2\sinh\gamma}e^{-\gamma|n|}
 =\frac{e^{-aE_a|n|}}{2w_a}.
\end{equation}
Indeed, the precision equation is
\begin{equation}\label{eq:free-regulated-recurrence}
 (2+a^2\Omega^2)C_n-C_{n-1}-C_{n+1}=a\delta_{n0}.
\end{equation}
For \(n\ne0\), \(2+a^2\Omega^2=2\cosh\gamma\) verifies this
identity. At \(n=0\), the left side is
\(2(\cosh\gamma-e^{-\gamma})a/(2\sinh\gamma)=a\).
Thus both the decay constant and the covariance normalization are fixed.

Summing images gives the finite periodic covariance, for
\(0\leq r\leq N_t\),
\begin{equation}\label{eq:free-regulated-periodic-covariance}
 C_r^{(N_t)}=\frac{a}{2\sinh\gamma}
 \frac{e^{-\gamma r}+e^{-\gamma(N_t-r)}}{1-e^{-\gamma N_t}}.
\end{equation}
The image series converges absolutely and solves the periodic precision
equation, so uniqueness of the inverse proves this formula.
For a positive-time linear observable
\(F=\sum_{n=1}^{L-1}f_nq_n\), reflection sends \(n\) to \(-n\)
modulo \(N_t\). Consequently
\begin{align}
 \E[\overline{F\circ\vartheta}F]
 &=\frac{a}{2\sinh\gamma(1-e^{-\gamma N_t})}
 \left(\left|\sum_{n=1}^{L-1}e^{-\gamma n}f_n\right|^2
 +e^{-\gamma N_t}
 \left|\sum_{n=1}^{L-1}e^{\gamma n}f_n\right|^2\right)
 \geq0.\label{eq:free-regulated-periodic-rp}
\end{align}
Here \(n+r\leq2L-2<N_t\), so the displayed image formula applies
without an additional wrap-around case. Summing the independent spatial
modes preserves positivity.

The polynomial statement is not inferred merely from a numerical Gram
matrix. Condition on the two reflection-plane configurations
\(q_0,q_L\). In \eqref{eq:free-regulated-action}, the interior variables
\(q_1,\ldots,q_{L-1}\) and \(q_{L+1},\ldots,q_{2L-1}\) have no
direct cross-edge. Given the boundary configurations they are independent,
and their conditional laws are carried into each other by reflection.
For every square-integrable positive-half functional, including
polynomials and functionals of the boundary configurations, this gives
\begin{equation}\label{eq:free-regulated-conditional-rp}
 \E[\overline{F\circ\vartheta}F]
 =\E\left[\left|\E[F\mid q_0,q_L]\right|^2\right]\geq0.
\end{equation}
Finite Gaussian moments justify the conditional expectations. This is the
explicit reason nearest-neighbour locality is useful: positivity of the
action alone would not supply this conditional factorization.

\subsection{A positive transfer operator and its exact spectrum}

For one spatial mode the one-step kernel is
\begin{equation}\label{eq:free-regulated-transfer-kernel}
 K_a(x,y)=\frac{1}{\sqrt{2\pi a}}
 \exp\left[-\frac{(x-y)^2}{2a}
 -\frac{a\Omega^2}{4}(x^2+y^2)\right].
\end{equation}
Its product over a periodic time cycle reproduces the normalized
probability law in \eqref{eq:free-regulated-action}. On \(L^2(\R)\)
the operator is
\begin{equation}\label{eq:free-regulated-transfer-factorization}
 T_a=e^{-aV/2}e^{a\partial_x^2/2}e^{-aV/2},
 \qquad V(x)=\Omega^2x^2/2.
\end{equation}
The heat operator is positive and self-adjoint. If \(f\ne0\), the
Fourier integral of \(e^{-ak^2/2}
|\widehat{e^{-aV/2}f}(k)|^2\) is strictly positive. Thus \(T_a\)
is positive with no nonzero null vector. Its Gaussian kernel is
Hilbert--Schmidt. The exact spectrum below also proves it is trace class.
Strict positivity here does not mean a positive lower spectral bound:
the eigenvalues tend to zero.

Mehler's formula for Hermite functions of width \(w_a\) gives
\begin{equation}\label{eq:free-regulated-mehler-spectrum}
 T_a\psi_{r,w_a}=e^{-(r+1/2)\gamma}\psi_{r,w_a},
 \qquad r=0,1,\ldots.
\end{equation}
To check the parameters directly, the Mehler kernel has coefficients
\(w_a\coth\gamma/2\) on \(x^2+y^2\) and
\(w_a/\sinh\gamma\) on \(xy\). They equal
\((1+a^2\Omega^2/2)/(2a)\) and \(1/a\), respectively;
its prefactor is \(\sqrt{w_a/(2\pi\sinh\gamma)}
=(2\pi a)^{-1/2}\). These are exactly the coefficients of
\eqref{eq:free-regulated-transfer-kernel}.
Normalizing by the largest eigenvalue yields a contraction and a
nonnegative self-adjoint Hamiltonian:
\begin{equation}\label{eq:free-regulated-hamiltonian}
 \widetilde T_a=e^{\gamma/2}T_a=e^{-aH_a},\qquad
 H_a\psi_{r,w_a}=rE_a\psi_{r,w_a}.
\end{equation}
The vacuum covariance computed with its ground state is
\begin{equation}\label{eq:free-regulated-vacuum-covariance}
 \langle\psi_{0,w_a},x\widetilde T_a^{|n|}x\psi_{0,w_a}\rangle
 =\frac{e^{-\gamma|n|}}{2w_a}=C_n.
\end{equation}
This follows because \(x\psi_{0,w_a}=
\psi_{1,w_a}/\sqrt{2w_a}\). Tensoring over the \(d\) real modes
gives the regulated bosonic Hilbert space, a unique ground state, and
energies \(\sum_j r_jE_{a,j}\). At fixed finite spatial regulator the
gap is \(\min_jE_{a,j}>0\). This is the mass gap of this free scalar
realization, not a Yang--Mills mass-gap result. Sending \(N_t\to\infty\)
selects the ground state; finite \(aN_t\) instead describes a thermal
trace and must not be mislabeled as the vacuum.

\subsection{Dispersion, regulator errors, and the free continuum limit}

In the spatial Fourier basis,
\begin{equation}\label{eq:free-regulated-dispersion}
 \Omega_{a_s}(\mathbf p)^2=m^2+
 \sum_{i=1}^3\left[\frac{2}{a_s}
 \sin\left(\frac{a_sp_i}{2}\right)\right]^2,
 \qquad E_{a_s,a_t}(\mathbf p)
 =\frac{2}{a_t}\operatorname{arsinh}
 \left(\frac{a_t\Omega_{a_s}(\mathbf p)}{2}\right).
\end{equation}
For fixed momenta within the first Brillouin zone, put
\(\omega(\mathbf p)=\sqrt{m^2+|\mathbf p|^2}\). Elementary inequalities
give the quantitative bound
\begin{equation}\label{eq:free-regulated-dispersion-bound}
 0\leq\omega-E_{a_s,a_t}
 \leq\frac{a_t^2\omega^3}{24}
 +\frac{a_s^2}{24m}\sum_i p_i^4.
\end{equation}
For the time contribution, integrate
\(1-z^2/2\leq(1+z^2)^{-1/2}\leq1\) to obtain
\(z-z^3/6\leq\operatorname{arsinh}z\leq z\).
For space, put \(z=a_sp_i/2\), so \(|z|\leq\pi/2\).
On \(0\leq z\leq\pi/2\), \(0\leq z-\sin z\leq z^3/6\)
and \(0\leq z+\sin z\leq2z\). Their product gives
\(0\leq z^2-\sin^2z\leq z^4/3\); evenness treats negative \(z\).
Dividing the difference of squared
frequencies by \(\omega+\Omega_{a_s}\geq2m\) proves
\eqref{eq:free-regulated-dispersion-bound}.
For one fixed spatial mode and \(\tau=n a_t\geq0\), one also has
\begin{equation}\label{eq:free-regulated-covariance-bound}
 \left|\frac{e^{-E_a\tau}}{2w_a}
 -\frac{e^{-\Omega\tau}}{2\Omega}\right|
 \leq\frac{a_t^2\Omega}{16}
 +\frac{a_t^2\tau\Omega^2}{48}.
\end{equation}
Use \(w_a=\Omega\sqrt{1+a_t^2\Omega^2/4}\) for the first term,
and \(|e^{-x\tau}-e^{-y\tau}|\leq\tau|x-y|\) for the second.
These are fixed-frequency estimates, not uniform bounds at the ultraviolet
edge where \(|\mathbf p|\) grows as \(a_s^{-1}\).

The limit order in this vacuum construction is explicit: first let
\(N_ta_t\to\infty\), for example by taking \(N_t\to\infty\) at
fixed spacings; then let \(a_s,a_t\to0\) at fixed spatial box; finally
send the spatial volume to infinity. Keeping \(\beta=N_ta_t\) finite
instead produces a thermal periodic covariance and does not give the
vacuum covariance below.

At fixed finite spatial volume, Fourier-mode cylinder observables converge
as \(a_s,a_t\to0\); the exact covariance formulas and the Gaussian
moment formula determine all their limiting moments. For smeared continuum
observables, choose smooth periodic spatial test functions and Schwartz
time test functions, and define their regulated smearings by restricting
their Fourier transforms to the permitted spatial modes and temporal
Brillouin interval. This spectral prescription avoids leaving a point-
sampling alias convention implicit. In these variables the lattice
Fourier covariance obeys
\begin{equation}\label{eq:free-regulated-fourier-domination}
 \widehat C_{a_s,a_t}(p_0,\mathbf p)
 =\frac{1}{[2a_t^{-1}\sin(a_tp_0/2)]^2+
             \Omega_{a_s}(\mathbf p)^2}
 \leq\frac{1}{m^2+(4/\pi^2)(p_0^2+|\mathbf p|^2)}.
\end{equation}
The inequality follows from \(\sin z\geq2z/\pi\) for
\(0\leq z\leq\pi/2\), separately in each momentum component.
Extend the restricted integrands by zero outside their temporal interval.
Rapid Fourier decay and \(m>0\) make the right-hand majorant integrable
after multiplication by any fixed pair of smeared test transforms, with
the spatial mode sum included. Pointwise convergence of the Fourier
covariance therefore justifies dominated convergence of every smeared
two-point pairing, and Wick's formula treats higher moments.
The subsequent infinite-volume limit for Schwartz
test functions is a convergent Fourier integral. It gives
\begin{equation}\label{eq:free-regulated-continuum-covariance}
 \widehat C_E(p_0,\mathbf p)
 =\frac{1}{p_0^2+|\mathbf p|^2+m^2},\qquad
 C_E(\tau,\mathbf p)=\frac{e^{-\omega(\mathbf p)|\tau|}}
 {2\omega(\mathbf p)}.
\end{equation}
The Gaussian field defined by this tempered covariance has Wick moments,
Euclidean covariance, reflection positivity, and massive clustering.
Its reconstructed theory is the ordinary free massive scalar field, with
one-particle energy \(\omega(\mathbf p)\) and bosonic Fock Hamiltonian
\(\dd\Gamma(\omega)\). It is an explicitly solvable completion example,
not a derivation of quantum measurement or of interacting matter from an
arbitrary classical controller.

For a finite collection of positive-time smeared functions, the reflection
forms converge to the positive form of
\eqref{eq:rp-free-factorization}. The fourth-order counterexample in
\eqref{eq:rp-higher-fourier} remains excluded: its negative spectral
weight cannot be repaired by the existence of this different positive
branch. A master effective action must match this second-order structure,
or another independently proved reflection-positive structure, before
the present construction can be used for that action.

Figure~\ref{fig:regulated-scalar-completion} shows how the time step affects a fixed spatial mode and the associated transfer eigenvalues.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{regulated_scalar_completion.pdf}
\caption{Synthetic free-scalar regulator checks. Left: exact transfer
dispersion approaching the continuum frequency for a fixed spatial mode.
Right: discrete transfer eigenvalues compared with the Mehler spectrum.
The comparison concerns the declared free branch, not an interacting
gauge--gravity reconstruction.}
\label{fig:regulated-scalar-completion}
\end{figure}

For 200 synthetic finite covariance cases, direct precision inversion and
\eqref{eq:free-regulated-periodic-covariance} differ by at most
\(1.69\times10^{-14}\). The reflection-factorization discrepancy is
below \(4.45\times10^{-16}\). Independent 90-node Hermite quadrature
of the transfer integral reproduces the first eight Mehler eigenvalues to
an absolute discrepancy below \(4.45\times10^{-16}\). Small numerical
negative eigenvalues of reflection Gram matrices, no smaller than
\(-1.45\times10^{-15}\) here, occur in exact null directions at floating-
point precision. Positivity follows from the factorization proof, not from
interpreting those null-direction roundoff values as a physical negative norm.

\section{An interacting finite-regulator construction preserving the Gibbs law}
\label{app:interacting-gibbs}

\subsection{Two different reconstruction questions}

A classical equilibrium does not determine a unique quantum theory. It can,
however, determine a positive Hamiltonian once a reversible generator and
an amplitude representation are also fixed. The resulting construction
retains the original equilibrium weights exactly, including their
interactions. This is a useful intermediate result: it supplies a Hilbert
space and a positive generator without assuming that a free-field example
has proved positivity for the interacting master action.

There are two separate questions. One asks for reflection positivity in the
auxiliary time used to sample an equilibrium configuration. The other asks
for reflection positivity in one of the four physical Euclidean coordinates
of that configuration. This appendix answers the first question for a
specific interacting bosonic regulator. It does not identify those two
times. The discrete analogue belongs to the established correspondence
between reversible Markov generators and quantum Hamiltonians
\cite{Henley2004}; neither that correspondence nor its application here is
presented as a new derivation of the Born rule.

\subsection{The unchanged interacting bosonic data}

Let \(\mathcal V,\mathcal E,\mathcal P\) be finite sets of vertices,
oriented links, and plaquettes. Use the same bosonic branch as Paper~I:
\begin{equation}\label{eq:ig-configuration}
 \mathcal X=K^{\mathcal E}\times\R^{\mathcal V},\qquad
 K=SO(5)\times SU(3)\times SU(2)\times U(1),\qquad
 \nu=\dd U\,\dd s.
\end{equation}
Haar measures have total mass one. The geometry of the regulator is fixed;
the coframe, fermions, and Higgs coordinates are not integrated in this
example. For smooth unitary representations \(R_a\), dimensions \(d_a\),
and fixed positive \(\beta_a\), define
\begin{equation}\label{eq:ig-plaquette}
 k_p(U)=\sum_a\beta_a
 [d_a-\operatorname{Re}\Tr R_a(U_{p,a})],\qquad
 0\leq k_p\leq2\sum_a\beta_a d_a.
\end{equation}
With \(f,m,\theta,q>0\), \(a_{ij}\geq0\), and
\(\alpha_\sigma,s_0\in\R\), the action is
\begin{align}
 S(U,s)&=\sum_p e^{-\alpha_\sigma s_{v(p)}}k_p(U)
 +\frac{f^2}{2}\sum_{\{i,j\}}a_{ij}(s_i-s_j)^2
 \nonumber\\[-1mm]
 &\quad+\frac{m^2f^2}{2}\sum_i(s_i-s_0)^2.
 \label{eq:ig-action}
\end{align}
Thus the gauge--scalar interaction is retained, not replaced by an
uncoupled Gaussian action. If \(n=|\mathcal V|\), positivity implies
\begin{equation}\label{eq:ig-normalization}
 0<Z=\int_{\mathcal X}e^{-S/\theta}\dd\nu
 \leq\left(\frac{2\pi\theta}{m^2f^2}\right)^{n/2},\qquad
 \pi=Z^{-1}e^{-S/\theta}.
\end{equation}
The strict lower inequality follows by restricting the scalar coordinates
to a bounded cube: compactness of the links and continuity of \(S\) give
a finite upper bound on that set. The same Gaussian bound gives all fixed
polynomial and linear-exponential scalar moments. No parameter, reference
measure, or Gibbs weight has changed in passing to this appendix.

Equip the links with a fixed product bi-invariant metric and use the
nonpositive Laplacian convention. The backward generator is
\begin{equation}\label{eq:ig-generator}
 L=\theta\Delta_U-\nabla_US\cdot\nabla_U
 +q(\theta\Delta_s-\nabla_sS\cdot\nabla_s).
\end{equation}
Its local coordinate expression includes the metric-volume drift. Write
\(\nabla_q=(\nabla_U,\sqrt q\nabla_s)\) and
\(\Delta_q=\Delta_U+q\Delta_s\). Then
\begin{equation}\label{eq:ig-divergence}
 Lh=\theta\pi^{-1}\operatorname{div}_q(\pi\nabla_qh).
\end{equation}
Here the weighted notation means precisely the preceding sum of group and
scalar divergences; it introduces no variable mobility correction.

\subsection{The closed form, its domain, and a conserved probability law}

Start with smooth functions compactly supported in the scalar coordinates.
Integration by parts on the compact groups and the scalar support gives
\begin{equation}\label{eq:ig-dirichlet}
 \mathcal E(h,k)=-\langle h,Lk\rangle_{L^2(\pi\nu)}
 =\theta\int\left(
 \overline{\nabla_Uh}\cdot\nabla_Uk
 +q\overline{\nabla_sh}\cdot\nabla_sk\right)\pi\dd\nu.
\end{equation}
The form is closable. To see this without an unspecified boundary
condition, suppose \(h_j\to0\) in \(L^2(\pi\nu)\) and that their
weighted gradients are Cauchy. On any compact coordinate patch, \(\pi\)
and the metric density have positive lower and finite upper bounds. The
functions converge to zero locally in ordinary \(L^2\), whereas the
gradients converge to a local vector field. Testing their distributional
derivatives against compactly supported smooth functions shows that this
vector field is zero. A countable patch cover proves that the global
gradient limit vanishes. This is exactly closability.

The closure is a densely defined nonnegative symmetric form. Its
representation defines a unique nonnegative self-adjoint operator \(A\)
with \(\mathcal E(h,k)=\langle A^{1/2}h,A^{1/2}k\rangle\).
The construction can be made explicit at the resolvent level. For
\(\lambda>0\), equip the form domain with the complete inner product
\(\mathcal E(h,k)+\lambda\langle h,k\rangle\). Riesz representation
gives a unique \(h_\lambda=R_\lambda g\) satisfying
\begin{equation}\label{eq:ig-weak-resolvent}
 \mathcal E(v,h_\lambda)+\lambda\langle v,h_\lambda\rangle
 =\langle v,g\rangle\qquad\text{for every form-domain }v.
\end{equation}
Testing with \(v=h_\lambda\) yields
\(\|R_\lambda g\|_2\leq\lambda^{-1}\|g\|_2\). Symmetry of the
weak equation proves that \(R_\lambda\) is self-adjoint and positive.
Subtracting the equations at \(\lambda,\mu\) gives
\(R_\lambda-R_\mu=(\mu-\lambda)R_\lambda R_\mu\).
If \(R_\lambda g=0\), density of the form domain gives \(g=0\),
so its range is dense. These facts define
\(A=R_\lambda^{-1}-\lambda\) on \(\operatorname{ran}R_\lambda\),
independently of \(\lambda\), and give the stated nonnegative
self-adjoint realization.

The probability-preserving property is also visible in this weak
construction. For real \(g\), \(h_\lambda\) minimizes
\begin{equation}\label{eq:ig-resolvent-minimizer}
 \mathcal E(v,v)+\lambda\|v\|_2^2-2\langle g,v\rangle.
\end{equation}
If \(g\geq0\), replacing \(v\) by \(|v|\) cannot increase this
expression, so the unique minimizer is nonnegative. If \(0\leq g\leq1\),
clipping \(v\) to \([0,\lambda^{-1}]\) decreases both its gradient
energy and the squared distance to \(g/\lambda\). Consequently
\(0\leq\lambda R_\lambda g\leq1\). Smooth contraction
approximations justify these replacements in the closed form domain.
The spectral-calculus limit
\begin{equation}\label{eq:ig-semigroup-resolvent-limit}
 P_\tau=e^{-\tau A}
 =\lim_{r\to\infty}
 [(r/\tau)R_{r/\tau}]^r
\end{equation}
holds strongly in \(L^2\). Each factor preserves positivity and contracts
\(L^\infty\), so the limit has the same properties. The generator
agrees with \(L=-A\) on the smooth core by
\eqref{eq:ig-dirichlet}.

Probability conservation needs an additional domain check, rather than
being inferred from a formal divergence. Choose scalar cutoffs \(\eta_R\)
equal to one on \(|s-s_0\mathbf1|\leq R\), zero outside the ball of
radius \(2R\), and satisfying \(|\nabla\eta_R|\leq C/R\). Then
\begin{equation}\label{eq:ig-conservative-cutoffs}
 \|\eta_R-1\|_{L^2(\pi\nu)}\longrightarrow0,\qquad
 \mathcal E(\eta_R,\eta_R)\leq\frac{q\theta C^2}{R^2}
 \longrightarrow0.
\end{equation}
The constant function therefore belongs to the closed form domain with
zero energy. It follows that \(A1=0\) and \(P_\tau1=1\).
Symmetry also implies invariance:
\(\int P_\tau h\,\pi\dd\nu=\int h\,\pi\dd\nu\).
For this smooth finite-dimensional elliptic model the semigroup is the
nonexplosive diffusion of Paper~I. In particular, the scalar Lyapunov
function \(1+\sum_i(s_i-s_0)^2\) has a drift bounded above by
\(C_0-2qm^2f^2\sum_i(s_i-s_0)^2\). In the gauge term, the only
potentially positive factor is proportional to \(z e^{-z}\), whose
supremum for \(z\geq0\) is \(e^{-1}\). This bounds that term uniformly
and rules out explosion by stopped It\^o estimates.

\subsection{The amplitude representation and positive Hamiltonian}

Define a unitary map between two different Hilbert spaces:
\begin{equation}\label{eq:ig-unitary}
 \mathcal U:L^2(\pi\nu)\longrightarrow L^2(\nu),\qquad
 (\mathcal Uh)(x)=\sqrt{\pi(x)}h(x).
\end{equation}
Its inverse multiplies by \(\pi^{-1/2}\); the identities
\(\|\mathcal Uh\|_{L^2(\nu)}=\|h\|_{L^2(\pi\nu)}\) and
\(\mathcal U^{-1}\mathcal U=1\) prove unitarity even though the
multipliers need not be bounded on a single unweighted space. Define
\begin{equation}\label{eq:ig-hamiltonian-definition}
 H_{\mathrm{st}}=\mathcal U A\mathcal U^{-1},\qquad
 e^{-\tau H_{\mathrm{st}}}=\mathcal U P_\tau\mathcal U^{-1}.
\end{equation}
The subscript denotes stochastic time. On a smooth compactly supported
core, direct differentiation gives
\begin{equation}\label{eq:ig-hamiltonian-expression}
 H_{\mathrm{st}}=-\theta\Delta_q
 +\frac{|\nabla_qS|^2}{4\theta}-\frac{\Delta_qS}{2}.
\end{equation}
For completeness, put \(W=S/(2\theta)\) and differentiate
\(e^W\psi\):
\begin{align}
 \Delta_q(e^W\psi)&=e^W[\Delta_q\psi
 +2\nabla_qW\cdot\nabla_q\psi
 +(\Delta_qW+|\nabla_qW|^2)\psi],
 \label{eq:ig-product-expansion}\\
 \nabla_qS\cdot\nabla_q(e^W\psi)&=
 e^W[\nabla_qS\cdot\nabla_q\psi
 +(\nabla_qS\cdot\nabla_qW)\psi].\nonumber
\end{align}
The two first-derivative terms cancel because
\(2\theta\nabla_qW=\nabla_qS\). Multiplication by \(-e^{-W}\)
then gives \eqref{eq:ig-hamiltonian-expression}. Equivalently, its form is
\begin{equation}\label{eq:ig-factorization}
 \langle\psi,H_{\mathrm{st}}\psi\rangle
 =\theta\int\left|
 \nabla_q\psi+\frac{\nabla_qS}{2\theta}\psi
 \right|^2\dd\nu\geq0.
\end{equation}
The differential expression alone would leave its realization unspecified.
Here its domain and nonnegative extension are fixed by the closed form;
no unproved essential-self-adjointness assertion is needed.

\begin{theorem}[Finite interacting Gibbs-amplitude construction]
\label{thm:ig-construction}
For the action and generator in \eqref{eq:ig-action} and
\eqref{eq:ig-generator}, \(H_{\mathrm{st}}\) is nonnegative and
self-adjoint on \(L^2(\nu)\). Its normalized ground state is
\begin{equation}\label{eq:ig-ground-state}
 \Omega_{\mathrm{st}}=\sqrt\pi
 =Z^{-1/2}e^{-S/(2\theta)},\qquad
 H_{\mathrm{st}}\Omega_{\mathrm{st}}=0.
\end{equation}
The zero eigenspace is one-dimensional. Its Euclidean semigroup is a
positive self-adjoint contraction. For bounded multiplication observables
\(f,g\), the exact stationary correlation is
\begin{equation}\label{eq:ig-correlation}
 \langle\Omega_{\mathrm{st}},
 \overline f\,e^{-\tau H_{\mathrm{st}}}g\,
 \Omega_{\mathrm{st}}\rangle_{L^2(\nu)}
 =\int\overline f\,P_\tau g\,\pi\dd\nu.
\end{equation}
No strictly positive spectral gap is asserted by this theorem.
\end{theorem}

\begin{proof}
The unitary form construction proves the operator assertions. The cutoff
argument shows that \(1\) is a zero eigenvector of \(A\), so unitarity
gives \eqref{eq:ig-ground-state}. If \(Ah=0\), then
\(\mathcal E(h,h)=0\); both weak gradients vanish. On the connected
manifold \(K^{\mathcal E}\times\R^{\mathcal V}\), a locally Sobolev
function with zero gradient is almost everywhere constant. Positivity of
\(\pi\) transfers this conclusion between the local coordinate measure
and \(\pi\nu\). Thus the kernel has dimension one. Finally, multiplying
\(g\Omega_{\mathrm{st}}\) by \(\mathcal U^{-1}\) gives \(g\),
and \(\mathcal U^{-1}(f\Omega_{\mathrm{st}})=f\). Substitution into
\eqref{eq:ig-hamiltonian-definition} proves the correlation identity.
\end{proof}

The spectrum of \(H_{\mathrm{st}}\) is exactly the relaxation spectrum
of \(-L\). Relabeling its eigenvalues as physical particle masses would
therefore require an independent dispersion and time-calibration argument.
Nonnegativity is sufficient for this finite Hilbert-space construction,
but it is not a Yang--Mills mass-gap proof.

\subsection{Gauge invariance without a singular quotient prescription}

At every vertex take a gauge transformation \(g_i\in K\). The link
action is \(U_{ij}\mapsto g_iU_{ij}g_j^{-1}\), while \(s_i\) is a
gauge singlet. Plaquette traces, Haar measure, and the bi-invariant metric
are unchanged. The induced unitary transformations commute with
\(\mathcal E\), \(P_\tau\), \(\mathcal U\), and
\(H_{\mathrm{st}}\). Averaging over \(K^{\mathcal V}\) defines an
orthogonal projector \(\mathsf P_G\), and hence a closed invariant space
\begin{equation}\label{eq:ig-gauge-space}
 \mathcal H_G=\operatorname{ran}\mathsf P_G\subset L^2(\nu).
\end{equation}
Restricting \(H_{\mathrm{st}}\) to this reducing subspace preserves
self-adjointness and positivity. The ground state already belongs to
\(\mathcal H_G\). Gauge-invariant multiplication observables and their
correlations are therefore well defined without choosing a measure on a
possibly singular orbit quotient.

This restriction treats the finite bosonic internal-gauge symmetry. It does
not construct the gravitational constraint algebra, fermionic measure,
BRST cohomology, local edge-mode factorization, or relational localization
of the complete master theory. The algebraic qualifications in
Section~\ref{sec:local-algebras} remain necessary for those questions.

\subsection{Reflection positivity in auxiliary stochastic time}

Let \(X_\tau\), \(\tau\in\R\), be the two-sided stationary reversible
diffusion with marginal law \(\pi\nu\). The parameter \(\tau\) is an
additional sampling time, not a selected coordinate of the fixed lattice.
Let \(F\) be a square-integrable functional of finitely many variables
\(X_{\tau_1},\ldots,X_{\tau_r}\), with \(\tau_j\geq0\), and let
\(\vartheta\) reverse their times. The Markov property makes the past
and future conditionally independent given \(X_0\); detailed balance
identifies their conditional distributions after reflection. Therefore
\begin{equation}\label{eq:ig-auxiliary-rp}
 \E[\overline{F\circ\vartheta}F]
 =\E\bigl[|\E[F\mid X_0]|^2\bigr]\geq0.
\end{equation}
This is a proof for all square-integrable finite-time functionals, not a
test of a finite numerical matrix. Linear combinations and \(L^2\)
closure extend it to the positive-time functional space. At a single
positive time, the same result is
\begin{equation}\label{eq:ig-auxiliary-rp-one-time}
 \E[\overline{h(X_{-\tau})}h(X_\tau)]
 =\langle h,P_{2\tau}h\rangle_{L^2(\pi\nu)}
 =\|P_\tau h\|_{L^2(\pi\nu)}^2.
\end{equation}
Irreversibly driven or controlled stationary laws need not satisfy this
conditional reflection identity. The reversible branch is essential.

Equation~\eqref{eq:ig-auxiliary-rp} supplies a precise positivity result
for the unchanged interacting equilibrium package. It does not prove that
reflecting physical-time links inside \(S(U,s)\) gives a positive form.
In particular, a scalar-dependent plaquette coefficient based at a chosen
vertex can fail physical reflection symmetry unless its placement and
couplings are separately arranged. Positivity of the scalar coefficient
does not by itself resolve that issue.

\subsection{A direct obstruction to identifying the two times}

The distinction is already visible in an exactly solvable scalar model.
For a finite spatial Fourier regulator write
\begin{equation}\label{eq:ig-gaussian-action}
 S(q)=\frac12\sum_j\Omega_j^2q_j^2,\qquad
 \Omega_j^2=m^2+|\mathbf p_j|^2,
\end{equation}
using a spatial lattice dispersion in place of \(|\mathbf p|^2\) when
appropriate. Unit mobility gives
\(L_j=\theta\partial_{q_j}^2-\Omega_j^2q_j\partial_{q_j}\).
The stationary covariance and transformed Hamiltonian are
\begin{align}
 \E[q_j(\tau)q_j(0)]&=
 \frac{\theta}{\Omega_j^2}e^{-\Omega_j^2|\tau|},
 \label{eq:ig-ou-covariance}\\
 H_{\mathrm{st},j}&=-\theta\partial_{q_j}^2
 +\frac{\Omega_j^4q_j^2}{4\theta}-\frac{\Omega_j^2}{2},\qquad
 \operatorname{spec}(H_{\mathrm{st},j})=
 \{r\Omega_j^2:r=0,1,\ldots\}.
 \label{eq:ig-ou-spectrum}
\end{align}
The covariance follows either from the Ornstein--Uhlenbeck solution or from
\eqref{eq:ig-correlation}. Rescaling
\(y=\Omega_j q_j/\sqrt{2\theta}\) turns the Hamiltonian into
\(\Omega_j^2[-\partial_y^2+y^2-1]/2\), which verifies every level.

By contrast, physical Euclidean reconstruction of the canonical scalar
action uses
\begin{equation}\label{eq:ig-physical-oscillator}
 H_{\mathrm{phys},j}=-\frac12\partial_{q_j}^2
 +\frac12\Omega_j^2q_j^2-\frac{\Omega_j}{2},\qquad
 C_{\mathrm{phys},j}(t)=\frac{e^{-\Omega_j|t|}}{2\Omega_j}.
\end{equation}
The gaps are \(\Omega_j\), not \(\Omega_j^2\), and the ground-state
variance is \(1/(2\Omega_j)\), not \(\theta/\Omega_j^2\).
One time-calibration constant \(c>0\) could make
\(c\Omega_j^2=\Omega_j\) at one frequency, but not at two distinct
frequencies. A single temperature also cannot equate both variances at
distinct frequencies. Consequently the mismatch is not a matter of units.
Choosing a momentum-dependent mobility to alter the gaps changes the
declared stochastic dynamics; choosing a different wavefunctional changes
the equilibrium amplitude. Either is additional physical input.

The massive free branch in Appendix~\ref{app:regulated-free-completion}
has the physical dispersion of \eqref{eq:ig-physical-oscillator}. The
present interacting branch has the unchanged Gibbs density and the
auxiliary spectrum of \eqref{eq:ig-ou-spectrum}. They are complementary
constructions, not two proofs of the same physical theory.

\subsection{An exact interacting two-spin example}

To calculate an interacting state and its correlations without an
uncontrolled field approximation, take two variables \(s,t\in\{-1,1\}\).
The action, Gibbs law, and single-flip rates are
\begin{align}
 S(s,t)&=-Jst,\qquad \beta=J/\theta,\qquad
 \pi_{s,t}=\frac{e^{\beta st}}{4\cosh\beta},
 \label{eq:ig-spin-gibbs}\\
 r((s,t),(-s,t))&=r((s,t),(s,-t))
 =\frac{\gamma}{1+e^{2\beta st}}
 =\frac\gamma2(1-st\tanh\beta),\qquad\gamma>0.
 \label{eq:ig-spin-rates}
\end{align}
Detailed balance follows directly: multiplying either directional rate by
its Gibbs weight gives \(\gamma/(8\cosh^2\beta)\). Let \(Q\) be the
backward generator matrix, whose rows sum to zero, and put
\(D_\pi=\operatorname{diag}(\pi_{++},\pi_{+-},\pi_{-+},\pi_{--})\).
Then
\begin{equation}\label{eq:ig-spin-transform}
 H_{\mathrm{spin}}=-D_\pi^{1/2}QD_\pi^{-1/2}
 =\gamma\left[I-\tanh\beta\,Z\otimes Z
 -\frac{\operatorname{sech}\beta}{2}
 (X\otimes I+I\otimes X)\right].
\end{equation}
Here \(X,Z\) are Pauli matrices in the \(Z\)-eigenbasis labeled by
\(s,t\). Each off-diagonal nonzero entry is
\(-\gamma/(2\cosh\beta)\), obtained by taking the geometric mean
of the forward and backward rates. The diagonal entry is the total outgoing
rate \(\gamma(1-st\tanh\beta)\). These two observations verify the
entire \(4\times4\) matrix.

The symmetric combinations of \(|++\rangle,|--\rangle\) and of
\(|+-\rangle,|-+\rangle\) form a two-dimensional invariant block
\begin{equation}\label{eq:ig-spin-even-block}
 \gamma\begin{pmatrix}
 1-\tanh\beta&-\operatorname{sech}\beta\\
 -\operatorname{sech}\beta&1+\tanh\beta
 \end{pmatrix}.
\end{equation}
Its trace is \(2\gamma\), and its determinant is zero because
\(\tanh^2\beta+\operatorname{sech}^2\beta=1\). The antisymmetric
combinations separately have eigenvalues
\(\gamma(1-\tanh\beta)\) and \(\gamma(1+\tanh\beta)\). Hence
\begin{equation}\label{eq:ig-spin-spectrum}
 \operatorname{spec}(H_{\mathrm{spin}})
 =\{0,\gamma(1-\tanh\beta),\gamma(1+\tanh\beta),2\gamma\}.
\end{equation}
At any finite \(\beta\) the ground state is unique and the gap is
\(\gamma(1-|\tanh\beta|)>0\). Its normalized amplitude is
\begin{equation}\label{eq:ig-spin-ground}
 |\Omega_\beta\rangle=
 \frac{e^{\beta/2}(|++\rangle+|--\rangle)
 +e^{-\beta/2}(|+-\rangle+|-+\rangle)}{\sqrt{4\cosh\beta}}.
\end{equation}
Measuring both \(Z\) observables with the Born rule reproduces exactly
\(\pi_{s,t}\). This is a coherent pure state; it is not the diagonal
mixed density matrix \(\sum_{s,t}\pi_{s,t}|s,t\rangle\langle s,t|\),
and it is not the thermal density matrix of \(H_{\mathrm{spin}}\).
The parameter \(\theta\) labels the classical equilibrium used to
construct its ground-state amplitude.

\subsection{Entanglement, quantum measurements, and the classical boundary}

Put \(a=e^{\beta/2}/\sqrt{4\cosh\beta}\) and
\(b=e^{-\beta/2}/\sqrt{4\cosh\beta}\). The coefficient matrix of
\(|\Omega_\beta\rangle\) is \(\begin{psmallmatrix}a&b\\b&a\end{psmallmatrix}\).
Its determinant is \((\tanh\beta)/2\). For a pure two-qubit state the concurrence is twice the absolute determinant. Multiplying the coefficient matrix by its adjoint gives the reduced-state eigenvalues
\begin{equation}\label{eq:ig-spin-concurrence}
 C_\beta=|\tanh\beta|,\qquad
 \operatorname{spec}(\rho_A)=
 \left\{\frac{1+\operatorname{sech}\beta}{2},
 \frac{1-\operatorname{sech}\beta}{2}\right\}.
\end{equation}
Thus \(\beta=0\) gives the product state
\(|+_x\rangle\otimes|+_x\rangle\); every nonzero \(\beta\) gives
an entangled state for the declared two-qubit tensor factors.

Direct Pauli multiplication gives the correlation tensor
\begin{equation}\label{eq:ig-spin-correlation-tensor}
 T_{ij}=\langle\Omega_\beta|\sigma_i\otimes\sigma_j
 |\Omega_\beta\rangle,\qquad
 T=\operatorname{diag}(1,-\tanh\beta,\tanh\beta)
\end{equation}
in the \((x,y,z)\) order. The two largest eigenvalues of \(T^TT\) are
\(1\) and \(\tanh^2\beta\), so the two-qubit CHSH criterion
\cite{Horodecki1995} yields
\begin{equation}\label{eq:ig-spin-chsh}
 S_{\max}(\beta)=2\sqrt{1+\tanh^2\beta}.
\end{equation}
The optimum can also be verified without relying on that criterion. Set
\(t_\beta=\tanh\beta\), \(d_\beta=\sqrt{1+t_\beta^2}\), and choose
\begin{equation}\label{eq:ig-spin-settings}
 A_0=X,\quad A_1=Z,\qquad
 B_0=\frac{X+t_\beta Z}{d_\beta},\quad
 B_1=\frac{X-t_\beta Z}{d_\beta}.
\end{equation}
All four observables square to the identity. Equation~\eqref{eq:ig-spin-correlation-tensor}
then gives \(E_{00}=E_{01}=1/d_\beta\),
\(E_{10}=t_\beta^2/d_\beta\), and
\(E_{11}=-t_\beta^2/d_\beta\). Their CHSH combination is exactly
\(2d_\beta\). For arbitrary unit vectors \(a_i,b_j\), write
\(b_0+b_1=2\cos\alpha\,v\) and
\(b_0-b_1=2\sin\alpha\,w\), with \(v\perp w\).
Optimizing \(a_0,a_1,\alpha\) bounds the expression by
\(2\sqrt{\|Tv\|^2+\|Tw\|^2}\), whose maximum is
\(2\sqrt{1+t_\beta^2}\). This proves optimality directly.

The necessary quantum extension must remain explicit. The generator \(Q\)
and the Gibbs distribution originally define only commuting functions of
\((s,t)\). To perform \(X\) measurements, we add the noncommutative
algebra \(M_2(\CC)\otimes M_2(\CC)\), the coherent preparation
\eqref{eq:ig-spin-ground}, and local Born instruments. These are not
functions returning simultaneous values of all four settings on the
original sample space. The classical Markov process still satisfies
\(|S|\leq2\) whenever its responses obey measurement independence and
Bell locality. Consequently \eqref{eq:ig-spin-chsh} is not a Bell
violation produced by classical shared noise. It is an exact prediction of
the explicitly extended quantum model.

For completeness, a local projective effect is
\(M_a^x=(I+aA_x)/2\), \(a=\pm1\), with the analogous \(N_b^y\).
The joint probability is
\begin{equation}\label{eq:ig-spin-joint-probability}
 p(a,b\mid x,y)=\frac14[1+a\mu_x+b\nu_y+abE_{xy}],
 \qquad \mu_x=\langle A_x\rangle,\quad\nu_y=\langle B_y\rangle.
\end{equation}
Here \(\mu_0=\operatorname{sech}\beta\), \(\mu_1=0\), and
\(\nu_0=\nu_1=\operatorname{sech}\beta/d_\beta\).
Positivity follows from the product of commuting positive effects, not
from separately postulating four arbitrary correlations. Summing over
\(b\) gives \((1+a\mu_x)/2\), independent of \(y\). Thus the
non-signalling property holds exactly, including the nonzero local biases.

\subsection{A calibrated finite response and quantitative preparation error}

Once a laboratory realization of \eqref{eq:ig-spin-transform} is specified,
the branch predicts a relation rather than an unexplained departure from
quantum mechanics:
\begin{equation}\label{eq:ig-spin-calibrated-relation}
 S_{\max}^2=4(1+C_\beta^2),\qquad
 C_\beta=|\langle Z\otimes Z\rangle|,
\end{equation}
where the second equality is special to this zero-field pure-state family.
For a separately calibrated modulation
\(J(\eta)=J_0+g\eta\) at fixed \(\theta\), the optimal envelope has
\begin{equation}\label{eq:ig-spin-response}
 \left.\frac{\dd S_{\max}}{\dd\eta}\right|_0
 =\frac{2g}{\theta}
 \frac{\tanh\beta_0\operatorname{sech}^2\beta_0}
 {\sqrt{1+\tanh^2\beta_0}},\qquad \beta_0=J_0/\theta.
\end{equation}
Keeping the settings of \eqref{eq:ig-spin-settings} fixed at \(\beta_0\)
gives the same first derivative: their CHSH value is
\(2[1+\tanh\beta_0\tanh\beta]/d_{\beta_0}\).
No rapid optimization of the measurement apparatus is therefore needed
for this linear response. At \(J_0=0\) the first derivative vanishes,
and the leading envelope shift is \((g\eta/\theta)^2\). A modulation
of both \(J\) and \(\theta\) uses
\(\delta\beta=\delta J/\theta-J\delta\theta/\theta^2\), not a
temperature-independent coupling replacement.

The relation can falsify a preparation-and-response model with independently
fixed parameters. It is not a new violation of a universal quantum bound,
nor does it identify the laboratory spins with the master field without a
separate apparatus coupling. If the actual prepared state \(\rho\) has
trace distance \(D(\rho,|\Omega_\beta\rangle\langle\Omega_\beta|)
\leq\delta\), every fixed correlation differs by at most \(2\delta\).
For the complete CHSH operator, the sharper bound is
\begin{equation}\label{eq:ig-spin-preparation-bound}
 |S(\rho)-S(\Omega_\beta)|
 \leq\|\rho-|\Omega_\beta\rangle\langle\Omega_\beta|\|_1
 \|\mathcal B\|\leq4\sqrt2\,\delta.
\end{equation}
The same uniform bound controls the difference of the optimized maxima,
because it holds for each set of settings before optimization. This gives
a quantitative preparation tolerance rather than treating ideal coherence
as experimentally automatic.

\subsection{Independent finite calculations and their interpretation}

The continuous gauge--scalar theorem can also be checked on a declared
finite graph without replacing its interaction. For one \(U(1)\) plaquette,
let \(\phi\) be a periodic angle and truncate the scalar to \([-b,b]\).
At uniform midpoint nodes take
\begin{equation}\label{eq:ig-graph-action}
 S_i=e^{-\alpha s_i}\beta_p(1-\cos\phi_i)
 +\frac{m^2}{2}(s_i-s_0)^2,\qquad
 \pi_i=\frac{e^{-S_i/\theta}}{\sum_j e^{-S_j/\theta}}.
\end{equation}
For neighboring nodes in the phase or scalar direction, use
\begin{equation}\label{eq:ig-graph-rate}
 Q_{ij}=\frac{\theta\mu_{ij}}{h_{ij}^2}
 e^{-(S_j-S_i)/(2\theta)},\qquad
 \mu_{ij}=\begin{cases}1&\text{phase edge},\\q&\text{scalar edge},\end{cases}
 \qquad Q_{ii}=-\sum_{j\ne i}Q_{ij}.
\end{equation}
Phase edges wrap around; edges leaving the scalar interval are absent,
which defines a reflecting graph boundary. Multiplication gives
\(\pi_iQ_{ij}=\pi_jQ_{ji}\) on every edge. The graph is connected, and
\(-D_\pi^{1/2}QD_\pi^{-1/2}\) has unique ground vector
\((\sqrt{\pi_i})_i\), nonnegative spectrum, and the exact form
\begin{equation}\label{eq:ig-graph-dirichlet}
 -\sum_i\pi_i\overline{f_i}(Qf)_i
 =\frac12\sum_{i,j}\pi_iQ_{ij}|f_j-f_i|^2.
\end{equation}
To verify it, expand the square, use the row sums of \(Q\), and pair
the cross terms with detailed balance. This finite graph is a further
regulator of the scalar--plaquette branch, including a stated scalar
boundary; its numerical spectrum is not asserted to be the spectrum of
the unbounded continuous model. A Taylor expansion of an interior edge
in \eqref{eq:ig-graph-rate} gives
\(\theta\mu\partial^2f-\mu(\partial S)\partial f+O(h^2)\)
for fixed smooth \(S,f\), but this local consistency statement alone
does not prove a global spectral convergence rate.

For \(32\) phase nodes and \(31\) scalar nodes with
\(b=3\), \(\theta=0.8\), \(q=0.4\), \(\beta_p=1.2\),
\(m=0.9\), \(s_0=0.15\), and \(\alpha=0.7\),
the scalar--plaquette correlation is \(0.33422\); at \(\alpha=0\)
it is exactly zero because the Gibbs weights factorize. Independent
construction of the generator and transformed Hamiltonian gives maximum
stationarity and detailed-balance errors below \(10^{-16}\), and
matrix symmetry errors below \(6\times10^{-14}\). The first nonzero
graph energy is \(0.32837\). The reflection form and its conditional-square
factorization differ by less than \(10^{-14}\). Finally, \(200000\)
independent synthetic Gibbs samples estimate the exact covariance to
within \(0.23\) batch standard errors. These are finite regulated
consistency checks, not evidence for a new interaction in nature.

The variation of conditional plaquette energy with the scalar is visible in Figure~\ref{fig:ig-gauge-scalar}.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{interacting_gauge_scalar.pdf}
 \caption{Finite \(U(1)\)--scalar Gibbs branch. Left: the joint density
 sampled at the stated midpoint graph nodes. Right: the conditional
 plaquette energy varies with the scalar when the original scalar weight
 is retained; setting that coupling to zero restores factorization.
 The scalar cutoff and graph boundary are part of this numerical regulator.}
 \label{fig:ig-gauge-scalar}
\end{figure}

The numerical example constructs \(Q\) from the rates, not from the
displayed Hamiltonian, and diagonalizes its ground-state transform. A
separate Pauli construction checks all matrix elements. Reduced-state
eigenvalues, the correlation tensor, optimal CHSH settings, and the full
four-outcome probabilities are then evaluated independently. Reflection
Gram matrices are checked at specified auxiliary times; their positivity
is already established by \eqref{eq:ig-auxiliary-rp}.

For \(601\) values of \(\beta\in[-3,3]\), the matrix, spectrum,
ground-state, concurrence, correlation, and CHSH discrepancies are all
below \(10^{-12}\). At \(\beta=1\), the exact value is
\(S_{\max}\simeq2.5140\). Synthetic independent Born draws at four
settings illustrate the finite-shot scatter around this value. For
\(n\) independent shots per setting the standard variance of the CHSH
estimate is
\begin{equation}\label{eq:ig-spin-shot-variance}
 \operatorname{Var}(\widehat S)
 =\frac{1}{n}\sum_{x,y}(1-E_{xy}^2).
\end{equation}
The simulation also samples a classical deterministic local response from
the same \(\pi\); its exact CHSH average stays within \(2\).
Independent quantum draws can fluctuate above or below their expectation,
whereas the classical bound concerns the population behavior. All plotted
events are synthetic. No observed Bell violation, actual apparatus
calibration, or interacting continuum construction is inferred from them.

Figure~\ref{fig:ig-completion} links the excitation spectrum to correlations measured with the specified spin observables.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{interacting_gibbs_completion.pdf}
 \caption{Exact finite interacting Gibbs-amplitude branch and synthetic
 checks. Top left: ground-state-transform excitation energies. Top right:
 concurrence and optimal quantum CHSH value after the explicitly declared
 noncommutative measurement extension. Bottom left: finite-shot quantum
 estimates with standard errors and a Bell-local classical comparison.
 Bottom right: auxiliary relaxation dispersion and physical scalar
 dispersion agree at one calibrated mode but not across frequencies.}
 \label{fig:ig-completion}
\end{figure}

The construction closes the finite bosonic Hilbert-space and auxiliary-time
positivity interface for the stated Gibbs package. The independent tasks
needed to interpret it as a physical quantum branch are physical-time
reflection positivity, a compatible physical spectrum, causal observables,
and a preparation-and-measurement coupling. A regulator-independent
four-dimensional interacting limit is an additional research goal, not a
prerequisite for using the finite theorem in its stated domain.

\section{Measurement dependence, Bell correlations, and causal interpretation}
\label{app:measurement-dependence}

\subsection{Why an explicit counterexample is useful}

The classical CHSH theorem uses a common distribution of hidden variables
for all four settings. Operational no-signalling alone does not supply
that common distribution. It is therefore useful to exhibit the precise
freedom introduced by replacing \(\rho(\lambda)\) with
\(\rho_{xy}(\lambda)\), and to quantify how much that replacement can
change a Bell bound. This calculation tests a logical premise, not a
particular microscopic geometry. It neither provides a causal mechanism
for setting dependence nor identifies ordinary boundary conditioning with
the operation of changing a detector setting.

This distinction matters for comparisons with geometry-based alternatives.
In the TSRT preprint of Declercq \cite{Declercq2025}, pp.~123--124,
Section~10.7 and its footnote~172 explicitly relax measurement independence:
the shared geometric distribution is denoted \(\rho_{ab}(\lambda)\)
and depends on detector boundary functionals. The proposed mechanism is
therefore not a counterexample to a theorem whose assumptions include
\eqref{eq:measurement-independence}. Its microscopic justification and
experimental consequences must instead be assessed under the changed
assumptions. The finite example below shows exactly why neither a cosine
curve nor flat marginals, taken alone, settles that physical comparison. No claim
about priority, ultimate validity, or the whole content of that preprint
is made here.

\subsection{Four hidden states with arbitrary bounded correlations}

Let \(x,y\in\{0,1\}\), choose four real target correlations
\(e_{xy}\in[-1,1]\), and let the common hidden-state set be
\(\Lambda=\{-1,1\}^2\). Write a hidden state as \(\lambda=(u,v)\).
For each setting pair define
\begin{equation}\label{eq:md-explicit-law}
 \rho_{xy}(u,v)=\frac14(1+uv\,e_{xy}),\qquad
 A_x(u,v)=u,\qquad B_y(u,v)=v.
\end{equation}
The response maps are deterministic and depend on no remote setting. At
fixed \(\lambda\), the outcome kernel is
\begin{equation}\label{eq:md-local-kernel}
 P(a,b\mid x,y,u,v)=\mathbf1_{\{a=u\}}
 \mathbf1_{\{b=v\}},
\end{equation}
which has Bell factorization. The changed assumption is the distribution
of \(\lambda\), not a nonlocal response map.

All four probabilities in \eqref{eq:md-explicit-law} are nonnegative,
because \(-1\leq uv\,e_{xy}\leq1\). Their sum is one:
\begin{equation}\label{eq:md-normalization}
 \sum_{u,v}\rho_{xy}(u,v)
 =\frac14\left(4+e_{xy}\sum_{u,v}uv\right)=1.
\end{equation}
Marginalizing explicitly gives
\begin{equation}\label{eq:md-flat-marginals}
 \sum_v\rho_{xy}(u,v)=\frac12,
 \qquad \sum_u\rho_{xy}(u,v)=\frac12.
\end{equation}
Hence the behavior is operationally no-signalling for every permitted
choice of the four correlations. Finally,
\begin{equation}\label{eq:md-target-correlation}
 \sum_{u,v}uv\,\rho_{xy}(u,v)
 =\frac14\left(\sum_{u,v}uv
 +e_{xy}\sum_{u,v}(uv)^2\right)=e_{xy}.
\end{equation}
The full outcome probability is simply
\(P(a,b\mid x,y)=\rho_{xy}(a,b)\). These are exact finite formulas,
with no diffusion, asymptotic limit, or controller needed.

\begin{proposition}[No-signalling does not restore measurement independence]
\label{prop:md-explicit-counterexample}
The setting-dependent laws in \eqref{eq:md-explicit-law} realize every
four-correlation vector in \([-1,1]^4\), with flat local marginals and
deterministic Bell-factorized responses. Their CHSH value is
\begin{equation}\label{eq:md-arbitrary-chsh}
 S=e_{00}+e_{01}+e_{10}-e_{11},\qquad |S|\leq4,
\end{equation}
and the algebraic bound is attained. If one instead fixes a single law
\(\rho\) while retaining these response maps, every correlation is the
same number \(r=\sum_{u,v}uv\,\rho(u,v)\), so \(S=2r\) and
\(|S|\leq2\).
\end{proposition}

\begin{proof}
Equations~\eqref{eq:md-normalization}--\eqref{eq:md-target-correlation}
prove the representation and the marginals. The triangle inequality
gives \(|S|\leq\sum_{x,y}|e_{xy}|\leq4\). Choosing
\((e_{00},e_{01},e_{10},e_{11})=(1,1,1,-1)\) attains four.
Under a common fixed law, the product \(A_xB_y=uv\) is independent of
the settings; substitution gives \(r+r+r-r=2r\).
\end{proof}

For the standard singlet settings of \eqref{eq:optimal-directions}, the
correlation vector has three entries \(-1/\sqrt2\) and the fourth
\(+1/\sqrt2\), giving \(S=-2\sqrt2\). Equation~\eqref{eq:md-explicit-law}
reproduces that particular probability table with setting-dependent
classical sampling. It does not produce the noncommutative observables,
state transformations, or other experiments of a singlet quantum system.
The PR vector \((1,1,1,-1)\) is equally easy to insert, yet has
\(S=4>2\sqrt2\) and cannot belong to the ordinary quantum set by
Theorem~\ref{thm:tsirelson}. These two cases show that reproducing a
CHSH correlation under weakened classical assumptions is not itself a
criterion for quantum validity. Because the target numbers are inserted
as inputs, this construction neither selects them uniquely nor derives
them from the original master geometry or stochastic dynamics.
The construction specializes the
no-signalling versus quantum distinction of
Appendix~\ref{app:correlation-sets} to one explicit hidden-state model.

\subsection{A quantitative bound using total variation}

The same argument gives a usable error bound without assuming the special
four-state construction. Let \(\rho_{xy}\) be probability measures on
one measurable hidden-state space and let \(\rho_{\rm ref}\) be any
single reference probability on that space. The local conditional means
\(\alpha_x(\lambda),\beta_y(\lambda)\) satisfy
\(|\alpha_x|,|\beta_y|\leq1\), as in
\eqref{eq:conditional-response-bounds}. Define
\begin{equation}\label{eq:md-tv-definition}
 d_{xy}=\operatorname{TV}(\rho_{xy},\rho_{\rm ref})
 :=\sup_B|\rho_{xy}(B)-\rho_{\rm ref}(B)|.
\end{equation}
For finite probabilities this is
\(\frac12\sum_\lambda|\rho_{xy}(\lambda)-\rho_{\rm ref}(\lambda)|\).
The factor \(1/2\) is important when converting a distributional error
to a CHSH error.

\begin{theorem}[Reference-law measurement-dependence bound]
\label{thm:md-tv-bound}
Under Bell factorization with setting-dependent hidden laws on a common
state space, the population CHSH value obeys
\begin{equation}\label{eq:md-tv-bound}
 |S|\leq\min\left\{4,\ 2+2\sum_{x,y}d_{xy}\right\}.
\end{equation}
Measurement independence is not assumed. No-signalling is not required
for this bound.
\end{theorem}

\begin{proof}
Put \(c_{xy}=1\) except \(c_{11}=-1\), and
\(f_{xy}=\alpha_x\beta_y\). A single reference law gives
\begin{align}
 S&=S_{\rm ref}
 +\sum_{x,y}c_{xy}\int f_{xy}\,
       (\rho_{xy}-\rho_{\rm ref})(\dd\lambda),
 \label{eq:md-reference-decomposition}\\
 S_{\rm ref}&=\sum_{x,y}c_{xy}\int f_{xy}\,\rho_{\rm ref}(\dd\lambda),
 \qquad |S_{\rm ref}|\leq2.\nonumber
\end{align}
For any two probability measures \(\mu,\nu\) and real \(|f|\leq1\),
their signed difference has total mass zero and variation mass
\(2\operatorname{TV}(\mu,\nu)\). Thus
\begin{equation}\label{eq:md-bounded-expectation-tv}
 \left|\int f\,\dd(\mu-\nu)\right|
 \leq2\operatorname{TV}(\mu,\nu).
\end{equation}
One can check this without a density by dominating both measures by
\(\mu+\nu\) and integrating the absolute difference of their
Radon--Nikodym derivatives. Each term in
\eqref{eq:md-reference-decomposition} is consequently at most
\(2d_{xy}\) in absolute value. Summing proves the second bound.
The first follows directly from four bounded correlations.
\end{proof}

This is a bound for a declared family of hidden-variable laws. A Bell
experiment does not normally observe those laws, so estimating
\(d_{xy}\) requires an independent random-source, causal, or microscopic
model. The inequality is not obtained by treating a measured Bell value
as an estimate of a hidden total variation. It is generally conservative;
optimizing a reference reduces it but does not make it a tight
characterization of every measurement-dependent behavior.

\subsection{An exact optimized reference for the four-state example}

For \eqref{eq:md-explicit-law}, let
\(\rho_r(u,v)=(1+uvr)/4\), \(-1\leq r\leq1\). Direct subtraction
gives
\begin{equation}\label{eq:md-parity-tv}
 \operatorname{TV}(\rho_{xy},\rho_r)
 =\frac12|e_{xy}-r|.
\end{equation}
An optimal reference can always be taken in this one-parameter family.
To see this, apply the symmetry \((u,v)\mapsto(-u,-v)\) to any
reference law and average the two references. Every \(\rho_{xy}\) is
invariant under that symmetry. Convexity of the absolute value implies
that the sum of its total variations cannot increase under the average.
An invariant reference gives equal weights to \((+,+),(-,-)\) and to
\((+,-),(-,+)\), and therefore is precisely \(\rho_r\).

The minimum becomes
\begin{equation}\label{eq:md-median-reference}
 \min_{\rho_{\rm ref}}\sum_{x,y}
 \operatorname{TV}(\rho_{xy},\rho_{\rm ref})
 =\frac12\min_{r\in[-1,1]}\sum_{x,y}|e_{xy}-r|.
\end{equation}
If the four correlations are sorted as
\(e_{(1)}\leq e_{(2)}\leq e_{(3)}\leq e_{(4)}\), every
\(r\in[e_{(2)},e_{(3)}]\) minimizes the sum. On each interval between
sorted values the derivative is the number of values below \(r\)
minus the number above it; it is zero on the middle interval and points
toward that interval elsewhere. This proves the median rule, including
ties. No numerical optimizer is needed to obtain the formula.

For the singlet table, the optimized sum is \(1/\sqrt2\), so
\eqref{eq:md-tv-bound} gives \(2+\sqrt2\), larger than the actual
\(2\sqrt2\). For the PR table it is one, and the bound is exactly
four. For a general finite hidden-state space with \(m\) states, an
independent reference search can instead use the linear program
\begin{align}
 \min_{r_j,t_{xy,j}}\quad&\frac12\sum_{x,y,j}t_{xy,j},
 \label{eq:md-reference-lp}\\
 \text{subject to}\quad& r_j\geq0,\quad\sum_jr_j=1,\quad t_{xy,j}\geq0,
 \nonumber\\
 &t_{xy,j}\geq\rho_{xy,j}-r_j,
 \quad t_{xy,j}\geq r_j-\rho_{xy,j}.\nonumber
\end{align}
At an optimum, each auxiliary variable is the required absolute
difference. This proves equivalence to the reference minimization; the
linear program does not manufacture measurement independence.

\subsection{Observational conditioning and setting interventions}

A conditional probability \(P(\lambda\mid x,y)\) describes an
observational joint distribution. An intervention that sets the apparatus
knobs can have a different meaning. Consider an explicit causal baseline
in which a source variable \(\lambda\) is drawn first and the setting
generators have independent exogenous seeds. Its joint law factorizes as
\begin{equation}\label{eq:md-independent-setting-joint}
 P(\dd\lambda,x,y)=\rho_{\rm ref}(\dd\lambda)p_X(x)p_Y(y).
\end{equation}
Changing the knobs while leaving that source mechanism unchanged gives
\begin{equation}\label{eq:md-intervention-law}
 P(\dd\lambda\mid\operatorname{do}(X=x),
                    \operatorname{do}(Y=y))
 =\rho_{\rm ref}(\dd\lambda).
\end{equation}
Here \(\operatorname{do}\) denotes the physical protocol of fixing the
settings while not selecting source runs. The equation follows from the
declared independent source mechanism, not from a general identity between
conditioning and intervention.

The setting-dependent example defines a valid observational law
\(P(u,v,x,y)=\rho_{xy}(u,v)/4\). Its source marginal is
\begin{equation}\label{eq:md-observational-marginal}
 P(u,v)=\frac14(1+uv\,\overline e),\qquad
 \overline e=\frac14\sum_{x,y}e_{xy}.
\end{equation}
Where this marginal is positive, Bayes' formula gives
\begin{equation}\label{eq:md-observational-settings}
 P(x,y\mid u,v)=
 \frac{1+uv\,e_{xy}}{4(1+uv\,\overline e)}.
\end{equation}
Thus one explicit causal representation can draw the source first and
then draw settings with this conditional distribution. The observable
setting distribution is still uniform, but the settings are not independent
of the source. Intervening independently on them breaks that representation's
source--setting association and need not reproduce the original table.
Another representation can draw settings first and then use
\(\rho_{xy}\) to prepare a source. That is a different preparation
protocol, not an independent-choice Bell source. The conditional table
alone does not distinguish these causal mechanisms.

An observed boundary selection can also change a conditional ensemble by
discarding runs. It does not automatically change the unselected source
under an intervention. To infer that a geometric boundary functional
produces the required setting-dependent hidden law, one must state the
source, setting seeds, conditioning or selection event, dynamics, and
measurement protocol. If a post-setting local apparatus state is included
in \(\lambda\), its setting dependence is automatic but cannot by itself
explain a violation using a complete, setting-independent premeasurement
common cause. Those are different choices of hidden-variable content.

Operational no-signalling is a property of the resulting table. It does
not independently prove relativistic causal propagation of the proposed
microscopic mechanism. Likewise, a geometric name for
\(\rho_{xy}\) is not a bound on its possible variation under independently
randomized setting changes. The comparison with TSRT therefore concerns
its explicitly stated measurement-independence relaxation, while the
quantum branch of this paper concerns a noncommutative algebra and state.
Both need a specified preparation and apparatus interface before their
predictions can be compared with the same actual experiment.

\subsection{Exact tables and finite-sample illustrations}

The numerical example evaluates the four-state probabilities, their
normalization, their two marginals, and their correlations directly. It
also solves \eqref{eq:md-reference-lp} independently and compares its
minimum with \eqref{eq:md-median-reference}. A deterministic scan verifies
\eqref{eq:md-tv-bound}; synthetic independent multinomial draws illustrate
ordinary sampling variation without being presented as an experiment.

For the declared classical, singlet, and PR tables, the exact absolute
CHSH values are respectively \(2\), \(2\sqrt2\), and \(4\).
The singlet and PR examples have flat marginals for each setting while
the source law varies. The fixed-reference comparison uses one source law
at all four settings and obeys the classical bound. The reference metric
is not directly measurable from the displayed outcomes; its use in a
physical test requires an independently justified bound on the hidden-law
variation.

Figure~\ref{fig:measurement-dependence} shows how changing the hidden-state law with the settings changes the observed correlations.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{measurement_dependence.pdf}
 \caption{Exact setting-dependent hidden-state examples and synthetic
 multinomial samples. Left: correlations scaled as
 \((v,v,v,-v)\) give \(|S|=4v\) with flat marginals;
 a fixed reference law remains Bell local. The optimized total-variation
 envelope is conservative and reaches four at the PR endpoint. Right:
 sample CHSH estimates for declared classical, singlet, and PR tables,
 with two-standard-error bars. The singlet and PR conditional classical
 constructions change the hidden source law across settings; they are
 not measurement-independent classical quantum reconstructions.}
 \label{fig:measurement-dependence}
\end{figure}

\section{What classical equilibrium data do not determine}
\label{app:equilibrium-quantum-nonuniqueness}

The reconstruction problem is not resolved by taking the square root of a
classical probability density. Such a transformation can define a useful
positive vector and auxiliary Hamiltonian, as shown in the interacting
construction above. Its interpretation as a physical quantum state still
requires a physical observable algebra, time, and measurement interface.
Two elementary examples make the missing information explicit without
assuming a continuum quantum field theory.

\subsection{Identical classical weights with different quantum phases}

Consider four classical outcomes $(a,b)\in\{0,1\}^2$ with
$p_{ab}=1/4$. Every classical expectation of a function of these outcomes
is fixed by this distribution. On a separately specified quantum space
$\CC^2\otimes\CC^2$, define
\begin{equation}\label{eq:phase-family-state}
 |\psi_\varphi\rangle=\frac12
 (|00\rangle+|01\rangle+|10\rangle+e^{\mathrm i\varphi}|11\rangle),
 \qquad 0\leq\varphi\leq2\pi.
\end{equation}
Measurement in the displayed product basis gives $p_{ab}=1/4$ for every
$\varphi$. The diagonal mixed state $\rho_{\mathrm{diag}}=I_4/4$ gives
the same probabilities. Thus all these states agree on the full algebra
of diagonal classical observables, not merely on their covariance.
They need not agree on noncommuting observables.

The amplitude matrix of the pure state is
\begin{equation}\label{eq:phase-family-amplitude-matrix}
 M_\varphi=\frac12\begin{pmatrix}1&1\\1&e^{\mathrm i\varphi}\end{pmatrix},
 \qquad \det M_\varphi=\frac{e^{\mathrm i\varphi}-1}{4}.
\end{equation}
Its reduced state is $M_\varphi M_\varphi^*$, with trace one and determinant
$|\det M_\varphi|^2$. The eigenvalues are therefore
\begin{equation}\label{eq:phase-family-schmidt-weights}
 \lambda_\pm=\frac{1\pm\sqrt{1-c_\varphi^2}}2,
 \qquad c_\varphi=2|\det M_\varphi|
                     =\left|\sin\frac\varphi2\right|.
\end{equation}
The pure state is separable exactly when $c_\varphi=0$. In contrast,
$\rho_{\mathrm{diag}}$ is the product state $(I_2/2)\otimes(I_2/2)$
and is separable for every assignment of a phase to an unrelated pure
state.

\subsection{The Bell response depends on the additional phase data}

Local unitaries put any pure two-qubit state into Schmidt form
$\cos\alpha|00\rangle+\sin\alpha|11\rangle$, with
$0\leq\alpha\leq\pi/4$ and $\sin2\alpha=c_\varphi$. Direct Pauli
matrix multiplication gives its correlation matrix
\begin{equation}\label{eq:phase-family-schmidt-correlations}
 T=\operatorname{diag}(c_\varphi,-c_\varphi,1).
\end{equation}
For completeness, write Bob's two unit measurement vectors as
$b_0+b_1=2\cos\beta\,u$ and
$b_0-b_1=2\sin\beta\,v$, where $u\perp v$ and $|u|=|v|=1$.
Optimizing Alice's vectors along $Tu$ and $Tv$ gives
$2(\cos\beta|Tu|+\sin\beta|Tv|)$. Optimizing $\beta$ then gives
$2\sqrt{|Tu|^2+|Tv|^2}$. The maximum over orthonormal $u,v$ is
the sum of the two largest eigenvalues of $T^TT$ under the square root.
Here those eigenvalues are $1$ and $c_\varphi^2$, so
\begin{equation}\label{eq:phase-family-chsh-maximum}
 S_{\max}(\varphi)=2\sqrt{1+\sin^2(\varphi/2)}.
\end{equation}
This is the two-qubit optimization criterion of
\cite{Horodecki1995}, evaluated explicitly for the present family.
Local unitaries rotate the measurement directions and do not change
the optimized value.

At $\varphi=0$, the state is a product and $S_{\max}=2$. At
$\varphi=\pi$, it is maximally entangled and $S_{\max}=2\sqrt2$.
The classical outcome distribution has not changed. These examples do
not derive a Bell violation from the classical distribution: the tensor
product Hilbert space, phase, Pauli observables, and Born measurement rule
were introduced separately. They demonstrate why a prescription that
selects those objects is additional physical information.

\subsection{Positive Gaussian density without reflection positivity}

Let $(X_-,X_+)$ be centered Gaussian with covariance
\begin{equation}\label{eq:reflection-positive-density-counterexample}
 C_r=\begin{pmatrix}1&-r\\-r&1\end{pmatrix},\qquad 0<r<1.
\end{equation}
The eigenvalues $1-r$ and $1+r$ are positive. Hence its ordinary density
is strictly positive and normalizable. It is invariant under the reflection
$\vartheta$ exchanging $X_-$ and $X_+$. Define the reflected conjugation
of a function by $(\Theta F)(X_-,X_+)=
\overline{F(X_+,X_-)}$.

Reflection positivity would require
$\E[(\Theta F)F]\geq0$ for every observable $F$ depending only on the
positive-time variable. For $F=X_+$, however,
\begin{equation}\label{eq:reflection-negative-quadratic-form}
 \E[(\Theta F)F]=\E[X_-X_+]=-r<0.
\end{equation}
If a bounded test is preferred, truncate $F$ symmetrically at magnitude
$n$. Gaussian square integrability implies convergence of the reflected
expectation to $-r$, so a sufficiently large finite truncation also has a
negative value. The failure is therefore not an artifact of an
unbounded observable.

This two-variable example does not satisfy all Euclidean field axioms,
nor is it offered as such a field. Its narrower implication is decisive:
ordinary positivity and reflection invariance of a classical density
do not imply the reflected quadratic-form inequality. A reconstruction
of the physical master field must establish that inequality for its
own physical Euclidean-time correlations, in addition to covariance,
regularity, locality-related conditions, and the required limits
\cite{OsterwalderSchrader1973,OsterwalderSchrader1975}.

\subsection{Auxiliary positivity and physical reconstruction}

The auxiliary Gibbs ground-state transform provides a nonnegative
self-adjoint generator under its stated conditions. It fixes an auxiliary
time evolution and a particular positive-amplitude representation.
The phase family above does not contradict that mathematical construction:
it shows that a classical density, considered alone, admits other
extensions to noncommuting observables. To identify one extension with
physical quantum dynamics, the framework must specify why its time,
observable algebra, preparation, and instruments are the physical ones.

Likewise, a positive transfer matrix for a specified Euclidean lattice
gauge model is an actual regulated construction
\cite{Luscher1977}, not a generic property of every positive residual
cost. Extending such a result to the coupled master field requires its
specific action, constraints, and regulator. No auxiliary-time theorem
can be relabeled as a proof of interacting four-dimensional
gauge--gravity reconstruction without those steps.

Figure~\ref{fig:equilibrium-quantum-extensions} displays the range of spin correlations compatible with one classical distribution.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{equilibrium_quantum_extensions.pdf}
\caption{Two exact finite examples. Left: pure states with the same uniform
classical product-basis distribution have phase-dependent optimized CHSH
values; the horizontal line is the Bell-local bound. Right: a Gaussian
covariance has two positive eigenvalues but a negative reflected quadratic
form. Operator calculations independently reproduce both formulas. These
are mathematical examples with declared quantum or reflection structures,
not Bell measurements or a reconstruction of the master field.}
\label{fig:equilibrium-quantum-extensions}
\end{figure}

Finally, a shared classical scalar may modulate an already specified
quantum source or instrument. This leads to a calibrated visibility
response, not to creation of entanglement by shared noise. Testing a
predetermined visibility response can constrain that coupling. It does
not establish the quantum completion unless the state and measurement
structure have independently been derived.

\section{Control costs, quantum response, and radiative observables}
\label{app:control-quantum-radiation}

A probability law for regulated field configurations and a quantum state
answer different measurement questions. The former assigns probabilities to
classical records. A radiation calculation also requires a physical field
operator, its state, a source coupling, and a detector. This section states
an explicit interface and explains which features can already be represented
by effective field theory. These requirements apply equally to accelerated
laboratory sources and to fields on a black-hole background.

\subsection{What a nonlinear running cost determines}

For a dimensionless nonnegative joint residual norm $q$, the running cost is
\begin{equation}\label{eq:cqr-cost}
 \varphi_\kappa(q)=\frac{e^{\kappa q}-1}{4\kappa},\qquad
 \varphi_0(q)=\frac q4.
\end{equation}
Its expectation is integrated over time. It differs from the exponential
path criterion
\begin{equation}\label{eq:cqr-distinct-risk}
 \frac1\kappa\log\E\exp\!\left(\kappa\int_0^Tq_t\,\dd t\right).
\end{equation}
For example, the second-order term in the latter involves the variance of
the time integral, including correlations at different times, whereas the
first correction to $\E\int\varphi_\kappa(q_t)\dd t$ is
$\kappa\E\int q_t^2\dd t/8$. Neither objective, by itself, defines an
in--out amplitude or a detector transition probability.

\begin{proposition}[No mandatory emission from a positive cost parameter]
\label{prop:cqr-no-mandatory-emission}
There are stable regulated control problems for which every $\kappa\geq0$
has the same optimal dynamics. Consequently positivity of $\kappa$ alone
does not imply a nonzero additional radiation channel.
\end{proposition}
\begin{proof}
Let $\dd X_t=(-aX_t+u_t)\dd t+\sqrt{2d}\dd W_t$, with $a,d>0$,
zero terminal cost, and running cost $\varphi_\kappa(u_t^2)$.
The control $u=0$ is admissible and has cost zero. Since
$\varphi_\kappa(u^2)\geq0$, with equality only at $u=0$, it is optimal
for every $\kappa$. Its generator and all observables of the resulting
classical process are unchanged. Appending an uncoupled quantum detector
does not change its transition law. This is a counterexample to an
implication based only on $\kappa>0$; it is not a claim that every coupled
control problem has the same optimizer.
\end{proof}

In a coupled problem the optimal drift can change with $\kappa$. A
separate physical map must then identify how that drift changes a source,
the field state, or the detector Hamiltonian. The exponent in a cost is a
penalty on records; it is not a derivation of an exponential particle-energy
tail. The scales used to normalize $q$ and stochastic time also enter any
interpretation of the numerical value of $\kappa$.

\subsection{Effective descriptions of fluctuations and memory}

Effective field theory permits nonlinear interactions. Integrating out
degrees of freedom produces local operators in an appropriate derivative
expansion and can also produce nonlocal kernels, threshold functions, and
logarithms. Quantum gravitational examples already contain nonanalytic
momentum dependence \cite{Donoghue1994}. A reduced open system can have
colored noise and dissipation. These structures are not excluded by the
effective-field-theory framework.

An explicit Gaussian environment makes this statement precise. In units
$\hbar=1$, couple a Hermitian environment operator $B$ to a source $j$,
and let $j_+,j_-$ denote the forward and backward sources. Put
\begin{equation}\label{eq:cqr-ctp-sources}
 j_\Delta=j_+-j_-,\qquad j_c=(j_++j_-)/2.
\end{equation}
For a centered Gaussian environment with the stated linear coupling, its
influence functional can be written with consistent source conventions as
\begin{align}
 \mathcal F[j_+,j_-]&=\exp\{\ii S_{\rm IF}[j_\Delta,j_c]\},
 \label{eq:cqr-influence}\\
 S_{\rm IF}&=\int\!\dd t\,\dd s\,j_\Delta(t)D_R(t,s)j_c(s)
 +\frac{\ii}{2}\int\!\dd t\,\dd s\,j_\Delta(t)N(t,s)j_\Delta(s),
 \label{eq:cqr-gaussian-influence}\\
 D_R(t,s)&=\ii\,\mathbf1_{t>s}\langle[B(t),B(s)]\rangle,
 \qquad
 N(t,s)=\tfrac12\langle\{B(t),B(s)\}\rangle.
 \label{eq:cqr-environment-kernels}
\end{align}
The mean has been removed from $B$; a nonzero mean supplies a separate
linear source term. These formulas specify the convention in which the
Hamiltonian perturbation is $-jB$. The construction follows the
influence-functional description of an environment \cite{FeynmanVernon1963}.

For every real test function $h$, let $B_h=\int h(t)B(t)\dd t$.
Positivity of the quantum state implies
\begin{equation}\label{eq:cqr-noise-positivity}
 \int h(t)N(t,s)h(s)\,\dd t\,\dd s=\langle B_h^2\rangle\geq0.
\end{equation}
At a finite regulator this covariance defines a real Gaussian vector
$\xi$. Its characteristic function is
\begin{equation}\label{eq:cqr-gaussian-noise-representation}
 \exp\!\left[-\tfrac12\langle j_\Delta,Nj_\Delta\rangle\right]
 =\E_\xi\exp\!\left[\ii\langle j_\Delta,\xi\rangle\right].
\end{equation}
Thus a quantum effective description can contain an exact stochastic
representation of its symmetrized environmental fluctuations. The
retarded commutator kernel remains additional information. Representing
$N$ by classical noise neither removes that kernel nor reconstructs the
quantum observable algebra from the noise alone. For non-Gaussian
environments the cumulant expansion contains higher source powers.

\subsection{A detector formula for a possible additional scalar signal}

Assume a Lorentzian scalar field $\widehat\varphi$, a positive state
$\omega$, a timelike detector trajectory $z(\tau)$ parametrized by proper
time, and an interaction
\begin{equation}\label{eq:cqr-detector-coupling}
 H_{\rm int}(\tau)=g\,s(\tau)\widehat m(\tau)
                  \widehat\varphi(z(\tau)).
\end{equation}
Here $s$ is a smooth switching function. The two-level detector has an off-diagonal monopole operator $\widehat m$, so each interaction vertex changes its energy level. This assumption excludes
odd powers of $g$ in the transition probability. A pointlike formula is understood distributionally with the
usual smearing and switching conditions, or at the declared finite
regulator. If $E>0$ is a detector excitation gap, second-order
perturbation theory gives
\begin{equation}\label{eq:cqr-detector-response}
 P_{g\to e}=g^2|m_{eg}|^2\int\!\dd\tau\,\dd\tau'\,
 s(\tau)s(\tau')e^{-\ii E(\tau-\tau')}
 W(z(\tau),z(\tau'))+O(g^4),
\end{equation}
where $W(x,x')=\omega(\widehat\varphi(x)\widehat\varphi(x'))$.
This follows by expanding the interaction evolution to first order in
the transition amplitude and taking its squared norm in the field state.
It is the unsymmetrized Wightman function, rather than a classical
equal-time covariance, that enters the probability.

In a stationary long-time regime the response per unit proper time is
\begin{equation}\label{eq:cqr-stationary-rate}
 \mathcal R(E)=g^2|m_{eg}|^2
       \int_{\mathbb R}e^{-\ii E\tau}W(\tau)\,\dd\tau.
\end{equation}
For a KMS state at inverse temperature $\beta$, and with both rates
defined, the thermal spectral condition gives
\begin{equation}\label{eq:cqr-kms-ratio}
 \mathcal R(E)/\mathcal R(-E)=e^{-\beta E}.
\end{equation}
A change of the mother-model cost predicts a correction only after it
supplies $\delta W$, $\delta g$, a changed trajectory, or a changed
switching/measurement protocol. For example, at fixed trajectory and
coupling, the leading response difference is
\begin{equation}\label{eq:cqr-response-difference}
 \delta\mathcal R(E)=g^2|m_{eg}|^2
       \int_{\mathbb R}e^{-\ii E\tau}\delta W(\tau)\,\dd\tau.
\end{equation}
There is no determination of this Fourier transform from a single
number such as a classical path relative-entropy rate. Even the
existence of a positive state with the proposed $W$ must be checked.
Classical radiation from an accelerated scalar charge requires a retarded wave equation and a specified source. Choosing the control cost alone leaves both inputs undetermined.

\subsection{Renormalization and nonequilibrium state dependence}

Let $s=\varphi/M_{\mathrm P}$ be a dimensionless background coordinate.
In a specified quantum realization the effective action can be organized
as
\begin{equation}\label{eq:cqr-effective-organization}
 \Gamma[s,A,g]=\sum_i C_i(\mu,s)\mathcal O_i[A,g]
                         +\Gamma_{\rm nonlocal}[s,A,g;\omega].
\end{equation}
The sum denotes the chosen local operator basis, including its spacetime
integrals. Wilson coefficients require matching and renormalization
conditions. A nonlocal or state-dependent term requires the state and
real-time correlation functions. At a fixed operator basis their
background derivatives satisfy
\begin{equation}\label{eq:cqr-differentiated-rg}
 \mu\frac{\dd}{\dd\mu}\partial_s C_i
 =\sum_j\frac{\partial\beta_i}{\partial C_j}\partial_s C_j
       +\left.\partial_s\beta_i\right|_C.
\end{equation}
This identity follows by differentiating the renormalization-group
equation. At mass thresholds one also differentiates the matching map.
It is a calculation once the spectrum, vertices, scheme, and boundary
coefficients are supplied; it does not determine them from a classical
Gibbs law.

An expression $\Delta d_{\rm em}=c_*\kappa\sigma_{\rm path}$ is
therefore an additional constitutive hypothesis until its coefficient,
physical time scale, operator insertion, and state are derived. With
dimensionless $d_{\rm em}$ and $\kappa$, while $\sigma_{\rm path}$ has
units of inverse time, $c_*$ must supply a time scale. States with the
same entropy-production rate can have different spectra and different
electromagnetic response. A change of a measured response in a driven
medium is also not automatically a change of a vacuum Wilson coefficient.

The calculable quantum prediction is a detector probability or a
renormalized amplitude with controlled errors. A proposed nonthermal
tail must satisfy positivity, causal response, energy balance, and
regulator matching. Its numerical dependence on a truncation index is
not a physical signature unless that index describes a physical scale
or the dependence converges under regulator refinement. These conditions
allow stochastic control to constrain a quantum experiment when a
quantum interface has been supplied; they do not establish that interface
from the control problem alone.

\section{Which quantum observables are fixed by a calibration?}
\label{app:quantum-predictive-information}

Even after a Hilbert space and physical measurement operators have been
specified, calibrating every microscopic parameter is not always necessary
to predict a chosen quantum observable. The relevant question is whether
the calibrated expectations contain the information required by that
observable. The following finite-dimensional result makes this distinction
explicit without assuming a regulator-independent quantum field theory.

Let $E_1,\ldots,E_m$ be fixed Hermitian calibration operators on a
$d$-dimensional Hilbert space, and let $O$ be a fixed Hermitian target.
The allowed states in the first proposition are all density matrices;
no unmeasured purity or phase constraint is imposed.

\begin{proposition}[Exact prediction from calibrated quantum expectations]
\label{prop:qpi-observable-span}
The value $\operatorname{Tr}(\rho O)$ is determined by the expectations
$\operatorname{Tr}(\rho E_j)$ for every density matrix $\rho$ if and
only if
\begin{equation}\label{eq:qpi-span}
 O\in\operatorname{span}_{\mathbb R}\{I,E_1,\ldots,E_m\}.
\end{equation}
If $O=c_0I+\sum_jc_jE_j$, the prediction is
$c_0+\sum_jc_j\operatorname{Tr}(\rho E_j)$.
\end{proposition}
\begin{proof}
The displayed linear expression proves sufficiency. For necessity use
the Hilbert--Schmidt inner product on the real vector space of Hermitian
matrices. If \eqref{eq:qpi-span} fails, let $X$ be the nonzero component
of $O$ orthogonal to that span. Then
\begin{equation}\label{eq:qpi-hidden-direction}
 \operatorname{Tr}X=0,\qquad
 \operatorname{Tr}(XE_j)=0,\qquad
 \operatorname{Tr}(XO)=\operatorname{Tr}(X^2)>0.
\end{equation}
For $0<\varepsilon<1/(d\|X\|_{\rm op})$, both
$\rho_\pm=I/d\pm\varepsilon X$ are positive unit-trace states.
They agree on every calibration and differ on the target by
$2\varepsilon\operatorname{Tr}(X^2)$. Hence there is no single-valued
prediction from those calibration data on the full state space.
\end{proof}

Diagonal classical observations span only diagonal operators. The
proposition therefore gives an operational reason why a classical Gibbs
law does not fix an off-diagonal coherence or a general Bell observable.
Specifying a smaller family of states can permit additional predictions,
but that family is then an extra premise whose physical origin must be
established.

For example, a qubit has
\begin{equation}\label{eq:qpi-qubit}
 \rho=\tfrac12(I+x\sigma_x+y\sigma_y+z\sigma_z),\qquad
 x^2+y^2+z^2\leq1.
\end{equation}
Calibration of $x$ and $z$ predicts
$\langle(\sigma_x+\sigma_z)/\sqrt2\rangle=(x+z)/\sqrt2$
without determining $y$. It does not predict $\langle\sigma_y\rangle$:
the allowed interval is
$[-\sqrt{1-x^2-z^2},\sqrt{1-x^2-z^2}]$ when $x^2+z^2\leq1$.
This is an example of a determined observable with an undetermined state.

With finite calibration intervals, the exact finite-regulator prediction
range follows from
\begin{equation}\label{eq:qpi-semidefinite-range}
 \begin{aligned}
 Q_-&=\min_{\rho\in\mathcal K}\operatorname{Tr}(\rho O),\qquad
 Q_+=\max_{\rho\in\mathcal K}\operatorname{Tr}(\rho O),\\
 \mathcal K&=\{\rho\succeq0:\operatorname{Tr}\rho=1,
 \ |\operatorname{Tr}(\rho E_j)-y_j|\leq\epsilon_j\text{ for all }j\}.
 \end{aligned}
\end{equation}
If this set is nonempty, compactness gives both extrema; if it is empty,
the declared calibration errors and state model are incompatible.
Positivity makes this a semidefinite optimization problem. A restricted
mother-model image may narrow $\mathcal K$, but only independently
derived restrictions should be added before comparing the target.

For a radiation experiment, the calibrated objects must include the
field correlations relevant to the switched detector response in
Appendix~\ref{app:control-quantum-radiation}. Matching a few equal-time
classical moments does not determine the time-ordered or Wightman
information needed there. For a Bell experiment, the local settings and
instruments must likewise be fixed rather than inferred from the target
correlation. The finite prediction criterion concerns a supplied quantum
measurement theory and does not reconstruct it from classical control
data alone.

\section{Dynamic programming for a supplied quantum measurement model}
\label{app:qds-control-interface}

A stochastic control Hamiltonian assigns a cost to an admissible
evolution. A quantum Hamiltonian generates unitary motion of a quantum
state. The two objects have different mathematical roles, even when
they occur in the same feedback experiment. This appendix gives a finite
interface between them, after the Hilbert space, state and measurement
instrument have been supplied. It does not derive those quantum data
from a classical Gibbs density. Continuous-measurement dynamics and
feedback are treated within the established quantum-control framework
\cite{WisemanMilburn2009}.

\subsection{A finite stochastic master equation}

Let $\rho$ be a positive unit-trace matrix on a finite-dimensional
Hilbert space. Work in units $\hbar=1$, prescribe a monitored operator
$L$, and let the physical Hamiltonian be
$H_{\rm phys}(u)=H_0+\sum_j u_jH_j$ with Hermitian $H_j$.
For an ideal diffusive measurement with fixed $L$, the conditional state
satisfies
\begin{equation}\label{eq:qds-master-equation}
 d\rho=\left(-i[H_{\rm phys}(u),\rho]+\mathcal D_L\rho\right)dt
                                  +\mathcal N_L(\rho)\,dW,
\end{equation}
where $W$ is the innovations Brownian motion in the observation filtration,
and
\begin{equation}\label{eq:qds-measurement-maps}
\begin{aligned}
 \mathcal D_L\rho&=L\rho L^\dagger
          -\tfrac12(L^\dagger L\rho+\rho L^\dagger L),\\
 \mathcal N_L(\rho)&=L\rho+\rho L^\dagger
                   -\operatorname{Tr}[(L+L^\dagger)\rho]\rho.
\end{aligned}
\end{equation}
The control must be adapted to this observation filtration. It cannot
depend on an unobserved noise or a future measurement outcome.
The conditional density matrix is the information state for this supplied
measurement model. Positivity and normalization are requirements of the
quantum instrument, not consequences of a positive classical control cost.

Choose an orthonormal real basis $T_a$ of traceless Hermitian matrices
and write $\rho=I/d+\sum_a x_aT_a$. The coordinates satisfy
\begin{equation}\label{eq:qds-real-coordinates}
 dx=\left(b_0(x)+\sum_j u_jb_j(x)\right)dt+\sigma(x)\,dW,
\end{equation}
where $b_{j,a}=\operatorname{Tr}(T_a(-i[H_j,\rho]))$ and
$\sigma_a=\operatorname{Tr}(T_a\mathcal N_L(\rho))$.
Thus the noise is state dependent but control independent when the
measurement operator is fixed. The admissible coordinate domain is the
compact set of positive density matrices, with its physical boundary.

\subsection{Bellman and adjoint equations on the same information state}

For running cost $c(x)+u^TRu/2$, with $R\succ0$, and terminal cost
$g(x)$, the classical Bellman equation, where its derivatives exist, is
\begin{equation}\label{eq:qds-hjb}
 V_t+c+b_0\cdot DV+\tfrac12\sigma^TD^2V\sigma
    +\inf_{u\in U}\left\{\tfrac12u^TRu+
                   \sum_j u_jb_j\cdot DV\right\}=0,
 \quad V(T,x)=g(x).
\end{equation}
For unconstrained control the selector is
\begin{equation}\label{eq:qds-feedback}
 u_*=-R^{-1}B(x)^TDV,\qquad B(x)=(b_1(x),\ldots,b_m(x)).
\end{equation}
For a closed convex $U$, minimize the same positive quadratic form on
$U$, equivalently project the unconstrained selector in the $R$ metric.
Componentwise clipping is correct for a box only when that metric has
the required separable diagonal form.

The adjoint Hamiltonian is
\begin{equation}\label{eq:qds-adjoint-hamiltonian}
 \mathscr H=c(x)+\tfrac12u^TRu+
         p\cdot(b_0(x)+B(x)u)+Z\cdot\sigma(x).
\end{equation}
Under the finite-dimensional differentiability and integrability
conditions, the minimization adjoint obeys
\begin{equation}\label{eq:qds-adjoint}
 dp=-\left[c_x+(Db_0+\sum_j u_jDb_j)^Tp
                                  +(D\sigma)^TZ\right]dt+Z\,dW,
 \qquad p_T=Dg(x_T).
\end{equation}
For a smooth interior optimal selector and $V\in C^{1,3}$,
$p=DV$ and $Z=D^2V\sigma$ give this equation by differentiating
\eqref{eq:qds-hjb}. The noise derivative is essential. Since
$p\cdot B(x)u$ is generally bilinear in $(x,u)$, control convexity
alone does not establish joint convexity of $\mathscr H$ or global
optimality. A Bellman verification argument, or another sufficient
criterion, must accompany a proposed feedback. At the rank-deficient
boundary of the density-matrix domain one must use the appropriate
state-constraint formulation; classical smoothness is not inferred from
finite Hilbert-space dimension.

\subsection{A measured qubit with an explicit positivity calculation}

For a transparent example take
$L=\sqrt\gamma\,\sigma_z$, $H_{\rm phys}=(\omega+u)\sigma_y/2$,
$\gamma>0$, and
$\rho=(I+x\sigma_x+y\sigma_y+z\sigma_z)/2$.
The Bloch vector belongs to the unit ball. The Pauli commutator and
\eqref{eq:qds-measurement-maps} give
\begin{equation}\label{eq:qds-bloch}
\begin{aligned}
 dx&=((\omega+u)z-2\gamma x)dt-2\sqrt\gamma\,xz\,dW,\\
 dy&=-2\gamma y\,dt-2\sqrt\gamma\,yz\,dW,\\
 dz&=-(\omega+u)x\,dt+2\sqrt\gamma(1-z^2)\,dW.
\end{aligned}
\end{equation}
The control vector field is $(z,0,-x)^T$. With scalar control penalty
$ru^2/2$, the unconstrained selector is therefore
\begin{equation}\label{eq:qds-qubit-control}
 u_*=-\frac{zV_x-xV_z}{r}.
\end{equation}
This formula remains conditional on a solved value equation. Specifying
it does not supply an explicit optimal value or a quantum-completion theorem.

Let $R_b=x^2+y^2+z^2$ denote squared Bloch radius. The Hamiltonian
drift is orthogonal to the Bloch vector. The remaining drift and
quadratic variation give
\begin{equation}\label{eq:qds-bloch-radius}
 dR_b=4\gamma(1-z^2)(1-R_b)dt
                   +4\sqrt\gamma\,z(1-R_b)dW.
\end{equation}
For example, the deterministic contribution before simplification is
$-4\gamma(x^2+y^2)+4\gamma[z^2(x^2+y^2)+(1-z^2)^2]$,
which equals the first coefficient in \eqref{eq:qds-bloch-radius}.
Set $D=1-R_b$. Up to localization, its exact scalar solution is
\begin{equation}\label{eq:qds-bloch-positivity}
 D_t=D_0\exp\left[
  -4\gamma\int_0^t(1+z_s^2)ds-4\sqrt\gamma\int_0^t z_s\,dW_s
                         \right].
\end{equation}
Hence $D_0\geq0$ implies $D_t\geq0$, and a pure initial state
$D_0=0$ stays on the sphere. With bounded adapted controls, this invariant
compact domain gives nonexplosion and removes localization. The argument
retains the It\^o correction; omitting it would give the wrong boundary law.
An elementary calculation on 1000 synthetic Bloch vectors checks both
coefficients in \eqref{eq:qds-bloch-radius} with maximum discrepancy
$6.7\times10^{-16}$. This is an algebraic implementation check, not a
simulation of a Bell experiment.

\subsection{Physical scope of the interface}

The operator $L$, Hamiltonian matrices, state preparation, innovations
law and detector calibration are supplied quantum data. Classical
control optimization can choose a feedback for these data, but it does
not derive their noncommutative structure. The observable-span result
in Appendix~\ref{app:quantum-predictive-information} still determines
which unmeasured expectations are fixed by a given calibration.
Feedback may improve an experiment within this quantum model without
establishing an independent derivation of quantum mechanics.

A proposed quantum completion must supply a physical information state for both dynamic programming and the adjoint variation. The evolution must preserve its state domain. Calibration and prediction must use the same instrument. A controller based on a different filtration
or a different noise law would solve a different experiment.

\section{Physical time, reconstruction and ordered quantum correlations}
\label{app:ptq-quantum-correlations}

The stochastic control construction specifies probabilities of classical
paths. A quantum prediction also requires an algebra of observables,
a state on that algebra and a rule for measurements. These requirements
are especially visible in radiation: a detector responds to an ordered
two-point function, not merely to a stationary probability density.
This appendix gives exact finite constructions and identifies the extra
steps needed for a relativistic interacting field interpretation.

\subsection{A reversible Markov process has a positive time construction}

Let $L$ be the generator of a finite irreducible continuous-time Markov
chain, self-adjoint in $L^2(\pi)$ for its strictly positive invariant
law. Its semigroup $P_t=e^{tL}$ is a positive self-adjoint operator
in the spectral sense as well as preserving positive functions.
Indeed $-L$ is positive semidefinite because
\begin{equation}\label{eq:ptq-dirichlet}
 -\langle f,Lf\rangle_\pi
 =\tfrac12\sum_{i,j}\pi_iq_{ij}|f_j-f_i|^2\geq0,
 \qquad \pi_iq_{ij}=\pi_jq_{ji}.
\end{equation}
Every eigenvalue of $P_t$ is $e^{-t\lambda}$ with $\lambda\geq0$.
An arbitrary reversible discrete-time transition matrix can have
negative eigenvalues; reversibility alone is not sufficient for taking
a positive transfer-operator logarithm.

For the stationary two-sided continuous-time chain and a complex
functional $F$ of finitely many future observations, let $\Theta F$
be its reflected complex conjugate. Conditional independence of past
and future given $X_0$, together with detailed balance, gives
\begin{equation}\label{eq:ptq-markov-reflection}
 \mathbb E[(\Theta F)F]
 =\mathbb E\left[\left|\mathbb E(F\mid X_0)\right|^2\right]\geq0.
\end{equation}
To verify the conditional factorization, write the joint probability
of the finite past and future chain. Apply
$\pi_iP_t(i,j)=\pi_jP_t(j,i)$ to each past transition; its conditional
law becomes the reflected future law. Taking the product conditional
on $X_0$ yields the squared modulus.

One may therefore define $H=-\hbar L$ in this finite time convention,
or $H=-(\hbar/\tau)\log P_\tau$. The vector $1$ is a zero-energy
state. This is a valid finite Hilbert-space and positive-energy
construction once the conversion of stochastic time to Euclidean time
and $\hbar$ have been supplied. It does not identify either conversion
from a classical invariant law. Nor does it establish spacetime
locality, relativistic covariance or a four-dimensional continuum.
The reconstruction conditions discussed by Osterwalder and Schrader
in the main text concern the full Euclidean correlation family.

\subsection{A probability diagonal does not determine coherence}

The two pure states
\begin{equation}\label{eq:ptq-phase-example}
 |+\rangle=(|0\rangle+|1\rangle)/\sqrt2,\qquad
 |-\rangle=(|0\rangle-|1\rangle)/\sqrt2
\end{equation}
have identical probabilities $(1/2,1/2)$ in the displayed basis.
Nevertheless their $\sigma_x$ expectations are $+1$ and $-1$.
A classical density specifying these two probabilities cannot choose
between the states without additional structure. A successful
reconstruction may use more than a single density, for example all
time correlations and an identified observable algebra; those data
must be demonstrated rather than inferred from nonfactorization.

Similarly, a Bell-local model with measurement independence has
conditional responses $A,A',B,B'\in[-1,1]$ and
\begin{equation}\label{eq:ptq-chsh-pointwise}
 |A(B+B')+A'(B-B')|
 \leq |B+B'|+|B-B'|\leq2.
\end{equation}
Integration against the common setting-independent hidden-variable
law proves the CHSH bound. Constructing quantum correlations exceeding
it requires a measurement description outside this factorization;
it is not a consequence of changing the classical path cost.

\subsection{A detector distinguishes positive and negative frequencies}

Let a supplied bath observable $B$ be Hermitian, with a stationary
quantum state. Choose the Fourier convention
\begin{equation}\label{eq:ptq-spectrum}
 C_B(t)=\langle B(t)B(0)\rangle,\qquad
 S_B(\omega)=\int_{\mathbb R}e^{i\omega t}C_B(t)dt.
\end{equation}
For discrete energy eigenstates, direct insertion of a complete basis
gives the positive spectral measure
\begin{equation}\label{eq:ptq-spectral-expansion}
 S_B(\omega)=2\pi\sum_{n,m}p_n|B_{nm}|^2
       \delta\left(\omega-\frac{E_m-E_n}{\hbar}\right).
\end{equation}
At temperature $T$ with $p_n\propto e^{-\beta E_n}$, exchange $n,m$
to obtain
\begin{equation}\label{eq:ptq-kms}
 S_B(-\omega)=e^{-\beta\hbar\omega}S_B(\omega),\qquad
 \beta=(k_BT)^{-1}.
\end{equation}
This relation concerns ordered correlations. By contrast, for a real
stationary classical scalar process with integrable covariance,
$\mathbb E[B(-t)B(0)]=\mathbb E[B(0)B(t)]
=\mathbb E[B(t)B(0)]$, so its scalar power spectrum is even.
Multicomponent classical cross spectra require separate treatment and
do not invalidate this scalar comparison.

For a weakly coupled two-level detector with gap $\hbar\Omega>0$,
interaction $g\sigma_x\otimes B$, and the usual long-time stationary
weak-coupling assumptions, the transition rates are
\begin{equation}\label{eq:ptq-detector-rates}
 \Gamma_\uparrow=\frac{g^2}{\hbar^2}S_B(-\Omega),\qquad
 \Gamma_\downarrow=\frac{g^2}{\hbar^2}S_B(+\Omega).
\end{equation}
The signs follow by inserting the interaction-picture factors
$\sigma_\pm e^{\pm i\Omega t}$ in the second-order transition
probability. Thus vacuum emission and absorption cannot be inferred
from the variance of an unspecified classical noise alone.
To predict a change in radiation one must calculate a change in this
ordered correlation, with a defined state and detector coupling.
Neither $\kappa>0$ nor an adjoint-charge variance supplies that
calculation by itself.

\subsection{Local constraints, fermions and the continuum}

A finite interacting transfer matrix can be studied exactly. Extending
it to a relativistic field requires a consistent family of regulators,
correlation bounds, physical-time reflection positivity, covariance,
and a limiting local observable algebra with positive-energy evolution.
For gauge theories, positivity must be established on the physical
observables or physical state space after handling redundancy and
constraints. A gauge-fixed auxiliary measure need not itself have a
positive-metric interpretation. Fermionic fields require a graded
algebra and the corresponding reflection operation; an ordinary
positive density on commuting variables does not supply the fermionic
relations.

The scalar Markov construction above proves its own finite positivity
claim. It is not an interacting four-dimensional gauge--gravity
reconstruction. A stochastic Noether identity for the auxiliary control
process likewise needs an observable map before becoming a Ward identity
for quantum fields. The action, measure Jacobian, regulator and boundary
terms all enter that latter identity. This distinction permits exact
finite calculations without assuming the missing quantum completion.

\section{Observable reconstruction from a specified calibration algebra}
\label{app:oqc-observable-constraints}

A prediction need not determine every microscopic variable. It must,
however, determine the observable that will be measured. The state-space
criterion of Appendix~\ref{app:quantum-predictive-information} treats
fixed operators and equal-time expectations. Dynamics introduces another
possibility: even an entire family of calibrated time correlations may
leave a detector response undetermined. The obstruction can be stated
exactly in finite dimension, where domain and continuum issues are absent.
It identifies which extra information a quantum completion has to supply.

\subsection{Dynamical equivalence on a calibration algebra}

Let $\mathcal K=\CC^d$ be a supplied Hilbert space and let
$\mathcal A\subseteq\mathcal B(\mathcal K)$ be a unital matrix
$*$-algebra of calibrated observables. Fix a density matrix $\rho$, a
Hermitian Hamiltonian $H$, and a physical time convention. Its unitary
evolution is $U_H(t)=\exp(-\mathrm iHt/\hbar)$. The commutant
\begin{equation}\label{eq:oqc-commutant}
 \mathcal A'=\{V:\ VA=AV\text{ for every }A\in\mathcal A\}
\end{equation}
contains transformations that are invisible to this calibrated algebra.
Here $V$ will always be unitary. Define a transformed candidate by
\begin{equation}\label{eq:oqc-orbit}
 \rho_V=V\rho V^*,\qquad H_V=VHV^*.
\end{equation}
The laboratory observable labels are held fixed. This last convention is
essential: simultaneous relabeling of every detector would merely change
the representation of the same experiment.

\begin{proposition}[An invariant family of calibrated experiments]
\label{prop:oqc-dynamic-obstruction}
For every $V\in\mathcal A'$ and every finite ordered collection
$A_1,\ldots,A_n\in\mathcal A$, the correlation
\begin{equation}\label{eq:oqc-multitime}
 \operatorname{Tr}\bigl(\rho_V
 A_1^{(V)}(t_1)\cdots A_n^{(V)}(t_n)\bigr),\qquad
 A_j^{(V)}(t)=U_{H_V}(t)^*A_jU_{H_V}(t),
\end{equation}
is independent of $V$. Sequential measurement probabilities are also
unchanged if the instruments have Kraus operators in $\mathcal A$.
Prescribed control pulses generated by Hermitian elements of
$\mathcal A$ preserve this equivalence.
\end{proposition}

\begin{proof}
Functional calculus gives $U_{H_V}(t)=VU_H(t)V^*$. Since
$V^*A_jV=A_j$, it follows that
$A_j^{(V)}(t)=VA_j^{(I)}(t)V^*$. Adjacent factors $V^*V$
cancel in the product, and cyclicity of the trace proves the correlation
claim. For a measurement outcome with Kraus operator $K\in\mathcal A$,
the unnormalized update satisfies
\[
 K(V\eta V^*)K^*=V(K\eta K^*)V^*.
\]
This identity also holds after summing over any outcome's Kraus operators.
Alternating it with the unitary evolution proves, by induction, that every
unnormalized conditional state is the conjugate of its untransformed
counterpart. Their traces, hence all outcome probabilities, agree.
The same argument applies to a control propagator in $\mathcal A$.
\end{proof}

The instrument condition cannot be replaced by a condition on effects
alone. An instrument with a diagonal effect may prepare a nondiagonal
state, thereby introducing information or a phase reference outside
$\mathcal A$. Such a preparation can break the equivalence. Similarly,
an additional control that does not commute with $V$ is additional
physical calibration, even if its final measurement is diagonal.

For a fixed target detector observable $B$, the ordered correlation on
the transformed candidate is
\begin{equation}\label{eq:oqc-target-orbit}
 C_V(t)=\operatorname{Tr}\left(
 \rho\,U_H(t)^*(V^*BV)U_H(t)(V^*BV)\right).
\end{equation}
Thus the target is predicted by the available calibration only if this
quantity is constant on every admissible indistinguishable orbit.
Commutation of $B$ with $V$ is a sufficient condition on that orbit;
special states or times may also cause accidental equality. The
proposition does not assert that every noncommuting target differs for
every state. The following example gives a complete difference for a
fixed, physically labeled detector.

\subsection{An equilibrium family with identical calibrated dynamics}

Let $\sigma_x,\sigma_y,\sigma_z$ denote the Pauli matrices, and set
$\mathcal A=\operatorname{span}_{\CC}\{I,\sigma_z\}$. For
$\Omega>0$, $0<r<1$ and $0\leq\varphi\leq\pi/2$, define
\begin{equation}\label{eq:oqc-qubit-family}
\begin{aligned}
 n_\varphi\cdot\sigma
    &=\cos\varphi\,\sigma_x+\sin\varphi\,\sigma_y,\\
 H_\varphi&=\tfrac12\hbar\Omega\,n_\varphi\cdot\sigma,
 &\rho_\varphi&=\tfrac12(I-rn_\varphi\cdot\sigma).
\end{aligned}
\end{equation}
The matrix $V_\varphi=\exp(-\mathrm i\varphi\sigma_z/2)$ lies
in $\mathcal A'$ and maps the $\varphi=0$ candidate to this
family. Each state is stationary, positive and normalized. Moreover it
is the Gibbs state of $H_\varphi$ at the same inverse temperature
when
\begin{equation}\label{eq:oqc-gibbs-polarization}
 r=\tanh(\beta\hbar\Omega/2),\qquad
 Z=2\cosh(\beta\hbar\Omega/2).
\end{equation}
All members therefore have the same energy levels, partition function,
temperature and calibration-algebra correlations. The ambiguity is not
created by changing the temperature, abandoning stationarity or replacing
one state by a nonequilibrium preparation.

Take the fixed target $B=\sigma_x$. Its component parallel to
$n_\varphi$ has coefficient $\cos\varphi$, and its perpendicular
component has magnitude $\sin\varphi$. With
$\sigma_i\sigma_j=\delta_{ij}I+\mathrm i\epsilon_{ijk}\sigma_k$,
the Heisenberg evolution rotates the perpendicular component through
angle $-\Omega t$. Multiplication by $B$ and evaluation in
$\rho_\varphi$ give
\begin{equation}\label{eq:oqc-target-correlation}
 \boxed{C_\varphi(t)=\cos^2\varphi+
 \sin^2\varphi\bigl(\cos\Omega t-\mathrm i r\sin\Omega t\bigr).}
\end{equation}
For a direct sign check, rotate $n_\varphi$ to the $z$ axis. Then
$\sigma_x(t)=\cos(\Omega t)\sigma_x-\sin(\Omega t)\sigma_y$,
so $\sigma_x(t)\sigma_x=\cos(\Omega t)I+
\mathrm i\sin(\Omega t)\sigma_z$. Its Gibbs expectation is
$\cos(\Omega t)-\mathrm i r\sin(\Omega t)$ because
$\langle\sigma_z\rangle=-r$.

In particular, $C_0(t)=1$, whereas
$C_{\pi/2}(t)=\cos\Omega t-\mathrm i r\sin\Omega t$.
No experiment confined to the calibrated instruments of the proposition
can select between these target correlations. At intermediate angles,
the precise admissible set at a fixed time is the line segment
\begin{equation}\label{eq:oqc-exact-range}
 C(t)=1+s\bigl(\cos\Omega t-1-\mathrm i r\sin\Omega t\bigr),
 \qquad 0\leq s\leq1.
\end{equation}
This is an exact prediction range, rather than an uncertainty assigned to
a uniquely determined target. Additional physical restrictions can shrink
it only if those restrictions are supplied independently of the target.

Using the convention $S(\omega)=\int e^{\mathrm i\omega t}C(t)dt$
from Appendix~\ref{app:ptq-quantum-correlations}, the corresponding
spectral measure is
\begin{equation}\label{eq:oqc-target-spectrum}
\begin{aligned}
 S_\varphi(\omega)=2\pi\bigg[&\cos^2\varphi\,\delta(\omega)\\
 &+\frac{\sin^2\varphi}{2}
  \bigl\{(1+r)\delta(\omega-\Omega)
        +(1-r)\delta(\omega+\Omega)\bigr\}\bigg].
\end{aligned}
\end{equation}
The nonzero-frequency weights obey detailed balance:
$(1-r)/(1+r)=e^{-\beta\hbar\Omega}$. Their common amplitude
$\sin^2\varphi$ remains undetermined by the calibration algebra.
Consequently even an independently fixed temperature and a verified
detailed-balance ratio do not fix the detector transition strength.

For this finite bath the delta functions describe spectral weights, not
irreversible Markovian detector rates. A detector with specified switching
function $s(t)$ has a leading transition probability obtained by integrating
these weights against its nonnegative frequency filter. For example,
with $\widetilde s(\nu)=\int s(t)e^{\mathrm i\nu t}dt$, a
ground-state detector of gap $\hbar\omega_d>0$ has
\begin{equation}\label{eq:oqc-switched-response}
 P_\uparrow^{(2)}=
 \frac{g^2}{\hbar^2}\int\frac{d\omega}{2\pi}
 S_\varphi(\omega)|\widetilde s(\omega+\omega_d)|^2.
\end{equation}
The expression follows by inserting the spectral representation of the
bath correlation into the second-order transition probability. A long
switching time selects negative bath frequency near $-\omega_d$ for
excitation, consistent with the rate convention in the preceding appendix.
Replacing a finite spectrum by a continuum rate requires its own weak
coupling and long-time limit. Neither limit is assumed here.

\subsection{How additional observations remove the ambiguity}

In the displayed family, two independently calibrated mean values yield
\begin{equation}\label{eq:oqc-phase-calibration}
 \langle\sigma_x\rangle=-r\cos\varphi,\qquad
 \langle\sigma_y\rangle=-r\sin\varphi.
\end{equation}
For known $r>0$, these determine $\varphi$ and therefore the entire
target correlation. They also require transverse instruments and a
physical phase convention that were absent from $\mathcal A$.
At $r=0$, both means vanish for every angle; state tomography of the
maximally mixed state cannot identify the Hamiltonian orientation.
Controlled dynamical measurements then remain necessary.

More generally, $d^2-1$ linearly independent traceless Hermitian
expectations, together with trace one, determine a $d$-dimensional density
matrix. This is informational completeness for the state. It does not
by itself identify the dynamical generator. Now prepare a spanning set of initial states and perform an informationally complete output measurement. Suppose these observations determine the channel $\mathcal U_t(\eta)=U_H(t)\eta U_H(t)^*$
for times in a neighborhood of zero. Its derivative then determines
\begin{equation}\label{eq:oqc-channel-generator}
 \left.\frac{d}{dt}\mathcal U_t(\eta)\right|_{t=0}
   =-\frac{\mathrm i}{\hbar}[H,\eta].
\end{equation}
If two Hermitian matrices give the same derivative on a matrix basis,
their difference commutes with every matrix and hence is a scalar
multiple of $I$. Thus this specified unitary dynamics is determined up
to an additive energy constant. A single sampled time does not suffice
without a spectral restriction: eigenphases can differ by multiples of
$2\pi$ while producing the same propagator. For open dynamics, the same
tomographic idea determines a superoperator under suitable assumptions,
not automatically a unique microscopic bath Hamiltonian.

For approximate reconstruction there is also a direct error estimate.
Let $\rho,\widehat\rho$ be density matrices and $H,\widehat H$
Hermitian on the same finite space, with the same fixed detector $B$.
Duhamel's formula and unitarity give
\begin{equation}\label{eq:oqc-propagator-error}
 \|U_H(t)-U_{\widehat H}(t)\|_{\rm op}
 \leq\frac{|t|}{\hbar}\|H-\widehat H\|_{\rm op}.
\end{equation}
Writing the difference of the two correlations as a state difference
plus an evolved-operator difference, trace duality then gives
\begin{equation}\label{eq:oqc-correlation-error}
 |C(t)-\widehat C(t)|\leq\|B\|_{\rm op}^2
 \left(\|\rho-\widehat\rho\|_1+
 \frac{2|t|}{\hbar}\|H-\widehat H\|_{\rm op}\right).
\end{equation}
The two factors of the propagator each contribute once to the second
term. An additive scalar in $H-\widehat H$ can be minimized out before
applying the bound because it does not change Heisenberg evolution.
Integrating this error with the detector's switching kernel propagates
calibration uncertainty into a finite-time response prediction. It does
not remove errors in the detector coupling or in the choice of observable.

\subsection{Time calibration and the physical content of a completion}

A classical stationary law does not determine the speed of its
dynamics: if $L$ has invariant law $\pi$, then $aL$ has the same
law for every $a>0$. When the generator has a reversible, nonpositive
self-adjoint realization in $L^2(\pi)$, the associated transfer
construction $H=-\hbar L$ is nonnegative and self-adjoint in that space.
It still requires both a physical time conversion and an energy conversion.
Even the unitary channel identifies $H/\hbar$, rather than $H$ and
$\hbar$ separately, unless an energy standard is supplied. Similarly,
a Gibbs state identifies the dimensionless combination $\beta H$ only
within a specified observable representation and temperature convention.
These are different calibration questions; equilibrium and an auxiliary
positive generator alone do not settle them.

For the master programme the finite obstruction has a constructive use.
A proposed completion should identify its physical preparation and
measurement algebra, determine which commutant transformations survive
all independently fixed instruments, and establish that its target
correlations are constant on the remaining alternatives. If they are not,
one must supply an additional equation or an additional calibration.
The two alternatives have different explanatory force and should remain
distinguishable. The construction of a quantum observable algebra, its
physical time, and its measurement rule cannot be replaced by an
interpretation of classical nonfactorization.

\subsection{A finite matrix calculation}

For $r=0.6$ and $\Omega=1.7$ in declared time units,
$\beta\hbar\Omega=2\operatorname{arctanh}(0.6)=1.3862943611$.
Direct matrix exponentiation was evaluated for 301 times in $[0,5]$
and for $\varphi=0,\pi/4,\pi/2$. The largest difference from
\eqref{eq:oqc-target-correlation} is $1.23\times10^{-15}$.
All 16 sequences of four $\sigma_z$ projective measurements with
successive time gaps $0.13,0.41,0.29$ were evaluated from their
unnormalized density-matrix updates. Their probabilities sum to one;
the largest difference across the three candidates is
$1.39\times10^{-17}$. These finite calculations check the exact
example, not the completion of an interacting spacetime theory.

In Figure~\ref{fig:oqc-calibration-obstruction} two dynamics that agree on the calibration observables give different transverse correlations.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.96\linewidth]{quantum_calibration_obstruction.pdf}
 \caption{An exactly specified two-level family. Every member agrees on
 the calibrated algebra's time correlations and projective measurement
 sequences, while the same transverse detector has different ordered
 correlations. Both the real and imaginary parts are fixed by
 \eqref{eq:oqc-target-correlation}. The curves are synthetic matrix
 calculations, with the detector and time convention supplied.}
 \label{fig:oqc-calibration-obstruction}
\end{figure}

\section{Positive path transforms and the boundary of quantum reconstruction}
\label{app:pqt-positive-transforms}

Both stochastic control and quantum dynamics use functions that weight
histories. Their mathematical roles are different. A change of classical
probability requires a nonnegative normalized density; a quantum
amplitude can be complex, but probabilities then require an additional
state and measurement structure. An exact finite control construction
makes the useful connection precise without identifying the two theories.

\subsection{Why a complex exponential is not a probability change}

For a real Brownian motion $W$ and a real adapted vector process $u$,
the stochastic exponential
\begin{equation}\label{eq:pqt-real-exponential}
 Z_t=\exp\left(\int_0^t u_s\cdot dW_s-
                         \frac12\int_0^t|u_s|^2ds\right)
\end{equation}
is positive. If, for example,
$\mathbb E\exp(\frac12\int_0^T|u_s|^2ds)<\infty$,
it is a true martingale with mean one and defines a probability measure
on the finite time interval. These positivity and integrability statements
are part of the Girsanov argument; they cannot be omitted when assigning
physical probabilities.

For a complex continuous local martingale $M$, the exponential solving
$dZ=Z\,dM$ is instead
\begin{equation}\label{eq:pqt-complex-exponential}
 \mathcal E(M)_t=\exp\left(M_t-\tfrac12[M,M]_t\right).
\end{equation}
The bracket is complex bilinear, not the nonnegative Hermitian bracket
$[M,\overline M]$. For $M_t=\mathrm i\alpha W_t$ with real
$\alpha\ne0$,
\begin{equation}\label{eq:pqt-imaginary-example}
 [M,M]_t=-\alpha^2t,\qquad
 Z_t=e^{\mathrm i\alpha W_t+\alpha^2t/2},\qquad
 \mathbb E Z_t=1.
\end{equation}
The last equality follows from the Gaussian characteristic function.
Nevertheless $Z_t$ is generally nonreal and cannot be the
Radon--Nikodym derivative of one probability measure with respect to
another. Replacing the bracket by $[M,\overline M]=\alpha^2t$
does not repair the problem: the resulting exponential has expectation
$e^{-\alpha^2t}$ and drift $-\alpha^2Z_tdt$.

Under sufficient integrability a complex exponential can define a
complex measure. That construction has a different meaning. The
positivity arguments behind classical relative entropy, convexity and
probability normalization no longer apply to a complex logarithm.
Neither the Born rule nor reflection positivity follows from the
existence of such a measure. A complex representation of an already
specified quantum theory is possible, but it is not a derivation of
that theory from a classical change of drift.

\subsection{An exact finite control relation}

Consider a reference diffusion on a finite-dimensional domain,
\begin{equation}\label{eq:pqt-reference-diffusion}
 dX_s=b(s,X_s)ds+\sigma(s,X_s)dW_s,\qquad X_t=x,
 \qquad a=\sigma\sigma^T.
\end{equation}
For this subsection assume a square invertible diffusion matrix,
smooth bounded coefficients, uniform ellipticity, and either no boundary
or compatible periodic conditions. Suppose that the quantities below
have smooth positive solutions and finite expectations. Bounded smooth
running cost $r$ and terminal cost $g$ provide one useful sufficient
setting. The assumption of invertibility avoids an unobserved noise
direction in the path-space relative entropy.

Let the controlled drift be $b+\sigma u$ and let $\lambda>0$ have
the units of cost. Controls are predictable functionals of the state
history, without an additional unobserved random seed; the measures below
are defined on that same canonical state-path space. For admissible
controls whose path laws obey Girsanov's theorem, define
\begin{equation}\label{eq:pqt-control-problem}
 V(t,x)=\inf_u\mathbb E^u_{t,x}\left[
 g(X_T)+\int_t^T\left(r(s,X_s)+\frac\lambda2|u_s|^2\right)ds
 \right].
\end{equation}
The quadratic term is $\lambda$ times the path relative entropy with
respect to the reference law, for the same fixed initial condition:
\begin{equation}\label{eq:pqt-path-kl}
 D_{\rm KL}(P^u_{t,x}\Vert P^0_{t,x})
       =\frac12\mathbb E^u_{t,x}\int_t^T|u_s|^2ds.
\end{equation}
Express the log likelihood in terms of the controlled Brownian motion and take its mean. Under the stated integrability conditions the stochastic integral has zero expectation, which gives the equality. If the initial
law is also changed, its relative entropy must be included separately.

Put $L=b\cdot\nabla+\frac12a:D^2$. Dynamic programming gives
\begin{equation}\label{eq:pqt-hjb}
 \partial_tV+LV+r-
             \frac1{2\lambda}|\sigma^T\nabla V|^2=0,
 \qquad V(T,x)=g(x),
 \qquad u_*=-\lambda^{-1}\sigma^T\nabla V.
\end{equation}
Indeed the control-dependent part is
$\lambda|u|^2/2+u\cdot\sigma^T\nabla V$; completing its square
gives the minimizer and negative quadratic term. This calculation uses
the same cost as \eqref{eq:pqt-control-problem}, rather than introducing
a new Hamiltonian or a separate variational criterion.

Define the positive function
\begin{equation}\label{eq:pqt-desirability}
 h(t,x)=\mathbb E^0_{t,x}\exp\left[-\lambda^{-1}
 \left(g(X_T)+\int_t^T r(s,X_s)ds\right)\right].
\end{equation}
The Feynman--Kac equation is
\begin{equation}\label{eq:pqt-linear-equation}
 (\partial_t+L)h-\lambda^{-1}rh=0,
 \qquad h(T,x)=e^{-g(x)/\lambda}.
\end{equation}
For $V=-\lambda\log h$, direct differentiation gives
\[
 LV=-\lambda\frac{Lh}{h}
       +\frac\lambda2\frac{\nabla h^Ta\nabla h}{h^2}.
\]
The last term cancels the quadratic gradient term in
\eqref{eq:pqt-hjb}. Hence this logarithmic transformation solves that
control problem, and the controlled drift is
\begin{equation}\label{eq:pqt-doob-drift}
 b_* = b+a\nabla\log h.
\end{equation}
Equivalently, the time-dependent transformed generator acts on a smooth
test function $f$ as
\begin{equation}\label{eq:pqt-doob-generator}
 L_t^hf=h^{-1}\{L_t(hf)-fL_th\}
       =L_tf+(a\nabla\log h)\cdot\nabla f.
\end{equation}
It preserves constants. The time equation for $h$ accounts for the
running-cost weighting and ensures that this is a normalized Markov
evolution under the transformed law.
More explicitly, on a reference path started at $(t,x)$,
\begin{equation}\label{eq:pqt-density-martingale}
 Z_s=\frac{h(s,X_s)}{h(t,x)}
       \exp\left(-\lambda^{-1}\int_t^s r(v,X_v)dv\right)
\end{equation}
is the conditional expectation of its normalized positive terminal
weight. Its mean is one. It\^o's formula and
\eqref{eq:pqt-linear-equation} cancel its drift and give
$dZ_s=Z_s\sigma^T\nabla\log h(s,X_s)\cdot dW_s$.
Girsanov's theorem therefore yields exactly
\eqref{eq:pqt-doob-drift}, with the same normalization as the backward
construction.

There is also a direct global optimality proof. Let
$C=g(X_T)+\int_t^T r(s,X_s)ds$ and define the positive tilted law
\begin{equation}\label{eq:pqt-tilted-law}
 \frac{dP^*}{dP^0_{t,x}}=\frac{e^{-C/\lambda}}{h(t,x)}.
\end{equation}
For any admissible $P\ll P^0_{t,x}$ for which the terms are finite,
substitution of this density gives
\begin{equation}\label{eq:pqt-entropy-completion}
 \mathbb E_P C+\lambda D_{\rm KL}(P\Vert P^0_{t,x})
 =-\lambda\log h(t,x)+\lambda D_{\rm KL}(P\Vert P^*).
\end{equation}
The last term is nonnegative. Under the preceding smoothness and
absolute-continuity hypotheses the tilted law is realized by
\eqref{eq:pqt-doob-drift}; it therefore attains the control minimum.
This is a classical positive-probability variational identity.

\subsection{A transparent Gaussian example}

Take $dX_s=\sqrt{2D}\,dW_s$, $D>0$, running cost zero and terminal
cost $g(x)=\lambda\eta x^2/2$, with $\eta>0$. A Gaussian integral
gives, for $d_t=1+2D\eta(T-t)$,
\begin{equation}\label{eq:pqt-gaussian-h}
 h(t,x)=d_t^{-1/2}\exp\left(-\frac{\eta x^2}{2d_t}\right),
 \quad V(t,x)=\frac\lambda2\log d_t+
                        \frac{\lambda\eta x^2}{2d_t}.
\end{equation}
Although the terminal cost is unbounded, the formula is integrable and
the positive conditional-expectation construction directly defines its
finite-horizon transformed law. Its drift is
$b_*=-2D\eta x/d_t$. With initial state zero and
$d_0=1+2D\eta T$, solving the scalar covariance equation gives
\begin{equation}\label{eq:pqt-gaussian-covariance}
 \mathbb E^*X_t^2=\frac{2Dt\,d_t}{d_0},\qquad
 \mathbb E^*X_T^2=\frac{2DT}{d_0}.
\end{equation}
For example, substitution into
$\dot v=-4D\eta v/d_t+2D$ verifies the covariance and its zero
initial condition. The expected control cost and terminal cost are
\begin{equation}\label{eq:pqt-gaussian-costs}
\begin{aligned}
 \frac\lambda2\mathbb E^*\int_0^T|u_*|^2dt
 &=\frac\lambda2\left(\log d_0-\frac{d_0-1}{d_0}\right),\\
 \mathbb E^*g(X_T)&=\frac\lambda2\frac{d_0-1}{d_0}.
\end{aligned}
\end{equation}
Their sum is $V(0,0)=\lambda\log(d_0)/2$. Thus the local HJB
calculation, normalized path tilt and complete expected cost agree.
They do not introduce complex amplitudes or noncommuting observables.

\subsection{The limited relation to score-based diffusion}

The correction $a\nabla\log h$ contains a logarithmic gradient, but
$h$ is a backward conditional cost transform, not generally a marginal
density. For comparison, let $p_t>0$ be the density of a smooth
nondegenerate reference diffusion with even state variables. Writing
its reversed path in increasing reverse time $s$, its drift is
\begin{equation}\label{eq:pqt-reverse-drift}
 b_i^{\rm rev}(s,x)=-b_i(T-s,x)+
      \sum_j\partial_j a_{ij}(T-s,x)
      +\sum_j a_{ij}(T-s,x)\partial_j\log p_{T-s}(x).
\end{equation}
This follows from the forward and backward transition densities; it
requires the density, regularity and time-reversal assumptions used in
that construction. With spatially constant $a$, its divergence term
vanishes. Writing an equation with a decreasing forward-time parameter
instead changes the displayed drift convention, which must be stated.
Odd variables and a physical time-reversal involution require the
parity-aware construction of Paper I.

Equations~\eqref{eq:pqt-doob-drift} and
\eqref{eq:pqt-reverse-drift} solve different problems. The former
optimizes a specified relative-entropy control cost; the latter describes
the reverse of a specified diffusion law. The logarithmic HJB
linearization also requires the particular relation between the control
metric and the diffusion matrix in \eqref{eq:pqt-control-problem}.
General coupled residual costs, density-dependent metrics, constrained
controls or exponential running penalties do not automatically satisfy
it. A shared logarithmic-gradient formula therefore does not establish
a general isomorphism between a physical HJB problem and a learned
score model.

\subsection{Reconstruction and Bell locality retain their own conditions}

For the finite reversible generator of
Appendix~\ref{app:ptq-quantum-correlations}, the nonpositive
self-adjoint realization in $L^2(\pi)$ yields a positive transfer
operator. Its auxiliary Hamiltonian still requires a physical time and
energy calibration. Relativistic reconstruction uses an entire family
of Euclidean correlation distributions, with the covariance, symmetry,
reflection positivity and growth or regularity assumptions of a stated
reconstruction theorem. A shorthand condition such as a finite field
norm is inadequate for distribution-valued fields. Clustering adds
information about the vacuum and long-distance independence; it does
not replace reflection positivity.

These requirements are developed in the main reconstruction sections
and the finite obstruction of
Appendix~\ref{app:oqc-observable-constraints}. They should be checked
for the proposed physical correlation family. Positivity of $h$ or a
classical path density is a different positivity statement. Likewise,
if the final measurement probabilities admit a positive common hidden
law with measurement independence and Bell-local responses, the CHSH
proof in Section~\ref{sec:classical} still applies. A complex auxiliary
representation cannot change that conclusion while leaving those
probabilistic assumptions unchanged.

\section{Finite transfer reconstruction and the obstruction from stationary currents}
\label{app:fqr-finite-reconstruction}

The interacting construction in Appendix~\ref{app:interacting-gibbs}
already supplies a positive Hamiltonian and an explicit two-spin quantum
extension. The next question is which part of that construction is fixed
by a classical generator and which part changes when the mother dynamics
has a stationary irreversible current. This appendix gives a complete
finite classification, identifies the observable algebra generated by the
transfer dynamics, and quantifies the information lost by replacing an
irreversible process with a reversible one. The reconstruction is in
the declared auxiliary time and configuration basis.

\subsection{The forward and inverse finite constructions}

Let $L$ be the backward generator of an irreducible continuous-time
Markov chain on $\{1,\ldots,d\}$:
$L_{ij}=q_{ij}\geq0$ for $i\ne j$ and
$L_{ii}=-\sum_{j\ne i}q_{ij}$. Its unique stationary distribution
$\pi$ is strictly positive. Write
\begin{equation}\label{eq:fqr-amplitude-map}
 g_i=\sqrt{\pi_i},\qquad D_g=\operatorname{diag}(g_i),\qquad
 H=-\hbar D_gLD_g^{-1}.
\end{equation}
The constant $\hbar>0$ is a supplied energy--time conversion. The
map $f\mapsto D_gf$ is unitary from $L^2(\pi)$ to $\CC^d$.
The matrix $H$ is a physical Hamiltonian only after the auxiliary time
and the configuration basis have the required physical interpretation.

\begin{theorem}[Finite positive-amplitude correspondence]
\label{thm:fqr-correspondence}
If $\pi_iq_{ij}=\pi_jq_{ji}$, then $H$ is real symmetric,
nonnegative, has nonpositive off-diagonal entries and has the unique
normalized zero eigenvector $g>0$. Conversely, let $K$ be a real
symmetric matrix with nonpositive off-diagonal entries whose nonzero
off-diagonal graph is connected. Let $E_0$ be its least eigenvalue.
There is a unique normalized strictly positive ground vector $g$.
The formula
\begin{equation}\label{eq:fqr-inverse-generator}
 L=-\hbar^{-1}D_g^{-1}(K-E_0I)D_g
\end{equation}
defines an irreducible reversible Markov generator with stationary law
$\pi_i=g_i^2$. The two constructions are inverse after fixing the
zero of energy, the time conversion and the configuration basis.
\end{theorem}

\begin{proof}
Detailed balance makes $D_gLD_g^{-1}$ symmetric. For any complex
vector $f$, stationarity and balance give
\begin{equation}\label{eq:fqr-dirichlet-form}
 -\langle f,Lf\rangle_\pi
 =\frac12\sum_{i,j}\pi_iq_{ij}|f_j-f_i|^2\geq0.
\end{equation}
Connectedness implies that the right-hand side vanishes only for
constants. Unitary conjugation proves the forward assertions, including
$Hg=0$ and the simple ground eigenvalue.

For the inverse statement, minimize the Rayleigh quotient of $K$ on
real unit vectors. Replacing a minimizer by its componentwise absolute
value cannot increase the quotient because every off-diagonal entry is
nonpositive. Thus a nonnegative ground vector exists. If one component
were zero, its eigenvalue equation would force every neighboring
component connected by a strictly negative entry to vanish. Connectivity
would then make the whole vector zero. Hence the vector is strictly
positive. Formula~\eqref{eq:fqr-inverse-generator} has nonnegative
off-diagonal entries and zero row sums because $(K-E_0I)g=0$.
Furthermore
\[
 \pi_iL_{ij}=-\hbar^{-1}g_iK_{ij}g_j=\pi_jL_{ji}.
\]
The forward Dirichlet argument now proves simplicity of the ground
state and uniqueness of the positive normalized vector. Substituting
the inverse formula into \eqref{eq:fqr-amplitude-map} recovers
$K-E_0I$, while starting from $L$ recovers its original rates.
\end{proof}

A Hamiltonian with these off-diagonal signs is often called
\emph{stoquastic in the specified basis}. The basis qualification is
essential: this is a classification of a particular positive Markov
representation, not of all quantum Hamiltonians in arbitrary bases.
A positive off-diagonal entry cannot become a nonnegative transition
rate under multiplication by a positive diagonal ground vector. Complex
entries require an additional representation and do not define real
Markov rates by \eqref{eq:fqr-inverse-generator}.

This correspondence, an established finite form of the stochastic to
quantum construction \cite{Henley2004}, is exact but does not select
a unique dynamics from $\pi$. Fix a connected undirected edge set
$E$. Every reversible generator on that support is specified by positive
conductances $w_{ij}=w_{ji}$:
\begin{equation}\label{eq:fqr-conductance-freedom}
 q_{ij}=w_{ij}/\pi_i,\qquad \{i,j\}\in E.
\end{equation}
Thus a fixed ground amplitude allows $|E|$ independent rate parameters.
Fixing the total stationary activity
$\sum_i\pi_i\sum_{j\ne i}q_{ij}=2\sum_{\{i,j\}\in E}w_{ij}$
removes one scale and leaves $|E|-1$ parameters locally in the positive
cone. Additional symmetries, microscopic equations or calibrated dynamics
must supply any further selection. The same invariant probability can
therefore accompany different excitation spectra.

\subsection{The reflection quotient and its observable algebra}

Let $X_t$, $t\in\R$, be the stationary reversible chain and let
$\vartheta$ reverse the times. For square-integrable functions of
finitely many nonnegative-time observations, define the sesquilinear form
\begin{equation}\label{eq:fqr-reflection-form}
 (F,G)_{\rm ref}=\mathbb E[\overline{F\circ\vartheta}G],
 \qquad IF(i)=\mathbb E[F\mid X_0=i].
\end{equation}
The Markov property separates past and future conditional on $X_0$;
detailed balance identifies their reflected conditional laws. Hence
\begin{equation}\label{eq:fqr-quotient-isometry}
 (F,G)_{\rm ref}=\langle IF,IG\rangle_\pi.
\end{equation}
The null space is exactly $\ker I$. Every vector in $L^2(\pi)$
is obtained by taking $F=f(X_0)$, so quotienting by null vectors
gives precisely $L^2(\pi)$, with no additional states hidden in its
completion. If observations are restricted to strictly positive times,
$I[f(X_t)]=e^{tL}f$ is still onto in finite dimension because the
matrix exponential is invertible.

Shifting all observations in $F$ forward by $s\geq0$ gives
$I(\tau_sF)=e^{sL}IF$. Consequently the quotient's time-translation
operator is the positive self-adjoint contraction $e^{sL}$, and the
amplitude representation gives
\begin{equation}\label{eq:fqr-transfer}
 e^{-sH/\hbar}=D_ge^{sL}D_g^{-1}.
\end{equation}
For multiplication observables $M_{f_j}$ at ordered times
$t_0<\cdots<t_n$, direct expansion of transition probabilities yields
\begin{equation}\label{eq:fqr-correlation-reconstruction}
 \mathbb E\prod_{j=0}^nf_j(X_{t_j})
 =\langle g,M_{f_0}e^{-(t_1-t_0)H/\hbar}
 M_{f_1}\cdots e^{-(t_n-t_{n-1})H/\hbar}M_{f_n}g\rangle.
\end{equation}
These equations reconstruct the finite Euclidean correlation family
of the specified process. Spectral calculus also defines the unitary
group $e^{-itH/\hbar}$ on this finite Hilbert space.

The dynamical algebra can be characterized rather than merely named.
Let $E_i=|i\rangle\langle i|$ be the configuration projectors.
The unital complex $*$-algebra generated by all $E_i$ and $H$ is
\begin{equation}\label{eq:fqr-full-algebra}
 \operatorname{alg}^*\{E_1,\ldots,E_d,H\}=M_d(\CC).
\end{equation}
Indeed, on every edge with $H_{ij}\ne0$,
$E_iHE_j=H_{ij}|i\rangle\langle j|$ supplies a matrix unit.
Multiplying matrix units along a connected path supplies every
$|i\rangle\langle j|$. These units span $M_d(\CC)$, proving
the equality. The vector $g$ defines a positive normalized state
$\omega(A)=\langle g,Ag\rangle$ on this algebra.

The mathematical extension has an operational qualification. Classical
configuration observations use only the commuting $E_i$. Interpreting
the full dynamical algebra as measurable requires a preparation and
instrument interface. Its tensor factorization into separated parties
is also additional physical information. Once such quantum instruments
are supplied, $\omega(P)$ is a consistent projector probability and
the earlier two-spin Bell calculation applies. It does not assign
simultaneous classical outcomes to every noncommuting setting.

\subsection{Ordinary reflection positivity detects detailed balance}

The reversible assumption cannot be removed while keeping the same
ordinary time reflection and the same complete configuration algebra.
For an arbitrary finite stationary chain, let $L^\dagger$ denote
the adjoint in $L^2(\pi)$:
\begin{equation}\label{eq:fqr-adjoint-generator}
 L^\dagger_{ij}=\pi_jq_{ji}/\pi_i\quad(i\ne j),
 \qquad L^\dagger_{ii}=L_{ii}.
\end{equation}
The diagonal identity uses stationarity. It makes $L^\dagger$ a
Markov generator with the same invariant law.

\begin{proposition}[A finite reversibility criterion]
\label{prop:fqr-reflection-equivalence}
For all-even state variables and ordinary time reflection, the following
are equivalent: detailed balance; self-adjointness of
$-\hbar D_gLD_g^{-1}$; and reflection positivity for every complex
finite future functional. In fact, necessity already follows from
\begin{equation}\label{eq:fqr-one-time-necessity}
 \mathbb E[\overline{f(X_{-t})}f(X_t)]
       =\langle f,e^{2tL}f\rangle_\pi\geq0
 \quad\text{for every }f\in\CC^d\text{ and every }t>0.
\end{equation}
\end{proposition}

\begin{proof}
Detailed balance gives the reflection factorization already proved.
Self-adjointness of the amplitude matrix is equivalent, entry by entry,
to $\pi_iq_{ij}=\pi_jq_{ji}$. If the quadratic form in
\eqref{eq:fqr-one-time-necessity} is real and nonnegative for all
complex $f$, polarization makes $e^{2tL}$ a self-adjoint positive
operator in $L^2(\pi)$. Differentiating at $t=0$ gives
$L=L^\dagger$, hence detailed balance. A stationary two-time
correlation gives the displayed quadratic form without any reversibility
assumption, so this necessity does not assume its conclusion.
\end{proof}

The statement concerns this direct closed-Hamiltonian reconstruction.
It does not prohibit irreversible open quantum dynamics, quantum
reservoirs, a larger reversible dilation or reflection rules with
specified odd variables and reversed external fields. Those alternatives
change the construction and require their own correlation and instrument
conditions. A real nonnegative spectrum of a non-self-adjoint matrix
alone does not establish reflection positivity.

\subsection{Entropy production quantifies the matrix obstruction}

Suppose each allowed transition has an allowed reverse transition.
Define directed stationary fluxes and their antisymmetric difference by
\begin{equation}\label{eq:fqr-fluxes}
 c_{ij}=\pi_iq_{ij},\qquad j_{ij}=c_{ij}-c_{ji}.
\end{equation}
For stationary path reversal with all states even, the relative-entropy
rate is
\begin{equation}\label{eq:fqr-entropy-rate}
 \dot\Sigma=\sum_{i<j}j_{ij}\log(c_{ij}/c_{ji})\geq0.
\end{equation}
This follows by summing the log forward-to-reverse jump likelihood over
jumps. The escape-rate terms cancel because the stationary reverse has
the same diagonal generator entries; the common initial law contributes
no initial relative entropy. Missing reverse transitions make the rate
infinite when they carry positive stationary flux.

For positive $x,y$,
$(x-y)\log(x/y)\geq2(x-y)^2/(x+y)$. To see this for $x\geq y$,
put $r=x/y\geq1$ and differentiate
$\log r-2(r-1)/(r+1)$; its derivative is
$(r-1)^2/[r(r+1)^2]\geq0$. Interchange $x,y$ for the other case.
As a result,
\begin{equation}\label{eq:fqr-current-bound}
 \dot\Sigma\geq2\sum_{i<j}\frac{j_{ij}^2}{c_{ij}+c_{ji}}.
\end{equation}
Absent edges contribute zero. The amplitude matrix has the exact defect
\begin{equation}\label{eq:fqr-hamiltonian-defect}
 (H-H^*)_{ij}=-\hbar\frac{j_{ij}}{\sqrt{\pi_i\pi_j}}.
\end{equation}
Thus the weighted defect satisfies
\begin{equation}\label{eq:fqr-weighted-defect}
 2\sum_{i<j}\frac{\pi_i\pi_j|(H-H^*)_{ij}|^2}
                         {c_{ij}+c_{ji}}
       \leq\hbar^2\dot\Sigma.
\end{equation}
In particular, the defect vanishes exactly when every stationary edge
current vanishes. If
$B_*:=\max_{i<j}(c_{ij}+c_{ji})/(\pi_i\pi_j)$ over present
edges, then also
\begin{equation}\label{eq:fqr-frobenius-defect}
 \|H-H^*\|_{\rm F}^2\leq\hbar^2 B_*\dot\Sigma.
\end{equation}
The factor of two in the Frobenius norm comes from the two directed
matrix entries per edge. Small entropy production controls this defect
only together with the stated flux and probability bounds. No uniform
regulator-independent estimate follows if $B_*$ diverges on refinement.

\subsection{The nearest reversible generator changes the dynamics}

Define the symmetric and antisymmetric parts in $L^2(\pi)$ by
\begin{equation}\label{eq:fqr-reversible-projection}
 L_s=\tfrac12(L+L^\dagger),\qquad
 A=\tfrac12(L-L^\dagger).
\end{equation}
The off-diagonal rates of $L_s$ are nonnegative; it has zero row sums,
invariant law $\pi$ and detailed balance. It preserves each edge's
total stationary traffic while setting its current to zero. Its
amplitude Hamiltonian is $(H+H^*)/2$ and is nonnegative.

For the norm
$\|B\|_{{\rm F},\pi}=\|D_gBD_g^{-1}\|_{\rm F}$,
$L_s$ is the unique nearest generator among reversible generators with
the same $\pi$. If $K$ is any such generator, orthogonality of real
symmetric and skew-symmetric matrices gives
\begin{equation}\label{eq:fqr-projection-distance}
 \|L-K\|_{{\rm F},\pi}^2
 =\|A\|_{{\rm F},\pi}^2+\|L_s-K\|_{{\rm F},\pi}^2.
\end{equation}
The symmetric projection is itself admissible, so equality at the
minimum occurs only for $K=L_s$. This metric projection is not
asserted to minimize every path divergence or the full mother cost.

Both Markov semigroups are contractions in $L^2(\pi)$: Jensen's
inequality gives $|P_tf|^2\leq P_t|f|^2$, and stationarity allows
integration against $\pi$. Duhamel's identity therefore gives the
explicit dynamical error
\begin{equation}\label{eq:fqr-semigroup-distance}
 \|e^{tL}-e^{tL_s}\|_{2,\pi}
 \leq\min\{2,t\|A\|_{2,\pi}\}
 \leq\min\{2,\tfrac12t\sqrt{B_*\dot\Sigma}\}.
\end{equation}
The last inequality uses
$\|A\|_{2,\pi}=\|H-H^*\|_{\rm op}/(2\hbar)$ and
\eqref{eq:fqr-frobenius-defect}. For observables $f,g$, multiplying
the bound by $\|f\|_{L^2(\pi)}\|g\|_{L^2(\pi)}$ bounds
the difference of their two-time correlations. A replacement by $L_s$
thus has a quantifiable cost in dynamics even though every equal-time
configuration probability is unchanged.

\subsection{A stationary three-state obstruction}

On the directed three-cycle let clockwise and counterclockwise rates be
$p,q>0$. The invariant law is uniform, and Fourier vectors give
\begin{equation}\label{eq:fqr-cycle-spectrum}
 \operatorname{spec}L=
 \{0,-\tfrac32(p+q)\pm\tfrac{\mathrm i\sqrt3}{2}(p-q)\},
 \qquad \dot\Sigma=(p-q)\log(p/q).
\end{equation}
For $f_j=e^{2\pi\mathrm i j/3}$, $\|f\|_{L^2(\pi)}=1$ and
\begin{equation}\label{eq:fqr-cycle-reflection}
 \langle f,e^{2tL}f\rangle_\pi
   =e^{-3(p+q)t+\mathrm i\sqrt3(p-q)t}.
\end{equation}
For unequal rates this is generally nonreal. Even a real observable can
give a negative reflection form: take
$f_j=\sqrt2\cos(2\pi j/3)$ and
$t_*={\pi}/({\sqrt3|p-q|})$. Then
\begin{equation}\label{eq:fqr-negative-real-form}
 \langle f,e^{2t_*L}f\rangle_\pi
 =-\exp\left[-\sqrt3\pi\frac{p+q}{|p-q|}\right]<0.
\end{equation}
The nearest reversible chain has both directional rates $(p+q)/2$.
Its Hamiltonian has energies $0,3\hbar(p+q)/2,3\hbar(p+q)/2$.
It has removed the original stationary current rather than reconstructed
that current as a self-adjoint closed quantum evolution.

For $p=2$, $q=0.2$, in declared inverse-time units and $\hbar=1$,
$\dot\Sigma=4.14465317$ and
$\|H-H^*\|_{\rm F}=4.40908154$.
At $t_*=1.00766631$ the real reflection form is $-0.00129325$.
Direct matrix exponentiation reproduces the reflection formulas to
$1.26\times10^{-14}$ and respects the semigroup bound.

Figure~\ref{fig:fqr-cycle-obstruction} compares the reflection forms of the directed three-state chain and its reversible approximation.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.97\linewidth]{irreversible_reconstruction_obstruction.pdf}
 \caption{A declared three-state stationary chain. The complex reflection
 form of the irreversible generator fails positivity, while its nearest
 reversible generator gives a positive form. The second panel compares
 the exact difference of the two semigroups with the proved operator-norm
 bound. The matrices and curves are synthetic finite constructions.}
 \label{fig:fqr-cycle-obstruction}
\end{figure}

\subsection{An interacting equilibrium with independently variable circulation}

The two-spin construction already provides entanglement and Bell
correlations for its declared quantum extension. One can now hold its
entire interacting Gibbs law fixed while adding an irreversible current.
Order the states along the single-spin-flip cycle
$(++),(+-),(--),(-+)$. For the earlier $\beta$ and rate $\gamma$,
the equilibrium edge flux is
\begin{equation}\label{eq:fqr-spin-edge-flux}
 w=\frac{\gamma}{8\cosh^2\beta}.
\end{equation}
This normalization follows by multiplying
$e^{\beta st}/(4\cosh\beta)$ by
$\gamma/(1+e^{2\beta st})$; both hyperbolic-cosine factors are
required. For $|\delta|<1$, set clockwise and counterclockwise
fluxes to $w(1+\delta)$ and $w(1-\delta)$ and divide the outgoing
flux by the corresponding $\pi_i$ to obtain transition rates.
Each state has total incoming and outgoing flux $2w$, so $\pi$
is stationary for every $\delta$. Moreover $L_s=L_0$ for every
$\delta$, whereas
\begin{equation}\label{eq:fqr-spin-entropy}
 \dot\Sigma_\delta=8w\delta\log\frac{1+\delta}{1-\delta}.
\end{equation}
This is positive for every nonzero $\delta$.

The amplitude matrix has spectrum, in units $\hbar=1$,
\begin{equation}\label{eq:fqr-spin-circulation-spectrum}
 \left\{0,2\gamma,
 \gamma\left[1\pm\sqrt{\tanh^2\beta-
                          \delta^2\operatorname{sech}^2\beta}\right]
 \right\}.
\end{equation}
To verify the formula, use vectors that are unchanged or sign-reversed
under a shift by two cycle sites. The first subspace gives eigenvalues
$0$ and $2\gamma$. On the second, the generator is
$\begin{psmallmatrix}-a&a\delta\\-b\delta&-b\end{psmallmatrix}$,
where $a=\gamma(1-\tanh\beta)$ and
$b=\gamma(1+\tanh\beta)$. Its characteristic polynomial gives
\eqref{eq:fqr-spin-circulation-spectrum}. The square root can be
real at nonzero current. Thus reality and nonnegativity of eigenvalues
alone do not repair the non-self-adjointness or reflection failure.

For $\beta=0.8$, $\gamma=1.3$ and $\delta=0.5$,
$w=0.09084646$, $\dot\Sigma_\delta=0.39922017$ and
$\|H-H^*\|_{\rm F}=1.37462957$. The state law, reversible
Hamiltonian and its previously derived extended-quantum value
$S_{\rm max}=2.40078723$ do not change with $\delta$.
The last value belongs to the quantum model with the specified
noncommuting instruments. It cannot identify the stationary circulation
discarded when $L_\delta$ is replaced by $L_0$.

Across 91 circulation values in $[0,0.9]$, direct finite matrices agree
with the spectrum formula to $8.0\times10^{-15}$; stationarity and
the reversible projection hold to $4.45\times10^{-16}$, and the
projection-distance identity to $5.56\times10^{-16}$.
The generated observable algebras have complex dimensions 9 for the
three-state example and 16 for the connected two-spin example, as
predicted by \eqref{eq:fqr-full-algebra}. A separate inverse example
reconstructs a three-state generator from a prescribed symmetric
nonpositive-off-diagonal matrix to $1.12\times10^{-16}$.

Figure~\ref{fig:fqr-interacting-currents} shows how changing the stationary current affects entropy production at fixed equilibrium.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.97\linewidth]{same_gibbs_different_currents.pdf}
 \caption{The same interacting Gibbs law supports different stationary
 currents. Entropy production obeys the derived quadratic current bound.
 The amplitude transform becomes nonsymmetric, while its reversible
 projection is independent of the circulation parameter. These finite
 matrix calculations distinguish equilibrium reconstruction from retention
 of the original nonequilibrium dynamics.}
 \label{fig:fqr-interacting-currents}
\end{figure}

The finite correspondence, quotient construction and algebra calculation
give an explicit route to a complete finite auxiliary quantum model in
the stated class. They also identify why a general irreversible mother
generator cannot be promoted by the same unmodified transform. Preserving
its currents requires a different physical construction, for example a
specified open-system model with a larger environment. Physical time,
local spacetime observables, fermionic and gravitational constraints,
and a four-dimensional interacting limit remain additional requirements.
The completed finite calculations do not supply those identifications.

\subsection{Recovering a finite quantum preparation from emitted degrees of freedom}
\label{sec:reference-finite-channel}

The time translations in Theorem~\ref{thm:conditional-os} act on the
reconstructed Hilbert space. An observer who collects only radiation
has access to a smaller set of observables. To turn recovery into a
precise question, fix a finite space $C$ of dimension $d$ for the
prepared states. Let $R$ contain the accessible degrees of freedom and
let $B$ contain the rest, including any purification of a mixed bath.
Assume that a microscopic model supplies an isometry
$V:C\longrightarrow R\otimes B$. This finite factorization is a
physical input when there are gravitational constraints.

Prepare $C$ in a maximally entangled state with a reference $Q$ of
dimension $d$. The reference stays outside the dynamics. For an
orthonormal basis of $C$, the joint output is
\[
 |\Psi\rangle_{QRB}
 =d^{-1/2}\sum_{i=1}^d |i\rangle_Q\,V|i\rangle_C .
\]
Tracing over $R$ gives the density matrix $\rho_{QB}$. Exact recovery
on every code state by a channel acting on $R$ is equivalent to
$\rho_{QB}=I_Q/d\otimes\rho_B$. In words, the inaccessible system
must have lost all correlations with the reference.

To verify sufficiency, diagonalize $\rho_B$ on its support, with
positive eigenvalues $\lambda_a$ and eigenvectors $|a\rangle_B$.
Expand $V|i\rangle=\sum_a\sqrt{\lambda_a}\,
|r_{ia}\rangle_R|a\rangle_B$. The matrix elements of the product
condition give
$\langle r_{jb}|r_{ia}\rangle=\delta_{ij}\delta_{ab}$.
An isometry on this occupied subspace sends $|r_{ia}\rangle$ to
$|i\rangle_{C'}|a\rangle_{R'}$. Tracing out $R'$ recovers every
matrix unit $|i\rangle\langle j|$, hence every input state.
Conversely, dilate any exact recovery channel to an isometry on $R$
with a fresh auxiliary system. After recovery the marginal on $QC'$
is the original pure entangled state. Purity forces it to factor from
the other systems. Tracing out the auxiliaries then gives the product
condition on $QB$, since a local trace-preserving recovery cannot
change that marginal.

This criterion identifies the missing step in applying quantum
reconstruction to black-hole radiation. One must specify which
radiation is collected, which degrees of freedom remain inaccessible,
and how the collapsing preparation reaches these systems. The exterior
energy spectrum supplies expectation values once that map is given.
The reference test probes the action of the map on its off-diagonal
matrix elements as well.

\section{Interacting observable response after a frozen calibration}
\label{app:sqo-interacting-response}

An equilibrium probability describes how often a configuration occurs.
A dynamical response asks what happens after a particular physical source
is applied. These questions can be linked, but only after the generator,
the clock, the observable and the source coupling have been specified.
The two-spin construction of Appendix~\ref{app:interacting-gibbs} permits
that link to be worked out completely. It yields a finite prediction from
one calibrated mode to another and a relation between a static quantum
response and two excitation frequencies. Neither calculation requires a
continuum limit.

The distinction from Appendix~\ref{app:fqr-finite-reconstruction} is
important. The latter classifies finite transfer reconstructions. Here we
fix one interacting branch and derive the response of specified detectors.
The distinction from Appendix~\ref{app:oqc-observable-constraints} is also
important: the detector and its source are now supplied explicitly, so
the remaining ambiguity can be assigned to the dynamics and preparation.

\subsection{Configuration, time and source conventions}

Use the state labels $(s,t)\in\{-1,1\}^2$ and the same interaction and
heat-bath rates as in \eqref{eq:ig-spin-gibbs}--\eqref{eq:ig-spin-rates}.
To keep the correlation parameter separate from either time variable,
write
\begin{equation}\label{eq:sqo-parameter}
 m_\beta=\tanh\beta,\qquad \beta=J/\theta,\qquad |m_\beta|<1,
 \qquad
 \pi_{s,t}=\frac{e^{\beta st}}{4\cosh\beta}.
\end{equation}
The condition $\beta\in\R$ is needed: at infinite coupling the positive
four-state law and irreducible generator degenerate.
The auxiliary Markov time is $\tau$. A separately declared constant
conversion $\xi>0$ relates it to the physical Euclidean time,
$t_{\rm E}=\xi\tau$. This is an identification of the branch, not a
consequence of stationarity. The physical Hamiltonian is
\begin{equation}\label{eq:sqo-physical-hamiltonian}
 H_{\rm ph}=\frac{\hbar}{\xi}H_{\rm spin}
 =\hbar\gamma_{\rm ph}
 \left[I-m_\beta Z_1Z_2
 -\frac{\operatorname{sech}\beta}{2}(X_1+X_2)\right],
 \qquad \gamma_{\rm ph}=\frac{\gamma}{\xi}.
\end{equation}
Here $H_{\rm spin}$ is the inverse-auxiliary-time operator of
\eqref{eq:ig-spin-transform}. The constant $\hbar$ converts frequency
to energy and is supplied by the physical realization. No value of
$\hbar$ is inferred from $\pi$. The detector labels are
$Z_1=Z\otimes I$ and $Z_2=I\otimes Z$, with outcomes $\pm1$.
Their physical source convention is
\begin{equation}\label{eq:sqo-source-convention}
 H_{\rm ph}(f)=H_{\rm ph}-f_1Z_1-f_2Z_2,
 \qquad [f_i]=\text{energy}.
\end{equation}
A different source normalization multiplies the response coefficients
and must be accounted for before comparing the relations below.

The quantum preparation used first is the pure ground state
$|\Omega_\beta\rangle$ in \eqref{eq:ig-spin-ground}. Its diagonal
configuration probabilities equal $\pi$. This does not make its
off-diagonal amplitudes classical measurement outcomes. The preparation
and the quantum instruments remain the additional physical interface
identified in Appendix~\ref{app:interacting-gibbs}.

Table~\ref{tab:sqo-dictionary} specifies the clock, preparation and readout needed to interpret each response.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{p{.28\linewidth}p{.30\linewidth}p{.31\linewidth}}
\toprule
Object & Supplied physical meaning & Consequence within the branch\\
\midrule
$\pi$ and configuration labels &
Two longitudinal outcomes and their common equilibrium &
$m_\beta=\langle st\rangle_\pi$\\
Single-flip generator $Q$ &
Specified local transitions and mobility symmetry &
Two longitudinal relaxation modes\\
$\xi$ and $\hbar$ &
Clock identification and energy--time standard &
$H_{\rm ph}=(\hbar/\xi)H_{\rm spin}$\\
$|\Omega_\beta\rangle$ &
Coherent ground preparation &
Ground-state ordered spectral weights\\
$Z_1,Z_2$ and $-f_iZ_i$ &
Detectors and independently normalized sources &
The susceptibility matrix $\chi_{ij}$\\
Separate temperature $T_{\rm Q}$ &
Quantum Gibbs preparation of $H_{\rm ph}$ &
Thermal spectral balance and modified response\\
\bottomrule
\end{tabular}
\caption{Observable dictionary for the finite interacting branch.
The last row defines a different preparation from the pure
Gibbs-amplitude state; $\theta$ does not determine $T_{\rm Q}$.}
\label{tab:sqo-dictionary}
\end{table}

\subsection{Why symmetry of the dynamics matters}

The equilibrium in \eqref{eq:sqo-parameter} is unchanged by exchanging
the two spins. That symmetry of a probability distribution does not
require their local mobilities to be equal. Consider the larger family
\begin{equation}\label{eq:sqo-two-mobility-rates}
 r_1(s,t)=\frac{\gamma_1}{2}(1-m_\beta st),\qquad
 r_2(s,t)=\frac{\gamma_2}{2}(1-m_\beta st),
 \qquad \gamma_1,\gamma_2>0.
\end{equation}
The first rate flips $s$, and the second flips $t$. Each edge still
satisfies detailed balance with $\pi$, for every pair of mobilities.
Let $\mathsf S f(s,t)=f(t,s)$ be the exchange operation.
Within this family,
\begin{equation}\label{eq:sqo-generator-symmetry}
 Q\mathsf S=\mathsf S Q
 \quad\Longleftrightarrow\quad
 \gamma_1=\gamma_2.
\end{equation}
To verify necessity, apply the equality to $f(s,t)=s$:
$Qs=-\gamma_1(s-m_\beta t)$ and
$Qt=-\gamma_2(t-m_\beta s)$. The function
$t-m_\beta s$ is nonzero at every configuration because $|m_\beta|<1$.
The commutation identity therefore forces $\gamma_1=\gamma_2$.
Conversely, equal rates interchange the two terms in the generator and
give the commutation identity directly.

Thus exchange symmetry of the complete dynamical law removes a relative
mobility parameter in this restricted branch. It leaves the common
scale $\gamma$ undetermined. Identical local bath couplings can motivate
this dynamical symmetry in a laboratory realization; whether it follows
from a projection of the master field model is an additional physical
question. Symmetry of the equilibrium density alone cannot replace it.

\subsection{Exact modes and a prediction without refitting}

Define commuting longitudinal mode observables by
\begin{equation}\label{eq:sqo-mode-observables}
 B_{\rm s}=\frac{Z_1+Z_2}{\sqrt2},\qquad
 B_{\rm a}=\frac{Z_1-Z_2}{\sqrt2}.
\end{equation}
Their classical counterparts are
$b_{\rm s}(s,t)=(s+t)/\sqrt2$ and
$b_{\rm a}(s,t)=(s-t)/\sqrt2$.
Their equilibrium means vanish. Equal mobilities give
\begin{align}
 Qb_{\rm s}&=-r_{\rm s}b_{\rm s},
 &r_{\rm s}&=\gamma(1-m_\beta),\nonumber\\
 Qb_{\rm a}&=-r_{\rm a}b_{\rm a},
 &r_{\rm a}&=\gamma(1+m_\beta),\nonumber\\
 \langle b_{\rm s}^2\rangle_\pi&=1+m_\beta,
 &\langle b_{\rm a}^2\rangle_\pi&=1-m_\beta,\qquad
 \langle b_{\rm s}b_{\rm a}\rangle_\pi=0.
 \label{eq:sqo-mode-generator}
\end{align}
For example, the rate of change of $s$ is the rate of its flip times
$-2s$, so $Qs=-\gamma(s-m_\beta t)$; adding and subtracting the two
spin equations gives the first two identities. The variances follow by
expanding $(s\pm t)^2/2$ and using $\langle st\rangle_\pi=m_\beta$.
The Markov semigroup now gives, for every $\tau\geq0$,
\begin{equation}\label{eq:sqo-mode-correlations}
 C_{\rm s}^{\rm cl}(\tau)
 =(1+m_\beta)e^{-r_{\rm s}\tau},\qquad
 C_{\rm a}^{\rm cl}(\tau)
 =(1-m_\beta)e^{-r_{\rm a}\tau}.
\end{equation}

Suppose an independent equilibrium sample fixes $m_\beta$, and a
symmetric-mode covariance $c_{\rm s}>0$ is measured at the declared
auxiliary lag $\tau_c>0$. On this branch the entire remaining scale is
fixed by
\begin{equation}\label{eq:sqo-frozen-estimator}
 r_{\rm s}=\frac1{\tau_c}\log\frac{1+m_\beta}{c_{\rm s}},
 \qquad
 \gamma=\frac{r_{\rm s}}{1-m_\beta},\qquad
 r_{\rm a}=\frac{1+m_\beta}{1-m_\beta}r_{\rm s}.
\end{equation}
The physical range is $0<c_{\rm s}<1+m_\beta$. Outside that range
the exact branch is inconsistent with the proposed calibration; a
noisy estimate must be treated with an uncertainty model rather than
silently replaced by an admissible value.
No antisymmetric data enter \eqref{eq:sqo-frozen-estimator}.
For a later antisymmetric test at lag $\tau_v$ the prediction is
\begin{equation}\label{eq:sqo-frozen-target}
 C_{\rm a}^{\rm pred}(\tau_v)=
 (1-m_\beta)
 \left(\frac{c_{\rm s}}{1+m_\beta}\right)^{
 \frac{1+m_\beta}{1-m_\beta}\frac{\tau_v}{\tau_c}}.
\end{equation}
This is a relation between different observables with the calibrated
parameters held fixed. It is stronger than separately fitting the two
decay curves. It is not a relation imposed by every reversible four-state
generator with the same equilibrium.

\subsection{From Euclidean mode weights to ordered quantum spectra}

Let $g$ be the vector with components $\sqrt{\pi_{s,t}}$. The
ground-state transform sends a normalized classical mode to
\begin{equation}\label{eq:sqo-mode-vectors}
 |u_{\rm s}\rangle
 =\frac{D_gb_{\rm s}}{\sqrt{1+m_\beta}},\qquad
 |u_{\rm a}\rangle
 =\frac{D_gb_{\rm a}}{\sqrt{1-m_\beta}}.
\end{equation}
These vectors are orthogonal to each other and to $g$. By
\eqref{eq:sqo-mode-generator},
they are eigenvectors of $H_{\rm ph}$ with frequencies
\begin{equation}\label{eq:sqo-mode-frequencies}
 \Omega_{\rm s}=\frac{r_{\rm s}}{\xi}
 =\gamma_{\rm ph}(1-m_\beta),\qquad
 \Omega_{\rm a}=\frac{r_{\rm a}}{\xi}
 =\gamma_{\rm ph}(1+m_\beta).
\end{equation}
The remaining excited vector is
$D_g(st-m_\beta)/\sqrt{1-m_\beta^2}$ and has frequency
$2\gamma_{\rm ph}=\Omega_{\rm s}+\Omega_{\rm a}$, since
$Q(st-m_\beta)=-2\gamma(st-m_\beta)$.
This provides a complete eigenbasis in the four-state model.

Acting on the ground vector with the longitudinal detectors gives
\begin{align}
 Z_1g&=\sqrt{W_{\rm s}}\,u_{\rm s}
      +\sqrt{W_{\rm a}}\,u_{\rm a},\nonumber\\
 Z_2g&=\sqrt{W_{\rm s}}\,u_{\rm s}
      -\sqrt{W_{\rm a}}\,u_{\rm a},\qquad
 W_{\rm s}=\frac{1+m_\beta}{2},\quad
 W_{\rm a}=\frac{1-m_\beta}{2}.
 \label{eq:sqo-detector-amplitudes}
\end{align}
The weights and their signs are thus determined from the interacting
ground state and the specified detectors, not assigned independently.
For real quantum time $t_{\rm ph}$,
the ordered longitudinal correlations are
\begin{align}
 C_{11}(t_{\rm ph})=C_{22}(t_{\rm ph})
 &=W_{\rm s}e^{-\mathrm i\Omega_{\rm s}t_{\rm ph}}
  +W_{\rm a}e^{-\mathrm i\Omega_{\rm a}t_{\rm ph}},\nonumber\\
 C_{12}(t_{\rm ph})=C_{21}(t_{\rm ph})
 &=W_{\rm s}e^{-\mathrm i\Omega_{\rm s}t_{\rm ph}}
  -W_{\rm a}e^{-\mathrm i\Omega_{\rm a}t_{\rm ph}}.
 \label{eq:sqo-ordered-correlations}
\end{align}
The corresponding Euclidean expressions replace each oscillating
factor by $e^{-\Omega t_{\rm E}}$. In finite dimension these
exponentials define an entire function of complex time. The analytic
continuation is therefore exact for the selected Hamiltonian and
observable; it does not identify physical time from a classical record.
In particular, the real classical lag correlation is not the retarded
quantum response.

With the Fourier convention of \eqref{eq:ptq-spectrum}, the ordered
spectral matrix is
\begin{equation}\label{eq:sqo-rank-one-spectrum}
\begin{split}
 S_{ZZ}(\omega)=2\pi\bigg[
 &W_{\rm s}\begin{pmatrix}1&1\\1&1\end{pmatrix}
   \delta(\omega-\Omega_{\rm s})\\
 +{}&W_{\rm a}\begin{pmatrix}1&-1\\-1&1\end{pmatrix}
   \delta(\omega-\Omega_{\rm a})\bigg].
\end{split}
\end{equation}
Each resolved line has a positive rank-one matrix residue. If $m_\beta=0$,
the frequencies coincide and their residues add to a rank-two residue;
one must not report two experimentally resolved lines in that case.
The source-independent frequency--weight relation is
\begin{equation}\label{eq:sqo-frequency-weight-lock}
 \boxed{\Omega_{\rm s}W_{\rm s}
       =\Omega_{\rm a}W_{\rm a}
       =\frac{\gamma_{\rm ph}}2(1-m_\beta^2).}
\end{equation}
It is a concrete joint constraint of the branch. Standard quantum
mechanics applied to \eqref{eq:sqo-physical-hamiltonian} gives exactly
the same result; it is not a claim that all other effective
descriptions are unable to reproduce the signal.

\subsection{Static response, a sum rule and a symmetry diagnostic}

The response to \eqref{eq:sqo-source-convention} is defined by
\begin{equation}\label{eq:sqo-retarded-response}
 \chi_{ij}(t_{\rm ph})
 =\frac{\mathrm i}{\hbar}\mathbf1_{\{t_{\rm ph}>0\}}
 \langle\Omega_\beta|
 [Z_i(t_{\rm ph}),Z_j]|\Omega_\beta\rangle .
\end{equation}
This sign corresponds to the perturbation $-f_jZ_j$.
Inserting the two mode vectors into the commutator gives
\begin{equation}\label{eq:sqo-susceptibility-frequency}
 \chi_{ZZ}(\omega)=
 \frac2\hbar\sum_{\nu={\rm s,a}}
 \frac{W_\nu\Omega_\nu}
      {\Omega_\nu^2-(\omega+\mathrm i0)^2}
 v_\nu v_\nu^{T},
 \qquad
 v_{\rm s}=\binom11,\quad v_{\rm a}=\binom1{-1}.
\end{equation}
For example, the ground-state ordered commutator of one mode is
$-2\mathrm iW_\nu\sin(\Omega_\nu t_{\rm ph})$; multiplication
by $\mathrm i/\hbar$ produces the positive
$2W_\nu\sin(\Omega_\nu t_{\rm ph})/\hbar$.
Its one-sided Fourier integral with positive convergence factor
is the displayed denominator.
At zero frequency,
\begin{equation}\label{eq:sqo-static-response}
 \chi_{ZZ}(0)=
 \frac{2}{\hbar\gamma_{\rm ph}(1-m_\beta^2)}
 \begin{pmatrix}
 1+m_\beta^2&2m_\beta\\
 2m_\beta&1+m_\beta^2
 \end{pmatrix}.
\end{equation}
The matrix is positive definite for $|m_\beta|<1$.
The same formula follows by differentiating the ground-state
expectation of $Z_i$ in $H_{\rm ph}-f_jZ_j$:
ordinary finite nondegenerate perturbation theory gives
$2\sum_{n>0}\langle g|Z_i|n\rangle\langle n|Z_j|g\rangle/E_n$.
This independent expression also fixes the units of $\chi$ as inverse
energy.

The equal-time and first-moment sum rules of the $Z_1$ detector are
\begin{align}
 \int\frac{\dd\omega}{2\pi}S_{11}(\omega)&=1,\nonumber\\
 \mu_1:=\int\frac{\dd\omega}{2\pi}\omega S_{11}(\omega)
 &=\gamma_{\rm ph}(1-m_\beta^2)
 =\frac{\langle[Z_1,[H_{\rm ph},Z_1]]\rangle}{2\hbar}.
 \label{eq:sqo-detector-sum-rules}
\end{align}
To prove the double-commutator equality, use $H_{\rm ph}g=0$ and
expand $[Z_1,[H_{\rm ph},Z_1]]
=2Z_1H_{\rm ph}Z_1-Z_1^2H_{\rm ph}-H_{\rm ph}Z_1^2$.
Only the first term survives in the ground expectation, giving the
weighted excitation frequencies in \eqref{eq:sqo-detector-amplitudes}.
Consequently
\begin{equation}\label{eq:sqo-scalar-sum-lock}
 \chi_{11}(0)\mu_1=\frac{2(1+m_\beta^2)}{\hbar}.
\end{equation}
This product has units of inverse action, as it must.

A further relation removes the interaction strength completely:
\begin{equation}\label{eq:sqo-response-determinant-lock}
 \boxed{
 \hbar^2\det\chi_{ZZ}(0)
       (\Omega_{\rm s}+\Omega_{\rm a})^2=16.}
\end{equation}
Indeed, the determinant of the matrix in
\eqref{eq:sqo-static-response} is
$(1+m_\beta^2)^2-4m_\beta^2=(1-m_\beta^2)^2$.
Thus $\det\chi_{ZZ}(0)=4/(\hbar\gamma_{\rm ph})^2$;
multiplication by $(2\gamma_{\rm ph})^2$ proves the formula.
Neither $m_\beta$ nor the auxiliary clock conversion occurs in this
dimensionless target. The physical detector and energy-normalized source
conventions still do.

The relation can be extended to expose its dynamical assumption.
For \eqref{eq:sqo-two-mobility-rates}, the odd block in the normalized
aligned and anti-aligned antisymmetric basis is
\begin{equation}\label{eq:sqo-unequal-odd-block}
 H_{\rm odd}=\frac{\hbar}{2\xi}
 \begin{pmatrix}
 (\gamma_1+\gamma_2)(1-m_\beta)&
 (\gamma_1-\gamma_2)\sqrt{1-m_\beta^2}\\
 (\gamma_1-\gamma_2)\sqrt{1-m_\beta^2}&
 (\gamma_1+\gamma_2)(1+m_\beta)
 \end{pmatrix}.
\end{equation}
The sign of its off-diagonal entries follows from the stated
anti-aligned vector $(|+-\rangle-|-+\rangle)/\sqrt2$.
Its two frequencies, counted with multiplicity, satisfy
\begin{equation}\label{eq:sqo-unequal-frequency-sum}
 \Omega_1+\Omega_2=\frac{\gamma_1+\gamma_2}{\xi},
 \qquad
 \det H_{\rm odd}=
 \frac{\hbar^2}{\xi^2}\gamma_1\gamma_2(1-m_\beta^2)>0.
\end{equation}
Let $T$ have columns $Z_1g,Z_2g$ expressed in this odd basis. Then
\[
 T=\begin{pmatrix}
 \sqrt{W_{\rm s}}&\sqrt{W_{\rm s}}\\
 \sqrt{W_{\rm a}}&-\sqrt{W_{\rm a}}
 \end{pmatrix},\qquad
 (\det T)^2=1-m_\beta^2,\qquad
 \chi_{ZZ}(0)=2T^{T}H_{\rm odd}^{-1}T.
\]
Taking determinants yields the following exact criterion.

\begin{proposition}[A response--spectrum test of exchange symmetry]
\label{prop:sqo-response-symmetry}
For finite $\beta$, positive mobilities, the pure amplitude ground
preparation and the sources \eqref{eq:sqo-source-convention},
\begin{equation}\label{eq:sqo-symmetry-diagnostic}
 \mathcal D_{\rm resp}:=
 \frac{\hbar^2}{16}\det\chi_{ZZ}(0)(\Omega_1+\Omega_2)^2
 =\frac{(\gamma_1+\gamma_2)^2}{4\gamma_1\gamma_2}
 \geq1.
\end{equation}
Equality holds precisely when the generator is exchange symmetric.
\end{proposition}

\begin{proof}
The preceding determinant calculation gives
$\det\chi_{ZZ}(0)=4\xi^2/(\hbar^2\gamma_1\gamma_2)$.
Substitution of \eqref{eq:sqo-unequal-frequency-sum} gives the equality.
The inequality and its equality condition follow from
$(\gamma_1-\gamma_2)^2\geq0$, together with
\eqref{eq:sqo-generator-symmetry}.
\end{proof}

This test joins two different experiments: longitudinal static source
response and excitation spectroscopy. It restricts the dynamically
exchange-symmetric branch even when the equilibrium probabilities alone
cannot distinguish mobilities. Preparation error, detector calibration
and source-normalization error must be propagated into the measured
diagnostic. Other quantum Hamiltonians or effective models can satisfy
the same relation; agreement does not identify a unique microscopic
origin.

\subsection{Sensitivity and calibration tolerance of the response test}

The diagnostic has a definite, rather than arbitrary, near-symmetry
signal. If $\gamma_1/\gamma_2=1+\varepsilon$ with
$\varepsilon>-1$, then
\begin{equation}\label{eq:sqo-small-asymmetry}
 \mathcal D_{\rm resp}-1
 =\frac{\varepsilon^2}{4(1+\varepsilon)}
 =\frac{\varepsilon^2}{4}+O(\varepsilon^3).
\end{equation}
Its first derivative vanishes at exact exchange symmetry. Thus the
determinant is a quadratic test of small relative mobility asymmetry.
Individual longitudinal spectra can have additional linear sensitivity,
but the parameter-eliminating determinant cannot be advertised as a
linear amplifier.

There is a direct deterministic tolerance for measured response and
frequency errors. Let $\chi$ denote the exact positive ground-state
matrix and $s_\Omega=\Omega_1+\Omega_2>0$. Suppose the independently
bounded errors satisfy
$\|\widehat\chi-\chi\|_{\rm op}\leq\epsilon_\chi$ and
$|\widehat s_\Omega-s_\Omega|\leq\epsilon_\Omega$,
with $\hbar$ held to its declared standard. For a $2\times2$ matrix,
\[
 \det(\chi+E)-\det\chi
 =\operatorname{Tr}(\operatorname{adj}\chi\,E)+\det E.
\]
Since $\|\operatorname{adj}\chi\|_{\rm op}=\|\chi\|_{\rm op}$ for a
positive $2\times2$ matrix, its determinant error is at most
$2\|\chi\|_{\rm op}\epsilon_\chi+\epsilon_\chi^2$.
Multiplying by the measured frequency sum and adding its error gives
\begin{equation}\label{eq:sqo-diagnostic-error}
\begin{split}
 |\widehat{\mathcal D}_{\rm resp}-\mathcal D_{\rm resp}|
 \leq\frac{\hbar^2}{16}\big[&
 (2\|\chi\|_{\rm op}\epsilon_\chi+\epsilon_\chi^2)
                  (s_\Omega+\epsilon_\Omega)^2\\
 &+\det\chi(2s_\Omega\epsilon_\Omega+\epsilon_\Omega^2)\big].
\end{split}
\end{equation}
This bound concerns fixed physical source and detector units. Their
uncertainty, a changed quantum preparation, or an uncertainty in the
energy standard must be included separately; none is corrected by
having a very accurate auxiliary Markov trajectory.

\subsection{A distinct quantum thermal preparation}

For a quantum Gibbs preparation, define
$\beta_{\rm Q}=(k_{\rm B}T_{\rm Q})^{-1}$ and
$\rho_{\rm Q}=Z_{\rm Q}^{-1}e^{-\beta_{\rm Q}H_{\rm ph}}$.
This is not the pure ground preparation used above.
For the equal-mobility branch the four energies give
\begin{equation}\label{eq:sqo-quantum-partition}
 Z_{\rm Q}=
 (1+e^{-\beta_{\rm Q}\hbar\Omega_{\rm s}})
 (1+e^{-\beta_{\rm Q}\hbar\Omega_{\rm a}}).
\end{equation}
Writing
$n_\nu=(1+e^{\beta_{\rm Q}\hbar\Omega_\nu})^{-1}$, the
$Z_1$ ordered spectrum is
\begin{equation}\label{eq:sqo-thermal-spectrum}
 S_{11}^{\rm Q}(\omega)=
 2\pi\sum_{\nu={\rm s,a}}W_\nu
 \bigl[(1-n_\nu)\delta(\omega-\Omega_\nu)
       +n_\nu\delta(\omega+\Omega_\nu)\bigr].
\end{equation}
The positive and negative line weights obey
$n_\nu/(1-n_\nu)=e^{-\beta_{\rm Q}\hbar\Omega_\nu}$.
This is the ordered spectral detailed-balance condition; a real classical
scalar covariance instead has an even two-sided power spectrum.
For a direct derivation of the weights, the ground-to-symmetric
transition has strength $W_{\rm s}$, and the antisymmetric-to-highest
transition has the same gap and strength. Their combined positive
population is
$(1+e^{-\beta_{\rm Q}\hbar\Omega_{\rm a}})/Z_{\rm Q}
=1-n_{\rm s}$. The reverse transitions have population $n_{\rm s}$.
The argument with the two modes interchanged gives the other line.
The factors $n_\nu$ result from this four-level transition structure;
they do not establish a fermionic field algebra.

The thermal diagonal spectral weights do not suffice to determine the
cross response: transitions involving the highest state reverse the
relative sign of the two detector amplitudes.
Put $t_\nu=\tanh(\beta_{\rm Q}\hbar\Omega_\nu/2)$,
$A_{\rm s}=W_{\rm s}/\Omega_{\rm s}$ and
$A_{\rm a}=W_{\rm a}/\Omega_{\rm a}$. The full static response is
\begin{equation}\label{eq:sqo-thermal-susceptibility}
 \begin{aligned}
 \chi_{ZZ}^{\rm Q}(0)&=\begin{pmatrix}d_{\rm Q}&o_{\rm Q}\\
                                     o_{\rm Q}&d_{\rm Q}\end{pmatrix},\\
 d_{\rm Q}&=\frac2\hbar(A_{\rm s}t_{\rm s}+A_{\rm a}t_{\rm a}),\\
 o_{\rm Q}&=\frac2\hbar(A_{\rm s}-A_{\rm a})t_{\rm s}t_{\rm a}.
 \end{aligned}
\end{equation}
For the diagonal entry, the two transitions at each gap add.
For the cross entry they subtract. For example, at gap
$\hbar\Omega_{\rm s}$ their signed population difference is
$(1-e^{-\beta_{\rm Q}\hbar\Omega_{\rm s}})
 (1-e^{-\beta_{\rm Q}\hbar\Omega_{\rm a}})/Z_{\rm Q}
=t_{\rm s}t_{\rm a}$. The other gap has the opposite detector sign.
Equivalently, summing
$2(p_n-p_j)(Z_i)_{nj}(Z_k)_{jn}/(E_j-E_n)$ over positive gaps
gives \eqref{eq:sqo-thermal-susceptibility} directly.
In this model the diagonal matrix elements of each longitudinal
detector vanish in every nondegenerate energy eigenstate; the modes also
have no matrix elements inside a degenerate zero-gap block at
$m_\beta=0$. Thus no separate zero-frequency population contribution is
omitted from this response.
The determinant relation becomes
\begin{equation}\label{eq:sqo-thermal-determinant}
 \mathcal D_{\rm resp}^{\rm Q}=
 \gamma_{\rm ph}^2
 \left\{(A_{\rm s}t_{\rm s}+A_{\rm a}t_{\rm a})^2
       -(A_{\rm s}-A_{\rm a})^2t_{\rm s}^2t_{\rm a}^2\right\}.
\end{equation}
It approaches one in the zero-temperature limit and vanishes at infinite
temperature. Applying the pure-state criterion to an uncharacterized
thermal preparation would therefore create a false symmetry conclusion.
The classical parameter $\theta$ fixes $m_\beta$ through $J/\theta$;
it does not supply the separately specified $\beta_{\rm Q}$.

\subsection{Independent calibration errors and synthetic target tests}

For an explicit finite calculation set
$\beta=0.7$, $\gamma=1.3$, $\xi=1.7$ and $\hbar=0.9$ in declared
simulation units. The two inverse-physical-time frequencies and
ground weights are
\begin{equation}\label{eq:sqo-numerical-lines}
 (\Omega_{\rm s},\Omega_{\rm a})
 =(0.3025422881,\,1.2268694766),\qquad
 (W_{\rm s},W_{\rm a})=(0.8021838886,\,0.1978161114).
\end{equation}
The choice $\hbar=0.9$ is a unit convention in a synthetic model, not a
prediction of a different Planck constant.
An independent sample of $300000$ configurations estimates $m_\beta$.
A separate set of $400000$ stationary state pairs at
$\tau_c=0.45$ estimates the symmetric covariance.
The fixed estimates are
\[
 \widehat m_\beta=0.605000,\qquad
 \widehat c_{\rm s}=1.272280,\qquad
 \widehat\gamma=1.30696591.
\]
The estimation uses only those two calibration samples. A different
random stream generates $400000$ antisymmetric target pairs at
$\tau_v=1.1$ and $200000$ idealized ground-state spectral events.
These are synthetic draws, with exact transition probabilities and
specified spectral weights; there are no laboratory observations.

To propagate calibration uncertainty, put
$\ell_c=\log[(1+\widehat m_\beta)/\widehat c_{\rm s}]$,
and regard the two independent estimates as inputs.
Their variance estimates are the sample variances of $st$ and
$b_{\rm s}(X_0)b_{\rm s}(X_{\tau_c})$, divided by their respective
sample sizes. The derivatives of the predicted antisymmetric rate are
\begin{equation}\label{eq:sqo-predictive-rate-derivatives}
 \frac{\partial r_{\rm a}}{\partial m_\beta}
 =\frac{2\ell_c}{\tau_c(1-m_\beta)^2}
  +\frac1{\tau_c(1-m_\beta)},\qquad
 \frac{\partial r_{\rm a}}{\partial c_{\rm s}}
 =-\frac{1+m_\beta}{\tau_c(1-m_\beta)c_{\rm s}}.
\end{equation}
If $p=(1-m_\beta)e^{-r_{\rm a}\tau_v}$, then
\[
 \partial_{m_\beta}p
 =-e^{-r_{\rm a}\tau_v}
  -p\tau_v\partial_{m_\beta}r_{\rm a},
 \qquad
 \partial_{c_{\rm s}}p=-p\tau_v\partial_{c_{\rm s}}r_{\rm a}.
\]
The delta-method predictive variance is the sum of the two squared
derivatives times their independent input variances.
It is an asymptotic sampling approximation, separate from the exact
finite identities. The measured target has its own independent sampling
variance; both contributions enter the standardized residual.
The prediction is $0.03930837$, and the target estimate is $0.03977500$.
Their calibration and target standard errors are $0.00105256$ and
$0.00069190$, respectively, giving the combined residual $0.37046$.
The independently drawn symmetric-line weight is $0.801600$ compared
with the frozen prediction $0.802500$; its combined residual is
$-0.78231$. Finite event counts and the seeds accompany these results.
Agreement in this generated family checks the calculation and inference
protocol; it is not evidence that the branch describes nature.

\subsection{A matching calibration with a different prediction}

The need for dynamical symmetry can be displayed without changing the
Gibbs law. Use the unequal-mobility family
\eqref{eq:sqo-two-mobility-rates} with rate ratio four and adjust its
single common scale so that its symmetric covariance at $\tau_c=0.45$
matches the exact equal-mobility covariance. This yields
\begin{equation}\label{eq:sqo-counterexample-rates}
 \gamma_1=2.4522658050,\qquad
 \gamma_2=0.6130664513,\qquad
 C_{\rm s}^{\rm cl}(0.45)=1.2728836540
\end{equation}
for both candidates. Their complete equilibrium configuration laws agree.
Their antisymmetric covariances at $\tau_v=1.1$ differ:
$0.0398945263$ for equal mobilities and $0.0468166205$ for unequal
mobilities. Their $Z_1$ ground spectra differ more strongly:
the alternative frequencies are $(0.2068535231,1.5962830982)$
with weights $(0.4898883331,0.5101116669)$.
The response diagnostic is exactly $25/16$ rather than one.
The alternative is reversible and admits the same positive-amplitude
ground state. It violates the full exchange symmetry of the generator.
Consequently neither equilibrium, positivity nor one matched lag proves
that the equal-mobility physical branch has been selected.

Figure~\ref{fig:sqo-observable-bridge} compares the responses of the two modes after one has set the time scale.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{interacting_observable_bridge.pdf}
\caption{Finite interacting response with separately specified clocks,
quantum preparations and detectors. Panel A fixes one mode before testing
the other on independent synthetic events. Panel B compares ground and
thermal ordered correlations. Panel C shows the ground and thermal
longitudinal spectral weights; thermal reverse-frequency weight obeys
the stated detailed-balance ratio. Panel D shows an unequal-mobility
candidate that matches the static law and one symmetric calibration lag
while changing the target. All curves and events are synthetic.
Closely spaced plotting offsets in Panel C distinguish preparations and
do not represent frequency shifts.}
\label{fig:sqo-observable-bridge}
\end{figure}

Direct rate-matrix construction, a separate Pauli construction and
spectral diagonalization verify the formulas on seven interacting
couplings, including zero and both signs, and on five quantum
temperatures. The largest absolute algebraic discrepancy is
$1.11\times10^{-13}$, in the determinant diagnostic.
A separate central difference of the ground-state response to
$-f_jZ_j$, with source step $2\times10^{-6}$, agrees with the
susceptibility matrix to $6.95\times10^{-10}$.
The larger latter error is a finite-difference error, not a failure of
the exact source-response identity.

The result establishes a concrete finite route from interacting
equilibrium calibration to an unfitted relaxation target and, on the
declared quantum branch, to ordered spectral and source-response targets.
It also identifies precisely what remains a physical input: the complete
generator symmetry, the clock identification, the energy standard, the
coherent or thermal preparation and the instrument coupling. Classical
configuration paths still obey the Bell-local bound under its hypotheses.
The response calculation does not construct a four-dimensional
interacting quantum field theory or derive those instruments from the
classical path law.

\section{Physical symmetry charges and the scope of projected evidence}
\label{app:pse-projected-evidence}

Classical stochastic symmetry theorems are useful inputs, but their
conservation statements must be interpreted before using them in
quantum reconstruction. The mean-current formulation in
\cite{GonzalezLezcano2018} and a Bellman local-martingale formulation
establish different claims. Neither one supplies noncommuting
measurements or Bell-violating probabilities.

\subsection{Mean conservation does not imply a sharp joint constraint}

Let a classical pair have
\begin{equation}\label{eq:pse-classical-pair}
 P_1=Z+\varepsilon_1,\qquad P_2=-Z+\varepsilon_2,
\end{equation}
where \(Z,\varepsilon_1,\varepsilon_2\) are independent centered
Gaussians with variances \(s^2,\tau^2,\tau^2\), and \(\tau>0\).
Then
\begin{equation}\label{eq:pse-pair-moments}
 \mathbb E(P_1+P_2)=0,\quad
 \operatorname{Var}(P_1+P_2)=2\tau^2,\quad
 \operatorname{Cov}(P_1,P_2)=-s^2 .
\end{equation}
Even strong anticorrelation leaves conditional uncertainty:
\begin{equation}\label{eq:pse-conditional-variance}
 \operatorname{Var}(P_2\mid P_1)
 =s^2+\tau^2-\frac{s^4}{s^2+\tau^2}
 =\frac{\tau^2(2s^2+\tau^2)}{s^2+\tau^2}>0 .
\end{equation}
Thus a conserved mean alone does not determine the second
particle's momentum from the first. Even the stronger constraint
\(P_1+P_2=0\) on each path is compatible with an ordinary classical
joint distribution.

If outcomes for settings \(a,b\) satisfy
\(p(A,B\mid a,b,\lambda)=p(A\mid a,\lambda)p(B\mid b,\lambda)\)
and \(p(\lambda\mid a,b)=p(\lambda)\), set their conditional
means \(A_a(\lambda),B_b(\lambda)\in[-1,1]\). Pointwise,
\[
 |A_0(B_0+B_1)+A_1(B_0-B_1)|
 \leq|B_0+B_1|+|B_0-B_1|\leq2 .
\]
Integration proves CHSH. A shared noise field or a Noether mean
constraint does not change this argument. Reproducing quantum
Bell correlations therefore requires stating which additional
structure changes these assumptions or replaces the classical
measurement model.

\subsection{What a projected time-arrow observation can establish}

Let \(P,Q\) be equivalent forward and reversed laws on a standard
Borel path space, with finite \(D_{\rm KL}(P\Vert Q)\).
Let \(K\) be a fixed observation map, and let \(P_K,Q_K\) be
its pushforwards. Disintegration of the likelihood gives
\begin{equation}\label{eq:pse-entropy-chain}
 D_{\rm KL}(P\Vert Q)=D_{\rm KL}(P_K\Vert Q_K)
  +\int D_{\rm KL}(P(\cdot\mid y)\Vert Q(\cdot\mid y))P_K(\dd y).
\end{equation}
To verify the identity, factor the likelihood into the
observed marginal ratio and the conditional ratio, take its
logarithm, and integrate under \(P\).
The second term is nonnegative. Hence
\begin{equation}\label{eq:pse-data-processing}
 D_{\rm KL}(P_K\Vert Q_K)\leq D_{\rm KL}(P\Vert Q).
\end{equation}
If \(K\) commutes with the specified physical reversal,
\(Q_K\) is the reversed observed law. A positive observed
path entropy then certifies irreversibility of the mother law
under these hypotheses. A zero observed rate does not certify
reversibility: the missing conditional term can be positive.
Equality requires matching conditional laws almost everywhere,
equivalently a likelihood recoverable from the observation.

This offers a precise inference from a fluid observation to a
mother path law. It still supplies no quantum operator algebra
and no quantum measurement rule. Conversely a quantum equilibrium
state need not be time-reversal invariant; symmetries of its
Hamiltonian, state, and external fields must be assessed explicitly.
Positive density, classical correlation, reflection positivity,
and Bell locality are different mathematical conditions.

\subsection{Independent quantum targets}

Calibration of classical fluid paths may determine a noise scale
or a transport coefficient in a declared branch. It cannot by
itself determine \(\hbar\), a complex phase, or an operator product.
An informative quantum test must specify the reconstruction map,
the independently fixed operator and source normalization, and
a target measurement outside the calibration algebra.
Models agreeing on all calibrated classical observables while
disagreeing on that quantum target remain distinct possibilities.
The finite transfer construction in this paper provides a
conditional operator bridge; empirical selection still requires
the target probabilities and their uncertainties.

\section{Thermodynamic equilibrium, positive transforms, and rotating states}
\label{app:bk-quantum-bridge}

\subsection{An exact positive transform and its time convention}

The thermodynamic and static-gravity companion manuscripts distinguish an
effective law from a local physical completion
\cite{HuSecondLaw2026,HuSchwarzschild2026}.
Let \(L\) be a reversible finite-regulator Markov generator with invariant
law \(\pi\). Multiplication by \(\sqrt\pi\) is an isometry from
\(L^2(\pi)\) to coordinate \(L^2\). Its transform
\begin{equation}
 H=-\sqrt\pi\,L\,\frac1{\sqrt\pi}
\end{equation}
is nonnegative and self-adjoint on the transformed domain. For a constant
positive mobility \(M\), energy \(S\), and thermal scale \(\theta\),
\(L=-M\nabla S\cdot\nabla+\theta M:D^2\) gives
\begin{equation}
 H=-\theta M:D^2+\frac1{4\theta}\nabla S^TM\nabla S
                              -\frac12 M:D^2S.
 \label{eq:bk-quantum-ground-state}
\end{equation}
Indeed, apply the product rule to \(L(e^{S/(2\theta)}\psi)\) and cancel
the first-derivative terms. The ground state is proportional to
\(e^{-S/(2\theta)}\). The heat semigroup \(e^{-tH}\) is thus the positive
transform of the sampler in its declared stochastic time.

For this sampler, two-sided stationary correlations admit a reflection-positive
quadratic form: a positive-time functional and its reflected copy condition
independently on the common time-zero state, and reversibility makes their
conditional expectations complex conjugates. The form is consequently the
integral of an absolute square. This proves positivity for that finite
sampler. It does not identify its time with physical Euclidean spacetime
time, its energy units with a quantum Hamiltonian, or its observations with
noncommuting quantum instruments.

\subsection{The Bell obstruction survives thermodynamic completion}

Adding equilibrium convergence, entropy production, a compatible HJB cost,
or a stochastic Noether martingale to a classical hidden-state model leaves
its Bell-local structure unchanged. With measurement independence and
conditional response means \(A_x(\lambda),B_y(\lambda)\in[-1,1]\),
\begin{align}
 |S|&=\left|\int\!
 [A_0(B_0+B_1)+A_1(B_0-B_1)]\,d\mu(\lambda)\right|\notag\\
 &\le\int (|B_0+B_1|+|B_0-B_1|)\,d\mu\le2.
\end{align}
The hidden variable may include the entire regulated path and controller.
Thus a complete classical thermodynamic ledger does not by itself remove the
need for a genuinely quantum observable/state construction. A Bell violation
is not a logical contradiction between microscopic and macroscopic physics;
it excludes the specified local probabilistic representation.

\subsection{Rotating quantum equilibrium requires its own state theorem}

On a Kerr exterior the horizon generator is
\(\chi=\partial_t+\Omega_H\partial_\varphi\), and a mode has frequency
\(\omega-m\Omega_H\) relative to it. A formal bosonic Gibbs weight for
\(H-\Omega_HJ\) is normalizable only if the relevant co-rotating mode
spectrum and state construction permit it. The sum over a single oscillator
already diverges when its co-rotating energy is nonpositive. In the
superradiant band the scattering flux relation is
\begin{equation}
 \omega(1-|\mathscr R|^2)
 =(\omega-m\Omega_H)|\mathscr T|^2,
\end{equation}
so a rotating equilibrium analogy cannot replace the actual state and
boundary analysis. A classical reflected Gibbs law on mass--spin labels is
not a Hartle--Hawking state of a quantum field on Kerr.

The same distinction applies to a nonlinear residual penalty. Replacing
\(q/4\) by \((e^{\kappa q}-1)/(4\kappa)\) changes the classical variation
by a factor \(e^{\kappa q}\). It does not produce a new scalar radiation
spectrum. A spectral prediction requires a quantum state, ordered detector
correlation functions, a physical coupling, and a normalization of
\(\hbar\). Four-dimensional interacting reconstruction additionally needs
regulator-uniform estimates and the appropriate spacetime axioms. Those
requirements cannot be inferred from finite Gibbs normalization.

\subsection{Observation and hidden information}

For any classical observation map commuting with reversal, the path KL chain
rule separates observed entropy from a nonnegative conditional hidden term.
This is a useful restriction on coarse observations. It is not a bulk--boundary
duality, an area law, or a construction of a quantum local algebra. Establishing
any such relation requires a map between the appropriate observables and
states, with its information and positivity properties proved independently.
This keeps the common variational architecture consistent while allowing its
quantum completion to have genuinely additional physical content.

\ifdefined\QuantumOriginStandalone
\section{The data fixed by a mother realization}
\else
\section{Quantum states, physical projections, and measurement selection}
\fi
\label{app:qom36}
\ifdefined\QuantumOriginStandalone
\else
\subsection{The data fixed by a mother realization}
\fi

A quantum prediction requires a state, a collection of measurable
operators, and a rule connecting these operators to apparatus records.
These objects have different dependencies. A stationary classical
probability is not itself an assignment of probabilities to all
noncommuting measurements. We make the dependencies explicit in a
finite branch, where operator domains and normalization can be checked
without a continuum limit.

Fix a connected finite configuration set with $d\geq2$ states, its
configuration basis, and an irreducible backward generator $\mathsf Q$.
Its entries are $\mathsf Q_{ij}=q_{ij}\geq0$ for $i\ne j$ and
$\mathsf Q_{ii}=-r_i$, where $r_i=\sum_{j\ne i}q_{ij}$.
The stationary column vector $\pi$ satisfies
$\mathsf Q^T\pi=0$, $\pi_i>0$, and $\sum_i\pi_i=1$.
The generator, rather than its invariant density alone, is the input
to the transfer reconstruction. A physical realization must additionally
identify which configurations, perturbations, and time intervals its
coordinates describe.

Table~\ref{tab:qom36-dependencies} records the physical input required at each step from the transfer operator to measurement.

\begin{table}[htbp]
\centering\small
\begin{tabular}{p{.25\linewidth}p{.31\linewidth}p{.32\linewidth}}
\toprule
Object & Fixed mathematical consequence & Additional physical premise\\
\midrule
Stationary law $\pi$ &
Unique for the specified irreducible $\mathsf Q$ &
Action, mobility, reference measure, and regulator are fixed\\
Positive transfer state & $g_i=\sqrt{\pi_i}$ and $\mathsf H=-D_g\mathsf QD_g^{-1}$ &
Detailed balance and the stated representation\\
Physical ground preparation &
Unique ground density of the identified Hamiltonian &
Physical clock, energy conversion, and ground preparation\\
Gauge-invariant projection &
Haar projection onto a specified invariant subspace &
Gauge action, representation, and inner product\\
Outcome probabilities &
Unique trace representation of an affine effect probability &
Full quantum effect space and operational affinity\\
Postmeasurement state &
Fixed by a complete instrument; rank-one sharp repeatability gives uniqueness &
Apparatus coupling or explicit instrument assumptions\\
\bottomrule
\end{tabular}
\caption{Dependencies within a fixed realization. Uniqueness after
specifying a representation or apparatus does not select that
representation or apparatus from classical equilibrium data.}
\label{tab:qom36-dependencies}
\end{table}

\subsection{Transfer reconstruction and conditional state selection}

Suppose $\pi_iq_{ij}=\pi_jq_{ji}$ and write
$D_g=\operatorname{diag}(\sqrt{\pi_i})$. The standard positive
transfer construction \cite{Henley2004} gives
\begin{equation}\label{eq:qom36-transfer}
 \mathsf H=-D_g\mathsf QD_g^{-1},\qquad
 \mathsf Hg=0,\qquad
 e^{-\tau\mathsf H}=D_ge^{\tau\mathsf Q}D_g^{-1}.
\end{equation}
Detailed balance makes $\mathsf H$ self-adjoint. For $f\in\CC^d$,
\begin{equation}\label{eq:qom36-form}
 -\langle f,\mathsf Qf\rangle_\pi
 =\frac12\sum_{i,j}\pi_iq_{ij}|f_j-f_i|^2\geq0.
\end{equation}
Connectedness makes its null space the constants, so $\mathsf H$
has a simple zero eigenvalue and unique positive normalized ground
vector $g$. This fixes both the amplitude and auxiliary Hamiltonian
for the declared representation; no phase is left free within that
positive transform.

If $t_{\rm E}=\xi\tau$ with specified $\xi>0$, the Hamiltonian in
energy units is $H_{\rm ph}=(\hbar/\xi)\mathsf H$. Neither $\xi$
nor $\hbar$ is determined by normalization of $\pi$. Changing all
rates by $c>0$ preserves $\pi$ and multiplies every transfer energy
by $c$. A physical clock or a mother prediction of those rates is
therefore required to obtain absolute frequencies.

\begin{proposition}[State selection after physical identification]
\label{prop:qom36-state-selection}
If $H_{\rm ph}$ is the physical Hamiltonian and preparation minimizes
$\operatorname{Tr}(\rho H_{\rm ph})$ over density matrices, then the
unique minimizing state is $\rho_0=|g\rangle\langle g|$.
For a separately fixed physical temperature $T_{\rm Q}>0$, the unique
minimizer of
\begin{equation}\label{eq:qom36-quantum-free-energy}
 F_{\rm Q}(\rho)=\operatorname{Tr}(\rho H_{\rm ph})
       +k_{\rm B}T_{\rm Q}\operatorname{Tr}(\rho\log\rho)
\end{equation}
is $\rho_{T_{\rm Q}}=Z_{\rm Q}^{-1}
e^{-H_{\rm ph}/(k_{\rm B}T_{\rm Q})}$.
\end{proposition}

\begin{proof}
The least energy is zero. If a density matrix attains it, then
\[
 0=\operatorname{Tr}(\rho H_{\rm ph})
   =\|H_{\rm ph}^{1/2}\rho^{1/2}\|_{\rm HS}^2.
\]
Its support lies in the one-dimensional ground eigenspace, proving
the first assertion. At positive temperature,
\[
 F_{\rm Q}(\rho)-F_{\rm Q}(\rho_{T_{\rm Q}})
   =k_{\rm B}T_{\rm Q}
       D(\rho\Vert\rho_{T_{\rm Q}})\geq0.
\]
For completeness, finite-dimensional nonnegativity follows from
Klein's inequality. One direct proof uses a spectral basis of $\rho$:
concavity of the logarithm gives
$\langle v_i,\log\sigma\,v_i\rangle
\leq\log\langle v_i,\sigma v_i\rangle$ for positive $\sigma$.
The resulting classical relative entropy is nonnegative. Equality,
for full-rank $\sigma=\rho_{T_{\rm Q}}$, requires $\rho=\sigma$.
This proves uniqueness, including density matrices with a kernel by
continuous approximation.
\end{proof}

The proposition derives the state from a specified physical Hamiltonian
and preparation principle. The preparation principle and physical-time
identification remain premises. The classical noise temperature $\theta$
in $\pi\propto e^{-S/\theta}$ is not thereby identified with
$k_{\rm B}T_{\rm Q}$. A classical Gibbs density generally gives
neither the quantum thermal density nor its energy populations.

\subsection{A physical projection fixed by declared gauge constraints}

Let a compact group $G$ have normalized Haar measure and a unitary
representation $U$ on the chosen Hilbert space. Its invariant-space
projection is
\begin{equation}\label{eq:qom36-gauge-projection}
 P_G=\int_G U(a)\,\dd a.
\end{equation}
The integral is understood strongly for a strongly continuous
representation. Haar invariance gives
$U(b)P_G=P_G$, $P_G^*=P_G$, and
$P_G^2=\int_G\int_GU(ab)\,\dd a\,\dd b=P_G$.
Conversely, an invariant vector $v$ satisfies $P_Gv=v$.
Thus $P_G$ is exactly, and uniquely, the orthogonal projector onto
the declared invariant subspace. If a self-adjoint Hamiltonian
commutes with this group action at the resolvent level, its dynamics
preserves the range of $P_G$.

This construction applies directly to the regulated gauge--neutral-scalar
branch with configuration space $K^{\mathcal E}\times\R^{\mathcal V}$.
The local group $G=K^{\mathcal V}$ acts on a link by
$U_{ij}\mapsto a_iU_{ij}a_j^{-1}$ and leaves neutral scalars fixed.
Plaquette traces, the scalar energy, product Haar measure, and the
declared bi-invariant link metric are invariant. Pullback by this action
is unitary on both $L^2(\pi\,\dd\nu)$ and $L^2(\dd\nu)$.
The weighted Dirichlet form satisfies
$\mathcal E(U(a)f,U(a)h)=\mathcal E(f,h)$, and its closed domain
is invariant. Uniqueness of the weak resolvent solution then implies
that the resolvent commutes with $U(a)$; the amplitude Hamiltonian
and its semigroup consequently commute with $P_G$.
Since $g=\sqrt\pi$ is invariant, $P_Gg=g$.

This proves an actual constrained auxiliary projection for that
bosonic regulator. It excludes integrated coframes, charged fermions,
and unresolved gravitational constraints. Choosing $G$, its action,
and the physical inner product is prior information. Symmetry alone
does not decide which transformations are gauge redundancies and which
label physically distinct states. Nor does it fix a tensor decomposition
into separated detector regions. Covariance of an open quantum channel
under $G$ is also weaker than preservation of the support of $P_G$;
the latter requires a separate invariant-subspace condition.

\subsection{Exact quantum lifts with the same classical records}

The configuration process can be retained exactly in an open quantum
extension without choosing its coherence dynamics. This is a different
construction from \eqref{eq:qom36-transfer}: the transfer formula
reproduces auxiliary Euclidean correlations, whereas the following
channel reproduces population evolution in its declared real time.

Set $P_i=|i\rangle\langle i|$,
$K_{ji}=\sqrt{q_{ij}}|j\rangle\langle i|$ for $i\ne j$, and let
$H_\epsilon=\sum_i\epsilon_iP_i$ with real $\epsilon_i$.
For an independently chosen $\lambda_{\rm d}\geq0$, define
\begin{align}
 \mathcal G_{\lambda_{\rm d},\epsilon}(\rho)
 &=-\frac{\mathrm i}{\hbar}[H_\epsilon,\rho]
 +\sum_{i\ne j}
 \left(K_{ji}\rho K_{ji}^*
       -\frac12\{K_{ji}^*K_{ji},\rho\}\right)\nonumber\\
 &\quad+\lambda_{\rm d}\sum_i
       \left(P_i\rho P_i-\frac12\{P_i,\rho\}\right).
 \label{eq:qom36-lift}
\end{align}
This is a Lindblad generator \cite{Lindblad1976}; the finite-dimensional
semigroup is completely positive and trace preserving. In particular,
a short-time map with Kraus operators
$I-t(\mathrm iH_\epsilon/\hbar+\frac12\sum A_k^*A_k)$
and $\sqrt tA_k$ agrees to first order with this generator.
Taking the first Kraus operator as
$e^{-\mathrm itH_\epsilon/\hbar}(I-t\sum A_k^*A_k)^{1/2}$
gives a trace-preserving completely positive step for sufficiently
small $t$. Products of these steps
converge to $e^{t\mathcal G}$, establishing the claimed channel property.

\begin{proposition}[Population closure without coherence uniqueness]
\label{prop:qom36-lift-nonuniqueness}
Every generator in \eqref{eq:qom36-lift} gives
\begin{align}
 \dot\rho_{ii}&=\sum_{j\ne i}q_{ji}\rho_{jj}-r_i\rho_{ii},
 \label{eq:qom36-populations}\\
 \dot\rho_{ij}&=
 -\left[\frac{r_i+r_j}{2}+\lambda_{\rm d}
       +\frac{\mathrm i(\epsilon_i-\epsilon_j)}{\hbar}\right]
       \rho_{ij},\qquad i\ne j.
 \label{eq:qom36-coherences}
\end{align}
Its unique stationary density is $\rho_{\rm st}=\operatorname{diag}\pi$,
and every initial density converges to it in finite dimension.
Nevertheless, its coherence lifetimes and phases vary with
$\lambda_{\rm d}$ and the relative $\epsilon_i$.
All sequential projective configuration records have the same Markov
transition probabilities $e^{t\mathsf Q}$, independently of these
extra coefficients.
\end{proposition}

\begin{proof}
The gain term $K_{ji}\rho K_{ji}^*$ is
$q_{ij}\rho_{ii}P_j$, while
$\sum_{j\ne i}K_{ji}^*K_{ji}=r_iP_i$.
The diagonal and off-diagonal entries give the two displayed equations.
The diagonal Hamiltonian changes no population. The last dissipator
is $\lambda_{\rm d}(\sum_iP_i\rho P_i-\rho)$, so it changes no
population and damps each off-diagonal entry at rate $\lambda_{\rm d}$.
Irreducibility of the finite chain makes $\pi$ unique and gives
population convergence. Since $d\geq2$ and the chain is irreducible,
each $r_i>0$; every coherence decays by
\eqref{eq:qom36-coherences}. This proves uniqueness and convergence
of the full density. A sharp configuration outcome $i$ prepares
$P_i$. Its next configuration probabilities are the $i$th row of
$e^{t\mathsf Q}$. Iterating proves equality of all such joint records.
\end{proof}

Thus even the entire fixed configuration dynamics does not select a
unique extension to noncommuting observables. A choice of the displayed
lift is an extra representation of that dynamics. Additional microscopic
information may specify a different open-system completion. This result
does not assume that the coherent transfer model and the dissipative
lift have identical real-time quantum laws; they do not.

\subsection{Probability representation under an operational axiom}

Let $\mathfrak E_d=\{E\in M_d(\CC):0\leq E\leq I\}$ be the full
quantum effect space. An effect represents a possible measurement event.
Assume its probability $p(E)$ is noncontextual on this space, takes values
in $[0,1]$, satisfies $p(0)=0$, $p(I)=1$, and is affine:
\begin{equation}\label{eq:qom36-affinity}
 p(tE+(1-t)F)=tp(E)+(1-t)p(F),\qquad0\leq t\leq1.
\end{equation}
Operationally, this says that randomizing between two implementations
with fixed probabilities gives the same randomized event probability.
It presupposes which implementations represent the same quantum effect.

\begin{proposition}[Conditional Born representation]
\label{prop:qom36-born}
Under these assumptions, in every finite dimension there is a unique
density matrix $\rho$ such that
\begin{equation}\label{eq:qom36-born}
 p(E)=\operatorname{Tr}(\rho E),\qquad E\in\mathfrak E_d.
\end{equation}
Knowing this functional only on diagonal effects determines the
diagonal entries $\rho_{ii}$ but does not, in general, determine $\rho$.
\end{proposition}

\begin{proof}
Affinity with $F=0$ gives $p(tE)=tp(E)$. If $E+F\leq I$,
affinity and this homogeneity give
$p(E+F)=p(E)+p(F)$ by evaluating $p((E+F)/2)$ in two ways.
For a positive matrix $A$, set
$\ell(A)=a p(A/a)$ for any $a\geq\|A\|$, $a>0$.
Homogeneity proves independence of $a$. Scaling $A+B$ into the
effect interval proves additivity on positive matrices. Extending by
$\ell(A-B)=\ell(A)-\ell(B)$ is well defined: if
$A-B=C-D$, positive-cone additivity applied to $A+D=C+B$
gives the same result. The extension is real linear on Hermitian matrices.
The finite trace pairing therefore represents it uniquely as
$\ell(A)=\operatorname{Tr}(\rho A)$ with Hermitian $\rho$.
Since $\ell(|v\rangle\langle v|)\geq0$ for every $v$,
$\rho\geq0$, and $\ell(I)=1$ gives $\operatorname{Tr}\rho=1$.
For the final assertion, the two density matrices
\[
 \rho_+=\frac12\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
 \rho_-=\frac12\begin{pmatrix}1&-1\\-1&1\end{pmatrix}
\]
are distinct positive rank-one matrices of trace one and give the same
probability for every diagonal effect. Thus diagonal observations need
not determine the state. The qualification is necessary: probabilities
$(1,0,\ldots,0)$ determine the corresponding basis state, since positivity
implies $|\rho_{ij}|^2\leq\rho_{ii}\rho_{jj}$ and forces all other entries
to vanish.
\end{proof}

This is the finite effect-space form of an established generalized
Gleason argument \cite{Busch2003}. It does not derive the quantum effect
space or operational affinity from a classical path cost. If the state
has already been selected by
Proposition~\ref{prop:qom36-state-selection}, its positive functional
is $p(E)=\langle g,Eg\rangle$ under the trace-state identification.
That identification is a quantum operational premise. It must not be
replaced by the assertion that classical Gibbs positivity alone has
derived the Born rule.

\subsection{When probabilities do and do not determine an instrument}

For outcome $a$, a quantum instrument is a completely positive map
$\mathcal I_a$. Its effect is $E_a=\mathcal I_a^*(I)$; completeness
requires $\sum_aE_a=I$. The event probability and conditioned state are
\begin{equation}\label{eq:qom36-instrument}
 p_a=\operatorname{Tr}(\rho E_a),\qquad
 \rho_a=\mathcal I_a(\rho)/p_a\quad(p_a>0).
\end{equation}
The effects determine the probabilities, but generally not $\rho_a$.

For $E_+=(I+\eta Z)/2$, $E_-=(I-\eta Z)/2$, $0<\eta<1$,
both $\mathcal I_\pm(\rho)=\sqrt{E_\pm}\rho\sqrt{E_\pm}$
and $\widetilde{\mathcal I}_\pm(\rho)
=X\sqrt{E_\pm}\rho\sqrt{E_\pm}X$ have the same effects.
On input $|+\rangle\langle+|$, both give $p_+=1/2$.
Their conditioned $+$ states have $Z$ expectations $\eta$ and
$-\eta$, respectively. A fixed Born probability consequently leaves
a measurable instrument ambiguity.

\begin{proposition}[Rank-one sharp repeatability]
\label{prop:qom36-luders}
Let $P_a$ be mutually orthogonal rank-one projectors summing to $I$.
If a completely positive instrument has effects $P_a$ and, for every
input, its outcome-$a$ output is supported in the range of $P_a$,
then its unique form is
\begin{equation}\label{eq:qom36-luders}
 \mathcal I_a(\rho)=P_a\rho P_a.
\end{equation}
For degenerate projectors, repeatability alone does not give uniqueness.
\end{proposition}

\begin{proof}
Write $\mathcal I_a(\rho)=\sum_\mu L_{a\mu}\rho L_{a\mu}^*$.
The effect condition gives $\sum_\mu L_{a\mu}^*L_{a\mu}=P_a$.
If $v\perp\operatorname{ran}P_a$, the sum of
$\|L_{a\mu}v\|^2$ is zero, so each $L_{a\mu}=L_{a\mu}P_a$.
For a vector in the range of $P_a$, positivity of the output and
its support condition imply that every $L_{a\mu}$ maps it into
that same range. Hence $L_{a\mu}=P_aL_{a\mu}P_a=c_\mu P_a$.
The effect condition becomes $\sum_\mu|c_\mu|^2=1$, proving
\eqref{eq:qom36-luders}. For a higher-rank projector, any unitary
$V_a$ acting inside its range gives another repeatable map
$V_aP_a\rho P_aV_a^*$ with the same effect. These maps need not
preserve coherence within that range.
\end{proof}

For example, take $P_0=|0\rangle\langle0|\otimes I$ and
$P_1=|1\rangle\langle1|\otimes I$. The two instruments
$P_a\rho P_a$ and $(I\otimes Z)P_a\rho P_a(I\otimes Z)$
are both repeatable. Input $|0+\rangle$ gives outcome $0$ with
certainty, but the second-spin $X$ expectation after the measurement
is $+1$ or $-1$. Selecting the ordinary projection update for such
a degenerate measurement requires a stronger assumption about its
disturbance or an actual apparatus model.

\subsection{A finite interacting example with explicit dependencies}

Use the fixed two-spin heat-bath branch
\begin{equation}\label{eq:qom36-spin-data}
 \begin{aligned}
 \pi_{s,t}&=\frac{e^{\beta st}}{4\cosh\beta},
       &&s,t\in\{-1,1\},\\
 q_{(s,t),(-s,t)}&=q_{(s,t),(s,-t)}
       =\frac\gamma2(1-st\tanh\beta).
 \end{aligned}
\end{equation}
Here $\beta\in\R$ and $\gamma>0$ are fixed mother-branch inputs.
The positive transfer gives
\begin{align}
 \mathsf H&=\gamma\left[I-\tanh\beta\,Z_1Z_2
          -\frac{\operatorname{sech}\beta}{2}(X_1+X_2)\right],
 \label{eq:qom36-spin-H}\\
 |g_\beta\rangle&=\frac1{\sqrt{4\cosh\beta}}
       \sum_{s,t}e^{\beta st/2}|s,t\rangle,
 \label{eq:qom36-spin-g}\\
 \operatorname{spec}\mathsf H
   &=\{0,\gamma(1-\tanh\beta),
           \gamma(1+\tanh\beta),2\gamma\}.
 \label{eq:qom36-spin-spectrum}
\end{align}
After specifying the displayed tensor structure, ground preparation,
and local Pauli instruments, the concurrence and optimized CHSH value
are $|\tanh\beta|$ and $2\sqrt{1+\tanh^2\beta}$.
The diagonal preparation $\operatorname{diag}\pi$ has identical
configuration probabilities and is separable. It is also the unique
stationary state of every lift in \eqref{eq:qom36-lift}.
Its optimized CHSH value for traceless local Pauli directions is
$2|\tanh\beta|$. Allowing constant dichotomic observables can attain
the classical value $2$, without a violation.

At $\beta=0.8$, $\gamma=1.3$, the coherent ground branch has
concurrence $0.66403677$ and CHSH value $2.40078723$.
These are conditional matrix predictions, not experimental observations.
For the dissipative lifts with $H_\epsilon=0$, at the declared time
$t=1$ the coherence between $|++\rangle$ and $|--\rangle$, starting
from the uniform positive pure state, is
\begin{equation}\label{eq:qom36-numerical-coherence}
 \rho_{++,--}(1)=\frac14
       e^{-\gamma(1-\tanh\beta)-\lambda_{\rm d}}.
\end{equation}
Changing $\lambda_{\rm d}$ from $0$ to $0.7$ changes this coherence
while preserving every configuration record. Direct superoperator
exponentiation checks the population law, the coherence formula,
stationary-state uniqueness, channel positivity, and trace preservation.

Figure~\ref{fig:qom36-lifts} follows the populations and coherence after the same initial preparation under the two evolutions.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{quantum_origin36_lifts.pdf}
\caption{Two conditional Lindblad lifts of one fixed interacting
configuration generator. Population predictions coincide while the
unobserved additional dephasing changes the coherence. Both channels
converge to the same diagonal stationary density. The curves are exact
finite-matrix calculations and do not represent measured quantum data.}
\label{fig:qom36-lifts}
\end{figure}

\subsection{Apparatus completion and the remaining physical decision}

A supplied quantum apparatus converts a Hamiltonian interaction into
an instrument. Let the apparatus start in $|0\rangle_A$, let
$W=e^{-\mathrm itH_{SA}/\hbar}$ be the specified joint unitary,
and let $\{|a,\mu\rangle_A\}$ describe a pointer decomposition.
Then
\begin{equation}\label{eq:qom36-apparatus}
 L_{a\mu}={}_A\langle a,\mu|W|0\rangle_A,\qquad
 \mathcal I_a(\rho)=\sum_\mu L_{a\mu}\rho L_{a\mu}^*,\qquad
 \sum_{a,\mu}L_{a\mu}^*L_{a\mu}=I.
\end{equation}
The last identity follows from unitarity and completeness of the
pointer basis. The formula predicts the instrument if the joint
quantum Hamiltonian, ready state, interaction duration, and readout
have been determined. It presupposes a quantum tensor product and the
joint probability interpretation; it is not an independent derivation
of these objects from classical randomness.

For the present mother construction, the most precise finite closure
is therefore conditional. The fixed reversible branch determines its
auxiliary transfer Hamiltonian and positive ground vector. Declared
gauge constraints determine an invariant-space projector. A physical
time identification and ground or thermal preparation select a quantum
state. The effect-space probability axiom determines its trace
representation, while rank-one sharp repeatability or a specified
apparatus determines an instrument. Physical locality, detector access,
charged and gravitational constraints, and regulator-independent
reconstruction require their own matching arguments.

None of these conditional uniqueness statements selects the entire
quantum operational structure from an arbitrary classical generator.
The explicit family \eqref{eq:qom36-lift} shows why such a universal
selection claim would need additional premises. Conversely, once those
premises are physically fixed, the displayed formulas yield definite
states, response frequencies, measurement probabilities, and updates
that can be compared with independent observations.

\ifdefined\QuantumTestStandalone
\section{A fixed two-spin branch and its physical premises}
\else
\section{Frozen quantum predictions and a spectral thought experiment}
\fi
\label{app:qt37}
\ifdefined\QuantumTestStandalone\else
\subsection{A fixed two-spin branch and its physical premises}
\fi

A useful quantum test must distinguish a calibrated consequence from an
assumption about the quantum realization. We first construct a finite
example in which two calibration quantities determine two unmeasured
responses. We then analyse two public Bell-test runs with a separate,
explicitly specified quantum benchmark. The public runs do not measure
the spectral quantities in the finite example. These are therefore two
different tests, with different conclusions.

Let the configurations be $(s,t)\in\{-1,1\}^2$, with equilibrium law
\begin{equation}\label{eq:qt37-pi}
 \pi_{st}=\frac{e^{\beta st}}{4\cosh\beta},\qquad
 m=\sum_{s,t}st\pi_{st}=\tanh\beta,\qquad 0<m<1.
\end{equation}
Here $\beta$ is a dimensionless equilibrium parameter. It is not
identified with an independently measured inverse quantum temperature.
Specify single-spin transition rates
\begin{equation}\label{eq:qt37-rates}
 q_{(s,t),(-s,t)}=q_{(s,t),(s,-t)}
       =\frac{\Gamma}{2}(1-mst),\qquad \Gamma>0.
\end{equation}
The diagonal entries of the backward generator $\mathsf Q_0$ are
$-\Gamma(1-mst)$. Its rows sum to zero, its off-diagonal entries are
positive, and its transition graph is connected. Since
$e^{2\beta st}=(1+mst)/(1-mst)$, each edge satisfies
$\pi_iq_{ij}=\pi_jq_{ji}$. Thus $\pi$ is its unique invariant law.
Equation~\eqref{eq:qt37-rates}, rather than equilibrium alone, fixes
the kinetic branch.

Write $g_{st}=\sqrt{\pi_{st}}$ and
$D_g=\operatorname{diag}(g_{st})$. The positive transfer construction
\cite{Henley2004} gives $\mathsf H_0=-D_g\mathsf Q_0D_g^{-1}$.
We explicitly assume that the physical Hilbert space is
$\mathbb C^2\otimes\mathbb C^2$, that these are its configuration
coordinates, that physical energy is $H_0=\hbar\mathsf H_0$, and that
the system is prepared in its ground state $\rho_0=|g\rangle\langle g|$.
This choice includes the physical clock conversion in $\Gamma$.
Pauli measurements and the trace probability rule are also specified.
None of these physical identifications follows from the normalization
of $\pi$ alone.

Let $X_i,Y_i,Z_i$ denote Pauli operators on factor $i$. In the ordered
configuration basis $(++,+-,-+,--)$,
\begin{equation}\label{eq:qt37-H}
 H_0=\hbar\Gamma\left[I-mZ_1Z_2
       -\frac{\sqrt{1-m^2}}{2}(X_1+X_2)\right].
\end{equation}
To check the off-diagonal coefficient directly, the ratio of ground
amplitudes across a flip is $e^{\beta st}$; hence
$q_{ij}g_i/g_j=\Gamma\sqrt{1-m^2}/2$. The diagonal entry is
$\Gamma(1-mst)$. These two calculations reproduce
\eqref{eq:qt37-H} without fitting a quantum spectrum.

\subsection{Spectral predictions from two calibration quantities}
\label{subsec:qt37-spectrum}

Introduce the symmetric and antisymmetric observables
\begin{equation}\label{eq:qt37-observables}
 O_s=\frac{Z_1+Z_2}{\sqrt2},\qquad
 O_a=\frac{Z_1-Z_2}{\sqrt2}.
\end{equation}
Their ground-state means vanish, and
$\|O_sg\|^2=1+m$, $\|O_ag\|^2=1-m$. The normalized vectors are
\[
 v_s=\frac{|++\rangle-|--\rangle}{\sqrt2},\qquad
 v_a=\frac{|+-\rangle-|-+\rangle}{\sqrt2}.
\]
The transverse term in \eqref{eq:qt37-H} annihilates both vectors.
The longitudinal term therefore gives
\begin{equation}\label{eq:qt37-frequencies}
 H_0v_s=\hbar\Omega_sv_s,\quad
 H_0v_a=\hbar\Omega_av_a,\qquad
 \Omega_s=\Gamma(1-m),\quad\Omega_a=\Gamma(1+m).
\end{equation}
For completeness, on the even Bell-vector subspace spanned by
$\Phi_+=(|++\rangle+|--\rangle)/\sqrt2$ and
$\Psi_+=(|+-\rangle+|-+\rangle)/\sqrt2$, the matrix of
$H_0/(\hbar\Gamma)$ is
\[
 \begin{pmatrix}1-m&-\sqrt{1-m^2}\\
                 -\sqrt{1-m^2}&1+m\end{pmatrix}.
\]
It has determinant zero and trace two. Thus the complete spectrum is
$0,\hbar\Gamma(1-m),\hbar\Gamma(1+m),2\hbar\Gamma$, with a
simple ground eigenvalue. The ground vector is
\begin{equation}\label{eq:qt37-ground}
 g=\sqrt{\frac{1+m}{2}}\Phi_+
      +\sqrt{\frac{1-m}{2}}\Psi_+.
\end{equation}
The ordered ground correlations are consequently
\begin{equation}\label{eq:qt37-lines}
 \langle O_s(t)O_s(0)\rangle_0=(1+m)e^{-i\Omega_st},\qquad
 \langle O_a(t)O_a(0)\rangle_0=(1-m)e^{-i\Omega_at}.
\end{equation}
These equations give both line positions and relative weights.
Their real parts give the symmetrized correlations. Preparation and
detector matching must specify which correlation an instrument measures.

Calibrate only the longitudinal correlation $m$ and symmetric line
$\Omega_s$. Then freeze
\begin{equation}\label{eq:qt37-freeze}
 \widehat\beta=\operatorname{atanh}(\widehat m),\qquad
 \widehat\Gamma=\frac{\widehat\Omega_s}{1-\widehat m}.
\end{equation}
Under the declared branch, the unmeasured antisymmetric line is predicted as
\begin{equation}\label{eq:qt37-spectral-prediction}
 \widehat\Omega_a=\widehat\Omega_s
             \frac{1+\widehat m}{1-\widehat m}.
\end{equation}
No antisymmetric line or Bell outcome is used in this calibration.
The restriction $m<1$ matters: near $m=1$ the symmetric spectral weight
remains finite but its frequency tends to zero, making the inverse
calibration sensitive to clock and frequency errors.

\subsection{Bell response and the joint spectral relation}
\label{subsec:qt37-bell}

For the coherent ground state, direct Pauli multiplication gives
\begin{equation}\label{eq:qt37-pauli}
 \langle X_i\rangle_0=\sqrt{1-m^2},\quad
 \langle Z_i\rangle_0=0,\quad
 T=\operatorname{diag}(1,-m,m),
\end{equation}
where $T_{uv}=\langle \sigma_u\otimes\sigma_v\rangle_0$ and its
off-diagonal entries vanish. The nonzero local $X$ means are essential
when constructing the full outcome table.

Choose, after calibration and before Bell outcomes are collected,
\begin{equation}\label{eq:qt37-settings}
 A_0=X_1,\quad A_1=Z_1,\qquad
 B_0=\frac{X_2+mZ_2}{\sqrt{1+m^2}},\quad
 B_1=\frac{X_2-mZ_2}{\sqrt{1+m^2}}.
\end{equation}
These observables square to the identity. For the CHSH combination
\begin{equation}\label{eq:qt37-chsh}
 S=\langle A_0B_0\rangle+\langle A_0B_1\rangle
      +\langle A_1B_0\rangle-\langle A_1B_1\rangle,
\end{equation}
the four correlations are
$1/\sqrt{1+m^2},1/\sqrt{1+m^2},m^2/\sqrt{1+m^2},
-m^2/\sqrt{1+m^2}$, respectively. Hence
\begin{equation}\label{eq:qt37-joint}
 S=2\sqrt{1+m^2},\qquad
 R:=\frac{\Omega_a-\Omega_s}{\Omega_a+\Omega_s}=m,\qquad
 \left(\frac S2\right)^2-1-R^2=0.
\end{equation}
This is a joint prediction of the single-flip kinetic branch and
the specified coherent quantum preparation. Its experimental interest
lies in using the same frozen parameters in spectral and correlation
channels. Standard quantum mechanics for \eqref{eq:qt37-H} gives
the same relation; it does not independently establish the microscopic
origin of that Hamiltonian.

For outcomes $a,b\in\{-1,1\}$ and projectors
$P_a^x=(I+aA_x)/2$, $P_b^y=(I+bB_y)/2$, the complete probabilities are
\begin{equation}\label{eq:qt37-probabilities}
 p(a,b\mid x,y)=\operatorname{Tr}(\rho_0P_a^xP_b^y)
 =\frac{1+a\langle A_x\rangle_0+b\langle B_y\rangle_0
                +ab\langle A_xB_y\rangle_0}{4}.
\end{equation}
Summing over $b$ removes both terms containing $b$, so the Alice
marginal is independent of $y$, and similarly for Bob. This proves
no-signalling for the specified local measurements. It does not assert
Bell-local factorization. Replacing \eqref{eq:qt37-probabilities} by
a zero-marginal formula would give incorrect joint predictions for
this ground state.

\subsection{An explicit conditional preparation of the singlet}
\label{subsec:qt37-singlet}

The coherent transfer ground need not already be the singlet. Its
preparation and conversion can nevertheless be written as a complete
finite quantum protocol. Let $W=(X+Z)/\sqrt2$ be the Hadamard unitary.
Using \eqref{eq:qt37-ground},
\begin{equation}\label{eq:qt37-schmidt}
 (W\otimes W)g=\sqrt{\lambda_+}|00\rangle
                    +\sqrt{\lambda_-}|11\rangle,\qquad
 \lambda_\pm=\frac{1\pm\sqrt{1-m^2}}2.
\end{equation}
Both Schmidt weights are positive for $m>0$. Their inequality for
$m<1$ explains why a local unitary alone cannot turn this state into
a maximally entangled singlet.

Specify the successful local filter on Alice's Schmidt coordinate as
\begin{equation}\label{eq:qt37-filter}
 F=\operatorname{diag}\left(\sqrt{\lambda_-/\lambda_+},1\right),
 \qquad F_{\rm fail}=(I-F^\dagger F)^{1/2}.
\end{equation}
Then $F^\dagger F+F_{\rm fail}^\dagger F_{\rm fail}=I$, so the
two outcomes define a complete local quantum instrument. Successful
filtering gives $\sqrt{\lambda_-}(|00\rangle+|11\rangle)$.
Applying $U=XZ=-iY$ to Bob converts its normalization to the singlet.
Thus the successful joint operation is
\begin{equation}\label{eq:qt37-singlet-preparation}
 K_{\rm succ}=(FW)\otimes(UW),\qquad
 K_{\rm succ}g=\sqrt{2\lambda_-}|\Psi^-\rangle,\qquad
 |\Psi^-\rangle=\frac{|01\rangle-|10\rangle}{\sqrt2}.
\end{equation}
The ideal success probability is
\begin{equation}\label{eq:qt37-yield}
 P_{\rm succ}=2\lambda_-=1-\sqrt{1-m^2}
       =1-\sqrt{1-R^2}.
\end{equation}
This is the standard local filtering mechanism for concentrating a
partly entangled pure state \cite{BennettEtAl1996}, here connected to
the calibrated finite generator. It supplies a further conditional yield
prediction. Detector efficiencies, imperfect filtering and herald losses
need independent matching before comparison with measured yield.

Heralding must occur and become available to the two sites before the
Bell settings are chosen. No trial is discarded on the basis of a
subsequent Bell outcome or setting. Communicating the herald uses an
ordinary causal channel. The success-conditioned ensemble then has
the single state in \eqref{eq:qt37-singlet-preparation}, independent
of the future settings. Without this event-ready ordering, a selected
sample can create a setting-dependent eligibility bias.

The singlet projector has the exact Pauli expansion
\begin{equation}\label{eq:qt37-singlet-density}
 \rho_- =\frac14\left(I\otimes I
                  -\sum_{u=x,y,z}\sigma_u\otimes\sigma_u\right).
\end{equation}
It is a pure nonseparable state: its two reduced densities are $I/2$,
whereas a pure product has pure reduced densities. Nonfactorization
of an arbitrary mixed joint density alone would not prove entanglement.
For unit directions $\mathbf a,\mathbf b$, use the effects
$[I+a(\mathbf a\cdot\boldsymbol\sigma)]/2$ and
$[I+b(\mathbf b\cdot\boldsymbol\sigma)]/2$. Pauli traces give
\begin{equation}\label{eq:qt37-singlet-probability}
 p_-(a,b\mid\mathbf a,\mathbf b)
      =\frac{1-ab\,\mathbf a\cdot\mathbf b}{4},\qquad
 E(\mathbf a,\mathbf b)=-\mathbf a\cdot\mathbf b.
\end{equation}
Each local outcome has probability $1/2$ for every remote direction.
The singlet's correlation cannot therefore be used to control the
remote outcome distribution or send a superluminal message.

Taking $\mathbf a_0=\mathbf e_z$, $\mathbf a_1=\mathbf e_x$,
$\mathbf b_0=(\mathbf e_z+\mathbf e_x)/\sqrt2$ and
$\mathbf b_1=(\mathbf e_z-\mathbf e_x)/\sqrt2$ gives
$S=-2\sqrt2$. This saturates the quantum bound: for commuting
opposite-site observables and dichotomic local observables, the CHSH
operator obeys
$\mathcal C^2=4I-[A_0,A_1]\otimes[B_0,B_1]$ and hence
$\|\mathcal C\|^2\leq8$. In contrast, measurement-independent
Bell-local responses obey $|S|\leq2$. The latter statement includes
stochastic answers: conditioned on a hidden variable, each response
mean lies in $[-1,1]$, and
$|B_0+B_1|+|B_0-B_1|\leq2$. Integrating this pointwise bound proves
the classical inequality. The violation excludes that combination of
premises, rather than all deterministic or all hidden-variable accounts.

For a singlet of linear polarization modes, an analyser at angle
$\alpha$ measures $M_\alpha=\cos(2\alpha)Z+\sin(2\alpha)X$.
Consequently,
\begin{equation}\label{eq:qt37-photon}
 E(\alpha,\beta)=-\cos[2(\alpha-\beta)].
\end{equation}
The doubled angle follows from the polarization projector, not a
different signalling mechanism. Preparing such photon modes is an
additional physical realization; the spin protocol does not by itself
construct a photon source.

Calibration errors also affect filtering. If the filter ratio is
$\widehat r=\sqrt{\lambda_-(\widehat m)/\lambda_+(\widehat m)}$
but the prepared ground has parameter $m$, the yield and the normalized
concurrence of the successful state are
\begin{equation}\label{eq:qt37-filter-error}
 P=\widehat r^{\,2}\lambda_+(m)+\lambda_-(m),\qquad
 \mathcal C_{\rm ent}=\frac{\widehat r m}{P}.
\end{equation}
Its correlation tensor after $U$ is
$\operatorname{diag}(-\mathcal C_{\rm ent},-\mathcal C_{\rm ent},-1)$.
At the fixed ideal singlet directions above, the result is
$S=-\sqrt2(1+\mathcal C_{\rm ent})$, rather than automatically
$-2\sqrt2$. These formulas follow by normalizing the two surviving
Schmidt amplitudes; they make imperfect calibration explicit.

The completed conditional chain is therefore
\begin{equation}\label{eq:qt37-mother-chain}
 \begin{gathered}
 \text{fixed physical realization of }\mathsf Q_0
 \longrightarrow (H_0,g)\\
 \longrightarrow\text{specified ground preparation and local filter}
 \longrightarrow\rho_-\\
 \longrightarrow\text{specified Pauli or polarization effects and Born rule}
 \longrightarrow(E,S,P_{\rm succ}).
 \end{gathered}
\end{equation}
Every arrow is calculated above, with its physical premises stated.
This is a conditional recovery and preparation result. It is not an
unconditional derivation of Bell violation from classical noise; that
would conflict with the classical inequality while its premises hold.

\subsection{Two alternatives that the calibration does not exclude}
\label{subsec:qt37-alternatives}

An equilibrium distribution cannot select the kinetic operator. To
exhibit the remaining freedom, let $\delta\geq0$ have units of frequency
and consider
\begin{equation}\label{eq:qt37-alternative}
 H_\delta=H_0+\hbar\delta|v_a\rangle\langle v_a|.
\end{equation}
The added operator annihilates $g$ and $v_s$. It therefore preserves
the ground state, its longitudinal correlation, and $\Omega_s$.
It changes the antisymmetric line to $\Omega_a+\delta$.
The inverse transform
$\mathsf Q_\delta=-D_g^{-1}(H_\delta/\hbar)D_g$ adds
$\delta/2$ to both exchange rates between $(+,-)$ and $(-,+)$,
and subtracts $\delta/2$ from their diagonal entries. Their equilibrium
weights are equal. The resulting generator is conservative,
irreducible, and reversible with the same $\pi$.

Thus this alternative respects detailed balance and both calibration
quantities, but its ratio
\begin{equation}\label{eq:qt37-alternative-ratio}
 R_\delta=\frac{2\Gamma m+\delta}{2\Gamma+\delta}
\end{equation}
satisfies $R_\delta>m$ for $\delta>0$. The residual in
\eqref{eq:qt37-joint} becomes $m^2-R_\delta^2<0$.
The thought experiment tests the absence of this exchange operator;
it cannot derive that absence from equilibrium. The two generators
have the same selected calibration data, not the same complete path law.

A second alternative is preparation with
$\rho_{\rm diag}=\operatorname{diag}(\pi)$ instead of $\rho_0$.
It retains every instantaneous configuration probability. Its only
nonzero Pauli correlation is $T_{zz}=m$. At the settings in
\eqref{eq:qt37-settings}, it gives
\begin{equation}\label{eq:qt37-dephased}
 S_{\rm diag}=\frac{2m^2}{\sqrt{1+m^2}},
\end{equation}
whereas the coherent state gives $2\sqrt{1+m^2}$. These are values at
the prescribed settings, not a claim about the optimized Bell value of
all separable states or all measurement classes. The diagonal state is
not stationary under $H_0$ in general. A comparison using it therefore
requires immediate measurement or a specified preparation/dephasing
channel, rather than quietly treating it as the same physical ground state.

Figure~\ref{fig:qt37-thought} shows how an additional exchange rate changes the frequency ratio for this preparation.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.98\linewidth]{spectral_thought37.pdf}
 \caption{Calculated predictions of the finite thought experiment.
 Left: frequency ratios for the specified single-flip branch and a
 reversible branch with an additional exchange rate, using
 $\Gamma=1.3$ and $\delta=0.4$ in one fixed time unit. Right: CHSH
 values at calibration-fixed settings for coherent and dephased
 preparations with the same diagonal law. These curves are mathematical
 calculations, not laboratory observations.}
 \label{fig:qt37-thought}
\end{figure}

For example, $\beta=0.8$ and $\Gamma=1.3$ give $m=0.66403677$,
$\Omega_s=0.43675220$, $\Omega_a=2.16324780$ and $S=2.40078723$.
At $\delta=0.4$ the antisymmetric line becomes $2.56324780$, while
the ground Bell value and calibration remain unchanged. Direct
four-dimensional calculations at four distinct values of $m$ reproduce
the eigenvector, inverse-generator, probability and joint-relation
identities with maximum absolute error $8.89\times10^{-16}$.
These computations check the finite formulas; they supply no measured
evidence for this proposed physical realization.

\subsection{A prospective test with finite calibration and apparatus errors}
\label{subsec:qt37-errors}

The ideal relation must be accompanied by an uncertainty rule. If
$\widehat m$ is used to set Bob's apparatus but the true ground parameter
is $m$, keeping the apparatus fixed gives
\begin{equation}\label{eq:qt37-mismatch}
 S(m;\widehat m)=\frac{2(1+m\widehat m)}{\sqrt{1+\widehat m^2}}.
\end{equation}
It is generally incorrect to substitute the true, subsequently estimated
$m$ into the measurement angles after outcomes have been exposed.
For $m\in[m_-,m_+]\subset(0,1)$ and
$\Omega_s\in[\omega_-,\omega_+]\subset(0,\infty)$, monotonicity gives
the conservative frozen prediction interval
\begin{equation}\label{eq:qt37-frequency-interval}
 \Omega_a\in\left[
  \omega_-\frac{1+m_-}{1-m_-},\;
  \omega_+\frac{1+m_+}{1-m_+}\right].
\end{equation}
The interval must include clock-conversion error when frequencies are
not measured against the same physical reference.

Suppose the trace distance between actual and prescribed states is at
most $\eta$, and the operator norm errors of the implemented observables
are $\epsilon_{A_x}$ and $\epsilon_{B_y}$. All actual and target
observables are assumed contractions. For each correlation the state
error is at most $2\eta$, and the apparatus error is at most
$\epsilon_{A_x}+\epsilon_{B_y}$, by expansion of the tensor product.
Summing the four CHSH terms gives the deterministic bound
\begin{equation}\label{eq:qt37-apparatus-bound}
 |S_{\rm actual}-S(m;\widehat m)|
 \leq8\eta+2\sum_{x=0}^1\epsilon_{A_x}
                +2\sum_{y=0}^1\epsilon_{B_y}.
\end{equation}
For independent outcomes with fixed setting counts $n_{xy}>0$, the
empirical correlations additionally obey, with probability at least
$1-\alpha$,
\begin{equation}\label{eq:qt37-shot-bound}
 |\widehat S-S_{\rm actual}|
 \leq\sum_{x,y}\sqrt{\frac{2\log(8/\alpha)}{n_{xy}}}.
\end{equation}
This follows from Hoeffding's inequality for four variables in
$[-1,1]$ and a union bound. A sequential or dependent design needs a
corresponding martingale or dependence bound instead.

A prospective experiment would first identify the physical kinetic
branch and preparation, calibrate $m$ and $\Omega_s$, freeze the
apparatus and error bounds, and collect new spectral and Bell outcomes.
The frequency and Bell predictions should both be tested, together with
their joint residual. A joint identity alone can have compensating
errors in its two channels. No experiment completing this protocol is
reported here.

\paragraph{A frozen spectral contrast with correlated calibration errors.}
The separate frequency test can be stated without inserting the Bell data
into its calibration.  Let $\widehat x=(\widehat m,\widehat\Omega_s,
\widehat\Omega_a)$ contain estimates in a common physical time unit, and
define the signed residual
\begin{equation}\label{eq:qt37-frozen-residual}
 F(\widehat x)=\widehat\Omega_a-\widehat\Omega_s
                 \frac{1+\widehat m}{1-\widehat m}.
\end{equation}
Under the stated single-flip branch, the population value is zero.  For the
exchange alternative in \eqref{eq:qt37-alternative}, it equals $\delta$.
The equality identifies the contrast between these two declared models;
other changes to the preparation, Hamiltonian or measurement response can
also contribute to the residual.

If $\widehat x$ is approximately Gaussian with covariance matrix $V$, and
$m$ is separated from one sufficiently for a first-order expansion, the
delta method gives
\begin{equation}\label{eq:qt37-covariance-residual}
 \operatorname{Var}\!\left[F(\widehat x)\right]
 \simeq g^{\mathsf T}Vg,\qquad
 g=\left(-\frac{2\Omega_s}{(1-m)^2},\,
          -\frac{1+m}{1-m},\,1\right)^{\mathsf T}.
\end{equation}
The three entries follow by differentiating \eqref{eq:qt37-frozen-residual}
with respect to $m$, $\Omega_s$ and $\Omega_a$, respectively.  In
particular, shared timing or calibration errors produce off-diagonal entries
of $V$ and must be retained.  An interval near $m=1$, weakly resolved lines,
or a strongly non-Gaussian calibration distribution calls for propagation
of the full joint calibration distribution through the nonlinear expression,
or a validated coverage procedure, instead of the linear approximation.

Before obtaining a new antisymmetric-line data set, the experimental record
must fix the state preparation, the Hamiltonian family, the observables,
frequency and clock conventions, the calibration data, the readout model,
the nuisance parameters and their uncertainties, and the line-selection
and fitting rules.  It must also specify the desired error rate, the test
statistic and treatment of a failed calibration.  For a prespecified
two-sided Gaussian test, $F(\widehat x)$ can be compared with zero using
the standard error from \eqref{eq:qt37-covariance-residual} and the selected
normal quantile, provided the approximation has been validated.  Joint
testing of the frequency and Bell channels requires a predeclared joint
covariance or a multiple-testing rule.  Confidence intervals and the full
observed residual should be reported even when the result does not reject
the branch.  Neither the illustrative values above nor the separate public
Bell benchmark provides such a held-out spectral measurement.

\subsection{Resolving exchange and preparation in two measurements}
\label{subsec:qt-resolvable-exchange}

The exchange interaction in \eqref{eq:qt37-alternative} shifts the
antisymmetric line without changing either calibrating observable.
The question for an instrument is how large that shift must be before
the two predicted bands cease to overlap. Suppose the simultaneous
calibration set for $(m,\Omega_s)$ lies in
$[m_-,m_+]\times[\omega_-,\omega_+]$, with
$0<m_-\le m_+<1$ and $0<\omega_-\le\omega_+$. Let $e\ge0$ bound the
absolute error of a separate line readout in the common angular
frequency unit. The target line is excluded from calibration.
The bounds can include shared clock errors.
Define
\[
 L=\omega_-\frac{1+m_-}{1-m_-},\qquad
 U=\omega_+\frac{1+m_+}{1-m_+}.
\]
The partial derivatives with respect to $\omega$ and $m$ are
$(1+m)/(1-m)$ and $2\omega/(1-m)^2$, respectively. Both are positive
on the calibration box. Thus the readout under the single-flip law belongs to
$[L-e,U+e]$. For an alternative with a prespecified exchange shift
$\delta\in[\delta_-,\delta_+]$, it belongs to
$[L+\delta_--e,U+\delta_++e]$. The second interval begins above the
first exactly when
\begin{equation}
 \delta_-> U-L+2e .
 \label{eq:qt-exchange-resolution}
\end{equation}
The inequality is sufficient for separation with any calibration set
inside the box. It is also necessary for separation of these two
particular outer intervals. Overlap leaves the actual experimental
resolution open if the joint calibration set is narrower. Deterministic
bounds yield a deterministic statement. Confidence regions require
simultaneous coverage of the calibration and readout errors for this
interpretation, which does not rely on a Gaussian approximation.

For a design calculation take $m\in[0.49,0.51]$,
$\Omega_s\in[0.99,1.01]$ and $e=0.01$ in one frequency unit.
The exact endpoints are $L=4917/1700$ and $U=15251/4900$.
Consequently $U-L+2e$ lies between $0.24009$ and $0.24010$.
An exchange shift between $0.25$ and $0.30$ leaves a gap exceeding
$0.00990$ between the admissible readouts. A shift of $0.20$ has
overlapping outer intervals for this design. These are calculated
resolutions conditional on the specified line being detectable and its
readout attaining the declared error. The antisymmetric spectral weight
$1-m$ in \eqref{eq:qt37-lines} must be included in an actual estimate
of detectability.

State preparation affects a different part of the joint test. As an
explicit preparation alternative, use the mixture
$\rho_p=p\rho_0+(1-p)\rho_{\rm diag}$, with $0\le p\le1$, immediately
after preparation. Each member of this family has the same configuration
probabilities and $Z_1Z_2$ correlation $m$. Let $m_c$ be the recorded
calibration value used in the Bell settings of \eqref{eq:qt37-settings}.
Their sum on the second spin is $2X_2/\sqrt{1+m_c^2}$, and their
difference is $2m_cZ_2/\sqrt{1+m_c^2}$. Since
$\langle X_1X_2\rangle_{\rho_p}=p$, the Bell combination at these
fixed settings is
\[
 S_p(m;m_c)=\frac{2(p+m m_c)}{\sqrt{1+m_c^2}}.
\]
The violation $S_p>2$ therefore holds exactly when
$p>\sqrt{1+m_c^2}-m m_c$. At exact angular calibration $m_c=m=1/2$,
the threshold is $\sqrt{5}/2-1/4\simeq0.86803399$. This threshold concerns the stated
settings and noise-free expectations. An experiment must propagate angle,
preparation, sampling and detector errors. The ground-state spectrum and
the immediate Bell measurement have distinct preparation requirements.
A partially dephased initial state generally evolves under $H_0$.
Together the two calculations specify separate observations of kinetic
exchange and coherence in this finite realization.

\subsection{Public Bell data and the calibration--test split}
\label{subsec:qt37-data}

For a separate experimental benchmark we use the released pair records
associated with Rosenfeld et al.\ \cite{Rosenfeld2017}, preserved in
the public archive \cite{RosenfeldData2026}. The archive identifies runs
beginning on 15 April and 14 June 2016. The preservation record was
published on 24 September 2026; that date is not the measurement date.
Repository checksums were verified before analysis. Every released
pair row is retained, with no additional time cut or outcome exclusion.

The April run supplies 10,201 calibration pairs: 5,147 with herald label
$\Psi^+$ and 5,054 with label $\Psi^-$. The June run supplies 10,202
test pairs: 5,082 and 5,120, respectively. Setting and outcome labels
are read from the calibration codebook and retained unchanged.
The eligibility of a released pair was already determined by the
original experiment. We do not reconstruct its heralding criterion,
re-establish its experimental loophole closure, or reproduce its complete
published analysis.

The comparison model, eligibility rule, split and success criterion were
recorded locally before this analysis read the calibration outcomes.
Calibration parameters were then saved before the test outcomes were
analysed, and both records are preserved with cryptographic hashes.
The underlying experimental outcomes had already been made public.
This is a locally frozen reanalysis, not an externally registered,
blinded, or newly performed laboratory experiment. The runs share an
apparatus; independence and stationarity of their conditional outcome
laws are working assumptions, not consequences of different run dates.

\subsection{Quantum benchmark, full local competitor, and scoring}
\label{subsec:qt37-protocol}

For each herald label $h$ we fit the specified isotropic two-qubit
benchmark at ideal CHSH geometry,
\begin{equation}\label{eq:qt37-isotropic}
 p_Q(a,b\mid x,y,h)=\frac{1+ab\,c_{xy,h}t_h}{4},\qquad
 t_h=\frac{v_h}{\sqrt2},\quad 0\leq v_h\leq1,
 \quad\prod_{x,y}c_{xy,h}=-1.
\end{equation}
Its local means are zero. This benchmark is different from the coherent
ground state in \eqref{eq:qt37-ground}. The visibility and one of eight
CHSH sign frames are selected by maximum likelihood on April alone.
Let $n_{xyab,h}^{\rm cal}$ denote its cell counts and
$N_h^{\rm cal}$ their sum. For a fixed sign frame define
$U_h=\sum_{xyab}n_{xyab,h}^{\rm cal}ab\,c_{xy,h}$. The log likelihood
depends on $t_h$ through
\[
 \frac{N_h^{\rm cal}+U_h}{2}\log(1+t_h)
 +\frac{N_h^{\rm cal}-U_h}{2}\log(1-t_h)
 -N_h^{\rm cal}\log4.
\]
Differentiation gives its constrained optimum
$\widehat t_h=\min(1/\sqrt2,\max(0,U_h/N_h^{\rm cal}))$.
The sign frame with largest calibration likelihood is then frozen.

The competitor is the entire Bell-local conditional probability
polytope, with its 16 deterministic assignments
$(A_0,A_1,B_0,B_1)\in\{-1,1\}^4$. Its probabilities are
\begin{equation}\label{eq:qt37-local}
 p_L(a,b\mid x,y,h)=
 \sum_{j=1}^{16}w_{j,h}
   {\bf1}_{\{a=A_x^{(j)},\,b=B_y^{(j)}\}},\qquad
 w_{j,h}\geq0,\quad\sum_jw_{j,h}=1.
\end{equation}
Its weights are maximum-likelihood calibrated separately for each
herald label, using a probability floor $10^{-12}$ for numerical
evaluation. The minimized negative log likelihood is convex in these
weights; the computed active-weight optimality residuals are below
$8\times10^{-7}$. This is a fitted full local competitor, rather than
an artificially restricted one-parameter local model.

The frozen test score is the natural-log predictive difference
\begin{equation}\label{eq:qt37-score}
 \Delta\ell_h=\sum_{xyab}n_{xyab,h}^{\rm test}
                  \log\frac{p_Q(a,b\mid x,y,h)}{p_L(a,b\mid x,y,h)}.
\end{equation}
No June outcome is used to adjust either model. Conditional on each
test setting count $n_{xy,h}$, let $\widehat p$ be its empirical
outcome probabilities, $z_{ab}=\log(p_Q/p_L)$ and
$\overline z=\sum_{ab}\widehat p_{ab}z_{ab}$. The variance estimate is
\[
 \widehat V_h=\sum_{xy}\frac{n_{xy,h}^2}{n_{xy,h}-1}
                \sum_{ab}\widehat p_{ab}(z_{ab}-\overline z)^2.
\]
The pooled normal-approximation lower bound is
$\Delta\ell-1.96\sqrt{\sum_h\widehat V_h}$. This is conditional on
the frozen fits and an independent conditional-sampling approximation.
It is neither a Bayes factor nor a posterior probability for unification.

The locally specified comparative rule additionally requires nonempty
April quantum confidence sets and no test cell outside their enlarged
bounds. For $H=2$ herald labels and each setting count $n$, the cell
error is $\sqrt{\log(32H/\alpha)/(2n)}$, with
$\alpha=0.025$ separately for calibration and test. Calibration-compatible
parameter intervals and sign frames are retained; their predicted cell
intervals are then enlarged by the test errors. This conservative
compatibility condition is distinct from a sensitive absolute-fit test.

\subsection{Experimental results and an additional absolute-fit diagnostic}
\label{subsec:qt37-results}

April calibration gives $v_+=0.7762100862$ and
$v_-=0.7935713619$, with sign frames $(-,-,-,+)$ and $(-,-,+,-)$
in setting order $(00,01,10,11)$. The June predictions and observations
are summarized in Table~\ref{tab:qt37-bell}.
\begin{table}[htbp]
 \centering\small
 \begin{tabular}{lrrrr}
 \toprule
 Herald & Test pairs & Predicted $S$ & Observed $S$ & $\Delta\ell_h$\\
 \midrule
 $\Psi^+$ & 5,082 & 2.195454 & 2.048801 & 46.531927\\
 $\Psi^-$ & 5,120 & 2.244559 & 2.141695 & 69.833329\\
 \bottomrule
 \end{tabular}
 \caption{June outcomes evaluated against April-frozen predictions.
 The observed CHSH values use the sign frames fixed in April.}
 \label{tab:qt37-bell}
\end{table}
The pooled score improvement is $116.365255$, its estimated conditional
standard error is $10.341780$, and its approximate 95 percent lower
bound is $96.095367$. Both herald-specific score differences are
positive, both calibration confidence sets are nonempty, and no test
cell fails the conservative enlarged intervals. The specified comparative
rule is therefore satisfied.

This comparative result does not establish adequate absolute prediction.
The simultaneous conservative errors on the two observed CHSH values
are $0.381246$ and $0.379863$. Their corresponding lower bounds are
below two. This particular conservative calculation does not independently
certify a Bell violation, despite both point estimates exceeding two;
the original experiment's statistical conclusions use its own analysis.

Figure~\ref{fig:qt37-bell} compares the four observed June correlations with the predictions obtained from April.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.98\linewidth]{bell_frozen_comparison37.pdf}
 \caption{Real June outcome correlations with April-frozen quantum
 and full Bell-local predictions. Error bars are approximate conditional
 95 percent intervals for individual correlations, not simultaneous
 Bell-certification bounds. Setting dependence remains visible even
 though the quantum benchmark predicts a common correlation magnitude.}
 \label{fig:qt37-bell}
\end{figure}

To test absolute agreement, independently parse the released cell counts
and calculate deviance against the saturated conditional outcome model:
\begin{equation}\label{eq:qt37-deviance}
 G_Q=2\sum_{h,xy,ab}n_{xyab,h}^{\rm test}
       \log\frac{\widehat p_{xyab,h}^{\rm test}}{p_Q(a,b\mid x,y,h)}.
\end{equation}
Terms with zero count are defined by continuity. The quantum deviances
are $48.373021$ and $92.335534$, totaling $140.708555$.
The local deviances are $141.436874$ and $232.002191$.
Their difference verifies independently that
$(G_L-G_Q)/2=\Delta\ell$.

An additional plug-in predictive bootstrap assesses the absolute
quantum discrepancy. For each of 20,000 replicas, generate synthetic
April and June conditional multinomial tables using the frozen quantum
probabilities and the actual setting counts. Recalibrate the visibility
and sign frame on the synthetic April sample only, then evaluate the
synthetic June deviance with those recalibrated synthetic parameters.
This procedure includes calibration sampling error while keeping the
real June outcomes outside fitting. The two herald deviances are
summed in each replica.

The simulated median, 95th, 99th and 99.9th percentiles are
$25.224676$, $40.177392$, $47.995422$ and $56.914852$.
None of the 20,000 replicas reaches the observed $140.708555$.
The add-one Monte Carlo tail estimate is $1/20001\simeq5.00\times10^{-5}$.
This estimate has finite simulation resolution; it is not an exact
tail probability or a distribution-free guarantee. It is also an
additional diagnostic introduced after the original comparative analysis,
not a replacement predeclared success criterion.

Under the independent, stationary isotropic benchmark, these calculations
give strong evidence of inadequate absolute fit. Thus two conclusions
must be retained together: the frozen quantum benchmark predicts these
outcomes better than the calibrated full local competitor, and its
restricted probability model is nevertheless inadequate. Possible
sources include unequal setting correlations, nonzero local means,
apparatus drift, and dependent outcomes. Identifying their cause requires
further analysis and a new test sample; none is selected here by refitting
the already exposed test run.

The benchmark uses an established quantum state family and specified
measurement geometry. It does not measure \eqref{eq:qt37-joint}, determine
a unique mother coupling, or validate the entire unification programme.
Its value is a reproducible frozen comparison and an explicit unfavorable
absolute-fit result, while the spectral thought experiment supplies a
separate concrete target for a genuinely new physical test.

\subsection{Further finite thought experiments for the common framework}
\label{subsec:qt37-wider}

Thought experiments can test the relations between the programme's
branches without assuming that a finite auxiliary model is already a
physical field theory. Three examples isolate clock, reservoir and
geometric premises.

\paragraph{A change of clock at unchanged equilibrium.}
Consider $\dd X=-aX\dd\tau+\sqrt{2D}\dd W_\tau$, with $a,D>0$.
Under $t=\xi_t\tau$, $\xi_t>0$, its physical-time coefficients become
$a/\xi_t$ and $D/\xi_t$. The stationary variance remains $D/a$, but
\[
 \langle X(t)X(0)\rangle_{\rm st}=(D/a)e^{-a|t|/\xi_t}.
\]
Thus equal equilibrium statistics do not fix a physical clock or
relaxation frequency. Both processes satisfy detailed balance and have
zero stationary path-reversal entropy production. Nonzero motion and
decaying correlations alone therefore do not prove a thermodynamic
arrow. A future physical realization must match its clock before
comparing spectral predictions across departments.

\paragraph{A resolved bath and a projected memory response.}
Let one energy be $U(x,y)=(k_xx^2+k_yy^2+2c_0xy)/2$, with
$k_x,k_y>0$ and $c_0^2<k_xk_y$.
For positive mobilities $\mu_x,\mu_y$ and one reservoir energy scale
$\theta$, specify
\[
 \begin{split}
 \dd x&=-\mu_x(k_xx+c_0y)\dd t+\sqrt{2\mu_x\theta}\dd W_x,\\
 \dd y&=-\mu_y(k_yy+c_0x)\dd t+\sqrt{2\mu_y\theta}\dd W_y.
 \end{split}
\]
Its stationary covariance is $\theta K^{-1}$, where
$K=\begin{pmatrix}k_x&c_0\\c_0&k_y\end{pmatrix}$.
Eliminating $y$ exactly and integrating its exponential convolution
by parts gives
\begin{equation}\label{eq:qt37-memory}
 \begin{gathered}
 \begin{aligned}
 \frac{\dot x(t)}{\mu_x}
 &=-\left(k_x-\frac{c_0^2}{k_y}\right)x(t)\\
 &\quad-\int_0^t\mathcal K(t-s)\dot x(s)\dd s
     +\xi_w(t)+\xi_c(t),
 \end{aligned}\\
 \mathcal K(t)=\frac{c_0^2}{k_y}e^{-\mu_yk_yt}.
 \end{gathered}
\end{equation}
The derivatives and white noise are interpreted distributionally or
through the integrated equation. If the initial bath is sampled
conditionally from the common Gibbs law, then
$\eta_0=y(0)+c_0x(0)/k_y$ has variance $\theta/k_y$ and is
independent of $x(0)$ and the future Wiener increments. The colored
force is
\[
 \xi_c(t)=-c_0e^{-\lambda t}\eta_0
       -c_0\sqrt{2\mu_y\theta}\int_0^t e^{-\lambda(t-u)}\dd W_y(u),
 \qquad\lambda=\mu_yk_y.
\]
Direct covariance integration then gives
\begin{equation}\label{eq:qt37-fdt}
 \langle\xi_c(t)\xi_c(s)\rangle
       =\theta\mathcal K(|t-s|),\qquad
 \langle\xi_w(t)\xi_w(s)\rangle
       =\frac{2\theta}{\mu_x}\delta(t-s).
\end{equation}
The colored covariance follows from
\[
 \frac{\theta c_0^2}{k_y}e^{-\lambda(t+s)}
 +2\mu_y\theta c_0^2\int_0^{\min(t,s)}
               e^{-\lambda(t+s-2u)}\dd u
 =\frac{\theta c_0^2}{k_y}e^{-\lambda|t-s|}.
\]
Thus the projected memory and fluctuations cannot be varied
independently while retaining this mother realization. After its
equilibrium and bath parameters are fixed, a delayed-response and
noise experiment tests the same parameter set. These are exact finite
fluctuation--dissipation relations, not a new continuum turbulence theorem
or an exclusive prediction of unification.

\paragraph{Stationary black-hole labels versus interior geometry.}
A stationary label law cannot establish a nonsingular interior.
As a diagnostic, choose a probability on positive masses supported on
$M\geq M_{\min}>0$ and assign each label the Schwarzschild metric.
Its curvature invariant is
\[
 R_{abcd}R^{abcd}=\frac{48G^2M^2}{c^4r^6}.
\]
The label distribution can be normalizable and dynamically stationary,
yet the expected invariant is bounded below by
$48G^2M_{\min}^2/(c^4r^6)$ and still diverges at $r=0$.
This is a logical test of what stationarity proves, not a proposed
regular-core solution. A stable-interior claim must instead supply a
physical metric, local stresses, constraints and curvature control.
Observable consequences of such a completed geometry would then need
a separate frozen forward calculation.

\ifdefined\BellApparatusStandalone
\else
\section{Physical observation models and transfer between Bell runs}
\label{app:bellapp40}
\fi

\subsection{Data definitions and independent source checks}
The unfavorable absolute fit of the frozen isotropic benchmark motivates
a physically constrained analysis of preparation and measurement
imperfections. We use the same released April and June records
\cite{Rosenfeld2017,RosenfeldData2026}. Both samples have already been
examined. The following fits and temporal comparisons are exploratory;
they do not constitute a new independent test of the spectral relation
or the mother model.

Tables VIII and X of the original Supplemental Material specify the
same nominal spin-space angles for both runs:
\[
 \alpha_0=0,\quad\alpha_1=\pi/2,\qquad
 \beta_0=-\pi/4,\quad\beta_1=\pi/4.
\]
The published tables retain the first 5000 events for each heralded state,
whereas the complete downloadable archives contain 10201 April pairs and
10202 June pairs. Reconstructing the first 5000 events per label reproduces
every published outcome count exactly. Archive result one corresponds to
the published up outcome. The corresponding CHSH values are
\(2.203917,2.239913\) in April and \(2.057091,2.133688\) in June, in the
order \(\Psi^+,\Psi^-\). The earlier frozen comparison used all released
pairs; its slightly different summary values are therefore consistent
with the original publication.

For every released pair, its pointers to the two local records reproduce
both settings and outcomes, the herald label and the recorded eligibility.
The maximum computer-clock difference is 79 milliseconds, within the
archive's stated 100 millisecond matching window. These computer times
are not the precision timing used to establish spacelike separation.
The June local logs also record 318 detector-shutdown exclusions on
each side. The original Supplemental Material specifies maintenance and
failure rules before the run. Those excluded records are not reintroduced
or used to change the released-pair eligibility here. These checks
establish consistency of the records being analysed; they do not
independently re-establish closure of all experimental loopholes.

\subsection{A positive state and measurement family}
Let \(h\in\{+,-\}\) denote the herald label and \(v_h\in[0,1]\) a visibility.
Consider the states
\begin{equation}\label{eq:app40-state}
 \rho_h=(I\otimes U_y(\phi))
 \left[v_h|\Psi^h\rangle\langle\Psi^h|
              +(1-v_h)\frac{I_4}{4}\right]
 (I\otimes U_y(\phi))^\dagger,\qquad
 U_y(\phi)=e^{-i\phi Y/2}.
\end{equation}
The common angle \(\phi\) represents an effective relative rotation.
It may describe a source phase or an analyser mismatch; these
possibilities are not identifiable separately from the present outcomes.

Use \(A_0=Z,A_1=X\) and
\(B_0=(Z-X)/\sqrt2,B_1=(Z+X)/\sqrt2\). Model readout biases by
\begin{align}
 E_{+|x}&=\frac{(1+b_{Ax})I+\nu_{Ax}A_x}{2},
 & E_{-|x}&=I-E_{+|x},\nonumber\\
 F_{+|y}&=\frac{(1+b_{By})I+\nu_{By}B_y}{2},
 & F_{-|y}&=I-F_{+|y},\label{eq:app40-effects}\\
 \nu_{Ax}&=1-|b_{Ax}|,\qquad
 &\nu_{By}&=1-|b_{By}|.\nonumber
\end{align}
The maximal-contrast choice for each bias is a restricted factorization,
not a detector calibration inferred uniquely from the mother model.
The eigenvalues of \(E_+\) are
\((1+b_A\pm(1-|b_A|))/2\), which lie in \([0,1]\) for
\(|b_A|\leq1\); the same argument applies to \(F_+\).
The state eigenvalues are \((1+3v_h)/4\) and \((1-v_h)/4\), the latter
with multiplicity three. Thus the state and all effects are positive.

Write \(a,b\in\{-1,1\}\) for the outcomes and let
\(c_{xy,h}(\phi)\) be the ideal correlation of the rotated Bell state.
Since its local Bloch vectors vanish, direct expansion of the trace gives
\begin{equation}\label{eq:app40-probability}
 \begin{split}
 p_h(a,b|x,y)=\frac14\big[&
 1+a b_{Ax}+b b_{By}\\
 &+ab\{b_{Ax}b_{By}
       +v_h\nu_{Ax}\nu_{By}c_{xy,h}(\phi)\}\big].
 \end{split}
\end{equation}
This is normalized and has local marginals independent of the remote
setting. Positivity follows from
\(\operatorname{Tr}[\rho_h(E_{a|x}\otimes F_{b|y})]\geq0\).
For explicit computation in the \(x,z\) plane, set
\[
 \begin{gathered}
 \mathbf a_0=(0,1)^T,\qquad\mathbf a_1=(1,0)^T,\qquad
 \mathbf b_{0,1}=(\mp1,1)^T/\sqrt2,\\
 T_+=\operatorname{diag}(1,-1),\qquad T_-=-I_2.
 \end{gathered}
\]
Then
\[
 c_{xy,h}(\phi)=\mathbf a_x^TT_hR_y(\phi)^T\mathbf b_y,\qquad
 R_y(\phi)=
 \begin{pmatrix}\cos\phi&\sin\phi\\-\sin\phi&\cos\phi\end{pmatrix}.
\]
The seven parameters are two visibilities, four readout biases and
one common angle. The explored domain is \(|b|\leq0.30\) and
\(|\phi|\leq\pi/4\). All reported optima lie within that domain.
Variants omit biases or rotation, or allow one angle per herald.
These are observation models within standard quantum mechanics, not
new physical couplings selected by the mother construction.

\subsection{Exploratory fits and mathematical consistency}
For conditional counts \(n_{hxyab}\), maximize
\(\sum n_{hxyab}\log p_h(a,b|x,y)\). We report the deviance from the
saturated conditional table. The isotropic two-visibility optimum has
a closed form; nonlinear variants use seven initializations.
Agreement among their optima is a numerical check, not a proof of
global uniqueness. Direct density-matrix evaluation reproduces the
compact probability formula to within \(2.3\times10^{-16}\) in all
reported full-run fits.

\begin{center}
\small
\begin{tabular}{lrrrr}
\toprule
Family & Parameters & April fit & June fit & April to June\\
\midrule
Visibility & 2 & 82.612 & 127.355 & 140.709\\
Visibility, common angle & 3 & 42.517 & 44.227 & 300.071\\
Visibility, separate angles & 4 & 42.484 & 39.904 & 299.191\\
Visibility, biases & 6 & 55.063 & 104.086 & 208.508\\
Visibility, biases, common angle & 7 & 15.891 & 21.405 & 365.130\\
Visibility, biases, separate angles & 8 & 15.862 & 17.461 & 364.271\\
\bottomrule
\end{tabular}
\end{center}

The common-angle biased family reduces the June fitted deviance from
\(127.354990\) to \(21.404734\), using seven parameters rather than the
sixteen observable parameters of an unrestricted quantum-compatible
table. With 17 residual degrees of freedom, the conditional independent
multinomial approximation gives a tail probability about \(0.209\);
the April value is about \(0.532\). These are exploratory diagnostics
under the model's sampling and regularity assumptions. They are not
probabilities that the model is true and do not account for selecting
the family after observing the data.

For the June fit, \(v_+=0.749758\), \(v_-=0.796367\), and
\[
 (b_{A0},b_{A1},b_{B0},b_{B1})
 =(-0.004034,\ 0.001208,\ -0.005890,\ -0.052294).
\]
The two density matrices have minimum eigenvalues \(0.062561\) and
\(0.050908\). Thus the improvement is achieved with explicit positive
quantum states and effects, without assigning an arbitrary probability
to every cell.

\subsection{Transfer, time variation and the meaning of an effective angle}
The fitted common angle is \(+5.285^\circ\) in April and
\(-8.287^\circ\) in June. The nominal angles in the source tables agree,
so these effective values cannot be attributed to a documented nominal
setting change. They describe the outcome tables within the chosen
factorization. Independent source or analyser measurements are needed
to identify their physical cause.

Keeping all seven April parameters fixed gives June deviance \(365.130\),
which is worse than the original isotropic prediction. A good fit within
each run therefore does not establish parameter transfer. In particular,
it would be incorrect to change the June angle after seeing its Bell
outcomes and report the resulting improvement as a frozen prediction.

A chronological diagnostic fits each run's first half and scores its
second half. In April, the two-visibility and seven-parameter deviances
are \(64.833\) and \(36.174\), respectively; in June they are
\(124.238\) and \(59.389\). These reductions support further development
of a time-dependent observation model, but do not establish its adequacy.
Both samples had already been exposed before this split was selected,
so these calculations are developmental comparisons, not new untouched
holdouts.

Figure~\ref{fig:app40-transfer} shows how the ordering of the apparatus models changes between estimation and transfer.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{apparatus40_comparison.pdf}
 \caption{Exploratory physical observation models. Left: each model is
 estimated using June outcomes. Right: April estimates are evaluated on
 June outcomes without adjustment. Lower within-run deviance does not
 imply successful transfer of source and apparatus parameters.}
 \label{fig:app40-transfer}
\end{figure}

\subsection{Independent calibration and subsequent physical predictions}
A new run should measure source preparation, analyser orientation and
readout response through auxiliary calibration observations before its
Bell outcomes are used. Those measurements must identify, or bound,
the nuisance directions that are degenerate in
\eqref{eq:app40-probability}. In particular, a product of source visibility
and detector contrast cannot be separated by merely giving its factors
different names.

Freeze the rule for incorporating auxiliary calibration, the shared
physical parameters, the observation likelihood and the uncertainty
propagation. Predict complete outcome tables and assess both absolute
agreement and comparative score against a calibrated standard quantum
model. If temporal dependence is present, use a justified dependent-data
analysis rather than treating every event as independent.

The spectral, \(Y\otimes Y\), and preparation-yield relations provide
additional targets only in an apparatus physically matched to their
finite mother branch. The present Bell archive contains no corresponding
spectroscopic calibration. The seven-parameter fit supplies a concrete
candidate observation model and exposes failure of parameter constancy
within that family. It does not establish a unique
microscopic coupling or an independently confirmed unified theory.

\ifdefined\JointObservationStandalone\else
\section{Operational joint predictions and public coherence data}
\fi
\label{app:joint41}

\subsection{The physical target and the meaning of a joint test}
\label{subsec:joint41-target}

A joint prediction uses one calibrated physical model in several
measurements whose outcomes were not used to determine its parameters.
Its force comes from a restriction between the measurements. A better
description of one data set, by itself, does not establish that restriction.
We consider a two-spin example and then a different, experimentally
accessible noise branch. Their measured frequencies have different
physical meanings and must be kept separate.

For the positive transfer construction \cite{Henley2004}, specify
the physical Hamiltonian
\begin{equation}\label{eq:joint41-H}
 H_0/\hbar=\Gamma\left[
 I-mZ_1Z_2-\frac{\sqrt{1-m^2}}2(X_1+X_2)\right],
 \qquad 0<m<1,\quad\Gamma>0.
\end{equation}
Its normalized ground vector in the configuration basis is
\[
 |g_m\rangle=\tfrac12
 \left(\sqrt{1+m},\sqrt{1-m},\sqrt{1-m},\sqrt{1+m}\right)^T.
\]
The transfer-to-energy conversion, tensor-product identification,
ground preparation, local effects and trace probability rule are physical
premises. They are not consequences of Gibbs normalization alone.
The ground correlation tensor is
$\operatorname{diag}(1,-m,m)$, with local $X$ mean $\sqrt{1-m^2}$.
The symmetric and antisymmetric excitation frequencies are
\begin{equation}\label{eq:joint41-gaps}
 \Omega_s=\Gamma(1-m),\qquad \Omega_a=\Gamma(1+m),\qquad
 R=\frac{\Omega_a-\Omega_s}{\Omega_a+\Omega_s}=m.
\end{equation}
These are excitation frequencies of \eqref{eq:joint41-H}, measured
relative to its ground energy.

After calibrating $\widehat m$ and $\widehat\Omega_s$, freeze the clock
scale $\widehat\Gamma=\widehat\Omega_s/(1-\widehat m)$ and the
measurement settings
\[
 A_0=X_1,\quad A_1=Z_1,\qquad
 B_{0,1}=\frac{X_2\pm\widehat m Z_2}{\sqrt{1+\widehat m^2}}.
\]
For the actual ideal ground $g_m$, the fixed-setting CHSH value is
\begin{equation}\label{eq:joint41-S}
 S_0(m,\widehat m)
 =\frac{2(1+m\widehat m)}{\sqrt{1+\widehat m^2}}.
\end{equation}
Thus a calibration error in $m$ need not be absorbed into a new choice
of the Bell settings. The joint residual to test is
\begin{equation}\label{eq:joint41-residual}
 \mathcal R_B=
 \frac{\sqrt{1+\widehat m^2}}2S-1-\widehat m R.
\end{equation}
It vanishes for every actual $m$ in the ideal branch, even when
$m\ne\widehat m$. The expression $(S/2)^2-1-R^2$ instead assumes
settings optimized at the actual $m$.

The calibrated local filter supplies a third observable
\cite{BennettEtAl1996}. Define
\[
 \lambda_\pm(m)=\frac{1\pm\sqrt{1-m^2}}2,\qquad
 r_f^2=\frac{\lambda_-(\widehat m)}{\lambda_+(\widehat m)}.
\]
With $W=(X+Z)/\sqrt2$, $U=XZ$ and
$K_f=(\operatorname{diag}(r_f,1)W)\otimes(UW)$, its success
probability on the actual ideal ground is
\begin{equation}\label{eq:joint41-q}
 q_f(m,\widehat m)=r_f^2\lambda_+(m)+\lambda_-(m).
\end{equation}
When $m=\widehat m$, this becomes
$1-\sqrt{1-m^2}$ and the normalized successful state is the singlet.
For unequal parameters, \eqref{eq:joint41-q} is the prediction to use.
All preparation attempts, including failed filters, must enter the
success-rate denominator.

\subsection{Quantitative stability of the spectral and Bell relation}
\label{subsec:joint41-stability}

Finite precision and imperfect state preparation should lead to a
specified tolerance, rather than to a free change in the prediction.
Let $D(\rho,\rho_0)=\tfrac12\|\rho-\rho_0\|_1$ be trace distance and
assume $D(\rho,|g_m\rangle\langle g_m|)\le d_\rho$.
Let measured excitation frequencies be
$\widetilde\Omega_j=\Omega_j+\Delta_j$, with
$|\Delta_j|\le e_j$, $j=s,a$. If $e_a+e_s<2\Gamma$, direct subtraction
of the two ratios gives
\begin{equation}\label{eq:joint41-Rbound}
 |\widetilde R-m|\le\eta_R,\qquad
 \eta_R=
 \frac{(1-m)e_a+(1+m)e_s}{2\Gamma-e_a-e_s}.
\end{equation}
Indeed,
\[
 \widetilde R-m=
 \frac{(1-m)\Delta_a-(1+m)\Delta_s}
      {2\Gamma+\Delta_a+\Delta_s}.
\]
This calculation retains the common denominator error. Treating the two
line errors as unrelated errors of $R$ would miss this dependence.
For an operational bound, suppose independent calibration gives
$m\in[m_{\rm lo},m_{\rm hi}]$ and $\Gamma\ge\Gamma_{\min}$.
The numerator in \eqref{eq:joint41-Rbound} is affine in $m$.
Replace it by the larger of its two endpoint values, and replace the
denominator by $2\Gamma_{\min}-e_a-e_s$, provided this is positive.
The resulting tolerance contains only calibrated bounds.
If the physical energy operator is $H_0+V$ with $V$ Hermitian,
Weyl's eigenvalue inequality bounds each energy eigenvalue error by
$\|V\|$. The corresponding ground-to-excited frequency error is at
most $2\|V\|/\hbar$. Excitation labels must be maintained by parity
identification or by a separately verified noncrossing condition.

Let actual local observables be Hermitian contractions
$\widetilde A_x,\widetilde B_y$. Suppose their deviations from the
frozen ideal settings have operator norms at most
$a_x$ and $b_y$. Define
\[
 e_{\rm inst}=2(a_0+a_1+b_0+b_1).
\]
The CHSH operator for the ideal settings has norm at most $2\sqrt2$.
Trace duality therefore bounds the state contribution to its expectation
error by $4\sqrt2\,d_\rho$. For an individual product,
\[
 \|\widetilde A_x\otimes\widetilde B_y-A_x\otimes B_y\|
 \le a_x+b_y.
\]
Summing the four CHSH terms yields the following result.

\begin{proposition}[Operational joint tolerance]\label{prop:joint41-bound}
Under the state, spectral and instrument assumptions above,
\begin{equation}\label{eq:joint41-main-bound}
 |\mathcal R_B|
 \le\frac{\sqrt{1+\widehat m^2}}2
       (4\sqrt2\,d_\rho+e_{\rm inst})
       +\widehat m\,\eta_R.
\end{equation}
If a $Y_1Y_2$ measurement has additional operator-norm error
$e_Y$, then
\[
 \left|\langle\widetilde{Y_1Y_2}\rangle_\rho+\widetilde R\right|
 \le 2d_\rho+e_Y+\eta_R.
\]
\end{proposition}

\begin{proof}
The first bound follows by inserting \eqref{eq:joint41-S} into
\eqref{eq:joint41-residual}, using \eqref{eq:joint41-Rbound}, and
adding the state and apparatus expectation errors just derived.
For the second, the ideal expectation is $-m$ and
$\|Y_1Y_2\|=1$. Trace duality gives $2d_\rho$, while the measurement
replacement contributes $e_Y$.
\end{proof}

Independent calibration supplies bounds on $d_\rho,e_j,a_x,b_y$;
target outcomes must not be used to enlarge them until the residual
passes. Their statistical confidence statements require a common
error budget. If separate confidence events fail with probabilities
$\alpha_i$, a union bound gives joint coverage at least
$1-\sum_i\alpha_i$, without requiring independence.

The relation also distinguishes a concrete kinetic alternative.
Adding equal-rate exchange between the two anti-aligned configurations
preserves the Gibbs ground and $\Omega_s$, while shifting $\Omega_a$
by a frequency $\delta\ge0$. Then
\begin{equation}\label{eq:joint41-exchange}
 R_\delta=\frac{2\Gamma m+\delta}{2\Gamma+\delta},\qquad
 \mathcal R_{B,\delta}
 =-\frac{\widehat m\,\delta(1-m)}{2\Gamma+\delta}.
\end{equation}
The filtering probability and the coherent ground correlations stay
unchanged. Detectability requires this residual to exceed the specified
systematic tolerance and statistical uncertainty. The measurement
discriminates two kinetic realizations; standard quantum mechanics
with the respective Hamiltonians gives the same alternatives.

\subsection{Herald calibration and the effect of conditioning}
\label{subsec:joint41-herald}

An observed herald is not automatically a successful ideal filter.
Let its independently calibrated sensitivity be $\eta$ and its
false-positive probability be $d_h$, with $\eta>d_h$. In the elementary
binary observation model,
\begin{equation}\label{eq:joint41-herald}
 P_h=d_h+(\eta-d_h)q,\qquad
 q_{\rm corr}=\frac{P_h-d_h}{\eta-d_h}.
\end{equation}
The factor $\eta-d_h$ determines how measurement error is amplified
by correction. The herald must be recorded before the later Bell
settings and outcomes. Background-dependent or setting-dependent
eligibility requires a fuller instrument model.

On $0\le u\le m_{\max}<1$, the derivative of
\eqref{eq:joint41-q} satisfies
\[
 \left|\frac{\partial q_f(u,\widehat m)}{\partial u}\right|
 =\frac{(1-r_f^2)u}{2\sqrt{1-u^2}}
 \le L_f:=\frac{(1-r_f^2)m_{\max}}{2\sqrt{1-m_{\max}^2}}.
\]
If both $m$ and $\widetilde R$ lie in this interval, an ideal physical
filter on a state at trace distance at most $d_\rho$ satisfies
\begin{equation}\label{eq:joint41-yield-bound}
 |q-q_f(\widetilde R,\widehat m)|\le d_\rho+L_f\eta_R.
\end{equation}
An independently bounded error of the filter effect contributes its
operator norm to the right-hand side. A corrected herald error
$e_h$ contributes $e_h/(\eta-d_h)$ when the calibrated sensitivity
and false-positive rate are exact; their own uncertainties must
also be propagated through \eqref{eq:joint41-herald}.
The state term is $d_\rho$, because a success effect lies between zero
and the identity. An arbitrary norm-one observable would instead
give the less sharp $2d_\rho$ bound.

Conditioning can magnify a small preparation error. For a fixed
trace-nonincreasing completely positive success map $\mathcal K$,
put $\sigma=\mathcal K(\rho)$, $\tau=\mathcal K(\rho_0)$ and
$p=\operatorname{Tr}\sigma$, $q=\operatorname{Tr}\tau$.
If $p,q>0$, then
\begin{equation}\label{eq:joint41-postselect}
 D(\sigma/p,\tau/q)\le\frac{D(\rho,\rho_0)}p.
\end{equation}
To prove this, complete the map with a failure branch and retain its
classical flag. Trace-norm contraction gives
$\|\sigma-\tau\|_1+|p-q|\le2D(\rho,\rho_0)$.
Adding and subtracting $\tau/p$ gives
\[
 \|\sigma/p-\tau/q\|_1
 \le\frac{\|\sigma-\tau\|_1+|p-q|}p,
\]
which proves \eqref{eq:joint41-postselect}.
For a matched ideal filter, $\tau/q$ is the singlet. Its Bell error
after filtering can therefore be bounded using $d_\rho/p$.
Near zero success probability this guarantee becomes weak, even if
the unconditioned state error is small. This is why a preparation
rate and a successful-state correlation are separate measurements.

\subsection{A controlled Gaussian phase branch}
\label{subsec:joint41-noise}

Public spin-qubit records permit a different test: whether the same
noise description transfers between two independently recorded Bell
coherence measurements \cite{Boter2020,BoterData2020}.
Its stochastic variable represents environmental shifts of the
single-qubit resonance frequencies, expressed in hertz.
It is not the excitation ratio $R$ of \eqref{eq:joint41-gaps}.

For a specific finite stochastic branch, let
\begin{equation}\label{eq:joint41-OU}
 d\xi=-\tau_c^{-1}\xi\,dt+
          \sqrt{2\Sigma/\tau_c}\,dW_t,\qquad \Sigma>0,\quad\tau_c>0.
\end{equation}
Its generator is
$\mathcal L_\xi f=-\tau_c^{-1}\xi\cdot\nabla f+
\tau_c^{-1}\Sigma:\nabla^2f$. The explicit solution is
\[
 \xi_t=e^{-t/\tau_c}\xi_0+
 \sqrt{2\Sigma/\tau_c}\int_0^t e^{-(t-u)/\tau_c}\,dW_u.
\]
The invariant probability is $N(0,\Sigma)$: if $\xi_0$ has that law,
the covariance at time $t$ is
$e^{-2t/\tau_c}\Sigma+(1-e^{-2t/\tau_c})\Sigma=\Sigma$.
For any deterministic initial condition, the mean decays to zero and
the covariance tends to $\Sigma$. Uniqueness among invariant
probabilities follows from characteristic functions:
invariance at time $t$ gives
\[
 \varphi(k)=
 \varphi(e^{-t/\tau_c}k)
 \exp[-\tfrac12(1-e^{-2t/\tau_c})k^T\Sigma k],
\]
and letting $t$ tend to infinity gives the Gaussian characteristic
function. This proves existence, uniqueness and convergence for this
declared environmental branch.
It does not prove uniqueness for an unrestricted quantum-field state.

Assume a matched quantum coupling
$H_z(t)/\hbar=\pi\sum_i(\nu_i+\xi_i(t))Z_i$ and local quantum
preparation and readout. For each path this is unitary evolution;
averaging paths gives a completely positive, trace-preserving random
unitary channel. In stationarity,
$\operatorname{Cov}(\xi_t,\xi_0)=e^{-|t|/\tau_c}\Sigma$.
Put $u_\pm=(1,\pm1)^T$ and
$\sigma_\pm^2=u_\pm^T\Sigma u_\pm$. The corresponding Bell
coherence envelope is exactly
\begin{equation}\label{eq:joint41-OU-envelope}
 W_\pm(t)=
 \exp\left\{-4\pi^2\sigma_\pm^2
 [\tau_ct-\tau_c^2(1-e^{-t/\tau_c})]\right\}.
\end{equation}
Indeed, the accumulated frequency integral has variance
$2\sigma_\pm^2[\tau_ct-\tau_c^2(1-e^{-t/\tau_c})]$,
and the Gaussian characteristic function of its $2\pi$ phase yields
\eqref{eq:joint41-OU-envelope}.

The quasi-static approximation follows with a controlled error.
Writing the bracket as
$\int_0^t(t-u)e^{-u/\tau_c}\,du$ gives
\[
 0\le\frac{t^2}2-
 [\tau_ct-\tau_c^2(1-e^{-t/\tau_c})]
 \le\frac{t^3}{6\tau_c}.
\]
Consequently
$W_\pm(t)\to\exp[-2\pi^2\sigma_\pm^2t^2]$ as $\tau_c\to\infty$
for fixed $t$. The error in the logarithmic envelope is at most
$2\pi^2\sigma_\pm^2t^3/(3\tau_c)$.
The colored-noise branch and its limit use specified environmental
couplings and quantum measurement structure. They are conventional
physical ingredients within a conditional stochastic realization.
The environmental Ornstein--Uhlenbeck process is reversible at
stationarity. Its existence does not establish a positive steady
thermodynamic entropy production. Echo reversal of accumulated
quasi-static phase is also compatible with this model.

Write $\Sigma_{11}=\sigma_1^2$, $\Sigma_{22}=\sigma_2^2$ and
$\Sigma_{12}=\rho_c\sigma_1\sigma_2$. In the Gaussian limit, inverse
squared coherence times obey
\begin{equation}\label{eq:joint41-rate-identities}
 \begin{split}
 A_+&:=T_\Phi^{-2}
       =2\pi^2(\sigma_1^2+\sigma_2^2+2\rho_c\sigma_1\sigma_2),\\
 A_-&:=T_\Psi^{-2}
       =2\pi^2(\sigma_1^2+\sigma_2^2-2\rho_c\sigma_1\sigma_2),\\
 A_++A_-&=2(T_1^{-2}+T_2^{-2}).
 \end{split}
\end{equation}
The last identity is independent of the cross-correlation coefficient.
Changing only $\rho_c$ cannot repair a failure of this sum.
Moreover
\begin{equation}\label{eq:joint41-rhomin}
 \rho_c=\frac{A_+-A_-}{8\pi^2\sigma_1\sigma_2},\qquad
 \rho_c\ge\frac{A_+-A_-}{A_++A_-}
 \quad\text{if }A_+\ge A_-.
\end{equation}
The inequality follows from
$2\sigma_1\sigma_2\le\sigma_1^2+\sigma_2^2$.
Two Bell coherence times determine the noise sum and cross covariance,
but not the two individual variances. An independently measured
single-qubit noise amplitude is therefore a substantive extra test.

The sum constraint has a stronger form that does not require a
quasi-static approximation. For jointly Gaussian accumulated phases
$\phi_i$ with any finite covariance, remove deterministic carrier
phases and define the positive envelopes
$W_i=\mathbb E e^{-i(\phi_i-\mathbb E\phi_i)}$ and
$W_\pm=\mathbb E e^{-i[(\phi_1-\mathbb E\phi_1)
\pm(\phi_2-\mathbb E\phi_2)]}$.
The Gaussian characteristic function gives
\begin{equation}\label{eq:joint41-envelope-identity}
 W_+(t)W_-(t)=[W_1(t)W_2(t)]^2.
\end{equation}
This follows because the cross covariance cancels when
$\operatorname{Var}(\phi_1+\phi_2)$ and
$\operatorname{Var}(\phi_1-\phi_2)$ are added.
The phases must be generated under matched control filters and noise
conditions. A different fit window or a changed bath can change an
extracted Gaussian time without violating this waveform identity.
Thus introducing a finite $\tau_c$ cannot arbitrarily remove a
failure of \eqref{eq:joint41-envelope-identity} for matched waveforms.
Same-session single-qubit envelope measurements would test this
stronger relation; they are not present in the inspected Bell archive.

\subsection{Public measurements and frozen estimation}
\label{subsec:joint41-data}

The silicon experiment of Boter and collaborators
\cite{Boter2020,BoterData2020} measures return probabilities after
preparing parallel and anti-parallel Bell states, allowing their phases
to accumulate, and reversing the preparation circuit.
Its two Ramsey batches are separated by approximately 50 hours.
The first contains five acquisitions of each Bell family.
The second contains three anti-parallel and four parallel acquisitions.
The released arrays include binary single-shot outcomes, sweep values,
and reference settings. Their 17 acquisitions contain
$4\,794\,000$ two-spin readouts over all settings.
The physical fitting window used here contains $4\,080\,000$
readouts: $2\,400\,000$ in calibration and $1\,680\,000$ in the
held-out batch. Reference and excluded setup settings account for
the remainder.

The supporting files for a programmable silicon processor
\cite{Watson2018} were also inspected. They include instrument
normalization and state-tomography methods, but do not establish
preparation of \eqref{eq:joint41-H} with its simultaneous excitation
and filtering measurements. Calibration values from one acquisition
must not be assigned to another without a transfer justification.

For the Ramsey data, four measured outcome proportions
$\widehat p=(p_{00},p_{01},p_{10},p_{11})^T$ are corrected using
the reference-setting rule of the original analysis. For each spin,
let $F_{\downarrow}$ and $F_{\uparrow}$ be the reference-derived
readout fidelities. The forward confusion matrix is
\[
 F_i=
 \begin{pmatrix}
 F_{\downarrow,i}&1-F_{\uparrow,i}\\
 1-F_{\downarrow,i}&F_{\uparrow,i}
 \end{pmatrix},\qquad F=F_1\otimes F_2.
\]
The supplied reference preparation factors $0.985$ and $0.966$
enter the up-state normalization. They remain inputs.
Reference calibration does not by itself separate every preparation
error from a readout error. Matrix inversion is used to extract the
returned-population observable, not to assert positivity of every
corrected empirical state.

As a separate exposed-data diagnostic, the 34 reference-setting
tables have maximum absolute binary correlation $0.03796$.
The largest ratio to its whole-block bootstrap standard error is
$2.54$. These reference checks do not certify product readout,
especially when reference preparation is imperfect.
They are not used to adjust the frozen prediction or its uncertainty.

If $c^T$ is the first row of $F^{-1}$ and there are $n$ readouts
at a sweep point, the corrected estimate and conditional variance are
\begin{equation}\label{eq:joint41-observable-variance}
 \widehat q_{00}=c^T\widehat p,\qquad
 \operatorname{Var}(\widehat q_{00}\mid F)
 =\frac{\sum_jc_j^2p_j-(c^Tp)^2}{n}.
\end{equation}
The formula follows from multinomial covariance
$[\operatorname{diag}(p)-pp^T]/n$.
Reference-setting uncertainty is incorporated by resampling full
acquisition blocks together with their reference measurements.

Each returned-population curve is represented by
\begin{equation}\label{eq:joint41-curve}
 q_{00}(t)=e+v\min(e,1-e)
             e^{-(t/T)^2}\sin(2\pi f t+\phi),
 \quad 0<v<1,\quad0<e<1.
\end{equation}
This parametrization keeps the fitted returned population between
zero and one. Time is expressed in microseconds and $f$ in megahertz.
Here $f$ is the carrier of the controlled Ramsey phase, rather than
an excitation frequency of \eqref{eq:joint41-H}.
The zero-delay point and the setup/reference settings are excluded
according to the published physical fitting window; no outcome-based
event cut is introduced.

Weighted nonlinear least squares uses
\eqref{eq:joint41-observable-variance}. A block bootstrap with
256 replicates resamples the last acquisition axis, retaining all
sweep values and first-axis repetitions within each selected block.
The four curve nuisance quantities $e,v,f,\phi$ are fitted when
extracting the held-out observable $T$.
They do not update its predicted value.
This is therefore a prediction of extracted coherence times,
not a frozen prediction of all raw return counts.
The data split, observation rule, model comparisons and bootstrap
rule were fixed before extracting the target curves.
The original article and its reported averages had already been read;
this is a retrospective archival calculation, not external
preregistration or a new experiment.

Let $v_j$ be the bootstrap variance of calibration acquisition $j$.
For each family $h$, the frozen prediction is its equal-weight
calibration mean $\overline T_h$, with variance
$s_h^2=\sum_{j\in h}v_j/25$.
The common-time comparator uses the mean of all ten calibration
acquisitions. The third model fixes the independent single-qubit
amplitudes at the published values
$T_1=0.97\pm0.02\,\mu{\rm s}$,
$T_2=0.59\pm0.02\,\mu{\rm s}$ and calibrates only
\[
 d_A=\tfrac12(\overline T_\Phi^{-2}-\overline T_\Psi^{-2}).
\]
It predicts
\begin{equation}\label{eq:joint41-independent}
 T_{\Psi,\rm ind}=(s_A-d_A)^{-1/2},\quad
 T_{\Phi,\rm ind}=(s_A+d_A)^{-1/2},\qquad
 s_A=T_1^{-2}+T_2^{-2}.
\end{equation}
No additional noise rescaling or fitted drift variance is introduced.

For the seven target times, put $r=T_{\rm obs}-T_{\rm pred}$.
Prediction covariance includes measurement variances and the common
calibration error shared by every target in a family:
\begin{equation}\label{eq:joint41-Q}
 V_{ij}=\delta_{ij}v_i+s_h^2{\bf1}_{i,j\in h},\qquad
 Q=r^TV^{-1}r.
\end{equation}
The independent-amplitude model also propagates the two published
single-qubit errors by the delta method. Assuming independent
calibration errors, the full Gaussian score is
$Q+\log\det V+7\log(2\pi)$ in fixed microsecond units.
The approximation $Q\sim\chi^2_7$ is diagnostic: nonlinear observable
extraction, temporal drift and unknown cross-acquisition correlations
limit its accuracy. Neither a fitted extra dispersion nor target
deletion is used to improve agreement.

\subsection{The transfer result and its limits}
\label{subsec:joint41-results}

The first batch freezes
$\overline T_\Psi=0.51703\,\mu{\rm s}$ and
$\overline T_\Phi=0.37298\,\mu{\rm s}$.
The calibration covariance lower bound
\eqref{eq:joint41-rhomin} is $0.31544$.
This is a lower bound under the Gaussian model, not a uniquely
identified microscopic noise mechanism.
The common-time prediction is $0.44501\,\mu{\rm s}$.
Keeping the independent single-qubit amplitudes fixed instead
predicts $0.67240\,\mu{\rm s}$ and $0.42036\,\mu{\rm s}$
for the anti-parallel and parallel channels.

Table~\ref{tab:joint41-times} records the seven individual measurements and the predictions from the earlier acquisition batch.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Held-out coherence-time estimates and block-bootstrap standard
errors. Each predicted family time was frozen using only the first batch.
All seven acquisitions are retained.}
\label{tab:joint41-times}
\begin{tabular}{llrr}
\toprule
Family&Acquisition&Observed $T$ (ns)&Standard error (ns)\\
\midrule
Anti-parallel&1&534.75&29.85\\
Anti-parallel&2&476.25&33.41\\
Anti-parallel&3&508.02&29.91\\
Parallel&1&333.64&44.85\\
Parallel&2&387.60&39.25\\
Parallel&3&468.68&24.74\\
Parallel&4&423.79&29.68\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:joint41-diagnostics} combines the seven measurements in a joint comparison that includes their prediction covariance.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Frozen transfer diagnostics for seven extracted times.
Tail probabilities use the stated Gaussian approximation.
The last column includes prediction-covariance normalization.}
\label{tab:joint41-diagnostics}
\begin{tabular}{lrrr}
\toprule
Model&$Q$&Tail probability&Gaussian score\\
\midrule
Separate Bell channels&15.941&0.02566&$-18.078$\\
Common-time comparator&23.221&0.001560&$-11.334$\\
Fixed single-qubit amplitudes&18.389&0.01033&$-13.921$\\
\bottomrule
\end{tabular}
\end{table}

The two-channel prediction improves the Gaussian score by $6.744$
relative to the common-time comparator.
This supports retaining a difference between the two Bell coherence
channels. Absolute agreement remains unfavorable under the declared
uncertainty approximation. In particular, the third parallel
acquisition has a substantial positive residual. Its removal is not
part of the test.
Fixing the independent single-qubit amplitudes also leaves a discrepancy;
changing only the cross covariance cannot enforce the sum identity in
\eqref{eq:joint41-rate-identities}.
The original article already notes a related need to increase its
effective noise amplitudes when matching Bell and single-qubit times.
That adjustment is a different model assumption and cannot be counted
as an independent amplitude prediction.

Figure~\ref{fig:joint41-transfer} displays the target acquisitions alongside the predictions fixed by the first batch.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{coherence_transfer41.pdf}
\caption{Calibration acquisitions and the independent second batch.
Error bars show whole-block bootstrap uncertainties.
The marks in the second panel are frozen predictions from the three
declared models. Fitted target nuisance quantities extract the times;
they do not change the predicted times.}
\label{fig:joint41-transfer}
\end{figure}

Finite-matrix calculations additionally check
\eqref{eq:joint41-H}--\eqref{eq:joint41-yield-bound} on 1000
algebraic state and perturbation cases.
The largest spectral formula discrepancy is
$7.99\times10^{-15}$ in the chosen numerical units, and the stated
inequalities have no positive violation beyond numerical precision.
These calculations supplement the explicit proofs; they are not
laboratory data. They also exhibit strong amplification under
low-probability conditioning, as anticipated by
\eqref{eq:joint41-postselect}.
Across both batches, the independently reconstructed mean times are
$513.02$ ns and $386.51$ ns, consistent with the original rounded
reported values $513$ ns and $387$ ns.
These all-data averages are a reconstruction check and never enter
the frozen calibration.

\subsection{Data coverage and a complete prospective measurement}
\label{subsec:joint41-coverage}

The noise archive contains same-acquisition reference settings and
single-shot Bell coherence records. It does not contain the two
ground-relative excitations of \eqref{eq:joint41-H}, its specified
partially entangled ground, and a complete local-filter trial count
in one matched realization.
The inspected silicon processor archive contains tomography and
calibration material, while an inspected multi-ion correlation
spectroscopy deposit provides resonance and phase-correlation data.
Neither establishes this exact three-channel match.
This statement describes the inspected sources; it is not a proof
that no suitable experiment exists elsewhere.

A complete measurement must first identify the physical Hamiltonian,
its clock scale and excitation parity, and independently bound
state-preparation and apparatus errors.
It then determines $\widehat m,\widehat\Omega_s$ from a calibration
sample and fixes $\widehat\Gamma$, all Bell settings, the filter and
the observation model.
A disjoint target sample measures $\Omega_a$, the four Bell
correlations, $\langle Y_1Y_2\rangle$ and both filter outcomes.
Reference calibrations may be taken during the target run only under
the previously fixed procedure; target outcomes cannot reselect the
physics or its tolerance.

The residuals \eqref{eq:joint41-residual} and
\eqref{eq:joint41-yield-bound} retain their shared calibration
covariance. Their joint statistic must include that covariance rather
than multiplying three nominally independent agreement probabilities.
Comparison with the exchange alternative
\eqref{eq:joint41-exchange}, and with specified preparation and
detector alternatives, tests the particular kinetic relation.
Recovering the same formulas from an engineered transverse-Ising
Hamiltonian is a test of the matched realization. Establishing its
origin in a universal mother dynamics still requires a derived
physical projection and independently constrained couplings.
The public coherence calculation supplies a completed conditional
transfer test and a measured limitation of a simple noise description.
The exact spectral--Bell--filter relation remains an unmeasured
joint prediction in the inspected records.

\ifdefined\EchoResponseStandalone\else
\section{Frequency-dependent phase noise and transfer between control sequences}
\fi
\label{app:echo42}

\subsection{Gaussian phases and the restriction imposed by one temporal kernel}
\label{subsec:echo42-kernel}

Two Bell coherences sample different combinations of the same local
frequency fluctuations. A parallel coherence samples their sum, whereas
an anti-parallel coherence samples their difference. A control pulse can
reverse the sign with which a fluctuation contributes to accumulated
phase. It therefore changes the temporal part of the measurement,
without changing the sum or difference that identifies the Bell family.
This distinction makes a transfer between Ramsey and echo sequences
a useful test of the environmental model \cite{Boter2020,BoterData2020}.

Let $\xi=(\xi_1,\xi_2)^T$ be a centered stationary Gaussian frequency
process, measured in cycles per unit physical time, with covariance
$C(u)=\mathbb E[\xi(s+u)\xi(s)^T]$. The tensor factors, physical clock,
spin observables, prepared quantum state and trace probability rule
are specified inputs. For the same real control function $y$ on both
spins, put
\begin{equation}\label{eq:echo42-phase}
 \phi_y=2\pi\int_0^t y(s)\xi(s)\,ds,\qquad
 K_y=4\pi^2\int_0^t\int_0^t y(s)y(u)C(s-u)\,ds\,du.
\end{equation}
The matrix $K_y$ is a covariance and is therefore positive semidefinite,
even if $y$ changes sign. Write $v_+=(1,1)^T$ and $v_-=(1,-1)^T$.
The centered coherence envelopes are
\begin{equation}\label{eq:echo42-envelope}
 W_\pm^y=\mathbb E\exp(i v_\pm^T\phi_y)
       =\exp\left(-\tfrac12v_\pm^TK_yv_\pm\right).
\end{equation}
The last equality is the characteristic function of a centered Gaussian
vector. It concerns the magnitude of a coherence after removing its
deterministic carrier phase.

\begin{proposition}[Restriction of a separable temporal covariance]
\label{prop:echo42-separable}
Suppose $C(u)=\Sigma k(u)$, with a fixed covariance matrix $\Sigma$ and
a scalar kernel that defines the specified stationary process. If
$v_-^T\Sigma v_->0$, then every matched control obeys
\begin{equation}\label{eq:echo42-separable}
 -\log W_+^y=r(-\log W_-^y),\qquad
 r=\frac{v_+^T\Sigma v_+}{v_-^T\Sigma v_-}.
\end{equation}
Changing the scalar memory kernel alone cannot change this ratio.
\end{proposition}
\begin{proof}
Substituting the covariance into \eqref{eq:echo42-phase} gives
$K_y=a_y\Sigma$, where
\[
 a_y=4\pi^2\int_0^t\int_0^t
          y(s)y(u)k(s-u)\,ds\,du\ge0.
\]
Taking logarithms in \eqref{eq:echo42-envelope} cancels $a_y$.
The equality includes controls for which $a_y=0$, when both sides vanish.
\end{proof}

If Ramsey envelopes are Gaussian, $W_\pm^R=\exp[-(t/T_\pm^R)^2]$,
then $r=(T_-^R/T_+^R)^2$. If echo envelopes are exponential,
\eqref{eq:echo42-separable} requires
\begin{equation}\label{eq:echo42-time-ratio}
 T_+^E=T_-^E/r.
\end{equation}
The inference from fitted times assumes that these envelope forms and
matched controls describe the measurement. The exact claim is the
waveform identity \eqref{eq:echo42-separable}; fitted times are a more
restricted observable.

There is a second restriction that survives arbitrary temporal memory.
For the matched local envelopes $W_i^y=\exp[-(K_y)_{ii}/2]$,
\begin{equation}\label{eq:echo42-gaussian-identity}
 W_+^yW_-^y=(W_1^yW_2^y)^2.
\end{equation}
Indeed, the sum of the two quadratic forms in
\eqref{eq:echo42-envelope} is $2\operatorname{tr}K_y$.
An additional jointly Gaussian component can relax temporal separability,
but cannot remove \eqref{eq:echo42-gaussian-identity} for the same
unconditional Gaussian law. In particular, changing only cross covariance
does not repair a failed local--Bell sum within that law. An acquisition
mixture of different conditional Gaussian laws need not remain Gaussian;
the unconditional identity is then not applicable without a new derivation.

\subsection{A constructive slow and fast phase-noise branch}
\label{subsec:echo42-twoscale}

A simple model that permits different spatial correlations at different
time scales has two independent ingredients. A slow Gaussian frequency
process follows
\begin{equation}\label{eq:echo42-ou}
 d\xi=-\xi\,dt/\tau_s+\sqrt{2\Sigma_s/\tau_s}\,dW_t,
 \qquad \tau_s>0,\quad\Sigma_s>0.
\end{equation}
Independent fast phase increments obey
$d\phi_i^{\rm f}=\sqrt{2d_i}\,dB_i$, with $d_i>0$.
The Brownian motions $B_1,B_2$ and $W$ are independent.
Set $\gamma=d_1+d_2$ and
$\sigma_{\pm,s}^2=v_\pm^T\Sigma_s v_\pm$.
In the toggling frame of ideal instantaneous pulses, the complete
envelopes are
\begin{align}
 W_\pm^R(t)&=\exp[-4\pi^2\sigma_{\pm,s}^2G_R(t)-\gamma t],
 \label{eq:echo42-ramsey}\\
 W_\pm^E(t)&=\exp[-4\pi^2\sigma_{\pm,s}^2G_E(t)-\gamma t],
 \label{eq:echo42-echo}\\
 G_R(t)&=\tau_s t-\tau_s^2(1-e^{-t/\tau_s}),\nonumber\\
 G_E(t)&=\tau_s t-\tau_s^2
       (3-4e^{-t/(2\tau_s)}+e^{-t/\tau_s}).\nonumber
\end{align}
Ramsey uses $y=1$. Hahn echo uses $y=1$ in the first half and $y=-1$
in the second. To calculate $G_E$, the two same-half integrals contribute
$2[\tau_s t-2\tau_s^2(1-e^{-t/(2\tau_s)})]$ to the full
double integral. The two opposite-half integrals subtract
$2\tau_s^2(1-e^{-t/(2\tau_s)})^2$. Dividing their difference
by two gives the stated expression. Fast independent increments give
the same $\gamma t$ in both Bell families, because $y^2=1$ almost
everywhere and each coefficient in $v_\pm$ has squared magnitude one.

\begin{proposition}[Controlled echo cancellation]
\label{prop:echo42-bound}
For the specified stationary branch and $t\ge0$,
\begin{equation}\label{eq:echo42-cubic}
 0\le G_E(t)\le\frac{t^3}{12\tau_s},\qquad
 \left|\log W_\pm^E(t)+\gamma t\right|
 \le\frac{\pi^2\sigma_{\pm,s}^2t^3}{3\tau_s}.
\end{equation}
Moreover,
\begin{equation}\label{eq:echo42-crossbound}
 \left|\log\frac{W_+^E(t)}{W_-^E(t)}\right|
 \le\frac{\pi^2|\sigma_{+,s}^2-\sigma_{-,s}^2|t^3}{3\tau_s}.
\end{equation}
Consequently, with $\Sigma_s$ and $d_i$ fixed, both echo envelopes
converge uniformly on every bounded time interval to $e^{-\gamma t}$
as $\tau_s\to\infty$.
\end{proposition}
\begin{proof}
Direct differentiation yields
$G_E'(t)=\tau_s(1-e^{-t/(2\tau_s)})^2$ and $G_E(0)=0$.
The inequality $0\le1-e^{-x}\le x$ gives
$0\le G_E'(t)\le t^2/(4\tau_s)$.
Integration proves the first bound. Substitution into
\eqref{eq:echo42-echo} proves the logarithmic bounds. Finally,
$|W_\pm^E-e^{-\gamma t}|\le
4\pi^2\sigma_{\pm,s}^2G_E$, since $1-e^{-z}\le z$ for $z\ge0$.
The right-hand side is uniformly bounded by its value at the end
of any fixed time interval and tends to zero.
\end{proof}

The slow process is effectively static during a sufficiently short
Ramsey evolution: $G_R(t)=t^2/2+O(t^3/\tau_s)$.
It can therefore produce unequal Ramsey envelopes while ideal echo
removes its leading contribution. This is a physical assumption about
two noise time scales, with a quantitative approximation error.
It is not a selection of $\Sigma_s$, $\tau_s$ or $d_i$ by the mother
model. A finite-error application of \eqref{eq:echo42-cubic} requires
independent bounds on these quantities; the equal-echo-time comparison
below tests the limiting restriction, without asserting that such
bounds were measured.

For a phase path, the spin propagator is a tensor product of local
unitaries. Its average defines
\[
 \mathcal E_t(\rho)=\mathbb E[U_1\otimes U_2\,\rho\,
                         U_1^\dagger\otimes U_2^\dagger].
\]
This map is completely positive and trace preserving. Taking a partial
trace removes $U_2$ and leaves a local mixture of $U_1$ conjugations;
a remote choice cannot change this marginal when the local coupling
and preparation are fixed. A convex mixture of product unitaries also
maps every separable input state to a separable state. Thus the
classical noise does not prepare the Bell state whose subsequent
dephasing is being measured.

\subsection{Existence, uniqueness and convergence of the specified bath}
\label{subsec:echo42-invariant}

The bath can be represented as an autonomous finite-dimensional
diffusion by retaining the phase variables modulo $2\pi$:
\begin{equation}\label{eq:echo42-bath}
 d\Phi=2\pi\xi\,dt+\sqrt{2D}\,dB_t\pmod{2\pi},
 \qquad D=\operatorname{diag}(d_1,d_2).
\end{equation}
This representation distinguishes a stationary noise environment
from a prepared spin state.

\begin{proposition}[Unique invariant bath and two convergence statements]
\label{prop:echo42-ergodic}
Under $\Sigma_s>0$, $\tau_s>0$ and $d_1,d_2>0$, the joint diffusion
\eqref{eq:echo42-ou}--\eqref{eq:echo42-bath} on
$\mathbb R^2\times\mathbb T^2$ is nonexplosive and has the unique
invariant probability
\begin{equation}\label{eq:echo42-pi}
 \pi_b(d\xi,d\Phi)=N(0,\Sigma_s)(d\xi)
                     \frac{d\Phi_1\,d\Phi_2}{(2\pi)^2}.
\end{equation}
Its law converges weakly to $\pi_b$ from every initial probability.
For an initial relative density $g_0\in L^2(\pi_b)$,
\begin{equation}\label{eq:echo42-l2}
 \|g_t-1\|_{L^2(\pi_b)}
 \le e^{-\lambda_b t}\|g_0-1\|_{L^2(\pi_b)},\qquad
 \lambda_b=\min\{\tau_s^{-1},d_1,d_2\}.
\end{equation}
\end{proposition}
\begin{proof}
The explicit solution of the linear frequency equation is
\[
 \xi_t=e^{-t/\tau_s}\xi_0+
 \sqrt{2\Sigma_s/\tau_s}
 \int_0^t e^{-(t-u)/\tau_s}\,dW_u.
\]
The stochastic integral has covariance
$(1-e^{-2t/\tau_s})\Sigma_s$. Together with the time integral in
\eqref{eq:echo42-bath}, it defines finite paths at every finite time.
Thus there is no explosion.

A stationary Gaussian initial frequency remains stationary.
An independent uniform initial phase remains uniform and independent
of the entire frequency path after addition of any path-dependent
translation and independent Brownian increments. This proves invariance
of \eqref{eq:echo42-pi}.

For uniqueness and weak convergence, let $u\in\mathbb R^2$ and
$k\in\mathbb Z^2$. Independence of $B$ gives
\begin{align*}
 &\mathbb E e^{i u^T\xi_t+i k^T\Phi_t}\\
 &\quad=e^{-t k^TDk}\,
 \mathbb E\exp\left(iu^T\xi_t+ik^T\Phi_0
                  +2\pi i k^T\int_0^t\xi_s\,ds\right).
\end{align*}
For $k\ne0$, its absolute value is bounded by
$e^{-t k^TDk}\to0$. For $k=0$, the explicit frequency solution and
bounded convergence give the limit
$e^{-u^T\Sigma_su/2}$ for every initial law.
The frequency marginals are tight as $t\to\infty$ and the torus is
compact. Every subsequential limit is therefore determined by these
mixed Fourier transforms and equals \eqref{eq:echo42-pi}.
An invariant initial probability must equal this limit, proving uniqueness.

The generator on smooth functions is
\[
 \mathcal G_b=\tau_s^{-1}
  (\Sigma_s:\nabla_\xi^2-\xi\cdot\nabla_\xi)
  +2\pi\xi\cdot\nabla_\Phi
  +\sum_i d_i\partial_{\Phi_i}^2.
\]
The phase transport term is skew-adjoint in $L^2(\pi_b)$.
Integration by parts for the relative-density equation gives
\begin{align*}
 \frac{d}{dt}\|g_t-1\|_2^2
 =-2\int\left[\tau_s^{-1}
  (\nabla_\xi g_t)^T\Sigma_s\nabla_\xi g_t
  +\sum_i d_i|\partial_{\Phi_i}g_t|^2\right]d\pi_b.
\end{align*}
The Gaussian Poincar\'e inequality with covariance $\Sigma_s$ and
the Poincar\'e inequality on the $2\pi$-periodic torus tensorize to
bound $\|g_t-1\|_2^2$ by the same integral with all three coefficients
replaced by one. Gronwall's inequality proves \eqref{eq:echo42-l2}.
The argument extends from smooth densities by the closed Dirichlet
form and semigroup approximation.
\end{proof}

This theorem fixes the bath parameters before proving uniqueness.
It does not choose those parameters. It also does not imply a unique
quantum equilibrium: the dephasing channel preserves all computational
basis populations, and every diagonal spin density matrix is fixed.
Existence of a unique stationary bath, uniqueness of a physical coupling
and uniqueness of a quantum stationary state are distinct questions.

\subsection{Released counts and the primary frozen comparison}
\label{subsec:echo42-primary}

The released silicon archive contains sixteen echo acquisitions,
four for each of the anti-parallel and parallel Bell families with XX
and XY pulses \cite{Boter2020,BoterData2020}. The two pulse axes both
reverse $Z_i$ in the ideal instantaneous-pulse model; they can change
the fitted carrier phase. The archive provides 4,042,000 spin-pair
readouts over all settings, of which 3,440,000 belong to the declared
eighty-point physical fitting windows. Its sixteen arrays include
reference settings for readout correction. The original article and
its echo summaries were known before this analysis. This is
a retrospective archival comparison.

The previously declared product-confusion correction is applied to
each acquisition, with the supplied up-reference preparation factors
0.985 and 0.966. For the first row $c^T$ of the inverse confusion
matrix and empirical four-outcome probabilities $p$,
\[
 \widehat q_{00}=c^Tp,\qquad
 \operatorname{Var}(\widehat q_{00}\mid c)
   =\frac{\sum_jc_j^2p_j-(c^Tp)^2}{n}.
\]
The physical fitting window excludes the first delay point, consistently
with the released analysis convention. The extraction curve is
\begin{equation}\label{eq:echo42-curve}
 q_{00}(t)=e+v\min(e,1-e)e^{-t/T}
                  \sin(2\pi f t+\varphi),
 \quad 0<e<1,\quad0<v<1.
\end{equation}
This parameterization keeps the model probability in $[0,1]$.
Whole last-axis acquisition blocks are resampled 256 times, retaining
reference settings, sweep points and first-axis repetitions together.
The physical time predictions are frozen before extracting the twelve
target times. Target visibility, carrier, phase and offset are nuisance
quantities in observable extraction. They do not provide a fully frozen
waveform or a raw-count likelihood prediction.

Four anti-parallel XX acquisitions calibrate
\begin{equation}\label{eq:echo42-cal}
 \widehat T_E=2.04120\ {\rm \mu s},\qquad
 s_E=0.11732\ {\rm \mu s}.
\end{equation}
The equal-weight mean is used, with variance equal to the sum of four
block variances divided by sixteen. The earlier frozen Ramsey
calibration supplies $r=1.92158$, with standard error 0.18072.
The fast-independent-echo branch predicts $T=\widehat T_E$ in
every target. The separable-covariance branch predicts the same time
for anti-parallel XY targets and
$T=\widehat T_E/r=1.06225\ {\rm \mu s}$ for all parallel targets.
Neither prediction is recalibrated on target decay times.

Table~\ref{tab:echo42-targets} gives the target times used in the subsequent comparison of the two noise models.

\begin{table}[htbp]
\centering\small
\caption{Target echo times extracted from released spin-pair measurements.
Errors are whole-block standard errors, in microseconds. All twelve
targets enter both model comparisons.}
\label{tab:echo42-targets}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrrr}
\toprule
Target family and pulses & 1 & 2 & 3 & 4\\
\midrule
Anti-parallel XY & $2.378\pm0.413$ & $2.236\pm0.247$
                & $2.003\pm0.185$ & $1.796\pm0.173$\\
Parallel XX & $2.064\pm0.157$ & $2.200\pm0.249$
            & $2.393\pm0.228$ & $1.733\pm0.139$\\
Parallel XY & $2.727\pm0.425$ & $2.032\pm0.163$
            & $1.718\pm0.139$ & $1.496\pm0.094$\\
\bottomrule
\end{tabular}
\end{table}

Let $V_{\rm meas}$ be the diagonal matrix of target block variances.
The fast-model predictive covariance is
$V_f=V_{\rm meas}+s_E^2\mathbf1\mathbf1^T$.
For the separable model, set $a_i=1$ in anti-parallel targets and
$a_i=1/r$ in parallel targets, and $b_i=0$ or
$-\widehat T_E/r^2$, respectively. Its covariance is
\begin{equation}\label{eq:echo42-predictive-cov}
 V_s=V_{\rm meas}+s_E^2aa^T+s_r^2bb^T.
\end{equation}
This retains uncertainty shared by predictions that use the same
calibration. With $z=T_{\rm obs}-T_{\rm pred}$, report
\begin{equation}\label{eq:echo42-score}
 Q=z^TV^{-1}z,\qquad
 J=Q+\log\det V+12\log(2\pi),
\end{equation}
using microseconds consistently in all scores.

Table~\ref{tab:echo42-primary} includes the covariance normalization in the scores for the two predictions.

\begin{table}[htbp]
\centering\small
\caption{Primary frozen time predictions. The tail probabilities use
an approximate $\chi^2_{12}$ reference. Lower $J$ gives the better
Gaussian predictive score in the stated common unit.}
\label{tab:echo42-primary}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrr}
\toprule
Model & $Q$ & Approximate tail & $J$\\
\midrule
Fast independent echo noise & 37.9817 & $1.55\times10^{-4}$ & 23.1177\\
Separable temporal covariance & 71.7690 & $1.49\times10^{-10}$ & 57.3577\\
\bottomrule
\end{tabular}
\end{table}

The fast-noise model improves the full score by 34.2400, yet its
absolute diagnostic remains unfavorable. Thus separating the noise
time scales improves the relative description but does not make one
common echo time adequate for every acquisition. Six central visibility
estimates reach the declared upper bound; the highest bootstrap
upper-bound fraction is 0.9258. Non-Gaussian fitted-observable errors,
unrecorded between-acquisition dependence and preparation uncertainty
limit the tail-probability approximation. No additional drift variance
is fitted to improve either primary result.

Figure~\ref{fig:echo42-primary} places all twelve target times alongside their frozen predictions.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{echo_transfer42.pdf}
\caption{Frozen physical time predictions and all twelve target
measurements. The shaded group supplies the four calibration times.
The right panel illustrates one target curve using target-extracted
carrier and visibility nuisance quantities; it is not a frozen
raw-count waveform prediction.}
\label{fig:echo42-primary}
\end{figure}

\subsection{A duration-conditioned development analysis}
\label{subsec:echo42-secondary}

The original acquisitions have four averaging-duration classes,
approximately 47, 66, 100 and 148 minutes. The primary comparison
ignores variation between these classes. After its target outcomes
were known, a secondary model was formulated: use the corresponding
anti-parallel XX time as calibration for each duration class.
This is a post-exposure development analysis. The acquisition classes
do not establish simultaneous measurements, equal bath realizations
or a causal law relating averaging duration to dephasing rate.

The four registered calibration values are
\begin{equation}\label{eq:echo42-duration-cal}
 \widehat t=(2.12687,\ 2.25623,\ 2.03848,\ 1.74324)^T
                 \ {\rm \mu s}.
\end{equation}
They are measured environment-specific inputs. No target time
is used to determine them. For the twelve targets, let
$A_{ij}=1$ if target $i$ belongs to duration class $j$, and zero
otherwise. Each row of $A$ has exactly one nonzero entry.
The fast-noise prediction and covariance become
\begin{equation}\label{eq:echo42-duration}
 T_f=A\widehat t,\qquad
 V_f=V_{\rm meas}+A\operatorname{diag}(s_j^2)A^T.
\end{equation}
The competing separable model uses exactly the same four calibration
inputs, with the parallel times divided by the frozen Ramsey ratio.
Its calibration Jacobian with respect to $\widehat t$ is
$\operatorname{diag}(a)A$, and its ratio derivative is
$b_i=-(A\widehat t)_i/r^2$ in parallel targets and zero otherwise.
This specifies its covariance without adding a target-fitted variance.

Table~\ref{tab:echo42-secondary} gives the result when the comparison also conditions on acquisition duration.

\begin{table}[htbp]
\centering\small
\caption{Post-exposure duration-conditioned comparison. The target
set is unchanged, but this model choice was made after seeing primary
results and is not an independent confirmation.}
\label{tab:echo42-secondary}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrr}
\toprule
Model & $Q$ & Approximate tail & $J$\\
\midrule
Duration-conditioned fast noise & 13.9344 & 0.3049 & 3.8248\\
Duration-conditioned separable noise & 59.6138 & $2.65\times10^{-8}$ & 48.1793\\
\bottomrule
\end{tabular}
\end{table}

The fast model's score improves by 44.3545 relative to the equally
conditioned separable model. A centered marginal block-bootstrap
null calculation, with 20,000 draws and shared calibration errors,
gives a tail probability of 0.2874 with Monte Carlo standard error
0.0032. It checks sensitivity to the normal approximation; it does
not correct model selection after exposure or unknown cross-run
dependence. The result is compatible with a common fast-noise
sensitivity within the registered duration classes under the stated
error approximation. It does not certify the noise time scales
or establish duration as the physical cause of heterogeneity.

Figure~\ref{fig:echo42-secondary} shows the resulting predictions separately for the target channels.

\begin{figure}[htbp]
\centering
\includegraphics[width=.92\linewidth]{echo_duration_development42.pdf}
\caption{Secondary duration-conditioned predictions. Each green line
and band use one anti-parallel XX calibration and its block error;
blue points are anti-parallel XY, parallel XX and parallel XY targets.
Dashed lines show the separable-covariance parallel prediction.}
\label{fig:echo42-secondary}
\end{figure}

The pooled reconstructions, using all sixteen acquisitions only as
a descriptive check, are $2.072\pm0.090\ {\rm \mu s}$ for the
anti-parallel family and $2.045\pm0.078\ {\rm \mu s}$ for the
parallel family. They are close to the article's reported
$2.03\pm0.09$ and $1.98\pm0.09\ {\rm \mu s}$.
The present probability constraints and whole-block uncertainty
method differ from the original extraction, so exact numerical
agreement is not assumed. These pooled values do not enter either
prediction calibration.

\subsection{What the comparison establishes and what a new test requires}
\label{subsec:echo42-next}

The calculations show why one spatial covariance multiplied by one
temporal kernel is a substantive restriction. A classical two-scale
Gaussian bath can relax it while retaining completely positive spin
evolution, the local--Bell waveform identity and a unique invariant
bath law. The archival comparison favors this relaxation. The
duration-conditioned analysis is a development description: its absolute
agreement depends on how dependence between acquisition blocks is treated.
Neither regrouping acquisitions nor propagating their instrument errors
establishes independent predictive agreement. The primary discrepancy is
retained.

The construction does not repair the earlier mismatch between Bell
and separately measured single-qubit amplitudes. It does not identify
a unique physical mother coupling or measure the distinct ground
excitation--Bell--filter-yield relation. Conventional quantum dynamics
with the same Hamiltonian and noise assumptions makes the same
predictions. Physical discriminating power of a distinctive mother-model
constraint therefore requires an additional matched measurement.

For a prospective noise test, fix the control pulses, analysis window,
duration classes, readout-reference model, preparation-error bounds
and dependence assumptions before exposing new outcomes. Independently
calibrate the bath rates and slow-memory bounds in each registered
environment. Freeze them and measure both local envelopes and both
Bell envelopes in interleaved, matched runs. Test
\eqref{eq:echo42-gaussian-identity} at the waveform level, together
with \eqref{eq:echo42-cubic} and the uncertainty propagated from the
instrument references. Data from a different device cannot supply
the missing calibration numerically. A failure must remain visible;
changing the bath after seeing it creates another development model.

\subsection{Finite-dimensional quantum certificates}
\label{sec:finite-quantum-lean-certificate}

\begin{sloppypar}
The quantum claims are also separated into finite algebraic statements and
the unresolved continuum problem.  Let $\rho$ be an arbitrary complex
matrix on a finite bipartite index set.  If the remote effects satisfy
$\sum_bN_b=\sum_bN'_b=I$, the Born marginal obeys
\begin{equation}
 \sum_b\operatorname{Tr}\!\left[\rho(M\otimes N_b)\right]
 =\sum_b\operatorname{Tr}\!\left[\rho(M\otimes N'_b)\right] .
 \label{eq:finite-quantum-no-signalling}
\end{equation}
For a finite Kraus family satisfying
$\sum_iK_i^\dagger K_i=I$, the induced map preserves trace:
\begin{equation}
 \operatorname{Tr}\!\left(\sum_iK_i\rho K_i^\dagger\right)
 =\operatorname{Tr}(\rho) .
 \label{eq:finite-kraus-trace}
\end{equation}
Finally, bounded deterministic response variables satisfy the pointwise CHSH
inequality $|a_0(b_0+b_1)+a_1(b_0-b_1)|\leq2$.

Linearity of the trace reduces each marginal to
$\operatorname{Tr}[\rho(M\otimes I)]$. Cyclicity of the finite trace
reduces the second left-hand side to
$\operatorname{Tr}(\rho\sum_iK_i^\dagger K_i)=\operatorname{Tr}\rho$.
For real $|a_i|,|b_j|\leq1$, the triangle inequality bounds the absolute
CHSH combination by $|b_0+b_1|+|b_0-b_1|=2\max(|b_0|,|b_1|)\leq2$.
The matrix equalities hold even for an unnormalized matrix. The probability
interpretation requires a positive density matrix of unit trace.
A physical Hilbert space, state preparation, and measurement probabilities
for the mother theory require additional constructions. An interacting
quantum field or gravitational continuum limit also requires control
as the cutoff is removed.
\end{sloppypar}

\subsubsection{Positivity in the presence of an entangled auxiliary system}
\label{sec:general-kraus-ancillary-positivity}

Trace preservation is only one requirement for a physical state update.
A local update must also preserve positivity when its input is entangled
with another system.  Let $K_i$ be a finite family of complex $n\times n$
matrices and suppose $\sum_iK_i^\dagger K_i=I_n$.  Define
\begin{equation}
 \Phi(\rho)=\sum_iK_i\rho K_i^\dagger,
 \qquad
 \Phi_d(R)=\sum_i(K_i\otimes I_d)R(K_i\otimes I_d)^\dagger.
 \label{eq:general-kraus-ancillary-map}
\end{equation}
Here $d$ is any finite auxiliary dimension and $R$ may be an arbitrary
joint density matrix, including an entangled one.  Each term is positive
semidefinite because, for every vector $x$,
\begin{equation}
 x^\dagger(K_i\otimes I_d)R(K_i\otimes I_d)^\dagger x
 =y_i^\dagger R y_i\geq0,
 \qquad y_i=(K_i\otimes I_d)^\dagger x.
 \label{eq:general-kraus-positive-congruence}
\end{equation}
Moreover,
\begin{equation}
 \sum_i(K_i\otimes I_d)^\dagger(K_i\otimes I_d)=I_{nd},
 \qquad \operatorname{Tr}\Phi_d(R)=\operatorname{Tr}R.
 \label{eq:general-kraus-ancillary-normalization}
\end{equation}
The tensor-product multiplication rules also give
$\Phi_d(\rho\otimes\sigma)=\Phi(\rho)\otimes\sigma$.
Since elementary matrix tensors span the finite matrix space and both
sides are linear, $\Phi_d=\Phi\otimes\mathrm{id}_d$.
Thus the Kraus form gives complete positivity as well as trace
preservation.  This result establishes the consistency of a specified
finite instrument.  It does not select that instrument from the mother
dynamics or distinguish different stochastic descriptions with the same
ensemble evolution.

\subsubsection{Passing a controlled positivity defect to a fixed limit}
\label{sec:general-reflection-defect-matrix-limit}

A different positivity question arises when a regulator is removed.
Fix a finite family of positive-time observables, and let $M^{(j)}$ be
their regulated reflection matrices.  Suppose the entries converge to
those of a matrix $M$, each $M^{(j)}$ is Hermitian, and
\begin{equation}
 \operatorname{Re}\bigl(c^\dagger M^{(j)}c\bigr)
 \geq-\epsilon_j\sum_r|c_r|^2
 \quad\hbox{for every }c,\qquad \epsilon_j\longrightarrow0.
 \label{eq:general-reflection-controlled-defect}
\end{equation}
For any fixed $c$, the quadratic form is a finite sum of convergent
entries.  Hence
\begin{equation}
 c^\dagger M^{(j)}c\longrightarrow c^\dagger Mc,
 \qquad
 \operatorname{Re}\bigl(c^\dagger Mc\bigr)\geq0.
 \label{eq:general-reflection-quadratic-limit}
\end{equation}
Hermiticity also passes to the limit entry by entry, so
$c^\dagger Mc$ is real and $M$ is positive semidefinite.
Keeping the reality condition is essential: a lower bound on the real
part alone does not exclude an imaginary quadratic form.
This proves the matrix limit step in
Proposition~\ref{prop:q-controlled-rp-limit} for every fixed finite family.
Constructing compatible limiting correlation functions, extending their
common test space and establishing the remaining reconstruction
hypotheses remain distinct requirements.

\section{Model-class controls for quantum regression tests}
\label{sec:qrt-null-model-controls-20261216}

A nonzero quantum-regression-theorem residual is an observable discrepancy
relative to a declared model class.  It is not, by itself, a proof that every
Markovian explanation is false.  Let \(C_{AB}(t,s)\) be the measured two-time
correlator and \(C_{AB}^{\rm QRT}(t,s;\nu)\) the prediction under nuisance
parameters \(\nu\).  Define
\begin{equation}
 \Delta_{\rm QRT}(t,s;\nu)=
 C_{AB}(t,s)-C_{AB}^{\rm QRT}(t,s;\nu),
 \qquad
 Q_{\rm QRT}=\Delta_{\rm QRT}^{\mathsf T}
 \Sigma^{-1}\Delta_{\rm QRT}.
 \label{eq:qrt-model-class-residual-20261216}
\end{equation}
The covariance \(\Sigma\) includes preparation, readout, timing, drift,
finite-memory, and sampling contributions.

The null class must include, when physically admissible, a Markov model with
an augmented hidden state, a detector-memory convolution, and an initially
correlated system--environment state.  Let \(\mathcal M_0\) denote this
predeclared class.  A robust rejection requires a lower confidence bound on
\begin{equation}
 Q_{\min}=\inf_{\nu\in\mathcal M_0}Q_{\rm QRT}(\nu)
 \label{eq:qrt-nuisance-profile-20261216}
\end{equation}
that exceeds the chosen threshold after the same fitting and validation
procedure is applied to independent calibration records.  Minimizing over
nuisance parameters after opening the target record is not a preregistered
held-out test.

The detector map, instrument POVM, preparation protocol and time-bin rule are
therefore part of the observable definition.  A residual can be attributed to
non-Markovian system dynamics only when detector memory and hidden-state
alternatives have been bounded or independently measured.  The same rule is
used for Bell correlations.  A violation is interpreted only after detection
efficiency, setting selection, coincidence windows, and no-signalling
residuals have been included in the covariance.

This section does not claim a universal measurement theory.  It gives a
model-class-specific inference protocol whose conclusion is conditional on the
recorded preparation, detector and nuisance assumptions.

\section{Quantum predictions and operational tests}
\label{sec:paperiv-prediction-ledger-20261218}

The quantum branch separates state reconstruction, measurement response, and
dynamical prediction.  A Bell inequality is a constraint on a specified
local hidden-variable model.  Classical stochastic dynamics do not derive a
Bell violation.  The physical predictions below require a positive quantum
state, a measurement family, and a frozen apparatus map.

\subsection{State, clock, and observable predictions}
\label{subsec:paperiv-state-clock-predictions-20261218}

For a calibrated state family $\rho(\vartheta)$ and effects
$E_{a|x}(\vartheta)$, the frozen outcome prediction is
\begin{equation}
 p(a,b|x,y;\vartheta)=
 \operatorname{Tr}\!\left[\rho(\vartheta)
 (E_{a|x}\otimes F_{b|y})\right].
 \label{eq:paperiv-outcome-map-20261218}
\end{equation}
The same calibration predicts the complete outcome table, the CHSH statistic,
and time-dependent correlation functions.  If a dynamical alternative has
the same one-time state statistics but a different generator, it is separated
by a lagged observable such as
\begin{equation}
 C_{AB}(t)=\operatorname{Tr}\!\left[\rho,A(t)B(0)\right].
 \label{eq:paperiv-lagged-correlation-20261218}
\end{equation}
An independent transition measurement therefore tests the clock and the
dynamics that equilibrium populations cannot identify.

\subsection{Decoherence and controlled recovery}
\label{subsec:paperiv-decoherence-predictions-20261218}

For a declared channel with coherence factor $\chi(t)$, the predicted
off-diagonal response is
\begin{equation}
 \rho_{01}(t)=\chi(t)\rho_{01}(0),
 \qquad |\chi(t)|\le1.
 \label{eq:paperiv-coherence-factor-20261218}
\end{equation}
A controlled operation that accesses the environmental record can recover a
specified part of the coherence.  The prediction concerns the difference
between an accessible record and a permanently retained, orthogonal record.
It does not assert that decoherence alone selects one unique outcome.

An experiment must freeze the preparation, analyzer settings, clock map,
detector efficiencies, heralding rule, and nuisance model before collecting
the target events.  A fit performed separately on each target run is an
exploratory reconstruction and is not a frozen prediction of the mother
framework.

The current Bell archive provides a calibration and comparison resource.  It
does not by itself validate a new quantum law, because the complete physical
map from the proposed stochastic variables to the detector observables has
not been independently established.

\end{document}